\documentclass[11pt,reqno,a4paper]{amsart}

\ifdefined\pdfgentounicode
  \ifnum\pdfgentounicode=0
    \input{glyphtounicode.tex}
  \fi
\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[width=450pt,hcentering,height=686pt,headsep=13pt,headheight=14pt]{geometry}
\usepackage{microtype,enumitem,booktabs}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
  colorlinks=true,linkcolor=black!72!blue,citecolor=black!65!blue,
  urlcolor=black!65!blue,pdfborder={0 0 0}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=2}
\hypersetup{pdftitle={Finite-time blow-up of the velocity for the three-dimensional Euler equations},
  pdfsubject={Incompressible Euler equations and formation of singularities}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate,1]{label=\upshape(\arabic*),ref=\arabic*,leftmargin=2em,
  labelsep=.55em,itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[1]

\ifdefined\AddToHook
  \newcommand{\keeptogether}[1]{\AddToHook{env/#1/begin}{\samepage}}
\else
  \usepackage{etoolbox}
  \newcommand{\keeptogether}[1]{\AtBeginEnvironment{#1}{\samepage}}
\fi
\keeptogether{theorem}
\keeptogether{proposition}
\keeptogether{lemma}
\keeptogether{corollary}
\keeptogether{definition}
\keeptogether{remark}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\dist}{dist}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\eps}{\varepsilon}

\newcommand{\ideafigure}{%
  \definecolor{ink}{HTML}{1D2B36}%
  \definecolor{axisgray}{HTML}{576571}%
  \definecolor{guidegray}{HTML}{89949B}%
  \definecolor{plusflow}{HTML}{05608B}%
  \definecolor{minusflow}{HTML}{B64415}%
  \definecolor{pluswash}{HTML}{E2F1F8}%
  \definecolor{minuswash}{HTML}{FCEBE0}%
  \definecolor{bound}{HTML}{11655E}%
  \definecolor{gain}{HTML}{744589}%
  \tikzset{
    idea/.style={x=1pt,y=1pt,font=\small,text=ink,line cap=round,line join=round,
      every node/.style={inner sep=1.3pt},>=Latex},
    heading/.style={font=\small\bfseries},
    axis/.style={draw=axisgray,line width=.53pt,-{Latex[length=4.2pt,width=3.3pt]}},
    guide/.style={draw=guidegray,line width=.55pt,dash pattern=on 2pt off 2pt},
    tick/.style={draw=axisgray,line width=.5pt},
    rule/.style={draw=guidegray!38,line width=.4pt},
    keypoint/.style={draw=white,line width=.8pt}
  }%
}

\author{Jeaheang Bang}
\address{Institute for Theoretical Sciences, Westlake University, 600 Dunyu Road, Xihu District, Hangzhou 310030, Zhejiang Province, P.R. China. \newline Westlake Institute for Advanced Study, 18 Shilongshan Road, Xihu District, Hangzhou 310024, Zhejiang Province, P.R. China.
}
\email{jhbang@westlake.edu.cn}

\author{Alexey Cheskidov}
\address{Institute for Theoretical Sciences, Westlake University, 600 Dunyu Road, 310030 Hangzhou, Zhejiang, China}
\email{cheskidov@westlake.edu.cn}

\begin{document}

\title[Velocity blow-up for the Euler equations]{Finite-time blow-up of the velocity\\
for the three-dimensional Euler equations}

\begin{abstract}
We study the growth of the velocity in the three-dimensional 
unforced Euler equations on $\R^3$. We construct a smooth, compactly supported
initial velocity for which the solution has finite lifespan and the
$L^\infty$ norm of the \emph{velocity} on every ball about a fixed point
tends to infinity at the first singular time.

Our construction exploits \emph{multiscale rippling} of shear
layers. A Kelvin--Helmholtz-type instability leads to local
thinning of layers of opposing flow and amplification of the
velocity. Repeating this mechanism on successively smaller
scales accelerates different groups of particles to arbitrarily
large speeds near a single point.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}

\subsection{The problem}
We consider the incompressible Euler equations on $\R^3$,
\begin{equation}\label{eq:euler}
 \left\{\begin{aligned}
  \partial_t u+(u\cdot\nabla)u+\nabla p&=0,\\
  \diver u&=0,\\
  u|_{t=-1}&=u_0 ,
 \end{aligned}\right.
\end{equation}
where $u$ and $p$ denote the velocity and pressure of a fluid of unit density.

In this paper, we are interested in the following question: 
\emph{Can the maximum speed tend to infinity in finite time even
when the initial velocity is smooth and compactly supported?}

The Beale--Kato--Majda criterion \cite{BKM} requires the time integral
of the vorticity norm $\|\curl u(t)\|_{L^\infty}$ to diverge at the
first singular time, a condition compatible with bounded velocity.

Let $B_r$ denote the open ball of radius $r$ centered at the origin
and set $H^\infty=\bigcap_{m\geq 0}H^m(\R^3)$.

\begin{theorem}\label{thm:main}
There exists a divergence-free $u_0\in C^\infty_c(\R^3)$ such that the
solution of \eqref{eq:euler} has the following properties.
\begin{enumerate}
\item For every $-1<t_0<0$, $u\in C^\infty([-1,t_0];H^\infty)$ and
$\|u(t)\|_{L^2}=\|u_0\|_{L^2}$ on $[-1,t_0]$.
\item For every $r>0$,
\begin{equation}\label{eq:blowup}
 \lim_{t\to 0^-}\|u(t)\|_{L^\infty(B_r)}=\infty .
\end{equation}
\end{enumerate}
\end{theorem}

Thus the maximal forward lifespan of the classical solution with data
$u_0$ is one. We have chosen zero as the terminal time since several
parts of the construction prescribe data there. 

During a brief pressure pulse, particles in adjacent layers gain
speed while moving in opposite directions. Figure~\ref{fig:particles}
shows such a pulse computed from the smooth hydrostatic model of
Section~\ref{sec:layers}. At each $x$ the pressure force $-p_x$
is the same in every layer. The particles that gain speed approach
the pressure minimum at $x=0$ from opposite sides, the blue ones
from the left and the orange ones from the right.

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/figure-1-stack.pdf}
\caption{Particle motion at $t=-0.04$ and $t=0$ for $N=4$,
$\eta=0.01$ and $L=64$. The $x$-velocity changes sign across each
sheet. The rightward (blue) layers thin just to the left of $x=0$
and the leftward (orange) layers just to the right. Dark curves
mark the central sections of the sheets. Streaks trace paths of
equal duration. Arrows show projected velocities at fixed points
on a common scale. Height and transverse displacements are magnified.}
\label{fig:particles}
\end{figure}

Now we will explain how these thin layers form. Figure~\ref{fig:two-scales} shows
the larger shear that prepares them. We measure the streamwise
velocity along this shear in a frame moving with its central
velocity. In (a) the two broad currents lie on opposite sides of
the dashed line. In (b) a weak transverse motion brings rightward
flow across the line at one height and leftward flow at the next.
The steeper the shear, the larger the velocity difference produced
by a given displacement. In (c) the direction of flow now alternates
with height in a stack of thin layers. On the much shorter time
scale of the pulse in (d)--(f), particles in these layers gain
speed while the outer flow changes little.

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/two-scales-six-times.pdf}
\caption{Two scales in one step of the construction, shown
schematically at six successive times. On the cut face the solid
curve marks where the streamwise velocity changes sign and the
dashed line marks its initial position. The thin layers and the
transverse motion are magnified. Thick arrows show streamwise
velocities on a common scale. The aligned arrows beneath (d)--(f)
show how the speed in the lower blue layer grows to exceed that
of the outer flow.}
\label{fig:two-scales}
\end{figure}

Each pulse gives a finite gain in speed. We repeat the construction
on successively smaller scales near the origin, accelerating a
different group of particles at each step while preserving the
speed bounds already obtained. The resulting sequence of smooth
solutions of the unforced Euler equations, with varying initial
velocities, converges on compact time intervals in $[-1,0)$.
The limiting solution has particle paths
$\gamma_j\in C^1([-1,0];\R^3)$ satisfying
\[
 \dot\gamma_j(t)=u(t,\gamma_j(t))\quad(t<0),\qquad \gamma_j(0)\to0,\qquad
    |\dot\gamma_j(0)|\to\infty .
\]
Here $\dot\gamma_j(0)$ is the left derivative of the path.
Given $r,L>0$, choose $j$ so that $|\gamma_j(0)|<r$ and
$|\dot\gamma_j(0)|>L$. By continuity this same particle stays in
$B_r$ with speed greater than $L$ for \emph{every} $t<0$
sufficiently close to zero. This gives \eqref{eq:blowup} (see
Figure~\ref{fig:mechanism}(c)).

\begin{remark}[\textit{Choice of the initial data}]
\itshape
In our original construction, we started with a smooth, compactly
supported, divergence-free velocity equal to
$\delta_0 x_2\mathbf{e}_1$ near the origin, with $\delta_0>0$
sufficiently small. We then introduced a localized oscillation
to produce the large transverse shear needed to start the iteration.
This construction is more closely aligned with the geometric
picture illustrated in our figures.

In the present proof, we construct our initial data as a small perturbation in $H^6$ of a steady flow obtained by rescaling Gavrilov's solution \cite{Gav}. This allows us to produce the required large
shear directly and considerably simplifies the initial step.
Although Gavrilov's solution is axisymmetric, axisymmetry plays
no role in the subsequent iteration.
\end{remark}

\subsection{Previous results}
The local theory of the Euler equations for smooth data is classical
(see, for instance, Kato \cite{Kato}). An important distinction in the
singularity problem is the regularity of the initial velocity.

\subsubsection*{Axisymmetric Euler flows without swirl}
For these flows in $\R^3$, global regularity for smooth, sufficiently
decaying data goes back to Ukhovskii and Yudovich \cite{UY}. In cylindrical
coordinates $(r,\theta,z)$ the vorticity is purely azimuthal and
$\omega^\theta/r$ is transported by the flow. For a $C^{1,\alpha}$
velocity, however, $\omega^\theta$ need only vanish like $r^\alpha$
at the axis, so the transported quantity can be unbounded.
For finite-energy data with compactly supported vorticity, Danchin's
criterion \cite{Danchin} gives global regularity when
$u_0\in C^{1,\alpha}$ with $\alpha>1/3$. Shao, Wei and Z.~Zhang
\cite{SWZglobal} covered the endpoint $\alpha=1/3$.

Elgindi \cite{Elgindi} constructed self-similar solutions without swirl
for which the vorticity blows up in finite time, starting from a
$C^{1,\alpha}$ velocity for sufficiently small $\alpha>0$. Elgindi, Ghoul and
Masmoudi \cite{EGM} proved stability and obtained finite-energy
examples. Numerical computations of Hou and S.~Zhang \cite{HZ}
suggested that blow-up could occur throughout the range
$0<\alpha<1/3$. C\'ordoba, Mart\'inez-Zoroa and Zheng \cite{CMZ}
introduced a multiscale construction in which separated regions of
vorticity interact. For small $\alpha>0$ they obtained finite-energy
initial velocities in $C^{1,\alpha}$ that are smooth away from the origin.

For each prescribed $0<\alpha<1/3$, Shkoller \cite{Shkoller},
Chen \cite{ChenI,ChenII} and Shao, Wei, P.~Zhang and Z.~Zhang
\cite{SWZZ} obtained finite-time blow-up with $C^{1,\alpha}$ initial
velocity. Bang and Cheskidov \cite{BC} used a multiscale construction
to obtain blow-up for a single compactly supported initial vorticity
belonging to $C^\alpha$ for every $0<\alpha<1/3$ simultaneously.
For related multiscale constructions in the study of ill-posedness
of the Euler equations in critical spaces, see Kim and Jeong \cite{KJ}
and Bang and Cheskidov \cite{BCLorentz}.
Blow-up of the vorticity alone does not imply the growth of the
speed required in \eqref{eq:blowup}.

\subsubsection*{Blow-up from smooth initial data}
For axisymmetric flows with swirl, Chen and Hou \cite{CH1,CH2} proved
finite-time singularity formation on the boundary of an axially
periodic cylinder from smooth initial data.

For smooth compactly supported initial velocities in $\R^3$,
OpenAI \cite[Theorem 1.1]{OAI} constructed a solution with finite
lifespan and unbounded velocity gradient. 
In the periodic case Alp\"oge, Buckmaster and Coiculescu \cite{ABC}
construct a solution for which the vorticity at the origin blows up
and the velocity stays bounded. For axisymmetric flows Shao, Wei and
Zhang \cite{SWZ} obtain finite-time blow-up by adding swirl to a
smooth initial velocity without swirl in $\mathbb{R}^3$.
Bang, Cheskidov and Hou \cite{BCH} construct smooth pure-swirl initial
data in an axially periodic cylindrical annulus. The axial vorticity
tends to $-\infty$ in finite time along a particle path that stays
away from both walls.

Finite-time blow-up from smooth periodic initial data without external
forcing has also been established for the incompressible porous media
equation \cite{DaiIPM,ZhengIPM}, the inviscid Boussinesq equations
\cite{CHXBoussinesq}, and the inviscid surface quasi-geostrophic
equation \cite{SilvestreSQG}.

\subsubsection*{Convex integration and inverse cascades}
Infinitely many frequencies are also superposed in convex integration,
where quadratic averages cancel stresses \cite{DLS}. Convex integration
can be used to produce a smooth inverse cascade from infinite wavenumber,
as in \cite{CDP}, where the construction relies on the Laplacian.
In our construction, each wave generates a mean whose effect before
release must be summable.

\subsubsection*{Velocity bounds and self-similarity for Navier--Stokes}
For the unforced Navier--Stokes equations in $\R^3$, the speed must
become unbounded as the first singular time is approached from the
left. Indeed, let $T<\infty$ be the first singular time of a solution
with smooth, compactly supported initial data. With viscosity
normalized to one, Leray's 1934 estimate \cite{Leray} reads
\[
 \|u(t)\|_\infty\geq \frac{c}{\sqrt{T-t}}
\]
for an absolute constant $c>0$. Escauriaza, Seregin and
\v{S}ver\'ak \cite{ESS} proved regularity under a uniform bound on
the $L^3$ norm of the velocity. Seregin \cite{Seregin} subsequently
showed that $\|u(t)\|_{L^3}\to\infty$ as $t \to  T^-$. For the
Euler equations, as the examples above illustrate, the velocity
can remain bounded up to the singular time.

Leray \cite{Leray} also proposed looking for backward self-similar
solutions. Ne\v{c}as, R\r{u}\v{z}i\v{c}ka and \v{S}ver\'ak \cite{NRS}
ruled out nontrivial profiles in $L^3(\R^3)$. Tsai \cite{Tsai}
extended this nonexistence result to backward self-similar solutions
satisfying local energy estimates.

\subsubsection*{Blow-up constructions for Navier--Stokes and related models}
Tao \cite{Tao} constructed finite-time blow-up for an averaged
Navier--Stokes equation retaining the energy cancellation of the
original nonlinearity. C\'ordoba, Mart\'inez-Zoroa and Zheng
\cite{CMZNS} constructed finite-time singularities for the forced
hypodissipative Navier--Stokes equations for sufficiently small
positive orders of dissipation.

For the three-dimensional Navier--Stokes equations with a smooth
compactly supported force, OpenAI \cite[Theorem 1.1]{OAIN} constructed
a solution starting from rest which develops unbounded velocity in
finite time while its kinetic energy remains bounded. The construction
uses a contracting vortex whose radial length scale shrinks faster
than its axial length scale. Near the edge of the vortex the
background shear amplifies oscillations whose mean momentum flux
compensates for an imbalance in the momentum equation. Viscosity
enters the leading-order balance in the core and eventually damps
the oscillations \cite[Section 2]{OAIN}. 

For the unforced Navier--Stokes equations, Alp\"oge and Buckmaster
\cite{ABNS} have announced a computer-assisted construction of
finite-time blow-up from smooth initial data. Their argument uses
a backward discretely self-similar profile and its stability
properties.

In this paper we show that the inviscid dynamics alone produce unbounded velocity from
smooth initial data of finite energy. Our proof of
Theorem~\ref{thm:main} does not use either Navier--Stokes blow-up
result. As in \cite{OAIN}, a background shear amplifies
oscillations. In our construction these oscillations prepare the
thin shear of small amplitude in Figure~\ref{fig:two-scales}(a)--(c).
The large gain in speed comes from the pressure gradient acting
on the resulting layers, as in Figure~\ref{fig:particles}.

\subsection{Main ideas of the construction}\label{sub:ideas}
We begin in Figure~\ref{fig:two-scales}(c) with the thin layers
already in place. We return to their preparation after describing
the pressure pulse and its correction.

\subsubsection*{Acceleration in a thin layer}
In a thin strip the pressure is independent of height to leading
order. The relative thicknesses $h_\pm$ and horizontal velocities
$v_\pm$ of two layers satisfy
\[
 \partial_t h_\pm+\partial_x(h_\pm v_\pm)=0,\qquad
 \partial_t v_\pm+v_\pm\partial_x v_\pm=-\partial_x p .
\]
We take $h_++h_-=1$ and $h_+v_++h_-v_-=0$. Write $a=v_+>0$
and $b=-v_->0$ for the two speeds. Since $h_+a=h_-b$, the faster
layer is the thinner one. Differentiating the zero flux identity
in time determines the pressure up to a function of time. We obtain
\[
 h_+=\frac{b}{a+b},\qquad h_-=\frac{a}{a+b},\qquad
 p=-h_+v_+^2-h_-v_-^2=-ab .
\]
An explicit example of a two-layer flow is Duchon and Robert's
hydrostatic vortex sheet \cite{DR} in the formulation of
Brenier \cite{BrGeo}.

At each $x$ both layers feel the same force. Along a particle
the rate of change of $v_\pm^2/2$ is $-v_\pm p_x$. The two
particles in Figure~\ref{fig:mechanism}(a) gain speed on opposite
slopes. They reach $x=0$ with velocities $\pm N$, $N\gg1$.
There $p=-N^2$ and the force vanishes by symmetry.

\begin{figure}[!htbp]
\centering
\ideafigure
\begin{tikzpicture}[idea,
  thinaxis/.style={draw=axisgray,line width=.48pt,-{Latex[length=4pt,width=3pt]}},
  interface/.style={draw=axisgray,line width=.67pt},
  pressure/.style={draw=ink,line width=1.25pt},
  velocity/.style={line width=1.8pt,-{Latex[length=7pt,width=5.8pt]}},
  force/.style={draw=ink,line width=1.05pt,-{Latex[length=5.6pt,width=4.5pt]}},
  marker/.style={draw=white,line width=.7pt},
  interval/.style={draw=bound,line width=1.6pt},
]

\def\stripframe{%
  \draw[interface] (-101,-14) -- (101,-14) (-101,-76) -- (101,-76);
  \draw[thinaxis] (-101,-89) -- (104,-89) node[right] {$x$};
  \node[above] at (0,-89) {$0$};
  \draw[axisgray,line width=.46pt] (0,-89) -- (0,-91.5);
}

\begin{scope}[shift={(101,0)}]
  \node[heading] at (0,0) {(a)\quad Acceleration toward lower pressure};
  \def\seam{(-101,-34) .. controls (-54,-34) and (54,-56) .. (101,-56)}
  \fill[pluswash] \seam -- (101,-14) -- (-101,-14) -- cycle;
  \fill[minuswash] \seam -- (101,-76) -- (-101,-76) -- cycle;
  \draw[interface] \seam;
  \stripframe
  \draw[guide] (-53,-26) -- (-53,-110.5) (53,-64) -- (53,-110.5);
  \draw[velocity,plusflow] (-53,-26) -- (-17,-26);
  \draw[velocity,minusflow] (53,-64) -- (17,-64);
  \fill[plusflow,marker] (-53,-26) circle (3.1pt);
  \fill[minusflow,marker] (53,-64) circle (3.1pt);
  \node[text=plusflow,left=5pt] at (-53,-26) {$v_+>0$};
  \node[text=minusflow,right=5pt] at (53,-64) {$v_-<0$};
  \draw[pressure] (-101,-96) .. controls (-79,-98) and (-67,-104) .. (-53,-110.5)
    .. controls (-35,-119) and (-20,-123) .. (0,-123)
    .. controls (20,-123) and (35,-119) .. (53,-110.5)
    .. controls (67,-104) and (79,-98) .. (101,-96);
  \node[below right] at (-101,-102) {$p(x)$};
  \fill[plusflow,marker] (-53,-110.5) circle (2.5pt);
  \fill[minusflow,marker] (53,-110.5) circle (2.5pt);
  \draw[force] (-53,-138) -- (-18,-138);
  \draw[force] (53,-138) -- (18,-138);
  \node at (-35.5,-151) {$-p_x>0$};
  \node at (35.5,-151) {$-p_x<0$};
\end{scope}

\begin{scope}[shift={(331,0)}]
  \node[heading] at (0,0) {(b)\quad Opposite velocities at $x=0$};
  \def\seam{(-101,-31.5) .. controls (-29,-31.5) and (-17,-32.5) .. (0,-45)
    .. controls (17,-57.5) and (29,-58.5) .. (101,-58.5)}
  \fill[pluswash] \seam -- (101,-14) -- (-101,-14) -- cycle;
  \fill[minuswash] \seam -- (101,-76) -- (-101,-76) -- cycle;
  \draw[interface] \seam;
  \stripframe
  \draw[guide] (0,-29.5) -- (0,-76) (0,-92) -- (0,-152);
  \draw[velocity,plusflow] (0,-29.5) -- (56,-29.5);
  \draw[velocity,minusflow] (0,-60.5) -- (-56,-60.5);
  \fill[plusflow,marker] (0,-29.5) circle (3.1pt);
  \fill[minusflow,marker] (0,-60.5) circle (3.1pt);
  \node[text=plusflow,right=2pt] at (56,-29.5) {$v_+=N$};
  \node[text=minusflow,left=2pt] at (-56,-60.5) {$v_-=-N$};
  \draw[pressure] (-101,-95) .. controls (-52,-97) and (-27,-101) .. (-17,-121)
    .. controls (-11,-133) and (-10,-152) .. (0,-152)
    .. controls (10,-152) and (11,-133) .. (17,-121)
    .. controls (27,-101) and (52,-97) .. (101,-95);
  \node[below right] at (-101,-102) {$p(x)$};
  \draw[axisgray,line width=.55pt,{Latex[length=4pt]}-{Latex[length=4pt]}]
    (-16.7,-121) -- (16.7,-121);
  \node[fill=white,font=\footnotesize] at (0,-112) {$\sim N^{-4}$};
  \draw[axisgray,line width=.5pt] (3,-152) -- (28,-152);
  \node[right=1pt] at (28,-152) {$p=-N^2$};
  \node[left=1pt] at (-23,-152) {$p_x=0$};
\end{scope}

\begin{scope}[shift={(0,-175)}]
  \node[heading,anchor=west] at (-1,-6) {(c)\quad Repetition near the origin};
  \node[anchor=west] at (-1,-26) {On $[t_j,0)$, particle $j$ stays in $B_r$ with};
  \node[anchor=west] at (-1,-39) {speed above $M_j$, where $M_j\to\infty$.};
  \node[anchor=west] at (-1,-62) {$\displaystyle\lim_{t\uparrow0}\|u(t)\|_{L^\infty(B_r)}=\infty\qquad (r>0)$};
  \draw[thinaxis] (211,-63) -- (435,-63) node[right] {$t$};
  \draw[guide] (418,3) -- (418,-63);
  \node[below=1pt] at (418,-63) {$0$};
  \foreach \j/\start/\height in {1/235/-49,2/311/-30,3/363/-11}{
    \draw[guide] (\start,\height) -- (\start,-63);
    \draw[interval] (\start,\height) -- (418,\height);
    \fill[bound] (\start,\height) circle (2.25pt);
    \draw[bound,fill=white,line width=.95pt] (418,\height) circle (2.25pt);
    \node[anchor=east] at (\start-5,\height) {$|u|>M_{\j}$};
    \node[below=1pt] at (\start,-63) {$t_{\j}$};
  }
  \node[font=\small] at (394,0) {$\cdots$};
\end{scope}
\end{tikzpicture}
\caption{One pulse and its repetition (schematic).
(a)--(b)~Colored arrows show velocities and black arrows the pressure
force. (c)~Each interval gives a lower bound for the speed of a
different particle in $B_r$.}
\label{fig:mechanism}
\end{figure}

To construct our pulse we use the \emph{hodograph transformation}.
Given the speeds $(a,b)$, we seek the time $T$ and position $x$
at which they occur. Locally, with
$D=T_a x_b-T_b x_a\ne0$, inversion of the derivative matrix gives
\[
 (a_t,a_x)=D^{-1}(x_b,-T_b),\qquad
 (b_t,b_x)=D^{-1}(-x_a,T_a).
\]
Substituting in the momentum equations with $p=-ab$ cancels
the common denominator and gives
\[
 x_a=(a-b)T_a-bT_b,\qquad x_b=aT_a+(a-b)T_b .
\]
The condition $\partial_b x_a=\partial_a x_b$ gives the
\emph{linear} equation
\[
 aT_{aa}+bT_{bb}+2(T_a+T_b)=0,
\]
which is elliptic since $a,b>0$. On a regular level of $T$ the
derivative of $x$ in the tangent direction $(-T_b,T_a)$ is
$D=aT_a^2+bT_b^2>0$. Thus a circuit of the curve in
Figure~\ref{fig:inverse-speeds}(a) traces the spatial profile
at a fixed time.

\begin{figure}[!htbp]
\centering
\ideafigure
\begin{tikzpicture}[idea,
  earlier/.style={draw=axisgray!78,line width=.72pt},
  level/.style={draw=bound!80,line width=.88pt},
  arc/.style={draw=bound,line width=1.85pt}]
\node[heading] at (102,174) {(a)\quad Levels of the inverse time};
\node[heading] at (334,174) {(b)\quad The two speeds at $t=0$};
\begin{scope}[shift={(28pt,0pt)},x=30pt,y=30pt]
  \draw[axis] (0,0) -- (5.27,0) node[right] {$a=v_+$};
  \draw[axis] (0,0) -- (0,5.27) node[right=1.5pt] {$b=-v_-$};
  \foreach \i in {1,...,5}{
    \draw[tick] (\i,0) -- ++(0,-2.3pt) node[below] {$\i$};
    \draw[tick] (0,\i) -- ++(-2.3pt,0) node[left] {$\i$};
  }
  \node[below left=1pt] at (0,0) {$0$};
  \draw[guide] (0,1) -- (1,1) -- (1,0);
  \draw[guide] (0,4) -- (4,4) -- (4,0);
  \foreach \u/\v in {1/0,0/1}{
  \begin{scope}[cm={\u,\v,\v,\u,(0,0)}]
  \draw[earlier] (1.1011,1.1011)
    .. controls (1.04893,1.15328) and (0.96761,1.17007) .. (0.90131,1.13408)
    .. controls (0.80431,1.08144) and (0.76177,0.92803) .. (0.8449,0.8449);
  \draw[earlier] (1.64127,1.64127)
    .. controls (1.61725,1.66528) and (1.59208,1.68814) .. (1.56583,1.70969)
    .. controls (1.42803,1.82283) and (1.24474,1.91451) .. (1.06195,1.88058)
    .. controls (1.03785,1.8761) and (1.01418,1.86944) .. (0.99127,1.86073)
    .. controls (0.95313,1.84621) and (0.91733,1.82602) .. (0.88446,1.80189)
    .. controls (0.81049,1.7476) and (0.75162,1.67493) .. (0.7017,1.5986)
    .. controls (0.63414,1.49529) and (0.58019,1.38278) .. (0.53328,1.2688)
    .. controls (0.50659,1.20391) and (0.48247,1.13773) .. (0.46669,1.06927)
    .. controls (0.44362,0.96918) and (0.43756,0.86433) .. (0.4492,0.76225)
    .. controls (0.45829,0.68249) and (0.47856,0.59587) .. (0.53722,0.53722);
  \draw[earlier] (2.67665,2.67665)
    .. controls (2.57006,2.78324) and (2.4506,2.8781) .. (2.3199,2.95349)
    .. controls (2.22498,3.00825) and (2.12343,3.05294) .. (2.01688,3.07941)
    .. controls (1.9512,3.09572) and (1.88361,3.10493) .. (1.81587,3.10448)
    .. controls (1.76764,3.10416) and (1.71944,3.09892) .. (1.67235,3.08841)
    .. controls (1.47945,3.04537) and (1.32398,2.91509) .. (1.20298,2.76396)
    .. controls (1.09141,2.6246) and (1.00345,2.46727) .. (0.92418,2.30784)
    .. controls (0.82561,2.10962) and (0.74012,1.90503) .. (0.65746,1.69975)
    .. controls (0.61452,1.59311) and (0.57252,1.48608) .. (0.53101,1.37888)
    .. controls (0.49614,1.28885) and (0.45776,1.19886) .. (0.43497,1.10482)
    .. controls (0.41344,1.01599) and (0.40676,0.92401) .. (0.40948,0.8328)
    .. controls (0.41152,0.7642) and (0.41794,0.69435) .. (0.4364,0.62802)
    .. controls (0.44916,0.58216) and (0.46903,0.5372) .. (0.50312,0.50312);
  \draw[arc] (4,4)
    .. controls (3.84721,4.15279) and (3.67685,4.28934) .. (3.49101,4.3999)
    .. controls (3.35003,4.48376) and (3.19916,4.55303) .. (3.04054,4.59593)
    .. controls (2.93304,4.625) and (2.82188,4.64165) .. (2.7104,4.64079)
    .. controls (2.64099,4.64025) and (2.57163,4.63288) .. (2.50377,4.61822)
    .. controls (2.45562,4.60782) and (2.40827,4.59377) .. (2.36222,4.57629)
    .. controls (2.07442,4.46706) and (1.85688,4.23178) .. (1.68604,3.98352)
    .. controls (1.65607,3.93997) and (1.62728,3.89561) .. (1.59947,3.85066)
    .. controls (1.5636,3.7927) and (1.52935,3.73375) .. (1.49634,3.67412)
    .. controls (1.45238,3.59469) and (1.41062,3.51406) .. (1.37041,3.43268)
    .. controls (1.31907,3.32878) and (1.27025,3.22364) .. (1.22301,3.11782);
  \draw[level] (1.22301,3.11782)
    .. controls (1.14377,2.94037) and (1.06894,2.76097) .. (0.99593,2.58088)
    .. controls (0.86481,2.25742) and (0.73933,1.93167) .. (0.61423,1.60584)
    .. controls (0.57759,1.5104) and (0.54103,1.41494) .. (0.50452,1.31946)
    .. controls (0.47014,1.22952) and (0.43532,1.13989) .. (0.41957,1.04443)
    .. controls (0.39962,0.92352) and (0.40013,0.79468) .. (0.42273,0.67413)
    .. controls (0.43444,0.61166) and (0.45434,0.54648) .. (0.50041,0.50041);
  \end{scope}
  }
  \fill[ink] (1,1) circle (1.75pt);
  \draw[bound,line width=1.6pt,-{Latex[length=6.8pt,width=6.3pt]}]
    (4.6408,2.71) .. controls (4.6416,2.822) and (4.625,2.933) .. (4.596,3.041);
  \filldraw[fill=ink,keypoint] (4.52754,2.25342) circle (2.9pt)
    node[right=2.5pt] {$P$};
  \filldraw[fill=ink,keypoint] (4,4) ++(0,.135)
    -- ++(.135,-.135) -- ++(-.135,-.135) -- ++(-.135,.135) -- cycle;
  \node[above right=1.8pt] at (4,4) {$Q$};
\end{scope}
\begin{scope}[shift={(334pt,0pt)},x=100pt,y=30pt]
  \draw[axis] (-1,0) -- (1.05,0) node[right] {$x$};
  \draw[axis] (-1,0) -- (-1,5.27);
  \foreach \i in {1,...,5}{
    \draw[tick] (-1,\i) -- ++(-2.3pt,0) node[left] {$\i$};
    \draw[rule] (-1,\i) -- (1,\i);
  }
  \foreach \xx/\value in {-1/{-0.08},-.2/{x_*},0/0,1/0.08}
    \draw[tick] (\xx,0) -- ++(0,-2.3pt) node[below] {$\value$};
  \draw[guide] (-.2,0) -- (-.2,4.52754) (0,0) -- (0,4);
  \def\speedcurve{(-1,3.11782)
    .. controls (-0.90169,3.19587) and (-0.80412,3.28704) .. (-0.70918,3.403)
    .. controls (-0.6198,3.51218) and (-0.5325,3.64412) .. (-0.45188,3.81371)
    .. controls (-0.3867,3.95082) and (-0.32748,4.11369) .. (-0.27244,4.29309)
    .. controls (-0.26327,4.323) and (-0.25418,4.35321) .. (-0.24509,4.38341)
    .. controls (-0.23806,4.40678) and (-0.23103,4.43015) .. (-0.22391,4.45323)
    .. controls (-0.21873,4.47004) and (-0.2135,4.48669) .. (-0.20818,4.50301)
    .. controls (-0.2041,4.51553) and (-0.19996,4.52786) .. (-0.19573,4.53983)
    .. controls (-0.17621,4.59507) and (-0.15063,4.65843) .. (-0.12338,4.63624)
    .. controls (-0.11917,4.63281) and (-0.11511,4.62752) .. (-0.11127,4.62087)
    .. controls (-0.10464,4.60939) and (-0.09866,4.59402) .. (-0.09322,4.57701)
    .. controls (-0.08345,4.54647) and (-0.07524,4.51058) .. (-0.06782,4.47355)
    .. controls (-0.05705,4.41981) and (-0.04783,4.36268) .. (-0.03929,4.30473)
    .. controls (-0.02465,4.20549) and (-0.01197,4.10308) .. (0,4)
    .. controls (0.04758,3.59038) and (0.08365,3.16713) .. (0.13041,2.75653)
    .. controls (0.16167,2.48208) and (0.1984,2.20458) .. (0.25885,1.98651)
    .. controls (0.28721,1.88419) and (0.32031,1.79793) .. (0.35629,1.7273)
    .. controls (0.40095,1.63963) and (0.44942,1.57503) .. (0.49869,1.52247)
    .. controls (0.55526,1.46213) and (0.61325,1.4172) .. (0.6715,1.3793)
    .. controls (0.78008,1.30866) and (0.89004,1.26198) .. (1,1.22301)}
  \draw[plusflow,line width=1.45pt] \speedcurve;
  \draw[minusflow,line width=1.45pt,xscale=-1,dash pattern=on 4pt off 2pt] \speedcurve;
  \node[text=plusflow] at (-.82,3.78) {$v_+$};
  \node[text=minusflow] at (.82,3.78) {$-v_-$};
  \foreach \vv in {4.52754,2.25342}
    \filldraw[fill=ink,keypoint] (-.2,\vv) circle (2.9pt);
  \node[fill=white] at (-.2,3.43) {$P$};
  \filldraw[fill=ink,keypoint] (0,4) ++(0,.135)
    -- ++(.0405,-.135) -- ++(-.0405,-.135) -- ++(-.0405,.135) -- cycle;
  \node[fill=white] at (0,2.97) {$Q$};
\end{scope}
\end{tikzpicture}
\caption{One time level gives one spatial period. Numerical example
for two layers with $N=4$.
(a)~From inside out, $t=-1.5,-0.16,-0.012,0$. The dot at $(1,1)$
marks the incoming state. The arrow indicates increasing $x$ at
fixed time. A moving particle samples successive levels.
(b)~The thick arc gives the speeds for $|x|\leq0.08$.
At $x_*=-0.016$, $P\simeq(4.53,2.25)$ gives $h_+\simeq1/3$.
At $x=0$, $Q=(4,4)$ gives $h_+=1/2$. The blue layer is faster and
thinner just to the left of the center, as in Figure~\ref{fig:particles}.}
\label{fig:inverse-speeds}
\end{figure}

In Section~\ref{sec:hydro} we construct closed levels surrounding
a logarithmic pole at $(1,1)$. As the levels shrink to this point,
$t\to-\infty$ and the velocities tend to $1$ and $-1$.
We normalize the logarithm so that $x$ increases by $2\pi$ in one
circuit, and set $t=0$ on the level through $(N,N)$.
In the coordinates $s=\log((a+b)/2)$ and $z=(b-a)/(a+b)$
this construction extends to a more general velocity distribution
as in \eqref{eq:hodograph}--\eqref{eq:inversepde}.

Speeds of order $N$ occur on a time scale of order $N^{-5}$ and
a horizontal length scale of order $N^{-4}$. The kinetic energy
of this part of the strip at the terminal time is therefore of
order $N^2N^{-4}=N^{-2}$. In three dimensions the velocity unit
is $\alpha=N^{-3/4}/\sqrt2$ in the rescaled background units of
\eqref{eq:scales}. Thus the incoming oscillation has amplitude
of order $\alpha$, while the outgoing speed is of order
$\alpha N=N^{1/4}/\sqrt2$.

For the hydrostatic Euler equations, we refer to Brenier
\cite{BrHydro} for the theory of convex velocity profiles and to
Han-Kwan and Nguyen \cite{HN} for ill-posedness near certain shears.
For a class of data in a strip, Wong \cite{Wong} obtained a finite-time
alternative. Either the maximum of the sup norms of the horizontal
velocity and the pressure gradient diverges, or the horizontal
derivative of the velocity tends to $-\infty$ on a boundary
trajectory. Collot, Ibrahim and Lin \cite{CIL} analyzed two blow-up
mechanisms for a reduced equation of the inviscid primitive equations.
Here we use a family of hydrostatic solutions which are smooth
up to the terminal time for each fixed $N$. The issue is to obtain
estimates in terms of $N$ that allow us to pass to a solution of
\eqref{eq:euler} on $\R^3$.

\subsubsection*{The correction problem}
To fit the pulse into the surrounding flow we need a common
horizontal force that produces prescribed changes in the total
thickness and flux, subject to the continuity equation. To see
how the two-layer calculation helps, sort a column of fluid by
horizontal velocity. A layer of constant velocity gives a point
mass equal to its thickness. We reduce the two endpoint masses
to allow a small constant density $\eta$ between $v_-$ and $v_+$,
retaining unit thickness and zero flux as in \eqref{eq:endpoints}.
The pressure is again minus the second moment. For this distribution
the linear response reduces to an elliptic equation for the two endpoints.

\begin{figure}[!htbp]
\centering
\ideafigure
\begin{tikzpicture}[idea]
\node[heading] at (105,133) {(a)\quad Before smoothing};
\node[heading] at (339,133) {(b)\quad Detail near $v_+=4$};
\begin{scope}[shift={(107pt,0pt)},x=18pt,y=106pt]
  \fill[minuswash] (-4.65,0) rectangle (4.65,.46);
  \fill[pluswash] (-4.65,.54) rectangle (4.65,1);
  \draw[axis] (-4.65,0) -- (5.06,0) node[right] {$v$};
  \draw[axis] (-4.65,0) -- (-4.65,1.1) node[left] {$r$};
  \foreach \q in {0,0.5,1}
    \draw[tick] (-4.65,\q) -- ++(-2.2pt,0) node[left] {$\q$};
  \foreach \q in {-4,0,4}
    \draw[tick] (\q,0) -- ++(0,-2.2pt) node[below=1.6pt] {$\q$};
  \draw[guide] (-4,.46) -- (-4,1) (4,0) -- (4,.54);
  \draw[ink,line width=1.05pt] (-4,.46) -- (4,.54);
  \draw[minusflow,line width=2pt] (-4,0) -- (-4,.46);
  \draw[plusflow,line width=2pt] (4,.54) -- (4,1);
  \node[text=minusflow] at (0,.22) {$h_-=0.46$};
  \node[text=plusflow] at (0,.77) {$h_+=0.46$};
  \draw[bound,line width=.78pt] (3.81,.55) rectangle (4.19,1);
\end{scope}
\draw[->,bound,line width=.95pt] (194,82) -- (231,82);
\begin{scope}[shift={(258pt,0pt)},x=172pt,y=106pt]
  \draw[axis] (0,0) -- (1.06,0) node[right] {$v$};
  \draw[axis] (0,0) -- (0,1.1) node[left] {$r$};
  \foreach \q/\rr in {0/0.55,.33333/0.70,.66667/0.85,1/1}{
    \draw[tick] (0,\q) -- ++(-2.2pt,0) node[left] {$\rr$};
    \ifdim\q pt>0pt \draw[rule] (0,\q) -- (1,\q);\fi
  }
  \foreach \q/\vv in {0/3.99,.5/4,1/4.01}
    \draw[tick] (\q,0) -- ++(0,-2.2pt) node[below=1.6pt] {$\vv$};
  \draw[ink,line width=.9pt,dash pattern=on 3pt off 2pt] (.5,0) -- (.5,1);
  \draw[plusflow,line width=1.55pt] (0.14197,0)
    .. controls (0.14739,0.09215) and (0.18458,0.16955) .. (0.22591,0.229)
    .. controls (0.23302,0.23923) and (0.24034,0.24906) .. (0.24782,0.25854)
    .. controls (0.25735,0.27063) and (0.26715,0.28215) .. (0.27714,0.29321)
    .. controls (0.32469,0.34587) and (0.37627,0.38763) .. (0.42777,0.42896)
    .. controls (0.47198,0.46442) and (0.51589,0.50083) .. (0.56006,0.53638)
    .. controls (0.60698,0.57413) and (0.65416,0.6113) .. (0.69867,0.65625)
    .. controls (0.71104,0.66874) and (0.72319,0.68179) .. (0.73502,0.69556)
    .. controls (0.74427,0.70632) and (0.75334,0.71753) .. (0.76214,0.72925)
    .. controls (0.76886,0.73821) and (0.77544,0.74747) .. (0.78182,0.75708)
    .. controls (0.81826,0.81195) and (0.85052,0.88127) .. (0.85832,0.96289)
    .. controls (0.85949,0.97516) and (0.86009,0.98758) .. (0.86009,1);
  \node[anchor=east] at (.31,.84) {Original};
  \draw[tick] (.33,.84) -- (.483,.84);
  \node[anchor=west,text=plusflow] at (.712,.51) {Smoothed};
  \draw[plusflow,line width=.6pt] (.55,.51) -- (.695,.51);
\end{scope}
\end{tikzpicture}
\caption{The velocity distribution at $t=x=0$ for the parameters
of Figure~\ref{fig:particles}. The ordinate $r$ is the fraction of
the column height measured from the bottom after sorting by velocity.
(a)~The vertical segments give the two point masses. The intervening
$8\%$ of the column has constant density $\eta=0.01$ in velocity.
(b)~The indicated part of the upper segment, before (dashed) and
after (solid) smoothing with $L=64$.}
\label{fig:layer-smoothing}
\end{figure}

For fixed $N$ we smooth this distribution by composing its Cauchy
transform with a holomorphic function (Figure~\ref{fig:layer-smoothing}).
Mass and flux are unchanged. The second moment, the mean squared
velocity, increases by the constant $(3+\pi^2)/(24L^2)$ in
\eqref{eq:exactmass}. Taking a horizontal derivative removes
this constant, so the pressure force is preserved exactly. The
endpoint formula for the linear response now leaves a small error
in the linearized momentum equation, estimated in
Section~\ref{sec:linear}.

To pass from a three-dimensional approximate solution to an exact
one we must avoid the factor
$\exp(\int\|Du(t)\|_\infty\dd t)$ in the initial value estimate.
The vertical shear alone makes this factor too large. We allow
a change of the initial velocity in a ball and vary the particle
paths $X(t,y)$ while fixing their terminal positions. For a family
$X+\eps Z+o(\eps)$, the terminal condition and preservation of
volume give
\[
 Z(0)=0,\qquad \diver_y\big((D_y X)^{-1}Z\big)=0 .
\]
For all such displacements we need a lower bound for the second
variation of the kinetic action \cite{Arnold,BrGeo},
\begin{equation}\label{eq:introaction}
 \iint\big(|\partial_t Z|^2-Z\cdot D^2p(t,X)Z\big)\dd y\dd t
    \geq c\iint|\partial_t Z|^2\dd y\dd t .
\end{equation}
Thus the pressure term can cancel at most a fraction $1-c$ of the
kinetic term. The constant $c>0$ may decrease at each step.
The initial condition on circulation cancels the boundary term at $t=-1$.

The pressure gradient determines the force on a particle. The
Hessian determines how this force changes between neighboring
paths. For instance, at the minimum in
Figure~\ref{fig:mechanism}(b), $p_x$ vanishes but $p_{xx}$ can be
large and positive. Such positive curvature enters
\eqref{eq:introaction} with a minus sign. Yet Lemma~\ref{lem:pressure}
implies that velocity blow-up requires
\[
 \int_{-1}^0\sqrt{\kappa(t)}\dd t=\infty,\qquad
 \kappa(t)=\sup_{x\in\R^3}\max\{0,\lambda_{\max}(D^2p(t,x))\},
\]
where $\lambda_{\max}$ denotes the largest eigenvalue. The uniform
upper bound on $D^2p$ in OpenAI's Euler construction
\cite[(5.5)]{OAI} would therefore preclude \eqref{eq:blowup}.

The key restriction on $Z$ is that neighboring particles cannot
move independently. In current coordinates $v=Z\circ X^{-1}$ is
divergence-free. Let $\ell\ll1$ be the ratio of the vertical to the
horizontal length unit. Measuring all components of $v$ in a common
unit, we have
\[
 \partial_3 v_3=-\ell(\partial_1 v_1+\partial_2 v_2).
\]
At moderate horizontal frequencies the small factor $\ell$ makes
$v_3$ nearly constant over one vertical period. Although the leading
pressure is independent of height, two vertical derivatives remove
the factor $\ell^2$ from the pressure correction in
\eqref{eq:physicalH}. The resulting leading vertical curvature
$H_{33}$ has mean zero by \eqref{eq:meanzero}. Thus, writing
$\bar v_3$ for the average over a vertical period $I_3$, we have
\[
 \int_{I_3} H_{33}v_3^2\dd x_3
   =\int_{I_3} H_{33}(v_3-\bar v_3)(v_3+\bar v_3)\dd x_3 .
\]
The small factor $v_3-\bar v_3$ is the source of cancellation in
Figure~\ref{fig:vertical-variation}(a).

\begin{figure}[!htbp]
\centering
\ideafigure
\begin{tikzpicture}[idea,
  shiftarrow/.style={draw=ink,line width=.7pt,-{Latex[length=3.6pt,width=3pt]}},
  direction/.style={line width=1.55pt,-{Latex[length=6.6pt,width=5.4pt]}}]
\node[heading] at (109,146) {(a)\quad Cancellation over one period};
\node[heading] at (341,146) {(b)\quad Vertical directions in label space};
\begin{scope}[shift={(37pt,0pt)}]
  \foreach \u in {0,83,166}
    \draw[guidegray!58,line width=.42pt,dash pattern=on 1.5pt off 2pt]
      (\u,6) -- (\u,127);
  \node[anchor=east] at (-5,110) {$H_{33}$};
  \node[anchor=east] at (-5,72) {$v_3$};
  \node[anchor=east] at (-5,18) {$H_{33}v_3^2$};
  \foreach \base/\coef in {110/0,18/0.25}{
    \begin{scope}[shift={(0,\base)},x=166pt,y=16pt]
      \foreach \lo/\hi/\col in {0/.5/gain,.5/1/bound}{
        \filldraw[fill=\col!19,draw=none]
          plot[domain=\lo:\hi,samples=51,variable=\r]
          (\r,{sin(360*\r)*(1+\coef*sin(360*\r))^2}) -- cycle;
        \draw[\col,line width=1.15pt]
          plot[domain=\lo:\hi,samples=51,variable=\r]
          (\r,{sin(360*\r)*(1+\coef*sin(360*\r))^2});
      }
    \end{scope}
  }
  \draw[tick] (0,110) -- (166,110) (0,61) -- (166,61);
  \draw[axis] (0,18) -- (173,18) node[right] {$r$};
  \node[text=gain] at (41.5,118) {$+$};
  \node[text=bound] at (124.5,102) {$-$};
  \foreach \i in {0,...,16}
    \draw[shiftarrow] ({166*\i/16},61) -- ++(0,{18*(1+.25*sin(22.5*\i))});
  \foreach \u/\r in {0/0,83/{1/2},166/1}
    \node[below] at (\u,6) {$\r$};
\end{scope}
\begin{scope}[shift={(246pt,18pt)}]
  \foreach \i in {0,...,8}
    \fill[bound!12] ({4+20*\i},0) rectangle ++(10,108);
  \draw[axis] (0,0) -- (183,0) node[right] {$a_2$};
  \draw[axis] (0,0) -- (0,110) node[left] {$\zeta$};
  \draw[direction,ink] (49,13) -- (49,86);
  \draw[direction,bound] (49,13) -- (153,86);
  \filldraw[keypoint,fill=ink] (49,13) circle (2.65pt);
  \node[fill=white] at (49,97) {$t=0$};
  \node[fill=white,text=bound] at (153,97) {$t<0$};
\end{scope}
\end{tikzpicture}
\caption{Two uses of incompressibility.
(a)~On a normalized period take $H_{33}=\sin(2\pi r)$ and
$v_3=1+\delta H_{33}$ (arrows). The signed area under
$H_{33}v_3^2$ is $\delta$, shown for $\delta=1/4$. For a constant
displacement it vanishes.
(b)~The physical vertical at one particle, expressed in label
coordinates and projected onto the $(a_2,\zeta)$ plane for $S'>0$.
The bands represent an oscillation in $a_2$.}
\label{fig:vertical-variation}
\end{figure}

At high horizontal frequencies the derivatives can offset the small
factor $\ell$. Here we use a second horizontal velocity $S(\zeta)$
which is constant along each particle path and passive in the
hydrostatic equations. In the particle labels $(a_1,a_2,\zeta)$ of
\eqref{eq:layercoords}, $\zeta$ indexes the layers and
$a_2=x_2-tS(\zeta)$. A vertical line at fixed
$x_2$ therefore samples a single value of $a_2$ at $t=0$ and cuts
across the bands in Figure~\ref{fig:vertical-variation}(b) at
earlier times.

In all three label coordinates the vertical direction is proportional
to $(q,-tS',1)$, where $q=\partial_\zeta a_1$ at fixed horizontal
position. By \eqref{eq:factor}, $\partial_t q=-h^2 S'$ at fixed
labels, with $h$ the layer thickness per unit label. A fixed wave
vector $\omega$ perpendicular to this direction throughout a time
interval would satisfy
\[
 q\omega_1-tS'\omega_2+\omega_3=0,\qquad
 S'(h^2\omega_1+\omega_2)=0 .
\]
If $S'\ne0$ and $h$ varies on the interval, the second identity
forces $\omega_1=\omega_2=0$, and the first then gives $\omega_3=0$.
Where this variation is large enough, \eqref{eq:timeaverage}
quantifies the argument. A fine oscillation of $v_3$ with small
derivative in the moving vertical direction must then vary rapidly
in time, at a cost in the kinetic term of \eqref{eq:introaction}.
Where $S'$ is small we complete a square.

\subsubsection*{Preparation and repetition}
How can we prepare a thin shear while making only a small change
to the initial velocity in $H^m$? We use the growth of
high-frequency perturbations of a smooth flow. The equations for
the wave vector and amplitude arise in hydrodynamic stability
theory \cite{FV,LH}. On an affine flow the corresponding plane waves
can be exact solutions, as observed by Craik and Criminale \cite{CC}.
For a varying background we also correct the phase \cite{Chev,OAI}.

An auxiliary oscillation adjusts the transverse strain. A second
oscillation has small amplitude but a steep rise over a short
part of each period. This rise supplies the larger shear in
Figure~\ref{fig:two-scales}(a). A small transverse motion across
the rise produces a large change in streamwise velocity. We choose
the strain so that this change reinforces the transverse motion.

More precisely, at a fixed position in the scaled coordinates of
Section~\ref{sec:preparation}, the leading transverse and streamwise
amplitudes $P,V$ satisfy
\[
 \partial_\tau P=-GV,\qquad \partial_\tau V=-B_0'P,\qquad
 \partial_\tau^2 V=GB_0' V .
\]
Here $B_0'$ is the scaled shear slope. We choose the strain so that
the coupling coefficient $G$ satisfies $GB_0'>0$. We take the growing mode
$V(\tau)=V(0)\ee^{\lambda\tau}$, $\lambda=\sqrt{GB_0'}$.
Prescribing $V(0)$ to match the incoming shear in
Figure~\ref{fig:two-scales}(c) makes the mode exponentially small
at the start of the growth interval
(Figure~\ref{fig:preparation}(a)). This smallness compensates for
the large spatial derivatives in the $H^m$ norm. The pressure
pulse occupies only a short terminal part of the preparation
interval, as in \eqref{eq:twolengths}.

\begin{figure}[!htbp]
\centering
\ideafigure
\begin{tikzpicture}[idea]
\node[heading] at (105,133) {(a)\quad The growing mode};
\node[heading] at (340,133) {(b)\quad Successive terminal positions};
\begin{scope}[shift={(28pt,9pt)},x=40pt,y=96pt]
  \foreach \v in {0.5,1}{
    \draw[rule] (0,\v) -- (4,\v);
    \draw[tick] (0,\v) -- ++(-2.2pt,0) node[left] {$\v$};
  }
  \draw[axis] (0,0) -- (4.3,0) node[right] {$\lambda\tau$};
  \draw[axis] (0,0) -- (0,1.12);
  \draw[guide] (4,0) -- (4,1);
  \foreach \u/\mark in {0/-4,2/-2,4/0}
    \draw[tick] (\u,0) -- ++(0,-2.2pt) node[below] {$\mark$};
  \node[anchor=west] at (.12,.845) {$V(\tau)/V(0)$};
  \draw[bound,line width=1.48pt] plot[domain=0:4,samples=81,variable=\u]
    (\u,{exp(\u-4)});
  \foreach \u in {0,2,4}
    \filldraw[fill=bound,keypoint] (\u,{exp(\u-4)}) circle (2.55pt);
  \draw[tick] (.46,.21) -- (.065,.052);
  \node[above] at (.46,.21) {$\mathrm e^{-4}$};
  \draw[tick] (1.82,.315) -- (1.965,.18);
  \node[above] at (1.82,.315) {$\mathrm e^{-2}$};
\end{scope}
\begin{scope}[shift={(234pt,0pt)}]
  \foreach \x/\y/\r in {42/53/40,119/71/21,159/84/10,179/91/5,190/95/2.5}
    \filldraw[fill=pluswash,draw=plusflow,line width=.85pt]
      (\x,\y) circle (\r pt);
  \node[text=plusflow] at (41,105) {$B_j$};
  \node[text=plusflow] at (118,105) {$B_{j+1}$};
  \foreach \x/\y in {55/59,125/67,161/86,178/91}
    \fill[ink] (\x,\y) circle (2.05pt);
  \fill[ink] (190,95) circle (1.1pt);
  \node[below left=1pt] at (55,59) {$z_j$};
  \draw[tick] (126,63) -- (134,35);
  \node[below] at (134,35) {$z_{j+1}$};
  \foreach \x/\y in {196/97,199/98,202/99}
    \fill[axisgray] (\x,\y) circle (.65pt);
  \fill[bound] (208,101) circle (2.45pt);
  \draw[tick] (206,97) -- (195,71);
  \node[text=bound,below] at (195,71) {$y_\infty$};
\end{scope}
\end{tikzpicture}
\caption{Preparation and repetition.
(a)~The leading mode, normalized by its prescribed terminal amplitude.
The pressure pulse acts on a much shorter time scale.
(b)~A schematic section through successive disjoint balls of terminal
positions. At step $j$ we select a fast particle ending at $z_j\in B_j$.
The endpoints approach $y_\infty$, which we translate to the origin.}
\label{fig:preparation}
\end{figure}

We curve the phase surface to control the direction of the shear
near its center. Two points on the same surface play different
roles (Figure~\ref{fig:slopes}). Near the center the full slope
prepares the accelerating flow. Near the edge the spatial cutoff
reduces the slope to the size needed for the next step.

Each step gives a new smooth solution on the same interval $[-1,0]$.
At step $j$ we select a particle ending at $z_j$ in a new ball
$B_j$. We choose the next center outside $B_j$, near the point of
reduced slope. Along every path ending in $B_j$ the subsequent
changes of velocity are summable by \eqref{eq:iterationpaths}.
Thus the speed gains of the different particles in
Figure~\ref{fig:preparation}(b) persist in the limit. By continuity
each particle gives a lower bound on an entire final interval,
as in Figure~\ref{fig:mechanism}(c).

\subsection{Organization of the paper}
In Section~\ref{sec:iteration} we state the main iteration proposition
and deduce Theorem~\ref{thm:main}. Section~\ref{sec:correction}
is devoted to the exact correction. We construct the accelerating
hydrostatic solution in Sections~\ref{sec:hydro} and~\ref{sec:layers}.
Sections~\ref{sec:action} and~\ref{sec:linear} contain the estimates
for the second variation and the linearized layer equations, respectively.
In Section~\ref{sec:localization} we localize the solution.
We construct the growing oscillations in Sections~\ref{sec:rays}
and~\ref{sec:waves}, and choose the phase surface in
Section~\ref{sec:alignment}. The pressure estimate in
Section~\ref{sec:projection} allows us to prepare the required
shear in Section~\ref{sec:preparation}. Finally, in
Sections~\ref{sec:matching} and~\ref{sec:conclusion} we combine
the constructions and complete the proof of the main proposition.

\section*{AI acknowledgment}
Our research program to study singularity formation in the three-dimensional incompressible Euler equations through a multiscale approach began more than two years ago. The present work is a continuation of this program.

Our use of AI was more extensive in the present work than in our previous papers. We used ChatGPT to develop and refine mathematical arguments and speed up the preparation of the first draft. 

\section{The main iteration}\label{sec:iteration}

We construct smooth Euler solutions on the same closed interval
$I=[-1,0]$. Each step produces a large speed at a new terminal
position. We control the changes in velocity along the earlier
particles up to time zero and in the whole space on every interval
$[-1,t_0]$ with $-1<t_0<0$.

\subsection{Notation and particle paths}
We use column vectors, the standard basis $(\mathbf{e}_i)_{i=1}^3$
and the identity map or matrix $\Id$. We write
$F^{-\top}=(F^{-1})^\top$. For vectors $v,w$ and a matrix field $S$
we use the conventions
\[
 (v\otimes w)_{ij}=v_i w_j,\qquad (\diver S)_i=\sum_j\partial_j S_{ij},
    \qquad (Du)_{ij}=\partial_j u_i,
\]
where $\partial_j$ denotes differentiation in $x_j$. Thus
$\diver(u\otimes u)=(Du)u=(u\cdot\nabla)u$ for divergence-free $u$.

We denote by $B_r(x)$ the open ball of radius $r$ centered at $x$
and by $H^m$ the $L^2$ Sobolev space. We omit the target space in
the notation for spaces of vector-valued functions and write
$\|\cdot\|_q=\|\cdot\|_{L^q}$ for spatial norms, $1\leq q\leq\infty$.
Unless otherwise indicated,
\[
 L^q_t L^p=L^q(I;L^p(\R^3)),\qquad C_t^j H^m=C^j(I;H^m(\R^3)).
\]
The orthogonal projections onto divergence-free fields and gradients
in $L^2(\R^3)$ are, respectively,
\[
 \PP=\Id-\QQ,\qquad \QQ=\nabla\Delta^{-1}\diver .
\]
Both commute with derivatives since $\QQ$ has Fourier multiplier
$\xi\otimes\xi/|\xi|^2$ for $\xi\ne0$.

The particle paths solve
\[
 \partial_t X(t,s,y)=u(t,X(t,s,y)),\qquad X(s,s,y)=y .
\]
Incompressibility implies $\det D_y X=1$. We compare different
solutions at the same \emph{terminal} position $y$, writing
\begin{equation}\label{eq:paths}
 Y(t,y)=X(t,0,y),\qquad F=D_yY,\qquad H(t,y)=D^2p(t,Y(t,y)).
\end{equation}

For a smooth Euler solution we measure size by a single family
of bounds on the terminal flow. For $K\geq10$ we require
\begin{equation}\label{eq:size}
 \|Y-\Id\|_{C_t^1 H^j}\leq K^{C_j^0},\qquad j=0,1,\ldots .
\end{equation}
Section~\ref{sec:correction} fixes the exponents $C_j^0$ once
for all steps. A polynomial bound in $K$ means a bound $CK^c$
with $C,c>0$ allowed to depend on the fixed orders. The constants
may change from line to line.

For $f,g\geq0$ we write $f\lesssim g$ if $f\leq Cg$ with $C$
independent of the parameters under consideration. Subscripts
on $\lesssim$ indicate the allowed dependence of $C$. We write
$f\sim g$ if $f\lesssim g\lesssim f$ and use $O(g)$ for a
quantity of absolute value at most $Cg$.

Write $\partial^{\leq j}$ for derivatives of total order at most
$j$ in the indicated variables. For each fixed $j$,
\eqref{eq:size} implies
\[
 \sup_{s,t\in I}\big\|\partial_{t,s,y}^{\leq j} (u,\nabla p,X-\Id,H)\big\|_{L^2\cap
    L^\infty}\leq C_j K^{c_j},
\]
with $u,\nabla p$ evaluated at $(t,y)$. Indeed
\[
 u=Y_t\circ Y^{-1},\qquad X(t,s)-\Id=(Y(t)-Y(s))\circ Y(s)^{-1}.
\]
For any diffeomorphism $Y$ with $\det DY=1$, writing $\adj$
for the adjugate,
\begin{equation}\label{eq:pullback}
 D(f\circ Y^{-1})=\big((Df)\adj DY\big)\circ Y^{-1}.
\end{equation}
Iteration and Sobolev embedding bound spatial derivatives,
taking the differentiated $f$ in $L^2$ and all other factors
in $L^\infty$. For time derivatives use successively
\[
 u_t=-\PP((Du)u),\qquad \nabla p=-\QQ((Du)u),\qquad Y_t=u\circ
    Y,\qquad \partial_t(Y^{-1})=-D(Y^{-1})u .
\]
The projections are bounded on every $H^j$.

To compare two flows, write $\widetilde Y(t,y)=Y(t,b(t,y))$.
Differentiation yields
\begin{equation}\label{eq:relflow}
 \partial_t b=R(t,b),\qquad b(0,y)=y,\qquad R=F^{-1}\big((\widetilde u-u)\circ Y\big) .
\end{equation}
The flow and its first variation satisfy
\begin{equation}\label{eq:relbounds}
 |b-y|\leq\int_t^0 |R(s,b)|\dd s,\qquad |(D_y b)^{\pm1}-\Id|
    \leq\exp\left(\int_t^0 |DR(s,b)|\dd s\right)-1
\end{equation}
with $b=b(s,y)$ in the integrals and operator norm on matrices.
For $j\geq2$, $(\partial_t-DR(t,b))D_y^j b$
is a sum of terms
\[
 D^l R(t,b)[D_y^{j_1}b,\ldots,D_y^{j_l}b],\qquad l\geq2,\quad
    j_i\geq1,\quad \sum_i j_i=j .
\]
Thus polynomial bounds on the first variation between any two
times and the integrals of higher derivatives of $R$ imply
polynomial bounds at each fixed order by variation of constants.
These estimates apply to any smooth rate $R$ in either time
direction, also with extra variables.

\subsection{The pressure along trajectories}
The acceleration along a particle path is $-\nabla p$. Taking the
divergence of the momentum equation in \eqref{eq:euler} and using
$\diver u=0$, we obtain
$-\Delta p=\sum_{i,j}\partial_i\partial_j(u_i u_j)$.
We normalize the pressure by
\begin{equation}\label{eq:pressure}
 p=p[u]:=\sum_{i,j=1}^3\partial_i\partial_j(-\Delta)^{-1}(u_i u_j),
\end{equation}
where $(-\Delta)^{-1}$ denotes convolution with the Newtonian
potential $G(x)=(4\pi|x|)^{-1}$.

To bound the acceleration in terms of the positive eigenvalues of
$D^2p$, we first record two estimates for $G$.
For $\psi\in C_c^\infty(B_2)$ let
$\psi_\ell(z)=\ell^{-3}\psi(z/\ell)$. Then
\begin{equation}\label{eq:smoothkernel}
 |D^j(G*\psi_\ell)(z)|\lesssim_{j,\psi}(\ell+|z|)^{-1-j}.
\end{equation}
By scaling take $\ell=1$. Differentiate $\psi$ on bounded
regions and $G$ for $|z|\geq4$.
For a smooth radial probability density $\chi$ supported in
$B_1$, write $G_s=G*\chi_s$. By the mean value property,
scaling and \eqref{eq:smoothkernel},
\begin{equation}\label{eq:kernelparts}
 G_s=G\quad(|z|\geq s),\qquad \|\nabla(G-G_s)\|_1\lesssim s,\qquad
    \|D^3 G_s\|_1\lesssim s^{-1}.
\end{equation}

\begin{lemma}\label{lem:pressure}
Let $u\in H^\infty$, $p=p[u]$ and
$\kappa=\sup_{x\in\R^3}\max\{0,\lambda_{\max}(D^2p(x))\}$. Then
\begin{equation}\label{eq:gradient}
 \|\nabla p\|_\infty\lesssim
    \min\big\{\|u\|_\infty\sqrt{\kappa},\,\|u\|_2^{2/5}\kappa^{4/5}\big\}.
\end{equation}
\end{lemma}

\begin{proof}
For every unit vector $e$ we have $\int z\chi(z-e)\dd z=e$.
Since $D^2p\leq\kappa\Id$, for every
$\ell>0$,
\[
 \begin{aligned}
  z\cdot\big(\nabla p(x)-\nabla p(x-\ell z)\big)
    &=\int_0^\ell z\cdot D^2p(x-sz)z\dd s\leq\ell\kappa|z|^2,\\
  e\cdot\nabla p(x)&\leq\int z\cdot\nabla p(x-\ell z)\chi(z-e)\dd z+C\ell\kappa .
 \end{aligned}
\]
Apply \eqref{eq:pressure} and \eqref{eq:smoothkernel} with $j=3$
and $\psi(z)=z_i\chi(z-e)$. The kernel bound is uniform in $e$.
Taking the supremum in $x,e$ yields
\[
 \begin{aligned}
  \|\nabla p\|_\infty&\lesssim \ell\kappa+ \sup_x\int_{\R^3}\frac{|u(x-z)|^2}{(\ell+|z|)^4}\dd z\\
  &\lesssim \ell\kappa+\min\big\{\|u\|_\infty^2/\ell,\,\|u\|_2^2/\ell^4\big\}.
 \end{aligned}
\]
For $\kappa>0$ take $\ell=\|u\|_\infty/\sqrt\kappa$ and
$\ell=(\|u\|_2^2/\kappa)^{1/5}$ in turn. If $\kappa=0$
let $\ell\to\infty$.
\end{proof}

For a smooth Euler solution the second bound in \eqref{eq:gradient}
uses only the conserved energy and $\kappa(t)$. Integrating the
first bound along particle paths and applying Gronwall's inequality
gives
\[
 \|u(t)\|_\infty\leq \|u(-1)\|_\infty
    \exp\left(C\int_{-1}^t\sqrt{\kappa(s)}\dd s\right).
\]
Thus \eqref{eq:blowup} requires
$\int_{-1}^0\sqrt{\kappa(s)}\dd s=\infty$.

We now describe the lower bound on the second variation of the
action that we use in place of a uniform upper bound on $D^2p$.
For $[t_1,t_2]\subset I$ and a measurable region $D$ of labels define
\begin{equation}\label{eq:action}
 \begin{aligned}
  E_{[t_1,t_2],D}(Z)&=\int_{t_1}^{t_2}\int_D|\partial_t Z|^2\dd y\dd t,\\
  A_{[t_1,t_2],D}(Z)&=E_{[t_1,t_2],D}(Z) -\int_{t_1}^{t_2}\int_D Z\cdot HZ\dd y\dd t .
 \end{aligned}
\end{equation}
We suppress the subscripts when the domain is clear. For $D$ open
we call $g>0$ a lower bound for the second variation if
$A(Z)\geq g E(Z)$ for every $Z\in H^1([t_1,t_2];L^2(D;\R^3))$
satisfying
\begin{equation}\label{eq:constraint}
 Z(t_2)=0,\qquad \diver_y(F^{-1}Z)=0\quad\text{in }D .
\end{equation}
There is no condition at $t_1$ or on $\partial D$. The divergence
constraint holds in distributions for almost every $t$. It is
equivalent to incompressibility of the displacement in current
coordinates, since for $\psi\in C_c^\infty(Y(t,D))$,
\[
 \int_{Y(t,D)}(Z\circ Y^{-1})\cdot\nabla\psi\dd x
    =\int_D F^{-1}Z\cdot\nabla_y(\psi\circ Y)\dd y .
\]
Thus any time-independent volume-preserving change of labels,
in particular the change to initial positions, preserves the
constraint and both forms in \eqref{eq:action}.

For smooth $Z$ of compact spatial support, the following identities
explain \eqref{eq:constraint} and \eqref{eq:action}. The first
linearizes volume preservation. The second uses pressure as the
Lagrange multiplier for this constraint.
\[
 \begin{aligned}
  \left.\frac{\mathrm d}{\mathrm d\theta}\det(F+\theta D_yZ)\right|_{\theta=0}
    &=\tr(F^{-1}D_yZ)=\diver_y(F^{-1}Z),\\
  \left.\frac{\mathrm d^2}{\mathrm d\theta^2}\right|_{\theta=0}
    \left(\tfrac12|\partial_t(Y+\theta Z)|^2-p(t,Y+\theta Z)\right)
    &=|\partial_t Z|^2-Z\cdot HZ .
 \end{aligned}
\]
In Section~\ref{sec:correction} we choose an initial condition
that cancels the boundary term in the linear problem while leaving
$Z(t_1)$ free. We also use \eqref{eq:action} for divergence-free
trial velocities with prescribed approximate pressures.

Let $\Omega$ be the open region of terminal labels on which we wish
to preserve the velocities. For $0\leq\beta\leq1/8$ we require
\begin{equation}\label{eq:twoaction}
 A_{I,\Omega}\geq K^{-1}E_{I,\Omega},\qquad \int_{-1}^0|t|\sup_{y\notin\Omega}\lambda_{\max}(H(t,y))_+\dd t\leq\beta ,
\end{equation}
where $s_+=\max\{s,0\}$. The first condition is void for
$\Omega=\varnothing$. For almost every label, $Z(0)=0$
and Cauchy--Schwarz yield
\begin{equation}\label{eq:terminalbound}
 |Z(t,y)|^2\leq |t|\int_t^0|\partial_s Z(s,y)|^2\dd s .
\end{equation}
Hence on the entire complement, including $\partial\Omega$,
the integral of $Z\cdot HZ$ is at most
$\beta E_{I,\Omega^c}(Z)$. Since restriction to $\Omega$ preserves
\eqref{eq:constraint}, every admissible displacement on $I\times\R^3$
satisfies
\[
 A_{I,\R^3}(Z)\geq K^{-1}E_{I,\Omega}(Z)+(1-\beta)E_{I,\Omega^c}(Z)
    \geq K^{-1}E_{I,\R^3}(Z).
\]

We compare the lower bounds for two flows on $I\times D$.
Write $M=(Du)\circ Y$ and use tildes for the second flow.
Suppose $F,M,H$ have polynomial bounds in supremum norm and
\begin{equation}\label{eq:actioncomparison}
 \|\widetilde M-M\|_\infty +\int_I |t|\,\|\widetilde H(t)-H(t)\|_{L^\infty(D)}\dd t\leq\eta .
\end{equation}
Since $F_t=MF$ and both terminal maps are the identity,
\[
 L=\widetilde F^{-1}F,\qquad L_t=-L F^{-1}(\widetilde M-M)F,\qquad L(0)=\Id .
\]
The cofactor formula bounds $F^{-1}$ polynomially. Hence for
$\eta$ sufficiently small in inverse powers of $K$, integration
and $F\widetilde F^{-1}=FLF^{-1}$ yield
\[
 \|L-\Id\|_\infty+\|L_t\|_\infty +\|F\widetilde F^{-1}-\Id\|_\infty
    +\|\partial_t(F\widetilde F^{-1})\|_\infty\lesssim K^c\eta .
\]
If $Z$ satisfies \eqref{eq:constraint} for the second flow, then
$W=F\widetilde F^{-1}Z$ satisfies it for the first. By
\eqref{eq:terminalbound},
\[
 \|(W-Z)_t\|_2\lesssim K^c\eta E(Z)^{1/2},\qquad \left|\int_I\int_D Z\cdot(\widetilde H-H)Z\dd y\dd t\right|
    \leq\eta E(Z) .
\]
Estimating $(W-Z)\cdot H(W+Z)$ with the reference bound on $H$,
we obtain
\[
 |E(W)-E(Z)|+|A(W)-\widetilde A(Z)|\lesssim K^c\eta E(Z).
\]
Thus a lower bound $0<g\leq1$ decreases by at most $CK^c\eta$,
uniformly in $D$.

\subsection{The velocity gradient needed for the next step}
We introduce the next oscillation near the path $Y(t,y_0)$. Along
this path we need a large shear and a smaller transverse entry of
the velocity gradient. Keeping the length unit fixed, we rescale
by a velocity $a_0>0$ and measure time in the new units on a
scale $\eps>0$. Thus
\begin{equation}\label{eq:units}
 \widehat t=a_0 t,\quad \widehat u=u/a_0,\quad \widehat p=p/a_0^2,\quad
    \tau=\widehat t/\eps=\lambda t,\quad \lambda=a_0/\eps .
\end{equation}
Both bounds in \eqref{eq:twoaction} are invariant under this change.
Indeed $\partial_{\widehat t}=a_0^{-1}\partial_t$ and
$\widehat H=a_0^{-2}H$, so both $A$ and $E$ acquire the factor
$a_0^{-1}$, while $|\widehat t|\widehat H\dd\widehat t=|t|H\dd t$.

We use the interval $-J\leq\tau\leq0$ with
\begin{equation}\label{eq:window}
 J=(\log K)^{3/2},\qquad K^{-1}\leq a_0\leq K,\qquad
    (\log K)^{30}\leq\lambda,\eps^{-1}\leq K .
\end{equation}
The interval shrinks in physical time, while exponential decay in
$\tau$ yields arbitrary inverse powers of $K$ at its left endpoint.
Indeed,
\[
 J/\lambda\leq(\log K)^{-57/2},\qquad K^q\ee^{-cJ}\to0\quad(K\to\infty)
    \quad\text{for every }q,c>0 .
\]

Write $M=(Du)(t,Y(t,y_0))/a_0$. We require an orthonormal frame
$(P,Q,R)$ with $R=P\times Q$, a background matrix $B$, a shear
strength $G$ and an error matrix $E$, all smooth on the interval,
such that
\begin{equation}\label{eq:frame}
 \begin{aligned}
  M&=B+G Q\otimes P+E,\\
  \dot P&=-B^\top P+B_{PP}P,\\
  \dot Q&=-BQ+2B_{PQ}P+B_{QQ}Q .
 \end{aligned}
\end{equation}
The dot denotes $\partial_{\widehat t}$ and $B_{PQ}=P\cdot BQ$,
with the same convention for other entries. The shear normal $P$
and direction $Q$ obey the equations for the normalized wave vector
and velocity on the background $B$ in Section~\ref{sec:rays}.
We impose
\begin{equation}\label{eq:framebounds}
 \sup_{-J\leq\tau\leq0} \big(|\eps^2G-1|+|B_{PQ}-1|+|B_{RQ}|
    +\eps(1+|B|)+|E|\big)\leq(\log K)^{-30}.
\end{equation}
In particular, uniformly on this interval,
\[
 \eps^2 M_{QP}=1+o(1),\qquad M_{PQ}=1+o(1),\qquad M_{RQ}=o(1).
\]
The first two entries explain the time scale
$(M_{QP}M_{PQ})^{-1/2}\sim\eps$. The smallness of $B_{RQ}$ is
used in \eqref{eq:scaledframe} to control the component out of
the shear plane.

\subsection{The iteration proposition}

\begin{definition}\label{def:admissible}
A smooth Euler solution on $I$ is \emph{admissible} with parameters
$(K,y_0,\Omega,\rho,\beta)$ if it satisfies \eqref{eq:size},
\eqref{eq:twoaction} and, for some choice of units and frame,
\eqref{eq:window}--\eqref{eq:framebounds}. We also require
$2\leq\rho\leq4$ and
\[
 \supp u(-1)\subset\overline B_\rho,\qquad |y_0|\leq 1-K^{-1},\qquad
    B_{1/K}(y_0)\cap\Omega=\varnothing .
\]
\end{definition}

\begin{lemma}[Initial step]\label{lem:first}
For every sufficiently large $K$ there is a steady solution
satisfying Definition~\ref{def:admissible} with $y_0=0$,
$\Omega=\varnothing$, $\rho=2$ and $\beta\leq 1/32$.
\end{lemma}

\begin{proof}
Use Gavrilov's smooth nonzero steady Euler flow $(U,\pi)$
with compactly supported velocity and $U\cdot\nabla\pi=0$
\cite[Section 3]{Gav}. Somewhere $\nabla\pi=-DU\,U\ne0$, since
otherwise every particle with nonzero velocity would move
along an unbounded straight line. By translation, spatial
dilation and multiplication of $U,\pi$ by $c,c^2$ respectively,
arrange
\[
 \nabla\pi(0)\ne0,\qquad \supp U\subset B_1,\qquad \|D^2\pi\|_\infty\leq1/64 .
\]
Use Gavrilov's pressure rescaling with a decreasing multiplier,
\[
 f(r)=1-\tfrac12\tanh\left(\frac{2K(r-\pi(0))}{|U(0)|^2}\right),\qquad
    u=f(\pi)U,\qquad \nabla p=f(\pi)^2\nabla\pi .
\]
Since $U\cdot\nabla\pi=0$, we have $\diver u=0$ and $Du\,u=-\nabla p$.
Moreover $f'\leq0$ and $0<f\leq3/2$, so
\[
 D^2p=f^2 D^2\pi+2ff'\nabla\pi\otimes\nabla\pi\leq\tfrac9{256}\Id .
\]
Thus \eqref{eq:twoaction} holds with $\Omega=\varnothing$ and
$\beta=9/512$.

Since $U\cdot\nabla(|U|^2/2)=-U\cdot\nabla\pi=0$, both $|U|$
and $\pi$ are constant on the trajectory ending at zero, where
$f(\pi)=1$. Near the terminal time take
\[
 P=\frac{\nabla\pi}{|\nabla\pi|},\qquad Q=-\frac{U}{|U|},\qquad
    R=P\times Q,\qquad a_0=\frac{|\nabla\pi(0)|}{|U(0)|},\qquad B=\frac{DU}{a_0}.
\]
The steady equation and $f'(\pi(0))=-K/|U(0)|^2$ yield
\[
 BQ=\frac{|\nabla\pi|}{a_0|U|}P,\qquad M=B+\frac{f'(\pi)}{a_0}U\otimes\nabla\pi=B+K
    B_{PQ}Q\otimes P .
\]
Using $D^2\pi\,U=-(DU)^\top\nabla\pi$ and $DU\,U=-\nabla\pi$
along the trajectory in $\widehat t$, we obtain
\[
 \dot P=-B^\top P+B_{PP}P,\qquad \dot Q=BQ=-BQ+2B_{PQ}P .
\]
Thus \eqref{eq:frame} holds with $G=K B_{PQ}$ and $E=0$.
The trajectory and $B$ are independent of $K$. With
$\eps=K^{-1/2}$ we have on $-J\leq\tau\leq0$
\[
 \eps^2 G=B_{PQ}=1+O(J\eps),\qquad B_{QQ}=B_{RQ}=0.
\]
This verifies \eqref{eq:window} and \eqref{eq:framebounds} for
all sufficiently large $K$.

Finally, if $X_U$ denotes the flow of $U$, then
\[
 Y(t,y)=X_U(tf(\pi(y)),0,y),\qquad \|Y-\Id\|_{C_t^1 H^j}\leq A_j K^j .
\]
Indeed the time argument stays in $[-3/2,0]$, each space
derivative costs at most a factor $K$ and the displacement
is supported in $B_1$. Taking $C_j^0\geq j+\log_2(1+A_j)$ in
\eqref{eq:size} completes the proof with $\rho=2$.
\end{proof}

The integer $m$ below controls both the order of approximation
and the target speed.

\begin{proposition}[Main iteration]\leavevmode\label{prop:main}%
For each integer $m\geq6$ there exist $K_m,c_m>0$ with the following
property. Given an admissible solution $u$ with $K\geq K_m$,
$\rho\leq3$ and $\beta\leq1/16$, there is an admissible solution
$u_1$ with parameters $(K_1,y_1,\Omega_1,\rho_1,\beta_1)$ such that
\begin{enumerate}
\item For some open ball $B\subset B_{K^{-2}}(y_0)$ we have
$\Omega_1=\Omega\cup B$, $|y_1-y_0|\leq K^{-2}$ and
\[
 K^2\leq K_1\leq K^{c_m},\qquad \rho_1\leq\rho+3K^{-2},\qquad
    \beta_1\leq\beta+(\log K)^{-2}.
\]
\item The velocities satisfy
\begin{equation}\label{eq:iterationvelocity}
 \sup_{-1\leq t\leq-(\log K)^{-10}} \|u_1(t)-u(t)\|_{H^m}\leq K^{-1},\qquad
    \|u_1(0)\|_{L^\infty(B)}>2m .
\end{equation}
\item The terminal paths in \eqref{eq:paths} satisfy
\begin{equation}\label{eq:iterationpaths}
 \|Y_1-Y\|_{L^\infty(I\times\R^3)} +\|\partial_t Y_1-\partial_t Y\|_{L^\infty(I\times\Omega)}\leq K^{-1}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume Lemma~\ref{lem:first} and Proposition~\ref{prop:main}.
Write $u^{(j)},K^{(j)},y^{(j)},\Omega^{(j)}$ for the solution
and its parameters after $j$ steps. Start with $K^{(0)}\geq K_6$
sufficiently large and apply the proposition at order
\[
 m_j=\max\{m\in\mathbb N:6\leq m\leq K^{(j)},\ K_m\leq K^{(j)}\} .
\]
Since $K^{(j)}\geq(K^{(0)})^{2^j}$, the bounds after any finite
number of steps satisfy
\[
 \begin{aligned}
  \rho&\leq 2+3\sum_{j\geq0}(K^{(0)})^{-2^{j+1}}<3,\\
  \beta&\leq\tfrac1{32}+\sum_{j\geq0}(2^j\log K^{(0)})^{-2}<\tfrac1{16}.
 \end{aligned}
\]
Thus the iteration continues indefinitely and $m_j\to\infty$.

Fix $-1<t_0<0$ and $n\geq0$. Eventually $m_j\geq n$ and
$t_0\leq-(\log K^{(j)})^{-10}$. Thus by \eqref{eq:iterationvelocity},
for all sufficiently large $j$,
\[
 \sup_{i>j}\|u^{(i)}-u^{(j)}\|_{C([-1,t_0];H^n)}
    \leq\sum_{\nu\geq j}(K^{(\nu)})^{-1}\to0 .
\]
The limits agree on overlapping intervals. Convergence in $H^{n+2}$
allows passage to the limit in the nonlinear term in $H^{n+1}$,
since $H^{n+2}(\R^3)$ is an algebra and $\PP$ is bounded on each
Sobolev space. The projected equation therefore reads
\[
 \diver u=0,\qquad u(t)=u(-1)-\int_{-1}^t\PP\diver(u\otimes u)(s)\dd s .
\]
By \eqref{eq:pressure}, $\QQ\diver(u\otimes u)=-\nabla p$, so $u$
solves \eqref{eq:euler}. Repeated differentiation in time yields
$u\in C^\infty([-1,t_0];H^\infty)$. Since every initial velocity
is supported in $\overline B_3$, so is $u(-1)$.

For $u$ and any other solution $u+v$ in this class with the same
initial data, incompressibility and integration by parts yield
\[
 \begin{aligned}
  \tfrac12\partial_t\|u\|_2^2 &=-\int_{\R^3}u\cdot\nabla\big(\tfrac12|u|^2+p\big)\dd x=0,\\
  \tfrac12\partial_t\|v\|_2^2 &=-\int_{\R^3}v\cdot(Du)v\dd x\leq\|Du\|_\infty\|v\|_2^2 .
 \end{aligned}
\]
This establishes energy conservation and, by Gronwall's inequality,
uniqueness on $[-1,t_0]$.

The centers $y^{(j)}$ converge to a point $y_\infty$ since
$|y^{(j+1)}-y^{(j)}|\leq(K^{(j)})^{-2}$. By \eqref{eq:iterationvelocity}
choose $z_j$ in the new ball at step $j$ with
$|u^{(j+1)}(0,z_j)|>2m_j$. Then $z_j\to y_\infty$ and
$z_j\in\Omega^{(i)}$ for every $i>j$. Hence by \eqref{eq:iterationpaths},
\[
 \sum_{i>j}\|Y^{(i+1)}(\cdot,z_j)-Y^{(i)}(\cdot,z_j)\|_{C^1(I)}
    \leq\sum_{i>j}(K^{(i)})^{-1}\to0,
\]
as $j\to\infty$.
For each $j$ the paths converge as $i\to\infty$ in $C^1(I)$
to a path $\gamma_j$ with
\[
 \gamma_j(0)=z_j,\qquad |\dot\gamma_j(0)|>2m_j-\sum_{i>j}(K^{(i)})^{-1}.
\]
For $t<0$ convergence of the velocities in $H^2$ implies uniform
convergence in space, so $\dot\gamma_j(t)=u(t,\gamma_j(t))$.
Given $r,L>0$, choose $j$ with $|z_j-y_\infty|<r$ and
$|\dot\gamma_j(0)|>L$. By continuity,
\[
 \|u(t)\|_{L^\infty(B_r(y_\infty))}\geq|\dot\gamma_j(t)|>L
\]
for every $t<0$ sufficiently close to zero. Translating
$y_\infty$ to the origin establishes \eqref{eq:blowup}.
\end{proof}

\subsection{Scales in one step}\label{sub:scales}
We give the scales in Proposition~\ref{prop:main} in the units of
\eqref{eq:units}. Use the frequencies
\[
 k_a=K^{\gamma_a},\qquad k=K^\gamma,\qquad 1<\gamma_a<\gamma
\]
for the first oscillation and the oscillation with the steep
rise, respectively. Write $h=1/k$. We choose a large integer
$b$ before fixing the frequency exponents. The amplification
factor $N$, incoming velocity scale $\alpha$,
aspect ratio $\ell$ and preparation time unit $d$ are
\begin{equation}\label{eq:scales}
 N=k^{16},\qquad \alpha=\frac{N^{-3/4}}{\sqrt2},\qquad \ell=N^{-b},\qquad
    d=\ell^{72}.
\end{equation}

Each horizontal component of the incoming shear has size $\alpha$.
Its unit profile has angular derivative $O(N)$ by \eqref{eq:Sbounds}.
In the pressure Hessian the linear term contains a primitive in
this angle, so only terms at least quadratic in $\alpha$ incur
the derivative loss, up to fixed powers of $k$ in
\eqref{eq:angpressure}. Thus
\[
 \alpha^2 N=\tfrac12 N^{-1/2}=\tfrac12 k^{-8},\qquad \alpha
    N=N^{1/4}/\sqrt2=k^4/\sqrt2 .
\]
The factor $\alpha^2N$ is small enough to preserve the lower
bound for the second variation, while the speed scale in
original units satisfies
$a_0\alpha N\geq k^4/(\sqrt2 K)\to\infty$ as $K\to\infty$.

\begin{table}[ht]
\centering
\caption{Lengths and time units in one iteration.}
\label{tab:lengths}
\small
\begin{tabular}{@{}lll@{}}
\toprule
 & Lengths & Time unit\\
\midrule
Steep oscillation & wavelength $2\pi h$, rise of width $\sim h d^2$ & $\eps$\\
Preparation & normal $d^2$, tangential $\delta=d^{3/4}$ & $d$\\
Hydrostatic flow & vertical $r_v=d^2\ell^9$, horizontal $r_h=d^2\ell^8$ & $r_h/\alpha$\\
 & radius $r=d^2\ell^4$ & \\
\bottomrule
\end{tabular}
\end{table}

On the steep rise a normal derivative of order $d^{-2}$ interacts
with a transverse entry of order one, producing growth at rate
$d^{-1}$. In the normal coordinate scaled by $d^2$, the preparation
occupies an interval of length comparable to $h$. The lengths in
Table~\ref{tab:lengths} satisfy
\[
 \frac{r_v}{r_h}=\ell,\qquad \frac{r_h}{r}=\ell^4,\qquad
    \frac{r}{h d^2}=k\ell^4\ll1 .
\]
Thus the region of radius $r$ contains many horizontal periods
and fits inside the rise. In the preparation we use the
same vertical period $2r_v$ as in the hydrostatic flow, with
\[
 r_v=d^{17/8},\qquad \frac{r_v}{d}=d^{9/8},\qquad \frac{r_v}{d^2}=\ell^9=d^{1/8}.
\]

The acceleration occupies the end of the preparation interval.
Their durations in $\widehat t$ satisfy
\[
 \frac{r_h}{\alpha}(\log N)^2\ll d(\log k)^2\ll\min\{\eps,a_0\}.
\]
Indeed the ratio of the two durations is
$256 d\ell^8/\alpha$, and $\eps,a_0\geq K^{-1}$ by
\eqref{eq:window}. Section~\ref{sec:conclusion} specifies the
order of choices for the full construction.

\section{Correction of an approximate solution}\label{sec:correction}

Let $U$ be a smooth divergence-free velocity on $I=[-1,0]$ and
$\pi$ a smooth approximate pressure. We label particles by their
\emph{initial} positions $a$, so $X_t=U\circ X$ and $X(-1,a)=a$.
Subscripts $i,f$ denote evaluation at $-1,0$, respectively.
Write $w=U_i$. We use the deformation gradient, the pressure
Hessian along paths and the momentum error in physical coordinates,
\begin{equation}\label{eq:trialres}
 F=D_a X,\qquad H=(D^2\pi)\circ X,\qquad R=\partial_t U+(DU)U+\nabla\pi .
\end{equation}
Compositions act on the space variable. We use \eqref{eq:action}
and \eqref{eq:constraint} in these labels. The correction must keep
the initial support within a prescribed margin $\sigma$ and control
derivatives of every order using only finitely many norms of the
approximate solution.

\begin{proposition}\label{prop:correction}
Let $m\geq6$ be an integer, $2\leq\rho\leq4$, $0<\sigma,\eta\leq1$
and $\Lambda\geq 2$. Suppose that $\supp w\subset\overline B_\rho$,
\begin{equation}\label{eq:trialnorm}
 \sigma^{-1}+\|F\|_\infty+\|U\|_{C_t H^{m+3}}\leq\Lambda
\end{equation}
and $A(Z)\geq\Lambda^{-1}E(Z)$ on $I\times\R^3$ for all $Z$
satisfying \eqref{eq:constraint}. There exists $\kappa_m>0$ such that
if $\|R\|_{C_t H^m}\leq\Lambda^{-\kappa_m}\eta$, then \eqref{eq:euler}
has a smooth solution $(u,p)$ on $I$ with the following properties.
\begin{enumerate}
\item $\supp u_i\subset\overline B_{\rho+\sigma}$ and
      \eqref{eq:size} holds with $K=(\Lambda/\eta)^{\kappa_m}$.
\item $\|u-U\|_{C_t H^m}+\|\nabla(p-\pi)\|_{C_t H^{m-1}}\leq\eta$.
\item The flow $\widetilde X$ of $u$ satisfies
\[
 \sup_{s,t\in I}\|\widetilde X(t,s)-X(t)\circ X(s)^{-1}\|_{H^m}\leq\eta .
\]
\end{enumerate}
\end{proposition}

A polynomial bound in this section means $\Lambda^c$, where $c$
depends only on $m$ and may change from line to line. On $\R^d$
for $d=2,3$ and $j\geq2$ we use
\begin{equation}\label{eq:product}
 \|f\|_\infty\lesssim\|f\|_{H^2},\qquad \|fg\|_{H^j}\lesssim_j \|f\|_{H^j}\|g\|_{H^2}+\|g\|_{H^j}\|f\|_{H^2}.
\end{equation}
With $\widehat f(\xi)=(2\pi)^{-d/2}\int_{\R^d}\ee^{-\ii x\cdot\xi}f(x)\dd x$
and $\ii^2=-1$, Cauchy--Schwarz yields
\[
 \|f\|_\infty\lesssim\|\widehat f\|_1 \leq\|(1+|\xi|^2)^{-1}\|_2\|(1+|\xi|^2)\widehat f\|_2 .
\]
For the product apply Young's inequality to $\widehat f*\widehat g$
with $(1+|\xi|)^j\lesssim_j(1+|\xi-\eta|)^j+(1+|\eta|)^j$.

We first record the consequences of \eqref{eq:trialnorm}. The
first variation between times $s,t$ on the same path is
$F(t)F(s)^{-1}$, of norm at most $C\Lambda^3$ by the cofactor
formula. Since $U\in C_t C^{m+1}_x$ with norm $O_m(\Lambda)$,
the variation equations after \eqref{eq:relbounds} bound spatial
derivatives of the flow through order $m+1$ polynomially.
Using $X_t=U\circ X$ we obtain
\begin{equation}\label{eq:trialpaths}
 \|F-\Id\|_{C^1_t C^m_x}+\|X-\Id\|_{C^1_t H^{m+1}}\leq\Lambda^c,\qquad
    \|R\circ X\|_{C_t H^m}\leq\Lambda^c\|R\|_{C_t H^m}.
\end{equation}
Indeed the derivatives of $U$ through order $m+1$ vanish at
infinity uniformly in time, so the same holds for $F-\Id$ through
order $m$ by the variation equations. For the Sobolev bounds take
the outer derivative in $L^2$ by volume preservation and all
derivatives of $X$ in $L^\infty$. When $R\in C_t H^m$,
\[
 \nabla\pi=\QQ\big(R-(DU)U\big)\in C_t H^m.
\]
Indeed, after testing \eqref{eq:trialres} in time, $\partial_t U$
belongs to $H^m$ by integration by parts, hence so does
$\nabla\pi$. The two fields are divergence-free and curl-free,
respectively.

\subsection{The initial condition}
We prescribe part of the final position and allow the initial
position to vary. In \cite[Section 3.3, (3.20)--(3.23)]{OAI}
a nonnegative operator compensates for a possibly negative
boundary term. We choose the initial condition to cancel the
term exactly while keeping the velocity change in a prescribed ball.

Fix a nonnegative $\psi\in C^\infty_c(B_1)$ of integral one.
For compactly supported $f$ define the Bogovski\u{\i}
operator $\mathcal B=\mathcal B_\psi$ by the real $L^2$ pairing
\begin{equation}\label{eq:bog}
 \av{\mathcal B f,g} =\iint f(y)\psi(z)(z-y)\cdot \int_0^1
    g((1-s)y+sz)\dd s\dd y\dd z .
\end{equation}
Thus $\supp\mathcal B f$ lies in the closed convex hull of
$\supp f\cup\supp\psi$. Testing with $g=\nabla\varphi$ yields
\[
 \av{\mathcal B f,\nabla\varphi} =\iint f(y)\psi(z)(\varphi(z)-\varphi(y))\dd y\dd z,\qquad
    \diver\mathcal B f=f-\psi\int f .
\]
For integers $j\geq-1$, $\supp f\subset\overline B_6$ and any $\psi\in C_c^\infty(B_2)$,
\begin{equation}\label{eq:bogestimate}
 \|\mathcal B_\psi f\|_{H^{j+1}} \lesssim_j \|\psi\|_{W^{j+4,1}}\|f\|_{H^j}.
\end{equation}
This includes the bound for $\mathcal B_\psi\diver$ on $L^2$.
For the general result see \cite[Corollary 3.4]{CM}. To track the
dependence on $\psi$, write
\[
 A(\xi)=(1+|\xi|)^j|(\widehat f,\widehat{y f})(\xi)|,\qquad
    K_s(\xi)=\frac{1+|\xi|}{(1+s|\xi|)^3}.
\]
Multiplying $f$ by a fixed smooth cutoff equal to one near $\overline B_6$
and using convolution yields $\|A\|_2+\|A\|_\infty\lesssim_j\|f\|_{H^j}$.
Taking the Fourier transform in \eqref{eq:bog},
\[
 (2\pi)^{-3/2}\widehat{\mathcal B_\psi f}(\xi)
    =\int_0^1\big(\widehat f((1-s)\xi)\widehat{z\psi}(s\xi)
    -\widehat{y f}((1-s)\xi)\widehat\psi(s\xi)\big)\dd s .
\]
Since $(1+|\xi|)^j\leq(1+s|\xi|)^{\max(j,0)}(1+(1-s)|\xi|)^j$,
Fourier decay yields
\[
 (1+|\xi|)^{j+1}|\widehat{\mathcal B_\psi f}(\xi)|
    \lesssim_j\|\psi\|_{W^{j+4,1}}\int_0^1 K_s(\xi)A((1-s)\xi)\dd s .
\]
For $s\geq1/2$ use $K_s(\xi)\lesssim(1+|\xi|)^{-2}$ and
$\|A\|_\infty$. Since $\int_0^1 K_s\dd s\leq1$ and
$K_s(\xi)\leq2K_s((1-s)\xi)$ for $s\leq1/2$, Cauchy--Schwarz yields
\[
 \Big\|\int_0^{1/2}K_s(\xi)A((1-s)\xi)\dd s\Big\|_2^2
    \leq\int_0^{1/2}\!\!\int K_s(\xi)A((1-s)\xi)^2\dd\xi\dd s \leq16\|A\|_2^2 .
\]
Thus for $\tau_h f(a)=f(a+h)$ and $|h|<1$ the identities
\[
 \tau_h\mathcal B_\psi\tau_{-h}=\mathcal B_{\tau_h\psi},\qquad
    \partial_h^\alpha\mathcal B_{\tau_h\psi}=\mathcal B_{\tau_h\partial^\alpha\psi}
\]
hold in the operator norm of \eqref{eq:bogestimate} for the original $\psi$.

Choose a smooth cutoff $\chi$ equal to one on $B_{\rho+\sigma/3}$,
supported in $B_{\rho+2\sigma/3}$, with
$\|D^j\chi\|_\infty\lesssim_j\sigma^{-j}$. Define
\[
 Lz=\chi\PP z-\mathcal B\diver(\chi\PP z).
\]
Then $\diver Lz=0$, $\supp Lz\subset\overline B_{\rho+2\sigma/3}$
and $Lz=z$ for divergence-free $z$ supported in $B_{\rho+\sigma/3}$.
Also $L=L\PP$, so $L^*=\PP L^*$ on $L^2$.

Write $M=Dw$, $S=(M+M^\top)/2$. To localize the quadratic
form of $M$ while preserving divergence, take
\begin{equation}\label{eq:initialop}
 J_w=LS(2\Id-L^*) .
\end{equation}
The range of $J_w$ consists of divergence-free fields supported
in $\overline B_{\rho+2\sigma/3}$. We use the following identity
also for divergence-free $w$ supported in $\overline B_{\rho+\sigma/8}$.

\begin{lemma}\label{lem:boundary}
For every divergence-free $z\in L^2$ we have
$\av{J_w z,z}=\av{Mz,z}$.
\end{lemma}

\begin{proof}
The field $h=z-L^*z$ is divergence-free. For
$\varphi\in C_c^\infty(B_{\rho+\sigma/3};\R^3)$,
\[
 \av{h,\curl\varphi}=\av{z,(\Id-L)\curl\varphi}=0 .
\]
Thus $h$ is curl-free and harmonic near $\supp w$. By symmetry of
$S$ and incompressibility of $w$,
\[
 \begin{aligned}
  \av{(M-J_w)z,z} &=\av{Sz,z}-\av{S(z+h),z-h}=\av{Mh,h}\\
  &=-\int w\cdot(h\cdot\nabla)h\dd a =-\tfrac12\int w\cdot\nabla|h|^2\dd a=0 .
 \end{aligned}\qedhere
\]
\end{proof}

For a bounded operator $A$ on $L^2$ write $A_h=\tau_h A\tau_{-h}$.
If $A_h$ is $C^m$ in operator norm, differentiating
$\tau_h(Az)=A_h\tau_h z$ in distributions yields
\begin{equation}\label{eq:translatedbound}
 \|A\|_{H^m\to H^m}\lesssim_m \max_{|\alpha|\leq m}\big\|\partial_h^\alpha
    A_h|_{h=0}\big\|_{L^2\to L^2}.
\end{equation}
The same estimate holds for $A^*$ since $(A^*)_h=(A_h)^*$.
In $L_h$ the cutoffs $\chi,\psi$ are replaced by their translates.
Thus \eqref{eq:bogestimate} with $j=-1$ yields
\[
 \|\partial_h^\alpha L_h\|_{L^2\to L^2}\lesssim_\alpha\sigma^{-|\alpha|},
    \qquad \|L,L^*\|_{H^m\to H^m}\lesssim_m\sigma^{-m}.
\]
By \eqref{eq:product} and \eqref{eq:initialop},
\[
 \|J_w\|_{H^m\to H^m}\lesssim_m\sigma^{-2m}\|w\|_{H^{m+1}} .
\]
For $w=U_i$, \eqref{eq:trialnorm} bounds $D^j M$ in $L^\infty$
for $0\leq j\leq m$. Hence $\tau_h J_w\tau_{-h}$ has polynomially
bounded derivatives through order $m$ on $L^2$.

\subsection{Equations for the particle paths}
For Euler paths $\Phi$ the equation $\Phi_{tt}=-(\nabla p)\circ\Phi$
implies conservation of circulation,
\[
 \partial_t\big((D_a\Phi)^\top\Phi_t\big) =\nabla_a\big(\tfrac12|\Phi_t|^2-p\circ\Phi\big),\qquad
    \partial_t\PP\big((D_a\Phi)^\top\Phi_t\big)=0 .
\]
We use the integrated equation with $\Phi_i$ free. Write
$\mathcal H=C^1(I;H^m)$ and let $H^m_6$ consist of the fields
in $H^m$ supported in $\overline B_6$. Seek
$Y=(\Phi,e)$ near $\bar Y=(X,0)$ with $Y-\bar Y\in\mathcal H\times H^m_6$.
The boundary data are a map $G$ with $G-X_f$ small in $H^m$
and a divergence-free $w_*$ close to $w$ in $H^{m+1}$, supported
in $\overline B_{\rho+\sigma/8}$.

Write the initial velocity in label coordinates as
\[
 W=w_*+(D_a w_*-J_{w_*})b+e,\qquad b=\Phi_i-\Id,\qquad F_*=\Id+D_a b .
\]
We solve $\mathcal F(Y)=0$ with
\begin{equation}\label{eq:nonlinearmap}
 \begin{aligned}
  \mathcal F_1&=\nabla\Delta^{-1}(\det D_a\Phi-1),\\
  \mathcal F_2&=\PP\big((D_a\Phi)^\top\Phi_t-F_*^\top W\big),\\
  \mathcal F_3&=\PP\big((D_a G)^\top(\Phi_f-G)\big),\\
  \mathcal F_4&=e-\mathcal B\diver_a\big((\Id-\adj F_*)W-(D_a w_*)b\big).
 \end{aligned}
\end{equation}
The first two equations impose volume preservation and circulation.
The third tests the final displacement against volume-preserving
relabelings, $\av{\Phi_f-G,(D_a G)z}=0$ for $z\in\PP L^2$.
In particular $G$ itself may change volume.

The input to $\mathcal B$ has integral zero by compact support.
Hence by \eqref{eq:bog} and \eqref{eq:initialop},
\[
 \diver_a\mathcal F_4=\diver_a\big((\adj F_*)W-w_*+J_{w_*}b\big)
    =\diver_a\big((\adj F_*)W\big).
\]
For any map $\Phi$ the columns of $\adj D_a\Phi$ are
divergence-free by equality of mixed derivatives. By this
Piola identity, $\diver w_*=0$ and
$\adj(\Id+A)=\Id+(\tr A)\Id-A+\adj A$ in dimension three,
\[
 \begin{aligned}
  &\diver_a\big((\Id-\adj F_*)W-(D_a w_*)b\big)\\
  &\qquad=\tr\big((\Id-\adj F_*)D_a(W-w_*)-(\adj D_a b)D_a w_*\big).
 \end{aligned}
\]
Thus the input is at least quadratic in $b,e$ and belongs to
$H^{m-1}$ by \eqref{eq:product}. With \eqref{eq:bogestimate}
this bounds $\mathcal F_4$ in $H^m_6$.

The target space of $\mathcal F$ is
$\mathcal Y=\QQ\mathcal H\times\PP C(I;H^m)\times\PP H^m\times H^m_6$.
By the Piola identity,
\[
 D_\Phi(\det D_a\Phi)[z]=\tr((\adj D_a\Phi)D_a z)=\diver_a((\adj D_a\Phi)z).
\]
Thus $D_\Phi\mathcal F_1[z]=\QQ((\adj D_a\Phi)z)$.
Integrate from $\Id$ to $\Phi$ to recover $\mathcal F_1$.
For this differential and the products in $\mathcal F_2,\mathcal F_3$
use the respective Fourier estimates
\[
 \|\QQ b\|_{H^m}\lesssim_m\|b\|_2+\|\diver b\|_{H^{m-1}},\qquad
    \|\PP b\|_{H^m}\lesssim_m\|b\|_2+\|\curl b\|_{H^{m-1}} .
\]
The trace above and
$\curl((D_a v)^\top z)=\sum_j\nabla z_j\times\nabla v_j$
involve only first derivatives, so \eqref{eq:product}
bounds both in $H^{m-1}$.

Consequently $\mathcal F$ is a polynomial in $Y,G,w_*$.
Near $(\bar Y,X_f,w)$ its differentials are bounded by $\Lambda^c$.
Here $w_*$ varies in the supported divergence-free subspace of $H^{m+1}$.

Consider a zero with $\|Y-\bar Y\|\leq\Lambda^{-c}$ for large $c$. Since
$\det D_a\Phi=1$ and $\Phi\circ X^{-1}$ is a small Lipschitz
perturbation of $\Id$, each $\Phi(t)$ is a volume-preserving
diffeomorphism. At the initial time, $V=\Phi_t(-1)-W$ satisfies
\[
 \PP(F_*^\top V)=0,\qquad \diver_a(F_*^{-1}V)=0,\qquad
    \|V\|_2^2=\av{F_*^\top V,F_*^{-1}V}=0 .
\]
Indeed the first identity is $\mathcal F_2(Y)_i=0$, the second
follows from $\mathcal F_4=0$ and differentiation of the volume
constraint, and the last is orthogonality.

Write $u=\Phi_t\circ\Phi^{-1}$, divergence-free by the volume
constraint. For a fixed divergence-free $v\in C_c^\infty(\R^3;\R^3)$,
Section~\ref{sec:iteration} and $\mathcal F_2=0$ yield
\[
 Z=(D_a\Phi)^{-1}(v\circ\Phi)\in C^1(I;\PP L^2),\qquad
    \av{u,v}=\av{(D_a\Phi)^\top\Phi_t,Z}=\av{F_*^\top W,Z}.
\]
Since $Z_t=(D_a\Phi)^{-1}\big(((Dv)u-(Du)v)\circ\Phi\big)$ is
also divergence-free, we obtain
\[
 \frac{\mathrm d}{\mathrm dt}\av{u,v} =\av{F_*^\top W,Z_t}
    =\av{u,(Dv)u-(Du)v} =-\av{(Du)u,v}.
\]
Here $\av{u,(Du)v}=\av{\nabla(|u|^2/2),v}=0$.
Thus $\partial_t u=-\PP((Du)u)$ in distributions, since a
solenoidal $L^2$ field orthogonal to all curls vanishes. This
is \eqref{eq:euler} with pressure \eqref{eq:pressure}.

\subsection{The linearized equation}
For $G=X_f$ and $w_*=w$ we have
$\mathcal F_1(\bar Y)=\mathcal F_3(\bar Y)=\mathcal F_4(\bar Y)=0$ and
$\mathcal F_2(\bar Y)_i=0$.
Since $F^\top((\nabla\pi)\circ X)=\nabla_a(\pi\circ X)$,
\[
 \partial_t\mathcal F_2(\bar Y)=\PP\big(F^\top(R\circ X)\big),\qquad
    \|\mathcal F(\bar Y)\|_{\mathcal Y}\leq\Lambda^c\|R\|_{C_t H^m}.
\]

\begin{lemma}\label{lem:lininv}
If $\|R\|_{C_t H^m}\leq\Lambda^{-c}$ for $c$ sufficiently large,
the differential $D_Y\mathcal F(\bar Y)$ is invertible from
$\mathcal H\times H^m_6$ to $\mathcal Y$, with polynomial inverse bound.
\end{lemma}

\begin{proof}
For a variation $(Z,e')$ write $Z=Fv$. Multiplication by $F$ and
$F^{-1}$ is polynomially bounded on $\mathcal H$ by
\eqref{eq:trialpaths} and the cofactor formula. Since $\det F=1$,
the two differentials computed above yield
\[
 D_Y(\mathcal F_1,\mathcal F_4)(\bar Y)[Z,e']=(\QQ(F^{-1}Z),e')=(\QQ v,e').
\]
Subtract the contributions of these prescribed components from
the other equations. We may then assume $\diver_a v=0$ and
$e'=0$, so $\delta W=(M-J_w)v_i$. In the circulation equation,
\[
 (D_a Z)^\top X_t=\nabla_a(Z\cdot X_t)-F_t^\top Z,\qquad F^\top
    Z_t-F_t^\top Z=Tv_t+\Xi v ,
\]
where $T=F^\top F$ and $\Xi=F^\top F_t-F_t^\top F$.
At $t=-1$ we have $F_t=M$ and $\Xi_i=M-M^\top$. Subtracting
the initial terms reduces the remaining equations to
\begin{equation}\label{eq:linmap}
 \PP\big(Tv_t+[\Xi v]_{-1}^t+J_w v_i\big)=f,\qquad \PP(T_f v_f)=g .
\end{equation}

Here $[\Xi v]_{-1}^t=\Xi(t)v(t)-\Xi_i v_i$,
$f\in\PP C(I;H^m)$ and $g\in\PP H^m$. First take
$v_f=0$ and solve for $z=v_t$ on $L^2(I;\PP L^2)$,
\[
 v(t)=-\int_t^0 z(s)\dd s,\qquad \mathcal L z=\PP\big(Tz+[\Xi
    v]_{-1}^t+J_w v_i\big)=f .
\]
Since $Z=Fv$, we have
\[
 \begin{aligned}
  \av{Tz+\Xi v,z}&=\av{Z_t,Fz}-\av{Z,F_t z}\\
  &=\|Z_t\|_2^2-\frac{\mathrm d}{\mathrm dt}\av{F_t v,Z}+\av{F_{tt}v,Z}.
 \end{aligned}
\]
Since $\int_I z\dd t=-v_i$ and $\Xi_i$ is skew-symmetric,
the endpoint terms cancel by Lemma~\ref{lem:boundary},
\[
 \av{Mv_i,v_i}+\av{(\Xi_i-J_w)v_i,v_i}=0 .
\]
Substituting $F_{tt}=((DR)\circ X-H)F$ from \eqref{eq:trialres} yields
\begin{equation}\label{eq:coerciveidentity}
 \int_I\av{\mathcal L z,z}\dd t=A_{I,\R^3}(Z)+\int_I\av{((DR)\circ X)Z,Z}\dd t .
\end{equation}
Here $Z$ satisfies \eqref{eq:constraint}. By $v=F^{-1}Z$,
$z=F^{-1}(Z_t-F_t v)$ and \eqref{eq:terminalbound},
\[
 \|z\|_{L^2_{t,a}}^2\leq\Lambda^c E(Z),\qquad \left|\int_I\av{((DR)\circ
    X)Z,Z}\dd t\right| \lesssim_m\|R\|_{C_t H^m} E(Z).
\]
Using $A(Z)\geq\Lambda^{-1}E(Z)$ and taking $R$ small enough,
we bound \eqref{eq:coerciveidentity} below by
$(2\Lambda)^{-1}E(Z)\geq\Lambda^{-c}\|z\|_{L^2_{t,a}}^2$.
Also, for each $t$,
\[
 \av{\PP Tz,z}=\|Fz\|_2^2\geq\|F^{-1}\|_\infty^{-2}\|z\|_2^2 \qquad(z\in\PP L^2).
\]
Both operators $\mathcal L$ and $\PP T(t)$ therefore have
polynomially bounded inverses on their respective Hilbert
spaces. Indeed the lower bound makes the range closed,
and the same bound for the adjoint makes it dense.

For $A=\mathcal L$ or $A=\PP T(t)$, by \eqref{eq:trialpaths}
and the bounds after Lemma~\ref{lem:boundary},
$A_h$ is $C^m$ in operator norm with polynomial bounds.
The inverse satisfies
\[
 A_{h+k}^{-1}-A_h^{-1}=-A_{h+k}^{-1}(A_{h+k}-A_h)A_h^{-1},
    \qquad \partial A_h^{-1}=-A_h^{-1}(\partial A_h)A_h^{-1} .
\]
Thus $A_h^{-1}$ has the same bounds through order $m$.
Applying \eqref{eq:translatedbound} on the divergence-free
subspaces yields polynomial bounds for $\mathcal L^{-1}$ on
$L_t^2\PP H^m$ and $(\PP T(t))^{-1}$ on $\PP H^m$, since the
translations act only in space. The latter inverse is also
$C^1$ in time by the same identity.

For general $g$ subtract the constant path $v_f=(\PP T_f)^{-1}g$
in \eqref{eq:linmap}, changing $f$ by
$-\PP\big((\Xi-\Xi_i+J_w)v_f\big)$. This yields
$\|v\|_{C_t H^m}\leq\Lambda^c(\|f\|_{L^2_t H^m}+\|g\|_{H^m})$
by integration of $z$. Finally
\[
 v_t=(\PP T)^{-1}\big(f-\PP([\Xi v]_{-1}^t+J_w v_i)\big)
\]
is continuous in $H^m$ with norm at most
$\Lambda^c(\|f\|_{C_t H^m}+\|g\|_{H^m})$. Restoring the
prescribed components completes the proof.
\end{proof}

\subsection{Solution and estimates of higher derivatives}

\begin{proof}[Proof of Proposition~\ref{prop:correction}]
Let $D_0$ be the inverse in Lemma~\ref{lem:lininv}. Smooth only
the boundary data. For a smooth probability kernel $\varphi$
supported in $B_1$ take
\[
 \mu=(\eta/\Lambda)^{c'},\qquad \varphi_\mu(a)=\mu^{-3}\varphi(a/\mu),\qquad
    G=\Id+\varphi_\mu*(X_f-\Id),\qquad w_*=\varphi_\mu*w .
\]
For $c'\geq5$ we have $\mu<\sigma/8$. By \eqref{eq:trialpaths},
$\|G-X_f\|_{H^m}+\|w_*-w\|_{H^{m+1}}\leq\Lambda^c\mu$.
For $\|Y-\bar Y\|\leq r$ the differential bounds for
\eqref{eq:nonlinearmap} imply
\[
 \|\Id-D_0D_Y\mathcal F(Y)\|\leq\Lambda^c(r+\mu),\qquad
    \|D_0\mathcal F(\bar Y)\|\leq\Lambda^c(\|R\|_{C_t H^m}+\mu).
\]
Choose $r$ to be a sufficiently small inverse power of $\Lambda$,
then $c',\kappa_m$ sufficiently large that the right sides are at most
$1/2$ and $r/4$. The map $Y\mapsto Y-D_0\mathcal F(Y)$
contracts the ball into itself and its fixed point satisfies
\begin{equation}\label{eq:contract}
 \|Y-\bar Y\|\leq\Lambda^c(\|R\|_{C_t H^m}+\mu).
\end{equation}
Since $D_Y\mathcal F_4(\bar Y)[Z,e']=e'$ for the original data,
each step replaces $e$ by the $\mathcal B$ term in
\eqref{eq:nonlinearmap}. Starting from $\bar Y$, we obtain by
\eqref{eq:bog} that $\supp(e,W)\subset\overline B_{\rho+2\sigma/3}$
at every step and in the limit. We can bound the right side of
\eqref{eq:contract} by $\eta$ times any fixed inverse power
of $\Lambda$ needed below. In particular $\|\Phi_i-\Id\|_\infty<\sigma/8$, so
\[
 u_i=W\circ\Phi_i^{-1},\qquad \supp u_i\subset\Phi_i(\overline B_{\rho+2\sigma/3})
    \subset\overline B_{\rho+\sigma}.
\]

Let $\mathcal F_z$ denote the map with $G-\Id,w_*,\chi,\psi$
translated by $z$. By \eqref{eq:bog}, the translated solution is
\begin{equation}\label{eq:equivariance}
 Y_z=(\tau_z\Phi-z,\tau_z e).
\end{equation}
For $|z|<\sigma/8-\mu$ the translated $w_*$ and $e$ stay in
$\overline B_{\rho+\sigma/8}$ and $B_6$, respectively. For $z$
near zero $Y_z$ stays in the ball by continuity. At every
fixed order the translated data and operators have polynomial
bounds in $\Lambda/\eta$. Indeed
\[
 \|\partial_z^k\tau_z(G-\Id)\|_{H^m} +\|\partial_z^k\tau_z
    w_*\|_{H^{m+1}} \lesssim_{k,m}\Lambda^c\mu^{-k}.
\]
For $L,L^*$ the bounds after Lemma~\ref{lem:boundary} cost
$C_{k,m}\sigma^{-m-k}$ on $H^m$. Thus all mixed derivatives
of $\mathcal F_z$ at fixed orders satisfy polynomial bounds.

The contraction estimate implies
$\|(D_Y\mathcal F(Y))^{-1}\|\leq2\|D_0\|$. By the implicit
function theorem $Y_z-\bar Y$ is smooth in $z$ near zero.
For $j\geq1$ differentiating $\mathcal F_z(Y_z)=0$ at zero
leaves $D_Y\mathcal F(Y)$ on the derivative of order $j$.
All remaining derivatives of $Y_z$ have lower orders.
Induction and \eqref{eq:equivariance} in distributions yield
\[
 \|D_a^j(\Phi-\Id)\|_{\mathcal H}\leq\|\partial_z^j(Y_z-\bar Y)|_{z=0}\|
    \leq(\Lambda/\eta)^{c_{j,m}} .
\]
Order zero follows from \eqref{eq:trialpaths} and \eqref{eq:contract}.

Apply these bounds and \eqref{eq:pullback} to
\[
 u=\Phi_t\circ\Phi^{-1},\qquad \widetilde X(t,0)-\Id=(\Phi(t)-\Phi_f)\circ\Phi_f^{-1}.
\]
Thus $u\in C_t H^j$ for every $j$, and the projected Euler
equation yields smoothness in time. Increasing $c_{j,m}$, we
obtain
\[
 \|\widetilde X(\cdot,0)-\Id\|_{C^1_t H^j}\leq(\Lambda/\eta)^{c_{j,m}}.
\]
The exponents use only $j,m$ and the fixed smoothing choice,
independently of any further increase in $\kappa_m$. Take
\[
 C_j^0\geq\max\big(\{1\}\cup\{c_{j,m}:6\leq m<j\}\big),\qquad
    \kappa_m\geq\max\big(\{4\}\cup\{c_{j,m}:0\leq j\leq m\}\big).
\]
Choose $C_j^0$ also as large as required in Lemma~\ref{lem:first}.
Then $c_{j,m}\leq C_j^0\kappa_m$ for every pair $j,m$, yielding
\eqref{eq:size} with a single sequence of exponents throughout
the iteration.

For the low-order comparisons we need bounds independent of
$\eta^{-1}$. By \eqref{eq:trialpaths} and \eqref{eq:contract},
$D_a\Phi-\Id$ is polynomially bounded in $C_t H^{m-1}$. Thus
$\adj D_a\Phi$ acts by multiplication on $H^q$ for
$0\leq q\leq m-1$. In the product rule place derivatives of
the cofactor through order $m-3$ in $L^\infty$ and for higher
orders place the other factor there. Induction from the $L^2$
isometry using \eqref{eq:pullback} yields
\[
 \|b\circ\Phi^{-1}\|_{H^m}\leq\Lambda^c\|b\|_{H^m}.
\]
At each time,
\[
 \begin{aligned}
  f\circ\Phi-f\circ X &=\int_0^1 (Df)\big(X+\theta(\Phi-X)\big)(\Phi-X)\dd\theta,\\
  \|f\circ\Phi-f\circ X\|_{H^m} &\leq\Lambda^c\|\partial_x^{\leq m}Df\|_\infty\|\Phi-X\|_{H^m}.
 \end{aligned}
\]
Indeed, at most one displacement factor has order greater than
$m-2$. Take this factor in $L^2$ if present, and otherwise take
the factor from $\Phi-X$ in $L^2$. By the bounds preceding
\eqref{eq:trialpaths}, the indicated norm of $Df$ is polynomial for $f=U(t)$ and
$f=X(t)\circ X(s)^{-1}$. Apply the two estimates to
\[
 \begin{aligned}
  (u-U)\circ\Phi&=\Phi_t-X_t-(U\circ\Phi-U\circ X),\\
  (\widetilde X(t,s)-f)\circ\Phi(s) &=\Phi(t)-X(t)-\big(f\circ\Phi(s)-f\circ
    X(s)\big),
 \end{aligned}
\]
where $f=X(t)\circ X(s)^{-1}$ in the second line. Both differences
in current coordinates are bounded in $H^m$ by
$\Lambda^c\|\Phi-X\|_{\mathcal H}$. Projecting the difference
of the momentum equations, we obtain
\[
 \nabla(p-\pi)=-\QQ\big((D(u-U))u+(DU)(u-U)+R\big).
\]
By \eqref{eq:product} in $H^{m-1}$ the sum of the three errors is at most
$\Lambda^c(\|\Phi-X\|_{\mathcal H}+\|R\|_{C_t H^m})\leq\eta$
by \eqref{eq:contract} and the choices of $c',\kappa_m$.
\end{proof}

\subsection{The linearized Euler equation}
To correct the mean of the second oscillation we need the
linear equation on the trial flow of the first. Its momentum
error need only have small first spatial derivatives for this
inverse.

\begin{corollary}\label{cor:mean}
Assume \eqref{eq:trialnorm}, $\supp w\subset\overline B_\rho$ and
the action bound of Proposition~\ref{prop:correction}. Suppose
$\|DR\|_\infty\leq(2\Lambda)^{-1}$ and $U,g\in C^\infty(I;H^\infty)$.
There is a smooth solution $(V,P)$ of
\begin{equation}\label{eq:lineareuler}
 \partial_t V+(U\cdot\nabla)V+(V\cdot\nabla)U+\nabla P=g, \qquad\diver V=0 ,
\end{equation}
linear in $g$, with $P(t,0)=0$ and
\[
 \supp V_i\subset\overline B_{\rho+\sigma},\qquad \|V\|_{C_t H^m}+\|\nabla P\|_{C_t H^{m-1}}
    \leq\Lambda^{\kappa_m}\|g\|_{C_t H^m}.
\]
The solution depends continuously on smooth data with common
bounds.
\end{corollary}

\begin{proof}
As in Lemma~\ref{lem:lininv} let $v(t)=-\int_t^0 z(s)\dd s$
with $\diver_a z=0$. Solve
\[
 \mathcal L_0 z:=\PP\left(Tz+\int_{-1}^t\Xi z\dd s+J_w v_i\right)
    =\int_{-1}^t\PP\big(F^\top(g\circ X)\big)\dd s .
\]
The only change from $\mathcal L$ is the replacement of
$[\Xi v]_{-1}^t$ by $\int_{-1}^t\Xi z\dd s$. Since $v_f=0$,
integration by parts yields
\[
 \int_I\av{(\mathcal L-\mathcal L_0)z,z}\dd t =\int_I\Big\langle\int_{-1}^t\dot\Xi
    v\dd s,v_t\Big\rangle\dd t =-\int_I\av{\dot\Xi v,v}\dd t=0
\]
by skew symmetry. Thus \eqref{eq:coerciveidentity} bounds both
forms below by $(2\Lambda)^{-1}E(Fv)$. The same inversion and
translation argument applies to $\mathcal L_0$ using only
$T,\Xi,J_w$.
Initially $z\in L^2_t H^m$, so the equation for $\PP Tz$
has a continuous right side. Applying $(\PP T)^{-1}$ yields
$z\in C_t H^m$ and then, by differentiation,
\[
 \|z\|_{C^1_t H^m}\leq\Lambda^c\|g\|_{C_t H^m}.
\]

Define $V\circ X=Fz$, so $(\diver V)\circ X=\diver_a z=0$.
Since $T_t+\Xi=2F^\top F_t$ and $F_t=((DU)\circ X)F$,
\[
 \begin{aligned}
  \partial_t\left(Tz+\int_{-1}^t\Xi z\dd s\right) &=F^\top(Fz_t+2F_tz)\\
  &=F^\top\big((\partial_t V+(DV)U+(DU)V)\circ X\big).
 \end{aligned}
\]
Testing the differentiated equation against $F^{-1}(b\circ X)$
for $\diver b=0$ yields \eqref{eq:lineareuler} with
$\nabla P=\QQ(g-(DV)U-(DU)V)$. At $t=-1$ the integral
equation yields $V_i=z_i=-J_w v_i$, so \eqref{eq:initialop}
ensures the support bound. Composition with $X^{-1}$ and
the pressure formula yield the estimates, increasing
$\kappa_m$ if needed.

The same lower bound suffices at every order.
Uniqueness for $\mathcal L_0$ makes the solution independent
of the order of estimation. The translation argument at higher
orders and the two projections in \eqref{eq:lineareuler} for
time derivatives cost only polynomial factors in finitely many
norms of the data. The inverse difference identity in
Lemma~\ref{lem:lininv} yields continuity at each order.
\end{proof}

The change of units \eqref{eq:units} costs only powers of $K$
by \eqref{eq:window}.

\section{A hydrostatic flow with large velocity}\label{sec:hydro}

In the units $r_h,r_h/\alpha,\alpha$ of Table~\ref{tab:lengths}
we seek a flow whose speed increases from order one to order $N$.
Here $t\leq0$ and $x\in\T=\R/(2\pi\mathbb Z)$ is a single
horizontal coordinate.

\subsection{The velocity distribution}
In coordinates moving with a thin layer, its horizontal velocity
$v$ and relative thickness $h$ satisfy
\begin{equation}\label{eq:hydro}
 \partial_t v+v\partial_x v=-\partial_x p,\qquad \partial_t h+\partial_x(hv)=0 .
\end{equation}
Through Section~\ref{sec:localization}, $h$ denotes thickness.
We return to $h=1/k$ in the construction of the oscillations.

All layers feel the same force $-p_x$. Let $\nu_{t,x}$ denote
the distribution of their thickness in velocity. Multiplying
the continuity equation by $F(v)$ and using the momentum equation,
we obtain, after summing over the layers,
\[
 \partial_t\int F(v)\dd\nu_{t,x}+\partial_x\int vF(v)\dd\nu_{t,x}
    =-p_x\int F'(v)\dd\nu_{t,x}.
\]
This is the kinetic incompressible Euler equation tested against
a smooth function of velocity, cf.\ \cite[Section 1.2]{HN}.
We require unit thickness and zero flux. Taking $F(v)=v$ then
determines the pressure up to a function of time,
\[
 \int\dd\nu_{t,x}=1,\qquad \int v\dd\nu_{t,x}=0,\qquad p=-\int v^2\dd\nu_{t,x}.
\]

For the smoothing in Section~\ref{sec:layers} we supplement the two
layers of Section~\ref{sub:ideas} with a constant density
$\eta=\eta_*/N$ between their velocities, where $\eta_*>0$ is small.
The field $(v,-p_x)$ in $(x,v)$ is divergence-free, so this
density is preserved between endpoints moving according to
\eqref{eq:hydro}. Write $w$ for the half-width,
$-A$ for the midpoint and $z=A/w$. The endpoint masses solve
$h_-+h_+=1-2\eta w$ and $h_+-h_-=z$. Thus
\begin{equation}\label{eq:endpoints}
 \begin{aligned}
  &v_\pm=-A\pm w,\qquad h_\pm=\frac{1\pm z}{2}-\eta w ,\\
  &\nu_{t,x}=h_-\delta_{v_-}+h_+\delta_{v_+} +\eta\mathbf{1}_{(v_-,v_+)}\dd v .
 \end{aligned}
\end{equation}
Taking the second moment about the midpoint, we obtain
\[
 A^2-p=\int(v+A)^2\dd\nu_{t,x} =w^2(1-2\eta w)+\tfrac23\eta w^3 .
\]
Hence the pressure is
\begin{equation}\label{eq:hydrop}
 p=A^2-w^2+\tfrac43\eta w^3 .
\end{equation}
Since
\[
 \partial_t v_\pm+v_\pm\partial_x v_\pm+p_x =-A_t+3AA_x-w(1-4\eta
    w)w_x\pm\big(w_t-(Aw)_x\big),
\]
the two momentum equations are equivalent to
\begin{equation}\label{eq:hydrosystem}
 w_t=(Aw)_x,\qquad A_t=3A A_x-w(1-4\eta w)w_x .
\end{equation}
Write $B=1-z^2-4\eta w$. The continuity equations follow as well,
since \eqref{eq:hydrosystem} implies
\[
 z_t=2A z_x-Bw_x,\qquad 2\big(\partial_t h_\pm+\partial_x(h_\pm v_\pm)\big)
    =\pm\big(z_t-2A z_x+Bw_x\big)=0 .
\]

\begin{proposition}\label{prop:pulse}
For $\eta_*>0$ sufficiently small and $N$ sufficiently large there
is a smooth periodic solution of \eqref{eq:hydrosystem} on
$(-\infty,0]\times\T$ with $(w,A)(0,0)=(N,0)$ and the following
properties.
\begin{enumerate}
\item $\tfrac12<w<2N$, $|z|<1/\sqrt5$ and $B\geq\tfrac12$.
\item For all integers $j\geq0$ and an absolute exponent $c$,
\begin{equation}\label{eq:pulsebounds}
 \left|\partial_{t,x}^{\leq j}(w-1,A)\right| \lesssim_j N^{c(j+1)}\ee^{t/2},\qquad
    |w_x|+|A_x|\lesssim (N^{-5}+|t|)^{-1}.
\end{equation}
For $t\leq-C_0$ with $C_0$ an absolute constant, the first
estimate holds without the power of $N$.
\end{enumerate}
\end{proposition}

In particular $4h_\pm=(1\pm z)^2+B\geq1/2$ and $v_\pm(0,0)=\pm N$.
Taking $F(v)=v^2$ in the moment equation, we find
\[
 \partial_t\int v^2\dd\nu_{t,x}+\partial_x\int v^3\dd\nu_{t,x}
    =-2p_x\int v\dd\nu_{t,x}=0 .
\]
Averaging this equation and $w_t=(Aw)_x$ over $\T$ and passing
to the limit as $t\to-\infty$ yields
\[
 \frac1{2\pi}\int_\T w^2(1-z^2-\tfrac43\eta w)\dd x=1-\tfrac43\eta,
    \qquad \frac1{2\pi}\int_\T w\dd x=1 .
\]
Thus $|\{x:w(t,x)\geq N/2\}|\lesssim N^{-2}$. The construction
below improves this to $O(N^{-4})$, with a matching lower bound
at $t=0$. In Section~\ref{sec:layers} we use the freedom in
the construction to ensure that each layer varies in thickness
along its particles.

\subsection{Time as a function of the velocities}
In the variables $s=\log w$ and $z=A/w$, \eqref{eq:hydrosystem}
takes the form
\[
\partial_t\begin{pmatrix}s\\z\end{pmatrix}
=\begin{pmatrix}2A&w\\-wB&2A\end{pmatrix}
\partial_x\begin{pmatrix}s\\z\end{pmatrix}.
\]
The eigenvalues $2A\pm\ii w\sqrt B$ are nonreal. We use the
hodograph transformation to reduce this elliptic system to a
linear equation. Writing time $T$ and position $x$ as functions
of $(s,z)$ and inverting the derivative matrix, we obtain
\begin{equation}\label{eq:hodograph}
 x_s=w(-2zT_s-BT_z),\qquad x_z=w(T_s-2zT_z) .
\end{equation}
The compatibility condition and the Jacobian are
\begin{equation}\label{eq:inversepde}
 \begin{aligned}
  w^{-1}(\partial_s x_z-\partial_z x_s) &=L_\eta T:=T_{ss}+3T_s+BT_{zz}-4zT_z,\\
  \mathcal J:=x_z T_s-x_s T_z&=w(T_s^2+BT_z^2).
 \end{aligned}
\end{equation}
Thus $L_\eta T=0$ makes $\dd x$ closed, and $\nabla T\ne0$
ensures local invertibility. The inverse derivatives are
\begin{equation}\label{eq:inverseoperators}
 \partial_x=\mathcal J^{-1}(T_s\partial_z-T_z\partial_s),\qquad
    \partial_t=\mathcal J^{-1}(x_z\partial_s-x_s\partial_z).
\end{equation}
The incoming state $(w,A)=(1,0)$ corresponds to $(s,z)=(0,0)$.
We seek a logarithmic pole there, with closed time levels reaching
$w=N$ before any critical point. The coefficient of the logarithm
will fix the period in $x$.

\subsection{A domain for the inverse equation}
For $\eta=0$ the solution of Duchon and Robert \cite{DR},
as described in \cite[Section 5 of the preprint]{BrGeo}, has
\[
 v_\pm=\tfrac13 t^{-1/3}(\xi\pm1),\qquad h_\pm=\tfrac12(1\mp\xi),
    \qquad \xi=xt^{-2/3},\quad t>0,\quad |\xi|<1 .
\]
Here $z=-\xi$, $w=t^{-1/3}/3$ and \eqref{eq:hodograph} holds with
\[
 T=\frac1{27w^3},\qquad x=-\frac{z}{9w^2}.
\]
Each level reaches $z=\pm1$, where a layer disappears. To keep
both thicknesses positive, we use a different solution of the
inverse equation to prescribe the boundary. Indeed
\[
 L_\eta\big(w^{-5}(1-5z^2)\big)=40\eta w^{-4},\qquad L_\eta(w^{-4})=4w^{-4}.
\]
Thus
\begin{equation}\label{eq:mode}
 \Psi=w^{-5}(1-5z^2-10\eta w)-(2N)^{-5},\qquad L_\eta\Psi=0 .
\end{equation}
We close the region $\Psi>0$ on the left by taking
\[
 \Omega_N=\{f>0\},\qquad f=w^5\Psi-\chi(s),\qquad \chi(s)=
 \begin{cases}
  \exp(2+2\log(2)/s)&s<0,\\
  0&s\geq0 .
 \end{cases}
\]
For small $\eta_*$ and large $N$ it contains $(0,0)$ and
$(\log N,0)$. Throughout $\Omega_N$,
\[
 \tfrac12<w<2N,\qquad |z|<1/\sqrt5,\qquad B\geq\tfrac12 .
\]
The domain is convex since $\chi''\geq0$ for $s\geq-\log2$.
The boundary is uniformly smooth, with $|\nabla f|\sim1$.
On bounded $s$ it converges smoothly to $5z^2+\chi(s)=1$,
where $\chi'(-\log2)\ne0$ at the left endpoint. For $s\geq0$
on the boundary,
\[
 -\nabla f=\big(10\eta w+5(w/(2N))^5,10z\big),\qquad 5z^2+10\eta w+(w/(2N))^5=1 .
\]

\begin{lemma}\label{lem:greentime}
There is a solution $T=T_\eta$ of $L_\eta T=0$ on
$\Omega_N\setminus\{(0,0)\}$ with $T=0$ on $\partial\Omega_N$.
For $\kappa=\sqrt{1-4\eta}$ and $r=|(s,z/\kappa)|$,
\begin{equation}\label{eq:logend}
 T=\kappa^{-1}\log r+c_\eta+O(r^{3/4}) \quad\text{near the pole},\qquad
    |c_\eta|\lesssim1 ,
\end{equation}
with a loss of one inverse radius per derivative of the error.
Outside any fixed small disk about the pole,
\begin{equation}\label{eq:greenbounds}
 -T\sim w^{-5}f,\qquad |\partial_{s,z}^{\leq j}T|\lesssim_j w^{-5},\qquad
    |\nabla T|\gtrsim w^{-5}\qquad(j\geq0).
\end{equation}
\end{lemma}

\begin{proof}
\emph{The pole.}
Use polar coordinates $(r,\theta)$ in $(s,z/\kappa)$, where the
principal part at zero is the flat Laplacian $\Delta$.
For a fixed radial cutoff $\psi$ supported in a small disk
and equal to one near zero, take
\[
 \ell=\frac{\psi}{\kappa}\left(\log r+\sum_{j=1}^2 r^j A_j(\theta,\log r)\right).
\]
The $A_j$ are finite cosine sums with polynomial coefficients in
$\log r$. Off the pole $L_\eta\log r$ starts at order $r^{-1}$.
For $j=1,2$ cancel the terms of order $r^{j-2}$ successively using
\[
 \Delta\big(r^j a(\log r)\cos n\theta\big) =r^{j-2}\cos n\theta\,\big((j+r\partial_r)^2-n^2\big)a(\log r).
\]
Indeed $L_\eta-\Delta$ contributes only higher powers, and
Taylor expansion of its coefficients yields finite cosine
sums at each order by evenness in $z$. On polynomials in
$\log r$, $r\partial_r$ is differentiation in $\log r$.
Hence the operator on the right is triangular with nonzero
diagonal if $n\ne j$. For $n=j$ it is still onto since it
factors as $r\partial_r(2j+r\partial_r)$. Take zero integration
constants. All coefficients are uniformly bounded.

Thus $L_\eta\ell=O(r(1+|\log r|)^2)$ near zero with all rescaled
derivatives. Its ordinary values off the pole extend by zero
in $C^{0,1/2}$. Solve $L_\eta u=-L_\eta\ell$ with this extended
source and zero boundary data \cite[Theorem 6.14]{GT}.
Since $L_\eta(w^{-1})=-2w^{-1}$ and the
source has fixed compact support, $|u|\lesssim w^{-1}$ by comparison.
Interior estimates bound $\nabla u$ uniformly near zero. Thus
$T=\ell+u$ satisfies \eqref{eq:logend} with $c_\eta=u(0,0)$,
including the derivative bounds by Schauder estimates on rescaled
annuli \cite[Chapter 6]{GT}. Uniqueness for $u$ yields evenness in $z$.

\emph{Comparison.}
By \eqref{eq:mode},
\[
 L_\eta(w^{-5}f)=-w^{-5}(\chi''-7\chi'+10\chi)\leq0 .
\]
For the reverse comparison, concavity of $f(s,0)$ in $s$
and $B\geq1/2$ imply
\[
 -s f_s-Bz f_z\geq f(0,0)-f(s,0)+10Bz^2\geq f(0,0)-f(s,z).
\]
For $E=\exp(-k(s^2+z^2))$ outside the fixed disk,
\[
 \frac{L_\eta E}{kE}=4k(s^2+Bz^2)-2(1+B)-6s+8z^2\geq4
\]
when $k$ is sufficiently large. Thus
\[
 \frac{L_\eta(Ef)}{E}=L_\eta f-4k(s f_s+Bz f_z)+f\,\frac{L_\eta E}{E}
    \geq-C+4k f(0,0)\geq1.
\]
The term $L_\eta(w^{-5}f)$ vanishes for $s\geq0$ and is bounded
for $s<0$, where $E\gtrsim_k1$. Thus outside the disk
\[
 L_\eta\big((w^{-5}+C_k E)f\big)\geq0
\]
for large $C_k$. Both comparison functions vanish on
$\partial\Omega_N$, and $-T\sim1$ on the fixed small circle
by \eqref{eq:logend}. Hence $-T\sim w^{-5}f$ by the maximum
principle. Local interior and boundary estimates on disks of
fixed radius yield the derivative upper bounds.

\emph{The gradient.}
The comparison on the boundary implies
$\partial_\nu T\sim w^{-5}$ for the outward unit normal
$\nu=-\nabla f/|\nabla f|$. In the upper half of the domain,
\[
 (L_\eta-2z\partial_z-4)T_z=(L_\eta-2z\partial_z-4)(zw^{-5})=0.
\]
There $T_z\gtrsim zw^{-5}$ on the outer boundary since
$\nu_z=10z/|\nabla f|$. Near the pole,
\[
 T_z=\frac{z}{\kappa^3r^2}+O(z r^{-5/4}).
\]
For $z<r/2$ use evenness and the second derivative
estimate in \eqref{eq:logend}, and otherwise the first derivative
estimate. Since $T_z=0$ on the regular axis, comparison yields
$T_z\gtrsim zw^{-5}$ for all $z>0$. Thus on the regular axis,
\[
 T_{zz}\gtrsim w^{-5},\qquad -(w^3T_s)_s=w^3 B T_{zz}\gtrsim w^{-2}.
\]
At both ends $\operatorname{sgn}(s)T_s\gtrsim w^{-5}$ by the
normal derivative bound. Integrating from the respective ends
toward the pole, using $(w^{-2})_s=-2w^{-2}$, yields the same
bound along the axis. Outside the disk it persists for small
$|z|$ by the second derivative bound off a disk of half the
radius. Elsewhere use $|T_z|\gtrsim |z|w^{-5}$.
\end{proof}

Figure~\ref{fig:pulse} illustrates the levels and the corresponding
half-widths when all the mass lies at the endpoints.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,line cap=round,line join=round,
  first/.style={black!50,line width=.63pt},
  second/.style={blue!38!black,line width=.68pt},
  third/.style={teal!80!black,line width=.72pt},
  fourth/.style={red!65!black,line width=.76pt},
  axis/.style={->,black!70,thin}]
\begin{scope}[x=3.5cm,y=4.8cm]
 \draw[axis] (-.81,0) -- (1.22,0) node[right] {$s$};
 \draw[axis] (0,-0.49) -- (0,.51) node[above] {$z$};
 \draw[black!50,thin] (.75,-.012) -- (.75,.012) node[below=3pt] {$0.75$};
 \foreach \sign in {-1,1}{
  \begin{scope}[yscale=\sign]
   \draw[black!55,densely dashed,thin] (.43,.44721) -- (1.15,.44721);
   \draw[first] (0.0965,0)
     .. controls (0.0965,0.033) and (0.0822,0.0658) .. (0.0576,0.0889)
     .. controls (0.0331,0.112) and (-0.0015,0.1251) .. (-0.0362,0.1249)
     .. controls (-0.0709,0.1247) and (-0.1055,0.1111) .. (-0.13,0.088)
     .. controls (-0.1546,0.0649) and (-0.1689,0.0326) .. (-0.1689,0);
   \draw[second] (0.2456,0)
     .. controls (0.2456,0.084) and (0.2087,0.1664) .. (0.1454,0.22)
     .. controls (0.0821,0.2737) and (-0.0069,0.2991) .. (-0.0965,0.2972)
     .. controls (-0.186,0.2952) and (-0.275,0.2645) .. (-0.3384,0.2094)
     .. controls (-0.4017,0.1542) and (-0.4385,0.077) .. (-0.4385,0);
   \draw[third] (0.4977,0)
     .. controls (0.4977,0.066) and (0.4832,0.1317) .. (0.4551,0.1873)
     .. controls (0.4271,0.243) and (0.3856,0.2883) .. (0.3337,0.3213)
     .. controls (0.2301,0.3872) and (0.0844,0.4058) .. (-0.0622,0.4084)
     .. controls (-0.1355,0.4097) and (-0.2088,0.4074) .. (-0.2765,0.3898)
     .. controls (-0.3442,0.3721) and (-0.4063,0.339) .. (-0.4581,0.2977)
     .. controls (-0.5618,0.2152) and (-0.6221,0.106) .. (-0.6221,0);
   \draw[fourth] (1.0944,0)
     .. controls (1.0944,0.0873) and (1.0711,0.1735) .. (1.0265,0.2398)
     .. controls (0.9818,0.306) and (0.9157,0.3524) .. (0.8331,0.3816)
     .. controls (0.7506,0.4109) and (0.6516,0.4244) .. (0.5437,0.4323)
     .. controls (0.4359,0.4402) and (0.3192,0.4425) .. (0.2024,0.4439)
     .. controls (0.0857,0.4453) and (-0.0311,0.446) .. (-0.1389,0.4452)
     .. controls (-0.1929,0.4448) and (-0.2446,0.442) .. (-0.2931,0.43)
     .. controls (-0.3417,0.4181) and (-0.387,0.3982) .. (-0.4283,0.374)
     .. controls (-0.5109,0.3257) and (-0.577,0.2621) .. (-0.6216,0.1977)
     .. controls (-0.6663,0.1332) and (-0.6895,0.0665) .. (-0.6895,0);
  \end{scope}
 }
 \fill (0,0) circle (1.15pt);
 \node[above left=0pt] at (1.15,.44721) {$1/\sqrt5$};
\end{scope}
\begin{scope}[shift={(8.9cm,-3.79cm)},x=3cm,y=1.9cm]
 \draw[axis] (-1.05,.78) -- (1.12,.78) node[right] {$x$};
 \draw[axis] (-1,.73) -- (-1,3.18) node[above] {$w$};
 \foreach \x in {-1,0,1}
   \draw[thin] (\x,.8) -- (\x,.76) node[below] {$\x$};
 \foreach \y in {1,1.5,2,2.5,3}
   \draw[thin] (-.985,\y) -- (-1.015,\y) node[left] {$\y$};
 \draw[black!40,densely dotted] (-1,1) -- (1,1);
 \foreach \sign in {-1,1}{
  \begin{scope}[xscale=\sign]
   \draw[first] (0,1.1013)
     .. controls (0.0499,1.1013) and (0.0951,1.1014) .. (0.2125,1.0999)
     .. controls (0.2713,1.0991) and (0.3486,1.0979) .. (0.4683,1.0943)
     .. controls (0.588,1.0908) and (0.7488,1.0855) .. (1,1.0693);
   \draw[second] (0,1.2783)
     .. controls (0.0499,1.2783) and (0.0951,1.2789) .. (0.2125,1.273)
     .. controls (0.2713,1.2701) and (0.3486,1.2657) .. (0.4683,1.2525)
     .. controls (0.588,1.2394) and (0.7488,1.2183) .. (1,1.1633);
   \draw[third] (0,1.645)
     .. controls (0.025,1.645) and (0.0498,1.6435) .. (0.0821,1.6382)
     .. controls (0.1144,1.6328) and (0.1538,1.6244) .. (0.2125,1.5996)
     .. controls (0.2713,1.5747) and (0.3486,1.5291) .. (0.4683,1.4453)
     .. controls (0.588,1.3614) and (0.7488,1.2504) .. (1,1.1459);
   \draw[fourth] (0,2.9873)
     .. controls (0.0062,2.9873) and (0.0125,2.9628) .. (0.0188,2.9134)
     .. controls (0.0252,2.864) and (0.0316,2.7878) .. (0.0383,2.7013)
     .. controls (0.045,2.6147) and (0.0519,2.5217) .. (0.0592,2.44)
     .. controls (0.0664,2.3582) and (0.074,2.2862) .. (0.0821,2.2229)
     .. controls (0.1144,1.9695) and (0.1538,1.829) .. (0.2125,1.7012)
     .. controls (0.2713,1.5733) and (0.3486,1.4695) .. (0.4683,1.3725)
     .. controls (0.588,1.2755) and (0.7488,1.1874) .. (1,1.0949);
  \end{scope}
 }
\end{scope}
\end{tikzpicture}
\caption{Levels of the inverse time $T$ (left) and the corresponding
half-widths $w$ (right), computed numerically at $\eta=0$, $N=8$.
The dashed lines mark $z=\pm1/\sqrt5$. From the innermost level
to the outermost, $T=-1.5,-0.6,-0.16,-0.008$. We take $x=0$ at
the rightmost point of each level.}
\label{fig:pulse}
\end{figure}

\subsection{Inversion and periodicity}

\begin{proof}[Proof of Proposition~\ref{prop:pulse}]
Let $T_f=T_\eta(\log N,0)$. By Lemma~\ref{lem:greentime},
\[
 -T_f\sim N^{-5},\qquad T_\eta>T_f\quad\text{on }\partial\Omega_N .
\]
The gradient never vanishes. Near the pole,
$\partial_r T_\eta\sim r^{-1}$
by \eqref{eq:logend}. Thus every level of value at most $T_f$
is a single smooth circle.
Indeed this holds for sufficiently negative levels, and the field
$\nabla T_\eta/|\nabla T_\eta|^2$ carries any such level to any
other up to $T_f$ in a compact region off the pole.

The differential $\dd x$ in \eqref{eq:hodograph} is closed. In
$s=r\cos\theta$, $z=\kappa r\sin\theta$,
the logarithmic term of \eqref{eq:logend} contributes
$(s\dd z-z\dd s)/(\kappa r^2)=\dd\theta$ to leading
order. Thus
\[
 \dd x=(1+O(r^{3/4}))\dd\theta +O(r^{3/4})\dd\log r
\]
with all fixed derivatives in $\theta,\log r$.
For every positively oriented level,
\[
 \oint\dd x=\lim_{\eps\downarrow0}\oint_{r=\eps}\dd x=2\pi,
    \qquad \dd x\big(-(T_\eta)_z,(T_\eta)_s\big)=\mathcal J>0 .
\]
Consequently $x$ maps each level diffeomorphically onto $\T$.
Choose $x=0$ at $(\log N,0)$ and $t=T_\eta-T_f$. Inversion by
\eqref{eq:inverseoperators} yields a periodic solution of
\eqref{eq:hydrosystem} with $(w,A)(0,0)=(N,0)$.

Outside the pole disk, $\mathcal J\sim w^{-9}$. The coefficients
of $\partial_t,\partial_x$ in \eqref{eq:inverseoperators} are
$O(w^5),O(w^4)$, respectively, with all fixed $s,z$ derivatives.
Inside the disk they are $O(r)$ on rescaled annuli,
and $r\sim\ee^{\kappa t}$. Iteration yields
\[
 |\partial_t^a\partial_x^b(w-1,A)|\lesssim_{a,b}
 \begin{cases}
  w^{1+5a+4b} &\text{outside the disk},\\
  \ee^{\kappa t} &\text{inside the disk}.
 \end{cases}
\]
Outside, $N^{-5}+|t|\lesssim w^{-5}$, so all $t\leq-C_0$ lie in
the disk for $C_0$ sufficiently large. Since $\kappa>1/2$ and
$w<2N$, these estimates imply \eqref{eq:pulsebounds}.
\end{proof}

We record the size of the region of large velocity. On $w\geq N/2$,
\[
 |t|\lesssim N^{-5},\qquad |w_t|\lesssim N^6,\qquad |w_x|\lesssim N^5 .
\]
Integrating from $(0,0)$ up to the first exit along a line segment
yields $|w-N|\lesssim N^6|t|+N^5|x|$. In particular
\[
 [-cN^{-5},0]\times[-cN^{-4},cN^{-4}]\subset\{w\geq N/2\}
\]
for small absolute $c>0$.

For the upper bound consider $\Omega_N\cap\{w\geq N/2\}$,
of bounded diameter in $(s,z)$. By \eqref{eq:greenbounds},
\[
 N^5|\nabla T_\eta|\gtrsim1,\qquad N^5|\nabla^2 T_\eta|\lesssim1 .
\]
Cover this region by a fixed number of small disks. In each
disk one component of $N^5\nabla T_\eta$ stays bounded away
from zero. By convexity each level there is a graph of bounded
slope, hence of bounded length. By \eqref{eq:hodograph},
\[
 |\nabla x|\lesssim N^{-4},\qquad |\{x:w(t,x)\geq N/2\}|\lesssim N^{-4}.
\]

\section{Smooth layers}\label{sec:layers}

We label each layer by its incoming velocity. A change in the
distribution of these labels produces a smooth periodic velocity
profile while preserving total thickness, flux and pressure gradient.

\subsection{The incoming velocity as a label}
Write $s$ for the incoming velocity. As $t\to-\infty$,
$(w,A)\to(1,0)$ and the measure \eqref{eq:endpoints} tends to
\begin{equation}\label{eq:incomingmeasure}
 \mu_0=b_0(\delta_{-1}+\delta_1)+\eta\dd s \quad\text{on }[-1,1],\qquad
    b_0=\tfrac12-\eta .
\end{equation}
We recover the current velocity $u(t,x,s)$ from a quantity
conserved along particles. For real $v\ne v_\pm$ the principal
value of the Cauchy transform $\int(v-y)^{-1}\dd\nu_{t,x}(y)$ is
\[
 G(t,x,v)=\sum_\pm\frac{h_\pm}{v-v_\pm}+\eta\log\left|\frac{v-v_-}{v-v_+}\right|.
\]
With $\mathcal D=\partial_t+v\partial_x-p_x\partial_v$,
\eqref{eq:hydro} implies
\[
 \mathcal D(v-v_\pm)=-(v-v_\pm)\partial_x v_\pm,\qquad
    \mathcal D\left(\frac{h_\pm}{v-v_\pm}\right)=\partial_x h_\pm .
\]
The logarithm contributes $\eta\partial_x(v_+-v_-)$, so
\[
 \mathcal D G=\partial_x\big(h_++h_-+\eta(v_+-v_-)\big)=0 .
\]
Recalling $z=A/w$ and $B=1-z^2-4\eta w\geq1/2$ from
Proposition~\ref{prop:pulse}, we find
\begin{equation}\label{eq:Gv}
 G_v=-\frac{(v+2A)^2+w^2B}{((v+A)^2-w^2)^2}<0 .
\end{equation}
Define $u$ by equating $G$ to its incoming value $G_0$,
\begin{equation}\label{eq:label}
 G(t,x,u)=G_0(s)=\frac{b_0}{s-1}+\frac{b_0}{s+1}+\eta\log\left|\frac{1+s}{1-s}\right|.
\end{equation}
Both functions decrease from $+\infty$ to $-\infty$ between
their poles, and decrease to or from zero on the exterior
intervals. Choose the matching branches, so $u$ maps the three
intervals cut out by $\pm1$ increasingly onto those cut out by
$v_\pm$. In the interior $\eta\dd v=u_s\eta\dd s$, so $u_s$
is the thickness per unit of $\mu_0$.
Write $\bar f=(2\pi)^{-1}\int_\T f\dd x$.

\begin{lemma}\label{lem:raw}
For some fixed $d_0>0$ the function $u$ in \eqref{eq:label}
is smooth on $|s|\leq1+d_0$, with $u(\pm1)=v_\pm$.
\begin{enumerate}
\item The velocity and thickness satisfy
\begin{equation}\label{eq:raw}
 \begin{aligned}
  &\partial_t u+u\partial_x u=-p_x,\qquad \partial_t u_s+\partial_x(u_s
    u)=0,\qquad b_0 u_s(\pm1)=h_\pm,\\
  &\int u_s(1,u,u^2)\dd\mu_0=(1,0,-p),\qquad \overline{u_s}=1 .
 \end{aligned}
\end{equation}
\item Uniformly for $t\leq0$ and $j\geq0$ we have
\begin{equation}\label{eq:rawbounds}
 \begin{aligned}
  &u_s\sim\left(\frac{w}{1+w|s|}\right)^2,\qquad |\partial_{t,x,s}^{\leq j}(u-s,u_s-1)|\lesssim_j N^{c(j+1)}\ee^{t/2},\\
  &|u_x|\lesssim(N^{-5}+|t|)^{-1},\qquad |u_x|\lesssim\ee^{t/2}\quad(t\leq-C_0).
 \end{aligned}
\end{equation}
The exponent $c$ is independent of $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $y=(u+A)/w$. At fixed $\eta$ differentiate
\eqref{eq:label} in $A,w$. By \eqref{eq:Gv},
\begin{equation}\label{eq:rawderivs}
 u_A=-\frac{2(1-2\eta w+zy)}{(y+z)^2+B},\qquad u_w=\frac{2((1-2\eta
    w)y+z)}{(y+z)^2+B}.
\end{equation}
Since $B\geq1/2$, the right hand sides are smooth functions
of $(A,w,u)$ with derivatives of order $l$ bounded by
$C_l w^{-l}$ for $l\geq0$. Starting with $u=s$ at $(A,w)=(0,1)$,
integrate first in $w$ at $A=0$, then in $A$ at fixed $w$.
The same equations hold for $v_\pm$ in place of $u$, so $u$
extends smoothly through $s=\pm1$ with $u(\pm1)=v_\pm$.
Multiplying \eqref{eq:label} by $u-v_\pm$ and passing to
the limit yields $b_0 u_s(\pm1)=h_\pm$.

On either exterior branch near the pole,
\[
 (|s|-1)^{-1}\lesssim |G_0(s)|=|G(u)|\leq |u-v_\pm|^{-1},
\]
since $\nu_{t,x}$ has mass one. Hence $|y|\leq1+O(d_0)$.
The pole terms dominate the logarithms near the endpoints,
and $G_0(0)=0$ with $G_0'<0$ in the interior. Thus
\[
 1+w|G(u)|\sim |1-y^2|^{-1},\qquad |G_0(s)|\sim\frac{|s|}{|1-s^2|}.
\]
By \eqref{eq:Gv} this yields
\[
 u_s=\frac{G_0'(s)}{G_v(u)} \sim w^2\left(\frac{1-y^2}{1-s^2}\right)^2\sim R^2,\qquad
    R=\frac{w}{1+w|s|}.
\]

For $j\geq2$ differentiate \eqref{eq:rawderivs} in $s$.
In the quotient below the terms linear in $\partial_s^j u$
cancel. Assuming $|\partial_s^i u|\lesssim_i u_s R^{i-1}$
for $1\leq i<j$ we obtain
\[
 \left|\partial_{A,w}\left(\frac{\partial_s^j u}{u_s}\right)\right|
    \lesssim_j\sum_{l=2}^j w^{-l}u_s^{l-1}R^{j-l} \lesssim_j w^{-2}R^j .
\]
The quotient starts at zero. Integrate along the same path,
using $\partial_w R=R^2/w^2$ and $|A|\leq w$.
This bounds the quotient by $C_j R^{j-1}$ since $R\leq w$
and $R\sim1$ for $w\leq1$. For a mixed derivative of order
$j$, differentiate the right side of \eqref{eq:rawderivs}
$j-1$ times. Each factor $\partial^i u$ costs $O_i(R^{i+1})$
but comes with $w^{-1}$, so by induction
\begin{equation}\label{eq:gapbound}
 |\partial_{A,w,s}^j u|\lesssim_j R^{j+1},\qquad j\geq1.
\end{equation}

Applying $\partial_t+u\partial_x$ to \eqref{eq:label} yields
\[
 0=(\mathcal D G)(t,x,u)+G_v(t,x,u)(u_t+uu_x+p_x).
\]
Thus $u_t+uu_x=-p_x$, and differentiation in $s$ yields the
continuity equation. By the endpoint identities and
$\dd v=u_s\dd s$ in the interior,
\[
 \int u_s(1,u,u^2)\dd\mu_0=\int(1,v,v^2)\dd\nu_{t,x}=(1,0,-p)
\]
by \eqref{eq:endpoints} and \eqref{eq:hydrop}. The continuity
equation implies $\partial_t\overline{u_s}=0$, and $u_s\to1$
as $t\to-\infty$. This establishes \eqref{eq:raw}.

Composition in \eqref{eq:gapbound} with \eqref{eq:pulsebounds}
costs at most $N^{c(j+1)}$ through order $j$. Each term with
a time or space derivative contains a differentiated $A$ or
$w$, hence $\ee^{t/2}$. For pure label derivatives use
$u(0,1,s)=s$ in $(A,w,s)$ coordinates and the mean value
theorem near the incoming state. Finally $|u_A|+|u_w|\lesssim1$
in \eqref{eq:rawderivs}, so \eqref{eq:pulsebounds} controls
$u_x=u_A A_x+u_w w_x$ as in \eqref{eq:rawbounds}.
\end{proof}

\subsection{Variation of the layer thickness}
Since $(\partial_t+u\partial_x)\log u_s=-u_x$, the following
estimate prevents a layer from keeping constant thickness for
too long. It will control high frequencies in
Section~\ref{sec:action}.

\begin{lemma}\label{lem:layervariation}
The solution of Proposition~\ref{prop:pulse} can be chosen so
that for an absolute $c>0$,
\begin{equation}\label{eq:layervariation}
 \max_{0\leq j\leq3}|(\partial_t+u\partial_x)^j u_x|
    \geq N^{-c}\ee^{ct},
\end{equation}
for all $t\leq 0$, $x\in \T$, and $|s|\leq1+d_0$.
\end{lemma}

\begin{proof}
In this proof write $\sigma$ for the incoming velocity and use
$s=\log w$ as in \eqref{eq:hodograph}. We vary the inverse time
by solutions of $L_\eta P=0$ polynomial in $z$. We will exclude
simultaneous smallness of four derivatives at every point
$(s,z,\sigma)$.

\emph{Perturbations.}
For $P=\sum_{i=0}^4 c_i(s)z^i$ the equation is
\[
 c_i''+3c_i'-i(i+3)c_i=-(i+2)(i+1)(1-4\eta\ee^s)c_{i+2}, \qquad c_5=c_6=0 .
\]
Let $(c_i(0),c_i'(0))_{i=0}^4$ vary in $[-1,1]^{10}$. On
$-\log2\leq s\leq\log(2N)$ the coefficients are bounded
and the interval has length $O(\log N)$. Hence the evolution
and its inverse have polynomial bounds. Differentiating the
equation yields $|\partial^{\leq j}P|\lesssim_j N^C$ with the
same $C$ at every fixed order. For a sufficiently large fixed $L$
take
\[
 T=T_\eta+N^{-L}P .
\]
On $\Omega_N$ the addition is $O_j(N^{-8})$ through each fixed
order $j$. Near the pole it changes only the constant and remainder
in \eqref{eq:logend}. Outside the disk, $w^{-5}\gtrsim N^{-5}$,
so by \eqref{eq:greenbounds},
\[
 |\partial_{s,z}^{\leq j}T|\lesssim_j w^{-5},\qquad |\nabla T|\gtrsim
    w^{-5},\qquad \inf_{\partial\Omega_N} T-T(\log N,0)\gtrsim N^{-5}.
\]
Thus the inversion and all physical bounds of
Section~\ref{sec:hydro} apply with $t=T-T(\log N,0)$
and $x=0$ at $(\log N,0)$.

\emph{The four conditions.}
Write $V(s,z,\sigma)$ for the raw velocity in the new variables.
The construction in Lemma~\ref{lem:raw} uses only $(A,w,\sigma)$
and applies throughout $\Omega_N$, independently of $T$. By
$|y|\leq1+O(d_0)$ and \eqref{eq:rawderivs},
\[
 -V_z=-w u_A=\frac{2w(1-2\eta w+zy)}{(y+z)^2+B}\gtrsim w , \qquad y=(V+A)/w .
\]
With $\nabla=\nabla_{s,z}$, \eqref{eq:inverseoperators} yields
\[
 \begin{aligned}
  Q&=\mathcal J u_x=a\cdot\nabla T,\qquad a=(V_z,-V_s),\\
  D&=\partial_t+u\partial_x=b\cdot\nabla,\qquad b=\mathcal J^{-1}(x_z-VT_z,-x_s+VT_s),\qquad
    b\cdot\nabla T=1 .
 \end{aligned}
\]
At each fixed point use the ten coordinates
$(\partial_z^i T,\partial_s\partial_z^i T)_{i=0}^4$ in place of
the initial data. This affine change and its inverse have
polynomially bounded linear parts by the evolution bounds and
Taylor expansion in $z$.

For $1\leq k\leq4$ fix all coordinates of order below $k$.
By \eqref{eq:inversepde} the entries of $\nabla^k T$ depend
affinely on the pair $(\partial_z^k T,\partial_s\partial_z^{k-1}T)$.
Indeed we eliminate two $s$ derivatives at a time.
The same affine dependence holds for $D^{k-1}Q$, with variation
\begin{equation}\label{eq:layertop}
 \delta(D^{k-1}Q)=(\delta\nabla^k T)[a,\underbrace{b,\ldots,b}_{k-1}].
\end{equation}
For $k=1$ this follows from the independence of $a$ from $T$.
For $k>1$ all $k-1$ derivatives must fall on $\nabla T$ to
reach order $k$, since $b$ uses only first derivatives of $T$.

For $k\geq2$ the tensor $H=\delta\nabla^k T$ satisfies
$H_{ss\cdots}+B H_{zz\cdots}=0$. Thus for all four orders
the two variations corresponding to the pairs $(1,0)$ and
$(0,\sqrt B)$ are the real and imaginary parts of
\[
 \lambda^{\otimes k},\qquad \lambda(v)=v_2+\ii\sqrt B\,v_1 ,
\]
since $(\ii\sqrt B)^2+B=0$. By \eqref{eq:layertop} the length
of the coefficient vector of the pair is at least
\[
 |\lambda(a)\lambda(b)^{k-1}|\gtrsim |a|\,|b|^{k-1}.
\]

\emph{Uniform choice.}
Off the pole write
\[
 R=N\big(1+|(s,z)|^{-1}\big),\qquad g=\max_{0\leq j\leq3}|D^j Q|.
\]
By \eqref{eq:greenbounds}, \eqref{eq:logend} and Lemma~\ref{lem:raw},
$T,V,\mathcal J^{\pm1}$ and their derivatives through order six
are bounded by $R^C$. The four coefficient lengths are at least
$R^{-C}$ since $|a|\gtrsim w$ and $|b|\geq|\nabla T|^{-1}$.

Choose the initial data uniformly in the cube. At a fixed point
the density and diameter in the ten coordinates are at most
$R^C$. For fixed admissible lower coordinates the strip
$|D^{k-1}Q|\leq2\delta$ in pair $k$ has width at most
$R^C\delta$. Integrate over the pairs in order $4,3,2,1$ and
then over the two remaining coordinates to obtain
\[
 \Pr(g\leq2\delta)\leq R^C\delta^4\qquad(0<\delta\leq1).
\]

For $R_0=2^\ell N$, $\ell=0,1,\ldots$, cover the region
$R_0\leq R<2R_0$ in $(s,z,\sigma)$ by cubes of side
$\delta R_0^{-C'}$ and choose one point of the region in each
intersecting cube. For large $C'$ the oscillation of $g$ there
is at most $\delta$. Indeed the segment to the chosen point
stays in the domain by convexity and at distance $\gtrsim N/R_0$
from the pole. There are at most $R_0^C\delta^{-3}$ cubes,
so the probability that $g\leq\delta$ anywhere in the region
is at most $R_0^C\delta$ after increasing $C$. Taking $\delta=R_0^{-C-2}$
and summing in $\ell$ yields a choice with $g\geq R^{-c}$.
Expand $D^j(\mathcal J u_x)$ and use
$R\lesssim N\ee^{-t}$ by \eqref{eq:logend} and $\kappa\leq1$
to obtain \eqref{eq:layervariation}.
\end{proof}

\subsection{Localization by a delay}\label{sub:delay}
To retain $w(0,0)=N$ at $X=0$ and recover the incoming state
outside $B_1$, replace $t$ by $t-\tau_0(X)$, where $X\in\R^3$ and
\begin{equation}\label{eq:delay}
 \tau_0(X)=
 \begin{cases}
  |X|^2/(1-|X|^2),& |X|<1,\\
  +\infty,& |X|\geq1 .
 \end{cases}
\end{equation}
At infinite delay use the incoming limit. Let $F$ be any component
of $(w-1,A,p+1-\tfrac43\eta,u-s,u_s-1)$. On $|X|<1$ the chain
rule, \eqref{eq:pulsebounds} and \eqref{eq:rawbounds} imply, for
$j=|\alpha|+|\beta|$,
\[
 \begin{aligned}
  |\partial_X^\beta\tau_0|&\lesssim_\beta(1+\tau_0)^{1+|\beta|},\\
  |\partial_{t,x,s}^\alpha\partial_X^\beta F(t-\tau_0(X),x,s)|
    &\lesssim_j N^{c(j+1)}\ee^{(t-\tau_0)/2}(1+\tau_0)^{2|\beta|}.
 \end{aligned}
\]
Thus every derivative of the deviation extends by zero at $|X|=1$.
We suppress $X$ in the layer equations, where it remains a parameter
until Section~\ref{sec:localization}.

\subsection{An exact smoothing of the velocity distribution}

We compose the Cauchy transform $G$ of \eqref{eq:endpoints} with
a holomorphic function. Its behavior at infinity removes the
atoms. Two square root singularities produce smooth extrema of
the vertical profile.

For a large fixed $b_s>2$ take $L=N^{b_s}$ and let $s_*>1$
satisfy $G_0(s_*)=L$, where $G_0$ denotes the incoming transform.
Then $s_*-1\sim L^{-1}$ by \eqref{eq:label}. For a function of
$\zeta$ of period two write
\[
 \av f=\tfrac12\int_0^2 f\dd\zeta,\qquad [f]=\overline{\av f}.
\]

\begin{lemma}\label{lem:quantile}
There is a smooth even function $S$ of period two with
$S(0)=-s_*$, $S(1)=s_*$ and $\av S=0$. With
$\lambda_\zeta=(LN)^{-1}$ we have
\begin{equation}\label{eq:Sbounds}
 \begin{aligned}
  &0<S'(\zeta)\lesssim N\quad(0<\zeta<1),\qquad \|(\lambda_\zeta\partial_\zeta)^j
    S\|_\infty\lesssim_j L^{-1}\quad(j\geq1),\\
  &|\{\zeta\in[0,1]:S'(\zeta)<r\}|\lesssim L^2 r\quad(r>0).
 \end{aligned}
\end{equation}
The law $\mu$ of $S$ on $[0,1]$ satisfies, for $f\in C^1([-s_*,s_*])$,
\begin{equation}\label{eq:weaklaw}
 \left|\int f\dd(\mu-\mu_0)\right|\lesssim L^{-1}\|f'\|_\infty .
\end{equation}
With the delay \eqref{eq:delay} understood, write
\begin{equation}\label{eq:smoothprofile}
 U=u(t,x,S(\zeta)),\qquad h=u_s(t,x,S(\zeta)),\qquad D=\partial_t+U\partial_x .
\end{equation}
Then
\begin{equation}\label{eq:exactmass}
 \begin{aligned}
  &DU=-p_x,\qquad U_\zeta=hS',\qquad h_t+\partial_x(hU)=0,\qquad \bar h=1,\\
  &\av{h(1,U,U^2)}=\left(1,0,-p+\frac{3+\pi^2}{24L^2}\right).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For $\operatorname{Im}q<0$ use principal square roots and define
\[
 F(q)=\frac{2\sqrt2}{\pi}\tan\left(\frac{\pi}{2\sqrt2}
    \big(\sqrt{1+q}-\sqrt{1-q}\big)\right) =q+\frac{3+\pi^2}{24}q^3+O(q^5).
\]
Since $\operatorname{Im}\sqrt{1+q}<0<\operatorname{Im}\sqrt{1-q}$,
we have $\operatorname{Im}F(q)<0$. Take boundary values from below.
Then $F(-\overline q)=-\overline{F(q)}$, with $F$ real on $(-1,1)$
and $\operatorname{Im}F(q)<0$ for real $q>1$.

Near $q=1$ the argument of the tangent is
$\pi/2-\pi z/(2\sqrt2)+O(z^2)$ for $z=\sqrt{1-q}$.
Thus $zF(1-z^2)$ is analytic at zero with real Taylor coefficients
and value $8/\pi^2$. At $z=\ii\sqrt y$ its real part
$-\sqrt y\,\operatorname{Im}F(1+y)$ is smooth in $y$ up to zero.

For $|q|\gg1$ one radicand has real part at most one,
so $-\operatorname{Im}(\sqrt{1+q}-\sqrt{1-q})\gtrsim\sqrt{|q|}$ and
\begin{equation}\label{eq:flatlimit}
 F(q)=-2\sqrt2\,\ii/\pi+O(\ee^{-c\sqrt{|q|}})
\end{equation}
with the same error after any fixed number of derivatives.

For $\operatorname{Im}v>0$ the transform $G(v)=\int(v-y)^{-1}\dd\nu_{t,x}(y)$
has negative imaginary part. Write
\[
 H(v)=L F(G(v)/L),\qquad m(y)=-\pi^{-1}\operatorname{Im}H(y+\ii0)\quad(y\in\R).
\]
The upper boundary value of $G$ equals its principal value minus
$\ii\pi\eta$ on $(v_-,v_+)$ and is real outside, by integration of
$(v-y)^{-1}$ from $v_-$ to $v_+$. Thus $m$ is
positive on $(u(-s_*),u(s_*))$ and zero outside its closure.
It is smooth across $v_\pm$ by \eqref{eq:flatlimit}, since $G$
has a simple pole term and a logarithm at each. Its only
singularities are inverse square roots at the two new endpoints,
where $G=\pm L$ and $G_v<0$.

By \eqref{eq:hydrop}, $G(v)=v^{-1}-pv^{-3}+O(v^{-4})$ at infinity.
Extend $H$ by reflection across the real axis outside the support.
For $0\leq j\leq2$ deform a large circle to the two sides of the cut,
\[
 \int v^j m(v)\dd v=\frac{1}{2\pi\ii}\oint v^j H(v)\dd v .
\]
The small arcs vanish since $H$ is bounded at $v_\pm$ and grows
at most as the inverse square root of distance at the new endpoints.
Expansion of $F$ yields the three moments in \eqref{eq:exactmass}.

Take $\dd\mu=m_0(s)\dd s$ with $m_0$ the incoming density at
$(A,w)=(0,1)$. It is even and has mass one. For $0\leq\zeta\leq1$
define $S$ by $\mu([-s_*,S(\zeta)])=\zeta$ and extend evenly
with period two. Then $\av S=0$. By \eqref{eq:label},
\[
 G(u(s)+\ii0)=G_0(s+\ii0)\quad(s\ne\pm1),\qquad m(u(s))=m_0(s)\quad(|s|<s_*).
\]
Thus $\av{h f(U)}=\int u_s f(u)m_0(s)\dd s=\int f(v)m(v)\dd v$.
Lemma~\ref{lem:raw} supplies the first line of \eqref{eq:exactmass}.
To prove \eqref{eq:weaklaw}, subtract $f(\pm1)$ on the
respective half intervals. These constants cancel by symmetry
and unit mass. For $y=1-|s|\geq C/L$ with $C$ large,
$|G_0(s+\ii0)|\lesssim y^{-1}$, so the cubic remainder in $F$
yields $|m_0-\eta|\lesssim L^{-2}y^{-3}$. On the rest of the
support $|y|\lesssim L^{-1}$. Hence
\[
 \left|\int f\dd(\mu-\mu_0)\right| \lesssim\|f'\|_\infty\left(L^{-1}+L^{-2}\int_{C/L}^1
    y^{-2}\dd y\right) \lesssim L^{-1}\|f'\|_\infty .
\]

We check \eqref{eq:Sbounds} first at the new endpoints.
For $y=L(s_*-s)\in(0,c]$ with $c$ small, $G_0(s_*-y/L)/L$
equals one at zero and has derivative comparable to one with
all higher derivatives bounded. Hence
\[
 L^{-1}m_0(s_*-y/L)=y^{-1/2}b(y),\qquad 1-\zeta=2\int_0^{\sqrt y} b(r^2)\dd r ,
\]
where $s=S(\zeta)$, $b\sim1$ and its derivatives are bounded.
Inverting in $\sqrt y$ yields a smooth even extension at $\zeta=1$,
with $S'\sim L^{-1}(1-\zeta)$ there. Reflect at the other end.

Off these endpoint pieces write $q=G_0(s+\ii0)/L$. We claim
\[
 N^{-1}\lesssim m_0\lesssim L^2,\qquad |m_0^{(j)}|\lesssim_j m_0(LN
    m_0)^j\quad(j\geq1).
\]
For $|q|\gg1$, \eqref{eq:flatlimit} yields $m_0\sim L$ and
absorbs the powers of $|q|$ in $|\partial_s^j q|\lesssim_j L^j|q|^{j+1}$.
For bounded $q$ the distance of $s$ to the old poles is at least
$c'/L$, so $\partial_s^j q$ is real and $O_j(L^j)$. Away from
the branch points $\pm1$ the desired bounds follow by the chain rule.
Indeed for $|\operatorname{Re}q|\geq1$ we have $-\operatorname{Im}F(q)\sim1$.
Otherwise $\operatorname{Im}q=-\pi\eta/L$, and since $F$ is real
with $F'>0$ on $(-1,1)$,
\[
 -\operatorname{Im}F(q)\sim\eta/L,\qquad |\operatorname{Im}F^{(j)}(q)|\lesssim_j\eta/L .
\]

Near $q=1$ return to $z=\sqrt{1-q}$. Since
$|\operatorname{Im} z^n|\leq |n||z|^{n-1}\operatorname{Im} z$
for $n\in\mathbb Z$, applying $-(2z)^{-1}\partial_z$ repeatedly yields
\[
 -\operatorname{Im} F(q)\sim\frac{\operatorname{Im}z}{|z|^2},\qquad
    |\operatorname{Im}F^{(j)}(q)|\lesssim_j |z|^{-2j}|\operatorname{Im} F(q)|.
\]
Here $|s|<1$ by the endpoint exclusion, so
$2\operatorname{Re}z\operatorname{Im}z=\pi\eta/L$. Thus
\[
 \eta|z|^{-3}\lesssim m_0\lesssim L/|z|\lesssim L^2,\qquad
    |m_0^{(j)}|\lesssim_j m_0(L/|z|^2)^j\lesssim_j m_0(LN m_0)^j .
\]
Reflection handles $q$ near $-1$.

Now $L^{-2}\lesssim S'=1/m_0(S)\lesssim N$ off the endpoint pieces.
In $S^{(j)}=((m_0^{-1}\partial_s)^{j-1}m_0^{-1})\circ S$ each term
has $l$ density derivatives of total order $j-1$ divided by
$m_0^{j+l}$. Hence $|S^{(j)}|\lesssim_j N(LN)^{j-1}$.
Together with the endpoint estimates this yields \eqref{eq:Sbounds}.
\end{proof}

\subsection{Scaled derivatives}
To control horizontal stretching choose $b_v$ sufficiently
large before fixing $b_s$. Take
\begin{equation}\label{eq:scaledlengths}
 \rho(t)=N^{-b_v}\left(1-\frac{\ee^{t/2}}{1+N^{-5}}\right)^{b_v/10},
    \qquad \lambda_X=N^{-2b_v},\qquad\lambda_\zeta=(LN)^{-1} .
\end{equation}
By \eqref{eq:rawbounds}, also after any delay,
\[
 2\big(\sup_{x,s,X}|u_x|+\ee^{t/2}\big)\leq -\frac{\rho'}{\rho}
    =\frac{b_v\ee^{t/2}}{20(1+N^{-5}-\ee^{t/2})}\lesssim N^5 .
\]
Indeed $1-\ee^{t/2}\sim|t|$ for $-C_0\leq t\leq0$ and
$1-\ee^{t/2}\sim1$ earlier. Since $1+N^5\leq N^6$,
\[
 N^{-8b_v/5}\leq\rho(t)\leq N^{-b_v}.
\]

All functions are periodic in $x$ and defined for $t\leq0$.
Use a weight $\ee^{-\sigma t}$ for decay in the past, with
$\sigma=0$ for bounded coefficients, $\sigma=1/2$ for the
model deviations and $0<\sigma\leq1/8$ for corrections.
For $I=(i,j,l,\beta)$, let $D_I$ denote the ordinary derivative
multiplied \emph{after} differentiation by its length factors,
\begin{equation}\label{eq:scalednorm}
 \begin{aligned}
  D_I f&=\rho^{i+2j}\lambda_\zeta^l\lambda_X^{|\beta|}
    \partial_x^i\partial_t^j\partial_\zeta^l\partial_X^\beta f,\\
  |f|_{k,\sigma}&=\max_{|I|\leq k}\sup \ee^{-\sigma t}|D_I f|.
 \end{aligned}
\end{equation}
The supremum is over all arguments. For the raw velocity label
$s$ in place of $\zeta$, use the same length $\lambda_X$ as for
the parameters $X$. For lists we sum the norms. Constants in
$\lesssim$ may depend on $k,\sigma$,
but exponents of $N$ are independent of both. We take
smooth data with finite norms at the indicated rates. By
Leibniz's rule,
\[
 |fg|_{k,\sigma+\sigma'}\lesssim_k |f|_{k,\sigma}|g|_{k,\sigma'} .
\]

Choose $b_v$ independently of $k,b_s$ so that for $|I|\geq1$,
\begin{equation}\label{eq:smallscaled}
 \begin{aligned}
  |\rho'|+|D_I(w,A,p,u_x,u_s)|&\lesssim_I N^{-24},\\
  |D_I u|&\lesssim_I\inf\rho\qquad(I\text{ in }s,X\text{ only}).
 \end{aligned}
\end{equation}
Indeed, by \eqref{eq:pulsebounds}, \eqref{eq:rawbounds} and
Section~\ref{sub:delay} the ordinary derivatives of order $j$
cost at most $C_j N^{c(j+1)}$ with $c$ independent of $b_v,j$.
For $b_v>5c+30$ and $j\geq1$,
\[
 N^{c(j+1)-b_v j}\leq N^{-24},\qquad N^{c(j+1)-2b_v
    j}\leq N^{-8b_v/5}\leq\inf\rho .
\]
In particular
\[
 |w-1,A,p+1-\tfrac43\eta,u-s,u_s-1|_{k,1/2}\lesssim N^c .
\]
For $b_s>2b_v$ each positive order scaled derivative of $S$
costs $O_j(L^{-1})$ by \eqref{eq:Sbounds}. Since $L^{-1}\leq\lambda_X$,
this supplies the length of one $s$ derivative in the chain rule.
Thus substitution of $S(\zeta)$ costs no power of $N$, and
\[
 |U-S,h-1|_{k,1/2}+|1/h|_{k,0}\lesssim N^c,\qquad 2|U_x|\leq-\rho'/\rho,\qquad
    |U|\leq 2w .
\]
Here $h\gtrsim1$ by \eqref{eq:rawbounds}, and all its positive
order scaled derivatives are bounded by \eqref{eq:smallscaled}.
At $X=0$, since $s_*-1\sim L^{-1}$ and $u_s\sim1$ near $s=1$,
\begin{equation}\label{eq:toplayer}
 U(0,0,1)=N+O(L^{-1}).
\end{equation}

The integral in \eqref{eq:weaklaw} commutes with derivatives
in $t,x,X$. Removing one $s$ weight yields
\begin{equation}\label{eq:scaledlaw}
 \left|\int f\dd(\mu-\mu_0)\right|_{k,\sigma} \lesssim L^{-1}\lambda_X^{-1}|f|_{k+1,\sigma}.
\end{equation}

\subsection{The three-dimensional particle map}
Give each particle a second horizontal velocity $S(\zeta)$,
constant along its path. The incoming shear $(S,S)$ then has
a fixed direction. This second component enters the divergence
constraint in Section~\ref{sec:action}.

For labels $a=(a_1,a_2,\zeta)\in\R^3$ and positions $(x,y,Z)$,
with $Z$ measured in units of $r_v$, prescribe
\begin{equation}\label{eq:layercoords}
 \begin{aligned}
  a_1&=x-tS(\zeta)+\int_{-\infty}^t(S-hU)(r,x,\zeta)\dd r,\\
  a_2&=y-tS(\zeta),\qquad Z(t,x,\zeta)=\int_0^\zeta h(t,x,z)\dd z .
 \end{aligned}
\end{equation}
Both shear terms use the unshifted time $t$. Since $hU-S$ decays
exponentially in the past and $h\to1$, \eqref{eq:exactmass} yields
\[
 \partial_x a_1=1-\int_{-\infty}^t\partial_x(hU)\dd r=h,\qquad
    \partial_t a_1=-hU,\qquad Z_\zeta=h .
\]
At fixed $\zeta$ the function $a_1$ increases by $2\pi$ as $x$
increases by $2\pi$. At fixed $x$ the function $Z$ increases by
two as $\zeta$ increases by two. Thus both changes of variables
from $(x,y,\zeta)$ are global diffeomorphisms and
\[
 \det D_{x,y,\zeta}(a_1,a_2,\zeta) =h=\det D_{x,y,\zeta}(x,y,Z).
\]
Hence the map $\Phi_t:a\mapsto(x,y,Z)$ preserves volume.
At fixed labels $0=h(\dot x-U)$ and $\dot y=S$, so the velocity is
\begin{equation}\label{eq:layervel}
 V=(U,S,W),\qquad W=DZ .
\end{equation}
Let $\Pi=-DW$ be the vertical pressure derivative. Since
$\partial_Z=h^{-1}\partial_\zeta$ at fixed $x,y$, we write
\begin{equation}\label{eq:layerH}
 H=\diag(p_{xx},0,\Pi_\zeta/h).
\end{equation}
Section~\ref{sec:localization} identifies $H$ as the leading
pressure Hessian in physical directions with time unit
$r_h/\alpha$. Its entries act on displacements measured in a
common length unit.

Both $h$ and $U$ are even in $\zeta$, and $\av h=1$. Hence
$Z-\zeta$, $W$ and $\Pi$ are odd of period two. In particular
$Z(t,x,j)=j$ for every integer $j$. Together with
$[hS]=\av{S\bar h}=\av S=0$, this implies
, for $j\in\mathbb Z$,
\begin{equation}\label{eq:meanzero}
 [hS]=[hW]=0,\qquad \av{h\Pi}=0,\qquad \int_{2j}^{2j+2}H_{33}(t,x,y,Z)\dd Z=0.
\end{equation}
Indeed the last integral equals
$\int_{2j}^{2j+2}\Pi_\zeta\dd\zeta=\Pi(2j+2)-\Pi(2j)$.

By the preceding estimates and \eqref{eq:layercoords}--\eqref{eq:layerH},
\[
 |U-S,h-1,a_1-x+tS,Z-\zeta,W,\Pi,H|_{k,1/2}\lesssim N^c.
\]
Indeed $\rho(t)\leq\rho(r)$ for $r\leq t$ in the integral
for $a_1$, and $Z-\zeta$ is the periodic primitive of $h-1$
vanishing at zero. Removing the weights at $X=0$ and then
shifting time bounds the ordinary $t,x,\zeta$ derivatives of
these deviations through order $j$ by
$C_j N^{c(j+1)}\ee^{(t-\tau_0)/2}$. Including derivatives
in $X$ through the same total order replaces the exponential
by $\ee^{t/2-\tau_0/4}$ by Section~\ref{sub:delay}.
On $-(\log N)^2\leq t\leq0$, the displacements of $\Phi_t$ and
$\Phi_t^{-1}$ and their derivatives of every fixed order therefore
have polynomial bounds in $N$, uniformly in $X$. Each implicit
differentiation divides by $\partial_x a_1=h$ or $Z_\zeta=h$,
both bounded below by an absolute constant. At infinite delay
$\Phi_t(a)=(a_1+tS,a_2+tS,\zeta)$ and $H=0$.

\section{The second variation in the thin region}\label{sec:action}

Measure positions in units $(r_h,r_h,\ell r_h)$ and all components
of a displacement $v$ in a common length unit. In current
coordinates incompressibility reads
\[
 \partial_Z v_3=-\ell(\partial_x v_1+\partial_y v_2).
\]
After averaging over a small ball this makes $v_3$ nearly
constant in height. The zero mean of $H_{33}$ in
\eqref{eq:meanzero} then controls its contribution to the action.
To estimate the error of averaging we use the motion of the
vertical direction in particle coordinates. Where $S'$ is small
we can instead complete a square for $v_3$ as for $v_1$.

\subsection{An estimate in particle coordinates}
Fix $X$ in \eqref{eq:delay}. On $I_p=[-J_p,0]$, $J_p=(\log N)^2$,
use the map $\Phi_t$ of \eqref{eq:layercoords} on the full space
of labels $a=(a_1,a_2,\zeta)$. We evaluate $v,H$ and the other
coefficients along $\Phi_t$ unless indicated otherwise. A prime
denotes differentiation at fixed labels, hence $D=\partial_t+U\partial_x$
on layer profiles, except that $S'=\partial_\zeta S$. The vertical
derivative in labels is
\[
 B=(D_a\Phi_t)^{-1}\mathbf{e}_3,\qquad (\partial_Z g)\circ\Phi_t=B\cdot\nabla_a(g\circ\Phi_t).
\]
By volume preservation $\|\cdot\|_2$ on $I_p\times\R^3$ is the
same in labels and in current positions. We allow a flux error $E$
for the horizontal components and a source $f$ for spatial cutoffs.

\begin{proposition}\label{prop:action}
There exist $\gamma_0,c>0$ independent of the delay such that
for all sufficiently large $N$ the following holds.
Let $v\in H^1(I_p;L^2(\R^3;\R^3))$ with $v(0)=0$. If $E,f$
are square integrable and satisfy in distributions
\begin{equation}\label{eq:defective}
 \diver_a(B v_3+E)=f ,
\end{equation}
then
\begin{equation}\label{eq:modelaction}
 \iint (|v'|^2-v\cdot Hv)\dd a\dd t \geq N^{-\gamma_0}\|v'\|_2^2-N^c(\|E\|_2^2+\|f\|_2^2).
\end{equation}
\end{proposition}

\begin{proof}
By Section~\ref{sec:layers}, for some $C$ independent of $X$,
\[
 h+h^{-1}+|Dh|+|D(1/h)|\leq N^C,\qquad |H|+|U_x|\leq N^C\ee^{(t-\tau_0(X))/2}.
\]
Choose $\gamma_0>4C+2$ and $T=4\gamma_0\log N<J_p$ for large $N$.
Where $t\leq-T$
or $\tau_0(X)\geq T$, the absolute contribution of the potential is
at most
\[
 N^{C-2\gamma_0}\|v\|_2^2\leq J_p^2 N^{C-2\gamma_0}\|v'\|_2^2
    =o(N^{-\gamma_0})\|v'\|_2^2
\]
by \eqref{eq:terminalbound}. Thus it suffices to prove
\eqref{eq:modelaction} on $I_T=[-T,0]$ with coefficient
$\tfrac32 N^{-\gamma_0}$ for $\tau_0(X)<T$. We restrict the norms
to this interval for the rest of the proof.

\emph{The scalar estimate.}
Differentiate \eqref{eq:layercoords} at fixed $x$ to define
$q=\partial_\zeta a_1$ and $J_3=\partial_\zeta Z=h$.
With $J_1=\partial_{a_1}x=1/h$ we have
\begin{equation}\label{eq:factor}
 \begin{aligned}
  B&=h^{-1}(q,-tS',1)^\top,\qquad q'=-h^2 S',\\
  H_{11}&=-J_1''/J_1,\qquad H_{33}=-J_3''/J_3-2S'D Z_x .
 \end{aligned}
\end{equation}
Using $Da_1=0$, $\partial_x a_1=h$ and \eqref{eq:exactmass},
we obtain
\[
 Dq=-U_\zeta\partial_x a_1,\qquad J_1'=U_x J_1,\qquad
    J_1''=(DU_x+U_x^2)J_1=-p_{xx}J_1 .
\]
For the last line of \eqref{eq:factor} use
$[\partial_\zeta,D]=U_\zeta\partial_x$ and
$\partial_\zeta DU=0$ to compute
\[
 \begin{aligned}
  -hH_{33}=\partial_\zeta D^2 Z &=D(Dh+U_\zeta Z_x)+U_\zeta\partial_x(DZ)\\
  &=D^2h+2hS'D Z_x .
 \end{aligned}
\]

For $J=J_1,J_3$ and $z\in H^1(I_T)$ with $z(0)=0$ we claim
\begin{equation}\label{eq:square}
 \begin{aligned}
  \int_{-T}^0\left(|z'|^2+\frac{J''}{J}z^2\right)\dd t
    &=\int_{-T}^0 J^2\big|(z/J)'\big|^2\dd t -\frac{J'(-T)}{J(-T)}z(-T)^2\\
  &\geq 2N^{-\gamma_0}\int_{-T}^0|z'|^2\dd t .
 \end{aligned}
\end{equation}
The identity follows by expanding the square. Since
$|J'/J|=|U_x|$, the boundary coefficient is at most
$N^{C-2\gamma_0}$ in absolute value. Apply \eqref{eq:terminalbound}
to $z/J$ and $z$ to obtain
\[
 \int_{-T}^0|z'|^2\dd t \leq 2N^{4C}(1+T^2)\int_{-T}^0J^2\big|(z/J)'\big|^2\dd t,
    \qquad |z(-T)|^2\leq T\int_{-T}^0|z'|^2\dd t .
\]
Since $\gamma_0>4C+2$ and $T\leq N$ for large $N$, these bounds
imply \eqref{eq:square} with no condition at $-T$.

\emph{Variation of the direction $B$.}
Since $t-\tau_0(X)\geq-2T$ and
$U=u(t-\tau_0(X),x,S(\zeta))$, Lemma~\ref{lem:layervariation} yields
\[
 N^{-c(8\gamma_0+1)}\lesssim\max_{0\leq j\leq3}|D^j U_x|
    \lesssim N^c\max_{1\leq j\leq4}|(h^2)^{(j)}|, \qquad U_x=-\frac{(h^2)'}{2h^2},
\]
where the last identity follows from \eqref{eq:exactmass}.

Let $0<\delta<1$. Until we choose $\delta$, all powers $N^c$
below are independent of it. By Section~\ref{sec:layers}, $H,B$,
the first spatial derivatives of $B,\Phi_t^{\pm1}$, and
$q,S',D Z_x,h^{\pm1}$ are bounded by $N^c$, as are the first
five time derivatives of $h^2$ at fixed labels. We have
\begin{equation}\label{eq:hvariation}
 \max_{1\leq j\leq4}|(h^2)^{(j)}|\geq N^{-c},\qquad
    |\{\zeta\in[0,2]:|S'|<\delta\}|\leq N^c\delta
\end{equation}
by the preceding estimate and \eqref{eq:Sbounds}.

At a label with $|S'|\geq\delta$ and for a unit vector $\omega$,
\[
 \begin{aligned}
  g&=hB\cdot\omega=q\omega_1-tS'\omega_2+\omega_3,\\
  g'&=-S'(h^2\omega_1+\omega_2),\qquad g^{(j+1)}=-S'(h^2)^{(j)}\omega_1,\qquad1\leq j\leq5.
 \end{aligned}
\]
By \eqref{eq:hvariation}, $|S'\omega_1|\leq N^c\max_{2\leq j\leq5}|g^{(j)}|$.
Since $|S'\omega_2|\leq|g'|+h^2|S'\omega_1|$, solving the
first line for $S'\omega_3$ yields
\[
 \max_{0\leq j\leq5}|g^{(j)}|\geq N^{-c}|S'|,\qquad |g^{(6)}|\leq N^c|S'| .
\]
Partition $I_T$ into intervals $J$ of lengths between $\delta$
and $2\delta$. Expand $g$ at the left endpoint to degree five.
After rescaling to $[0,1]$ some coefficient has magnitude at least
$N^{-c}|S'|\delta^5$, and the remainder is $O(N^c|S'|\delta^6)$.
The $L^2$ norm of the polynomial controls its coefficients.
Thus for $N^c\delta$ sufficiently small, increasing $c$ if necessary,
$h\leq N^c$ implies
\[
 |J|^{-1}\int_J |B\cdot\omega|^2\dd t\geq N^{-c}|S'|^2\delta^{10}
    \geq N^{-c}\delta^{12}.
\]
For $w\in H^1(I_T;\mathbb C)$ and $r,t\in J$, average
$|w(t)|^2\leq2|w(r)|^2+2|J|\int_J|w'|^2$ in $r$ with weight
$|B(r)\cdot\omega|^2$. Integrating in $t$ and summing yields
\begin{equation}\label{eq:timeaverage}
 \|w\|_{L^2_t}\lesssim\delta\|w'\|_{L^2_t} +N^c\delta^{-6}\|(B\cdot\omega)w\|_{L^2_t}.
\end{equation}

\emph{Spatial translations.}
Write $u=v_3$, $\theta=\mathbf 1_{\{|S'|\geq\delta\}}$ and
$\varepsilon_0=(\|E\|_2^2+\|f\|_2^2)^{1/2}$.
For $\Delta_b u(a)=u(a+b)-u(a)$ we claim, for $|b|\leq\delta^{14}$,
\begin{equation}\label{eq:labeltranslation}
 \|\theta\Delta_b u\|_2\leq N^c\big(\delta\|u'\|_2+\delta^{-6}\varepsilon_0\big).
\end{equation}
Tile label space by cubes $Q$ of side $\delta^7$, retaining
those meeting $\{\theta=1\}$. In each such cube freeze $B$
at a label with $\theta=1$, writing $B_Q(t)$ for the result.
Take $\chi_Q$ equal to one on $2Q$, supported in $3Q$,
with $|\nabla\chi_Q|\lesssim\delta^{-7}$. By \eqref{eq:defective},
\[
 \diver_a(B_Q\chi_Q u)=\diver_a\big(\chi_Q((B_Q-B)u-E)\big)
    +\chi_Q f+\nabla_a\chi_Q\cdot(Bu+E).
\]
Apply \eqref{eq:timeaverage} with $B_Q$, $\omega=\xi/|\xi|$
and $w=\widehat{\Delta_b(\chi_Q u)}(t,\xi)$ for almost every $\xi\ne0$.
The multiplier $\ee^{\ii b\cdot\xi}-1$ has size at most
$\min(2,|b|\,|\xi|)$. Thus after division by $|\xi|$ the
last two terms cost a factor $|b|$. On $3Q$ we have
$|B_Q-B|\leq N^c\delta^7$, and $a\in Q$ implies $a+b\in 2Q$
for small $\delta$. By Plancherel and bounded overlap,
\[
 \begin{aligned}
  \|\theta\Delta_b u\|_2&\leq \left(\sum_Q\|\Delta_b(\chi_Q u)\|_2^2\right)^{1/2}\\
  &\lesssim\delta\|u'\|_2+N^c\delta^{-6} \big((\delta^7+|b|\delta^{-7})\|u\|_2+\varepsilon_0\big).
 \end{aligned}
\]
This yields \eqref{eq:labeltranslation} since $\|u\|_2\leq T\|u'\|_2$.

\emph{Testing the vertical potential.}
In current coordinates let $R$ denote convolution with a fixed smooth
probability kernel rescaled to radius $r=\delta^{14}/\|D\Phi^{-1}\|_\infty$,
where the supremum is over space and time. By Jensen's inequality
and volume preservation,
\[
 \|\theta(u-Ru)\|_2^2\lesssim r^{-3}\int_{|b|\leq\delta^{14}}\|\theta\Delta_b
    u\|_2^2\dd b .
\]
Indeed at $\Phi_t(a)$ write the integration point as
$\Phi_t(a+b)$. Then $|b|\leq\|D\Phi^{-1}\|_\infty r=\delta^{14}$.
Since $\|D\Phi^{-1}\|_\infty\leq N^c$, \eqref{eq:labeltranslation} yields
\[
 \|\theta(u-Ru)\|_2\leq N^c\big(\delta\|u'\|_2+\delta^{-6}\varepsilon_0\big).
\]
In current coordinates \eqref{eq:defective} becomes
$\partial_Z u=f-\diver_{x,y,Z}(D_a\Phi_t\,E)$. Hence
\[
 \|\partial_Z Ru\|_2\leq N^c r^{-1}\varepsilon_0
\]
since $\|\nabla R\|_{2\to2}\lesssim r^{-1}$.

On each vertical cell $[2k,2k+2]$ the endpoints agree in
$Z,\zeta$ and $\dd Z=h\dd\zeta$. Thus by \eqref{eq:meanzero}
and \eqref{eq:hvariation},
\[
 \left|\int_{2k}^{2k+2}\theta H_{33}\dd Z\right|
    \leq \|h H_{33}\|_\infty|\{\zeta\in[0,2]:|S'|<\delta\}| \leq N^c\delta .
\]
Subtract the cell mean of $(Ru)^2$ in the potential integral.
By Poincar\'e's inequality the $L^1$ error in $(Ru)^2$ summed
over all cells is at most
\[
 C\|\partial_Z(Ru)^2\|_1\leq C\|u\|_2\|\partial_Z Ru\|_2 .
\]
Using $u^2-(Ru)^2=(u-Ru)(u+Ru)$ and Young's inequality yields
\begin{equation}\label{eq:activepotential}
 \begin{aligned}
  \left|\iint\theta H_{33}u^2\right|&\leq N^c\|u\|_2
    \big(\|\theta(u-Ru)\|_2+\|\partial_Z Ru\|_2+\delta\|u\|_2\big)\\
  &\leq N^c\big(\delta\|u'\|_2^2+\delta^{-29}\varepsilon_0^2\big).
 \end{aligned}
\end{equation}

\emph{Conclusion.}
Return to labels. Where $\theta=0$ use $|S'|<\delta$
in \eqref{eq:factor},
\[
 |H_{33}+J_3''/J_3|=2|S'DZ_x|\leq N^c\delta .
\]
The weights $\theta,1-\theta$ are constant in time at fixed labels.
Apply \eqref{eq:square} to $v_1$ and $(1-\theta)u$ and
use \eqref{eq:activepotential} for the remaining potential term.
Since $\|v\|_2\leq T\|v'\|_2$, this yields
\[
 \begin{aligned}
  \iint(|v'|^2-v\cdot Hv)\dd a\dd t &\geq 2N^{-\gamma_0}
    \big(\|v_1'\|_2^2+\|(1-\theta)u'\|_2^2\big) +\|v_2'\|_2^2+\|\theta u'\|_2^2\\
  &\quad-N^c\big(\delta\|v'\|_2^2+\delta^{-29}\varepsilon_0^2\big).
 \end{aligned}
\]
Take $\delta$ to be a sufficiently small inverse power of $N$
that $N^c\delta\leq\tfrac12 N^{-\gamma_0}$. This leaves a polynomial
cost on $\varepsilon_0^2$ and yields \eqref{eq:modelaction} on $I_p$.
\end{proof}

\subsection{Localization in terminal coordinates}
Use $b=\Phi_0(a)$ as terminal labels and write
$Y(t)=\Phi_t\circ\Phi_0^{-1}$. Since $\det D_a\Phi_0=1$,
the change of variables in Section~\ref{sec:iteration} yields
\[
 \begin{aligned}
  (D_b Y(t,b))^{-1}\mathbf{e}_3&=D_a\Phi_0(a)\,B(t,a),\\
  \diver_a\big((D_a\Phi_0)^{-1}(E\circ\Phi_0)\big) &=(\diver_b E)\circ\Phi_0 .
 \end{aligned}
\]
Thus \eqref{eq:modelaction} holds in terminal labels with
$B=(D_b Y)^{-1}\mathbf{e}_3$ and potential $H\circ Y$, where
$H$ denotes \eqref{eq:layerH} in current coordinates. The polynomial
bound on $(D_a\Phi_0)^{-1}$ changes only the exponent on the errors.

Let $Y_*$ be the terminal flow of a smooth incompressible velocity
in fixed orthonormal axes with length units $(r_h,r_h,\ell r_h)$
and time unit $t_*>0$. We allow a frame translating at constant
velocity. Write $H_*$ for the physical pressure Hessian in these
axes multiplied by $t_*^2$ and evaluated along $Y_*$. For a
displacement $v$ in physical lengths, both terms of the physical
action acquire the common factor $\ell r_h^3/t_*$ when expressed
in the scaled variables. Multiplying the divergence in current
coordinates by $\ell r_h$ and pulling back to $b$ yields
\begin{equation}\label{eq:anisodiv}
 \diver_b\big((D_b Y_*)^{-1}\diag(\ell,\ell,1)v\big)=0 .
\end{equation}

\begin{corollary}\label{cor:boxes}
Let $O$ be an open region of terminal labels and $\gamma_0$
as in Proposition~\ref{prop:action}. Use a smooth partition
$\sum_j\chi_j^2=1$ on cubes of side $2/\ell$ with bounded
overlap and $|\nabla\chi_j|\lesssim\ell$. For some fixed $c_0>0$
suppose that on $I_p$ each cube meeting $O$ satisfies one of
the following conditions.
\begin{enumerate}
\item $H_*\leq N^{c_0}\ell\Id$ on its intersection with $O$.
\item The cube is compactly contained in $O$. For a constant
delay, on the concentric cube of triple side length the rates
$V_*,V$ in scaled coordinates and the Hessians in current
positions satisfy
\begin{equation}\label{eq:boxcomparison}
 \|V_*-V\|_{C^1}+\|H_*\circ Y_*^{-1}-H\|_\infty\leq N^{c_0}\ell ,
\end{equation}
where $C^1$ refers to space.
\end{enumerate}
Then for $v\in H^1(I_p;L^2(O))$ satisfying \eqref{eq:anisodiv}
in $O$ and $v(0)=0$,
\begin{equation}\label{eq:boxaction}
 \int_{I_p}\int_O(|v'|^2-v\cdot H_*v)\dd b\dd t
    \geq \tfrac12 N^{-\gamma_0}\int_{I_p}\int_O|v'|^2\dd b\dd t
\end{equation}
provided $\ell\leq N^{-C}$ with $C$ sufficiently large depending
only on $c_0$ and the model exponents.
\end{corollary}

\begin{proof}
On a cube in the second case, compare the flows
in model labels $b_*=Y(t)^{-1}(Y_*(t,b))$. Until first exit
from the enlarged cube, the rate in \eqref{eq:relflow} is
$O(N^c\ell)$ in spatial $C^1$ by the first two derivative
bounds on $Y$. Thus \eqref{eq:relbounds} yields
\[
 |b_*-b|+|(D_b b_*)^{\pm1}-\Id|\lesssim |t| N^c\ell .
\]
The model displacement is polynomially bounded in $N$, so
$|Y_*(t,b)-b|\leq|Y(t,b_*)-b_*|+|b_*-b|<1/\ell$ for large $C$.
This excludes an exit. Since
\[
 (D_b Y_*)^{-1}=(D_b b_*)^{-1}(D_b Y(t,b_*))^{-1},
\]
we obtain, using also one spatial derivative of $H$,
\[
 |(D_b Y_*)^{-1}-(D_b Y)^{-1}|+|H_*-H\circ Y|\lesssim N^c\ell .
\]
The rate comparison alone bounds the first derivatives of
$Y_*$ and its inverse by powers of $N$ on $I_p$.

For each such cube, $\supp\chi_j$ is compactly contained in $O$.
Extend $\chi_j v$ by zero to $\R^3$. Writing
$C_*=(D_b Y_*)^{-1}\diag(\ell,\ell,1)$, we have by \eqref{eq:anisodiv}
\[
 \diver_b(C_*\chi_j v)=\nabla_b\chi_j\cdot C_*v .
\]
Thus in \eqref{eq:defective} for $\chi_j v$ take
\[
 E_j=(C_*-B\otimes\mathbf{e}_3)\chi_j v,\qquad f_j=\nabla_b\chi_j\cdot C_*v .
\]
Since $|C_*|\lesssim N^c$ and $|C_*-B\otimes\mathbf{e}_3|\lesssim N^c\ell$,
bounded overlap yields
\[
 \sum_j(\|E_j\|_2^2+\|f_j\|_2^2)\lesssim N^c\ell^2\|v\|_2^2 .
\]
Apply \eqref{eq:modelaction} there. On every other cube use
$H_*\leq N^{c_0}\ell\Id$ on its intersection with $O$, without
extending $v$ across $\partial O$. Since $\sum_j\chi_j^2=1$ and
the cutoffs are independent of time, we obtain
\[
 \int_{I_p}\int_O(|v'|^2-v\cdot H_*v)\dd b\dd t
    \geq N^{-\gamma_0}\|v'\|_2^2-N^c\ell\|v\|_2^2 .
\]
Here $c$ is independent of $\ell$ and the norms are on
$I_p\times O$. Since $\|v\|_2\leq J_p\|v'\|_2$,
$N^c\ell J_p^2\leq N^{-\gamma_0}/2$ for large $C$,
yielding \eqref{eq:boxaction}.
\end{proof}

\section{The linearized layer equations}\label{sec:linear}

The approximation of Section~\ref{sec:layers} neglects the
aspect ratio and the derivatives in $X$. To reach the accuracy
of Proposition~\ref{prop:correction}, we will correct the resulting
errors by solving the linearized layer equations finitely many times.

Two constraints couple the layers. A common horizontal force must
preserve total thickness, and a common vertical translation must
make the pressure periodic in height. Each leads to an elliptic
equation in $(t,x)$. For the first we solve exactly with the
measure $\mu_0$ of \eqref{eq:incomingmeasure}, then estimate the
error for the smooth profile by \eqref{eq:weaklaw}.

We use $u,u_s$ from Lemma~\ref{lem:raw} with velocity label $s$
and $U,h$ from \eqref{eq:smoothprofile} with vertical label $\zeta$.
The parameter $X$ enters through \eqref{eq:delay}. The two
coefficient matrices, in the order $(t,x)$, are
\begin{equation}\label{eq:matrices}
 B_1=\begin{pmatrix}
  w^{-2}&-2A w^{-2}\\
  -2A w^{-2}&1-4\eta w+3A^2w^{-2}
 \end{pmatrix},\qquad B_2=\diag(1,\av{hU^2}).
\end{equation}
The difference of the two endpoint continuity equations yields
$B_1$. The vertical average in \eqref{eq:verticalcompat} yields
$B_2$ with the second moment in \eqref{eq:exactmass}.

We use the derivatives and norms of \eqref{eq:scalednorm}.
In this section the powers of $N$ are independent of $k,\sigma$
and $b_s$. Indeed no unweighted $\zeta$ derivative is needed.
We will fix $b_s$ using the gain $L^{-1}$ in \eqref{eq:scaledlaw}.

\subsection{Transport estimates}

\begin{lemma}\label{lem:transport}
Let $0<\sigma\leq1/8$ and $D=\partial_t+U\partial_x$.
The solution of $Dz=f$ vanishing in the past satisfies
\begin{equation}\label{eq:transport}
 |z|_{k,\sigma}\lesssim |f|_{k,\sigma}.
\end{equation}
For $(D+U_x)z=f$ the same estimate holds with an additional factor
$N^c$. Both assertions hold also for $D_u=\partial_t+u\partial_x$
and $u_x$ in place of $D$ and $U_x$.
\end{lemma}

\begin{proof}
Write $e_x,e_t$ for the unit indices in $x,t$. For $I$ with
$i$ derivatives in $x$ and none in $t$, isolate the term
with one $x$ derivative on $U$ to obtain
\[
 \big(D+i(U_x-\rho'/\rho)\big)D_I z =D_I f-\sum_{\substack{0<J\leq I\\J\ne
    e_x}}\binom IJ \rho^{-1}(D_J U)D_{I-J+e_x}z .
\]
The coefficient $i(U_x-\rho'/\rho)$ is nonnegative by
Section~\ref{sec:layers}. For the indices $J$ in the sum,
\[
 |D_J U|\lesssim_J
 \begin{cases}
  \rho & (J_x\geq1,\ \text{since }D_J U=\rho D_{J-e_x}U_x),\\
  \inf\rho & (J_x=0).
 \end{cases}
\]
Both bounds follow from \eqref{eq:smallscaled} and \eqref{eq:Sbounds}
by composition with $S$. Each term has fewer derivatives
on $z$ or, if $|J|=1$, fewer derivatives in $\zeta,X$ at the
same total order.

Along characteristics the cost of integration is at most
$\int_{-\infty}^t\ee^{\sigma(r-t)}\dd r=1/\sigma$. Inducting
first on total order and then on the number of $\zeta,X$
derivatives yields \eqref{eq:transport} for these indices.
To pass from zero data at $-R$ to the infinite past, apply the
same estimate at rate $\sigma/2$ to the omitted forcing on
$t<-R$. Its spatial norm at this rate is at most
$\ee^{-\sigma R/2}|f|_{k,\sigma}$.

For $I_t\geq1$ use $z_t=f-Uz_x$ in the form
\[
 D_I z=\rho^2 D_{I-e_t}f -\rho\sum_{J\leq I-e_t}\binom{I-e_t}{J}
    (D_J U)D_{I-e_t-J+e_x}z .
\]
Since $\rho|D_J U|\lesssim_J1$, induction on time order suffices.
For $(D+U_x)z=f$, \eqref{eq:exactmass} yields $D(z/h)=f/h$.
Apply \eqref{eq:transport} and the bounds for $h,1/h$. The same
proof works for $u,u_s$ by \eqref{eq:raw}.
\end{proof}

\subsection{Two elliptic equations on a half-cylinder}
Here $\nabla,\diver$ act in $(t,x)$, in that order, and $X$ is
a parameter. We use the same estimate for both matrices in
\eqref{eq:matrices}.

\begin{lemma}\label{lem:cylinder}
Let $B=B_1$ or $B_2$, $\bar f=0$ and $F$ be a two-component
vector field. For $0<\sigma\leq1/8$ the problem
\begin{equation}\label{eq:cylinder}
 \diver(B\nabla\varphi+F)=f,\qquad \varphi(0,x)=0
\end{equation}
has a solution satisfying
\begin{equation}\label{eq:elliptic}
 |\nabla\varphi,\varphi-\bar\varphi|_{k,\sigma} \lesssim N^c|F,f|_{k+2,\sigma}.
\end{equation}
The horizontal mean of the first flux component vanishes.
\end{lemma}

\begin{proof}
By \eqref{eq:hydrop}, Proposition~\ref{prop:pulse} and
\eqref{eq:exactmass} we have
\[
 \det B_1=(1-4\eta w-A^2/w^2)w^{-2}\geq\tfrac12w^{-2},
    \qquad \av{hU^2}\sim -p\sim w^2 .
\]
Thus $B$ is positive definite and $|B|+|B^{-1}|\lesssim N^2$.
Moreover $\|B-\Id\|\leq1/8$ for $t\leq-C_0$ by the incoming
limit, increasing $C_0$ and then $N$ if necessary.
By \eqref{eq:smallscaled}, $|A|\lesssim N$, $w\geq1/2$ and
\eqref{eq:exactmass},
\[
 |D_I B|\lesssim_I N^{-20}\qquad(|I|\geq1).
\]

\emph{Orthogonal projection.}
Replacing $F_2$ by $F_2-\partial_x^{-1}f$ reduces
\eqref{eq:cylinder} to $f=0$ without changing the first flux
component. The mean-free periodic primitive is bounded in
\eqref{eq:scalednorm}. For the squared norm $\iint Bv\cdot v$,
project $-B^{-1}F$ onto
\[
 \big\{\nabla y\in L^2:y\in H^1_{\rm loc}((-\infty,0]\times\T),\ y(0)=0\big\}.
\]
This space is closed since
$\|y\|_{L^2((-R,0)\times\T)}\leq R\|\partial_t y\|_2$.
The projection $G=\nabla\varphi$ satisfies
\[
 \iint\mathcal F\cdot\nabla y=0,\qquad \mathcal F=BG+F,\qquad
    \diver\mathcal F=0,\qquad \overline{\mathcal F_1}=0.
\]
Indeed the mean is constant in time and belongs to $L^2(-\infty,0)$.
The ordinary $L^2$ projection onto the gradient space commutes
with translations in $x$ and is independent of $X$. Composing
multiplication by $B$ with this projection yields a coercive
operator on that space. The inverse identity in
Lemma~\ref{lem:lininv} therefore permits differentiation by
translations in $x,X$. In particular, for $I$ with $i$ derivatives
in $x$ and the rest in $X$, $\rho^{-i}D_I G$ is a gradient
with zero terminal data for its potential, and
$\rho^{-i}D_I\mathcal F$ remains orthogonal to all such gradients.

\emph{Weighted estimate.}
For $r\leq0$ take
\[
 d(t)=\min(t+C_0,0),\qquad q(t)=\ee^{-4\sigma|d(t)-d(r)|}\sim\ee^{-4\sigma|t-r|}.
\]
Write $E=\ee^{\sigma r}|F|_{k,\sigma}$. We claim
\[
 \|\sqrt q\,D_I G\|_2+N^{-2}\|\sqrt q\,D_I\mathcal F\|_2
    \lesssim N^2 E\qquad (|I|\leq k).
\]
Induct on $(|I|,I_t)$ in lexicographic order. Since
$\|\sqrt q\,\ee^{\sigma t}\|_{L^2_t}\lesssim_\sigma\ee^{\sigma r}$
and $|D_J B|\lesssim_J N^{-20}$ for $J\ne0$, the lower orders yield
\[
 \|\sqrt q(D_I\mathcal F-BD_I G)\|_2 =\|\sqrt q(D_I
    F+[D_I,B]G)\|_2\lesssim E+N^{-18}E.
\]
Thus it suffices to estimate $D_I G$.

For $I_t\geq1$ we have in distributions
\[
 D_I G_2=\rho D_{I-e_t+e_x}G_1,\qquad D_I\mathcal F_1=-\rho
    D_{I-e_t+e_x}\mathcal F_2 .
\]
The weighted $L^2$ norms on the right are $O(N^{2-b_v}E)$ and
$O(N^{4-b_v}E)$, respectively. Hence
\[
 \|\sqrt q\,D_I G_1\|_2\lesssim N^2(E+N^{4-b_v}E),
\]
since $B_{11}^{-1}+|B_{12}|\lesssim N^2$.

For $I_t=0$ and $i=I_x$, test $\rho^{-i}D_I\mathcal F$ against the gradient of
$q\rho^i D_I\varphi$. This function has zero terminal trace
and square integrable gradient since
$\|\rho^{-i}D_I\varphi(t)\|_{L^2_x}\leq |t|^{1/2}\|\rho^{-i}D_I G\|_2$.
Using $\overline{D_I\mathcal F_1}=0$ and $\varphi_x=G_2$, we obtain
\begin{equation}\label{eq:weightedenergy}
 \iint q D_I\mathcal F\cdot D_I G =-\iint D_I\mathcal F_1\big(q'D_I(\varphi-\bar\varphi)
    +2i q\rho' D_{I-e_x}G_2\big).
\end{equation}
The last term comes from $(\rho^{2i})'$ and is absent for $i=0$.
In \eqref{eq:weightedenergy}, $|q'|\leq4\sigma q\mathbf 1_{\{t<-C_0\}}$
almost everywhere. Horizontal Poincar\'e bounds the
term with $q'B$ by $(9/8)4\sigma\iint_{t<-C_0}q|D_I G|^2$,
which is absorbed since $(9/8)4\sigma<7/8$.
By \eqref{eq:smallscaled} and induction, the term with $\rho'$
costs at most $C_{k,\sigma}N^{-24}(N^2\|\sqrt q\,D_I G\|_2+E)N^2 E$.
Thus coercivity and Cauchy--Schwarz yield
\[
 N^{-2}\|\sqrt q\,D_I G\|_2^2 \lesssim E\|\sqrt q\,D_I G\|_2+N^{-22}E^2,
\]
which completes the induction.

On $[r-1,r]$ we have $q\gtrsim1$. Applying the one-dimensional
Sobolev embedding in $t$ and $x$ yields
\[
 \|D_I G(r)\|_\infty\lesssim \sum_{\alpha,\beta=0}^1
    \|\partial_t^\alpha\partial_x^\beta D_I G\|_{L^2([r-1,r]\times\T)}
    \lesssim N^c\ee^{\sigma r}|F|_{k+2,\sigma} \qquad(|I|\leq k).
\]
Indeed $\rho^{-1}$ is polynomially bounded and
$|\partial_t\log\rho^{i+2j}|=(i+2j)|\rho'/\rho|\lesssim_{i,j} N^5$.
Finally $D_I(\varphi-\bar\varphi)$ has zero horizontal mean
and $x$ derivative $D_I G_2$. Restoring the original $F_2,f$
yields \eqref{eq:elliptic}.
\end{proof}

\subsection{The response to a common force}
The two entries of the mass flux are thickness and horizontal
momentum. A force independent of the layer can prescribe the
average variation of this pair, subject to the continuity equation.

\begin{proposition}\label{prop:response}
Let $M=(M_1,M_2)^\top$ be a smooth function of $t,x,X$ with
$\diver M=0$ in $(t,x)$, decaying at rate $0<\sigma\leq1/8$.
There are variations $H,V$ of $h,U$ and a force $q$ independent
of $\zeta$, all linear in $M$, with
\[
 \diver (H,UH+hV)^\top=0,\qquad \av{(H,UH+hV)^\top}=M
\]
and
\[
 \begin{aligned}
  |H,V,q|_{k,\sigma}&\lesssim N^c|M|_{k+4,\sigma},\\
  |(D+U_x)V-q|_{k,\sigma}&\lesssim N^c L^{-1}|M|_{k+6,\sigma}.
 \end{aligned}
\]
\end{proposition}

\begin{proof}
\emph{The measure $\mu_0$.}
Since $v_+-v_-=2w$, we can split $2M$ into two fluxes
parallel to $(1,v_\pm)^\top$ by writing
\[
 M\pm F=\pm\frac{M_2-v_\mp M_1}{w}(1,v_\pm)^\top .
\]
Use Lemma~\ref{lem:cylinder} to solve $\diver(B_1\nabla\varphi+F)=0$.
For $\psi_\pm=-(\varphi_t+v_\mp\varphi_x)/w$ we have
\[
 \psi_+(1,v_+)^\top-\psi_-(1,v_-)^\top =2(\varphi_x,-\varphi_t)^\top=2\nabla^\perp\varphi .
\]
Thus the two fluxes on the left have the same divergence $q$.
Solve from the past
\[
 \partial_t\psi+\partial_x(u\psi)=q,\qquad J=\partial_s(\psi,u\psi)^\top .
\]
By uniqueness $\psi(\pm1)=\psi_\pm$. Since $q_s=0$,
\[
 \diver J=0,\qquad (-u,1)J=u_s\psi .
\]
We claim
\begin{equation}\label{eq:twoends}
 2b_0 J(\pm1)=M-2\eta\nabla^\perp\varphi\pm(B_1\nabla\varphi+F).
\end{equation}
Indeed \eqref{eq:matrices} and \eqref{eq:endpoints} yield
\[
 (-v_\pm,1)\big(\pm B_1\nabla\varphi-2\eta\nabla^\perp\varphi\big)
    =2h_\pm\psi_\pm=2b_0(-v_\pm,1)J(\pm1).
\]
Both sides of \eqref{eq:twoends} are divergence-free. Hence their
difference is $c(1,v_\pm)^\top$ with $c_t+(v_\pm c)_x=0$, so
$c=0$ by decay and Lemma~\ref{lem:transport}. Summing the two
atom contributions and including the continuous part yields
\[
 \int J\dd\mu_0=M-2\eta\nabla^\perp\varphi+\eta\left[(\psi,u\psi)^\top\right]_{s=-1}^{s=1}=M .
\]
By \eqref{eq:elliptic} and Lemma~\ref{lem:transport},
\[
 \begin{aligned}
  |\psi,q|_{k,\sigma}&\lesssim N^c|\nabla\varphi|_{k+1,\sigma}
    \lesssim N^c|M|_{k+3,\sigma},\\
  |J|_{k,\sigma}&\lesssim N^c|M|_{k+4,\sigma}.
 \end{aligned}
\]

\emph{The smooth profile.}
Write $J_S=J(t,x,S(\zeta))$, and similarly for $\psi_S$. Take
\[
 e=\av{J_S}-M=\int J\dd(\mu-\mu_0),\qquad (H,UH+hV)^\top=J_S-e .
\]
The two flux conditions hold since $\diver e=0$. By direct
averaging and \eqref{eq:scaledlaw},
\[
 |e|_{k,\sigma}\lesssim N^c\min\big\{|M|_{k+4,\sigma},
    L^{-1}|M|_{k+5,\sigma}\big\}.
\]
Here $\lambda_X^{-1}=N^{2b_v}$ is independent of $b_s$.
Since $(-U,1)J_S=h\psi_S$,
\[
 V=\psi_S+\frac{Ue_1-e_2}{h},\qquad (D+U_x)V-q=(D+U_x)\left(\frac{Ue_1-e_2}{h}\right).
\]
Use the first bound on $e$ for $H,V$ and the second for
the momentum error.
\end{proof}

\subsection{The full linear problem}
We now include the other two velocity components. Recall $V=(U,S,W)$,
$Z$ and $\Pi$ from \eqref{eq:layercoords}--\eqref{eq:layerH}. For
a periodic function $f$ let $\mathcal I f$ denote the unique
periodic function with
\[
 \partial_\zeta\mathcal I f=f-\av f,\qquad \av{\mathcal I f}=0 .
\]
We use $P_0 f=f-[f]$ to remove the double mean. These two operators
are bounded in \eqref{eq:scalednorm} by integration over fixed periods.

In this subsection a dot denotes a variation. The unknowns are
the variations of thickness $\dot h$, velocity
$\dot V=(\dot U,\dot S,\dot W)$ and vertical pressure derivative
$\dot\Pi$, together with a vertical translation $\dot\theta$ and
a horizontal pressure $\dot Q$, both independent of $\zeta$.
We take $\overline{\dot Q}=0$. The change in height is
$\dot Z=\dot\theta+\mathcal I\dot h$. We require the linearized
normalizations
\begin{equation}\label{eq:linearnorm}
 \av{\dot h}=0,\qquad [h\dot V+\dot h V]=0,\qquad \av{h\dot\Pi+\dot h\Pi}=0 .
\end{equation}
These express unit total thickness, zero mean velocity in volume
coordinates and periodicity of the vertical pressure.

Given a mass error $F$, a height error $G$ and a momentum error
$f=(f_1,f_2,f_3)$, with $[F]=[f]=0$, the system is
\begin{equation}\label{eq:layerlinear}
 \begin{aligned}
  &\partial_t\dot h+\partial_x(U\dot h+h\dot U)=F,\qquad
    \dot W-D\dot Z-\dot U Z_x=G,\\
  &(D+U_x)\dot U+\partial_x\dot Q=f_1+C_1,\qquad D\dot S=f_2+C_2,\\
  &D\dot W+\dot U W_x+\dot\Pi=f_3+C_3.
 \end{aligned}
\end{equation}
The terms $C_i=C_i(t,X)$ disappear under $P_0$. Write
$\mathcal L$ for the left side of \eqref{eq:layerlinear} with
$P_0$ applied to the three momentum equations and domain
\eqref{eq:linearnorm}.

\begin{proposition}\label{prop:linear}
Let $0<\sigma\leq1/8$. For $b_s$ sufficiently large there
is a linear operator $\mathcal T$ from
$g=(F,G,f)$ to variations satisfying \eqref{eq:linearnorm} such that
\[
 \begin{aligned}
  |\mathcal T g|_{k,\sigma}&\lesssim N^c|g|_{k+9,\sigma},\\
  |(\mathcal L\mathcal T-\Id)g|_{k,\sigma} &\lesssim N^{-2}|g|_{k+7,\sigma}.
 \end{aligned}
\]
Only the first horizontal momentum equation can have a nonzero
error. The operator acts separately at each $X$. At infinite
delay it preserves independence of $x$.
\end{proposition}

\begin{proof}
\emph{First horizontal velocity and thickness.}
We first ignore $\dot Q$. Let $u_p,h_p$ vanish in the past and
solve
\[
 (D+U_x)u_p=f_1,\qquad (D+U_x)h_p=F-\partial_x(h u_p) .
\]
Since $[F]=0$, the mean-free periodic primitive
$\partial_x^{-1}\av F$ exists. Take
\[
 M=(0,\partial_x^{-1}\av F)^\top -\av{(h_p,U h_p+h u_p)^\top} .
\]
Both terms have divergence $\av F$. Apply
Proposition~\ref{prop:response} with this $M$ and write
$H,V_1,q$ for its output. Take
\[
 \dot h=h_p+H,\qquad \dot U=u_p+V_1,\qquad \dot Q_x=\bar q-q .
\]
Then
\[
 \begin{aligned}
  \diver (\dot h,U\dot h+h\dot U)^\top&=F,\\
  \av{(\dot h,U\dot h+h\dot U)^\top}&=(0,\partial_x^{-1}\av F)^\top .
 \end{aligned}
\]
This enforces both normalizations, and
\[
 P_0\big((D+U_x)\dot U+\dot Q_x\big)-f_1=P_0\big((D+U_x)V_1-q\big).
\]

\emph{The remaining components.}
For a component $a$ with variation $b$ write
\[
 \mathcal F(a,b)=\begin{pmatrix}
  \av{h b+\dot h a}\\
  \av{U(h b+\dot h a)+h\dot U a}
 \end{pmatrix}.
\]
By the two mass equations, with divergence in $(t,x)$,
\begin{equation}\label{eq:componentflux}
 \diver\mathcal F(a,b)= \av{h(Db+\dot U a_x)+\dot h Da+F a}.
\end{equation}
Accordingly take
\[
 C_2=-[h f_2+F S],\qquad C_3=-[h f_3+F W].
\]
Solve $D\dot S=f_2+C_2$ from the past. Since $S_x=DS=0$,
the horizontal mean of \eqref{eq:componentflux} yields
\[
 \partial_t[h\dot S+\dot h S]=[h f_2+F S]+C_2=0 .
\]
The mean itself vanishes by decay.

By the height equation,
\[
 w_p=D\mathcal I\dot h+\dot U Z_x+G,\qquad \dot W=w_p+D\dot\theta .
\]
Since $\av h=1$ and $\av{hU}=0$,
\begin{equation}\label{eq:verticalcompat}
 \mathcal F(W,\dot W)=B_2\nabla\dot\theta+\mathcal F(W,w_p).
\end{equation}
Use Lemma~\ref{lem:cylinder} to solve
\[
 \diver\big(B_2\nabla\dot\theta+\mathcal F(W,w_p)\big) =\av{h f_3+F W}+C_3 .
\]
The right side has zero horizontal mean. Subtract the limit of
$\overline{\dot\theta}$ in the past, which exists by
\eqref{eq:elliptic}. The first flux component has zero horizontal
mean, hence $[h\dot W+\dot h W]=0$. Take
\[
 \dot\Pi=f_3+C_3-D\dot W-\dot U W_x.
\]
As $DW=-\Pi$, \eqref{eq:componentflux} yields
\[
 \av{h\dot\Pi+\dot h\Pi}=\av{h f_3+F W}+C_3-\diver\mathcal F(W,\dot W)=0 .
\]

\emph{Estimates.}
By Lemma~\ref{lem:transport} and Proposition~\ref{prop:response},
\[
 \begin{aligned}
  |u_p,h_p,M|_{k,\sigma}&\lesssim N^c|g|_{k+1,\sigma},\\
  |H,V_1,q,\dot U,\dot Q,\dot h,\dot S|_{k,\sigma} &\lesssim N^c|g|_{k+5,\sigma}.
 \end{aligned}
\]
The derivative in $w_p$ costs one additional order.
Lemma~\ref{lem:cylinder} costs two more for the translation,
whose mean we recover by integrating from the past using
$\rho(t)\leq\rho(r)$ for $r\leq t$. The term $D\dot W$ costs
one more for the pressure. Thus
\[
 \begin{aligned}
  |w_p,\mathcal F(W,w_p)|_{k,\sigma}&\lesssim N^c|g|_{k+6,\sigma},\\
  |\dot\theta,\nabla\dot\theta,\dot W|_{k,\sigma} &\lesssim N^c|g|_{k+8,\sigma},\\
  |\dot\Pi|_{k,\sigma}&\lesssim N^c|g|_{k+9,\sigma}.
 \end{aligned}
\]
The only residual satisfies
\[
 |P_0((D+U_x)V_1-q)|_{k,\sigma} \lesssim N^c L^{-1}|g|_{k+7,\sigma}.
\]
Fix $b_s>\max(2b_v,c+2)$. All operations act separately at
each $X$. At infinite delay the coefficients are independent of
$x$. Both the transport inverse and the elliptic projection then
commute with horizontal translations and preserve this property.
\end{proof}

\section{Localization of the accelerating flow}\label{sec:localization}

We insert the accelerating flow of Section~\ref{sec:layers}
into a field that already contains the incoming shear. To retain
its oscillations in height, we estimate the \emph{change} in the
equations before evaluating the profiles at physical positions.

\subsection{Differentiation on a graph}\label{sub:graphs}
Here and in Sections~\ref{sec:waves} and~\ref{sec:preparation}
the angle is the unique real root of $\Psi(t,x,\xi)=0$, where
$\Psi+\xi$ is periodic and $H=-\Psi_\xi>0$. For periodic
velocity $U$ and pressure $P$, write at fixed angle
\[
 D=\partial_t+U\cdot\nabla,\quad L=\nabla\Psi,\quad E=D\Psi,\quad
    E_H=\partial_t H+\diver(HU),\quad P_\xi=H\Pi .
\]
A superscript $\mathrm{phys}$ denotes differentiation after substitution.
The chain rule and $E_\xi=L\cdot U_\xi-DH$ yield
\begin{equation}\label{eq:graphchain}
 \nabla^{\rm phys}=\nabla+\frac LH\partial_\xi,\qquad
    D^{\rm phys}=D+\frac EH\partial_\xi,\qquad \diver^{\mathrm{phys}}U=\frac{E_H+\partial_\xi E}{H}.
\end{equation}
In particular a path of $U+b$ stays on the graph when
$\dot\xi=(E+L\cdot b)/H$.

For $G=\nabla^{\rm phys}P=\nabla P+\Pi L$ and any vector
profile $f$, the product rule and $L_\xi=-\nabla H$ yield
\begin{equation}\label{eq:graphmean}
 \begin{aligned}
  H G&=\nabla(HP)+\partial_\xi(P L),\\
  H D f&=\partial_t(Hf)+\diver(Hf\otimes U)-E_H f .
 \end{aligned}
\end{equation}
Also $G_\xi=\nabla(H\Pi)+\Pi_\xi L-\Pi\nabla H=H\nabla\Pi+\Pi_\xi L$.
Thus the pressure Hessian is
\begin{equation}\label{eq:graphhessian}
 \begin{aligned}
  (D_x^{\rm phys})^2P&=D_xG+\nabla\Pi\otimes L+\frac{\Pi_\xi}{H}L\otimes L,\\
  D_xG&=D_x^2P+\Pi D_x^2\Psi+L\otimes\nabla\Pi .
 \end{aligned}
\end{equation}

\subsection{Coordinates and unknowns}
Use fixed orthonormal axes in a frame translating at constant
velocity. For time $t$ and position $x$ in the units of
\eqref{eq:units}, take the lengths in Table~\ref{tab:lengths} and write
\begin{equation}\label{eq:fast}
 \tau=\alpha t/r_h,\qquad y=x_1/r_h,\qquad X=x/r,\qquad
    \ell=r_v/r_h=N^{-b},\qquad \delta_h=r_h/r=\ell^4 .
\end{equation}
Here $\tau,y$ replace $t,x$ of
Sections~\ref{sec:hydro}--\ref{sec:linear}. Treat $y,\zeta,X$
as independent variables, with periods $2\pi,2$ in $y,\zeta$.
At fixed $\tau,X$ the averages are
\[
 \bar f=\frac1{2\pi}\int_\T f\dd y,\qquad \av f=\frac12\int_0^2
    f\dd\zeta,\qquad [f]=\overline{\av f}.
\]

For a thickness $h>0$ with $\av h=1$ and a translation $\theta$
independent of $\zeta$, recover the vertical label from
\begin{equation}\label{eq:layergraph}
 x_3/r_v=\Theta(\tau,y,\zeta,X),\qquad \Theta=\zeta+\theta+\mathcal I(h-1).
\end{equation}
By the definition of $\mathcal I$ in Section~\ref{sec:linear},
$\Theta_\zeta=h$ and $\Theta(\zeta+2)=\Theta(\zeta)+2$.
Thus \eqref{eq:layergraph} determines a unique real $\zeta$ at
each physical point.

Measure velocity and pressure in units of $\alpha,\alpha^2$.
Their means $u_m,p_m$ depend only on $\tau,X$, with
$\diver_X u_m=0$. The vertical measure at fixed $\tau,y,X$ is
$\dd\Theta=h\dd\zeta$. To impose the corresponding weighted
mean conditions we start with a profile subject to linear constraints,
\begin{equation}\label{eq:profile}
 \begin{aligned}
  R&=(h-1,v,\theta,\pi_0,Q),\\
  \av{h-1}&=0,\qquad [v]=0,\qquad \av{\pi_0}=0,\qquad \bar Q=0 .
 \end{aligned}
\end{equation}
Here $Q$ is independent of $\zeta$. The velocity fluctuation
$V=(U,B,W)$, vertical pressure derivative $\Pi$, pressure
primitive $P$ and total fields $V_T,p_T$ are
\begin{equation}\label{eq:profilesub}
 \begin{aligned}
  V&=v-[hv],\qquad \Pi=\pi_0-\av{h\pi_0},\\
  P&=\mathcal I(h\Pi)-\av{h\mathcal I(h\Pi)},\qquad L_\ell=\diag(1,1,\ell),\\
  V_T&=u_m+L_\ell V,\qquad p_T=p_m+Q+\ell^2 P .
 \end{aligned}
\end{equation}
Since $\av h=1$, we have
\[
 [hV]=0,\qquad \av{h\Pi}=\av{hP}=0,\qquad P_\zeta=h\Pi,
    \qquad [hV_T]=u_m,\quad [hp_T]=p_m .
\]
The factor $\ell$ in the vertical velocity corresponds to the
length $r_v=\ell r_h$. In the vertical momentum equation
$(\ell h)^{-1}\partial_\zeta(\ell^2P)=\ell\Pi$ has the same factor.

\subsection{Equations before substitution}
At fixed $\zeta$ write
\[
 \nabla_s=\mathbf{e}_1\partial_y+\delta_h\nabla_X,\qquad
    D=\partial_\tau+V_T\cdot\nabla_s,\qquad P_0 f=f-[f].
\]
The errors in thickness, height, fluctuating velocity and mean
velocity are
\begin{equation}\label{eq:profilesystem}
 \begin{aligned}
  E_h&=\partial_\tau h+\nabla_s\cdot(hV_T),\qquad E_\theta=W+(u_m)_3/\ell-D\Theta ,\\
  E_v&=P_0\Big(DV+\delta_h L_\ell^{-1}((L_\ell V)\cdot\nabla_X)u_m
    +\Pi\mathbf{e}_3\\
  &\quad+L_\ell^{-1}\big(\nabla_s Q+\ell^2(\nabla_s P-\Pi\nabla_s\Theta)\big)\Big),\\
  E_m&=\partial_\tau u_m+ \delta_h\big(\diver_X(u_m\otimes u_m+\mathcal R)+\nabla_X p_m\big),
    \qquad \mathcal R=[h L_\ell V\otimes L_\ell V] .
 \end{aligned}
\end{equation}
Here $\mathcal R$ is the stress of the fluctuations,
\[
 [hV_T\otimes V_T]=u_m\otimes u_m+\mathcal R,\qquad [E_h]=\delta_h\diver_X u_m=0 .
\]
No derivative in $\zeta$ occurs in \eqref{eq:profilesystem}.

Apply \eqref{eq:graphchain} in units $\tau,x/r_h$ with
$\xi=\zeta$, velocity $V_T$ and
\[
 \Psi=X_3/(\delta_h\ell)-\Theta,\qquad M_v=\nabla_s\Psi=\mathbf e_3/\ell-\nabla_s\Theta .
\]
Thus $H=h$, $E=E_\theta$ and $E_H=E_h$. After substitution,
\begin{equation}\label{eq:layergrad}
 \begin{aligned}
  r_h\diver_x V_T&=(E_h+\partial_\zeta E_\theta)/h,\\
  G=r_h\nabla_x p_T&=\nabla_s(p_m+Q)+\ell^2(\nabla_s P+\Pi M_v).
 \end{aligned}
\end{equation}
By \eqref{eq:graphmean} with $\av{hP}=0$ and $f=V_T$ we have
$[hG]=\delta_h\nabla_X p_m$ and the first identity below. For
the second, use $P_0(Du_m)=\delta_h P_0(((L_\ell V)\cdot\nabla_X)u_m)$.
\begin{equation}\label{eq:layererror}
 [h(DV_T+G)]=E_m-[E_h V_T],\qquad P_0(DV_T+G)=L_\ell E_v .
\end{equation}
Since $f=[hf]+P_0 f-[hP_0 f]$, the momentum error in units
of $\alpha^2/r_h$ is
\[
 DV_T+G+\frac{E_\theta}{h}\partial_\zeta V_T =E_m-[E_h
    V_T]+L_\ell\left(E_v-[hE_v]+\frac{E_\theta}{h}\partial_\zeta V\right).
\]

By \eqref{eq:graphhessian} the scaled pressure Hessian is
\begin{equation}\label{eq:physicalH}
 \begin{aligned}
  H_T=r_h^2\nabla_x^2 p_T&=\nabla_s^2(p_m+Q)+\ell^2\big(\nabla_s^2P-\Pi\nabla_s^2\Theta\\
  &\quad+M_v\otimes\nabla_s\Pi+\nabla_s\Pi\otimes M_v
    +(\Pi_\zeta/h)M_v\otimes M_v\big).
 \end{aligned}
\end{equation}
This is the Hessian of $\alpha^2p_T$ multiplied by $(r_h/\alpha)^2$.
Since $\ell M_v=\mathbf{e}_3-\ell\nabla_s\Theta$, the last term
accounts for $H_{33}$ in \eqref{eq:layerH}.

\subsection{The localization proposition}
Let $\mathcal O\subset\R^3$ be open of finite measure and
$\mathcal K\subset\mathcal O$ compact, with $\overline B_3$
in the interior of $\mathcal K$.
On $[-J_p,0]$, $J_p=(\log N)^2$, take a profile $R_b$ as in
\eqref{eq:profile} on $\mathcal O$ and mean fields $u_b,p_b$
on $\R^3$, with $\diver_X u_b=0$. Assume these fields are smooth,
independent of $y$, with all derivatives of $R_b,u_b$ bounded
for fixed $N$.

Use \eqref{eq:scalednorm} with $\tau,y$ in place of $t,x$.
A region after a semicolon restricts the supremum in $X$.
For changes of mean fields use
\[
 |f|_{j,\sigma}^{\,g}=|f|_{j,\sigma} +|\mathcal O|^{-1/2}\max_{|I|\leq j}\sup_\tau\ee^{-\sigma\tau}\|D_I
    f\|_{L^2_X}.
\]
Assume $v_b=\pi_{0,b}=0$ and $h_b=h_b(\zeta)$ on
$\mathcal O\setminus\mathcal K$. In this region $Q_b=0$
by independence of $y$. Extend the velocity and pressure
fluctuations and their stress by zero outside $\mathcal O$.

Write $R_-=(0,(S,S,0),0,0,0)$ for the incoming shear.
Through the finite orders $j$ used below assume
\begin{equation}\label{eq:baseconditions}
 \begin{aligned}
  |R_b|_{j,0;\,\mathcal O}+|u_b|_{j,0}&\leq C_j N^{c_0},\qquad h_b\geq N^{-c_0},\\
  |R_b-R_-,L_\ell^{-1}u_b|_{j,0;\,|X|\leq3}&\leq C_j N^{c_0}\ell .
 \end{aligned}
\end{equation}
Section~\ref{sec:matching} verifies these assumptions.
For the model of Section~\ref{sec:layers} with delay
\eqref{eq:delay}, $Z-\zeta$ is odd so $\theta=0$. Hence
\eqref{eq:exactmass} and \eqref{eq:meanzero} yield the profile
\[
 R_p=(h-1,P_0V,0,\Pi-\av\Pi,p-\bar p).
\]
Since $R_p=R_-$ for $|X|\geq1$, the first approximation
$R_0=R_b+R_p-R_-$ agrees with $R_b$ there.

\begin{proposition}\label{prop:localization}
For $b$ sufficiently large the following holds for every fixed
order $j$ and power $d_0>0$.
For $N$ large there are smooth fields $R,u_m,p_m$ agreeing with
$R_b,u_b,p_b$ through $\tau=-J_p+1$, such that for $\sigma=1/8$
\begin{enumerate}
\item We have $h\geq N^{-c}$ and
$|R-R_0|_{j,\sigma;\,\mathcal O}\lesssim N^c\ell$.
On $\mathcal O\setminus\mathcal K$ only $\theta$ can change
in the profile. Only $|X|\leq1$ can have nonconstant modes in $y$.
\item The mean fields satisfy
\begin{equation}\label{eq:meanest}
 |u_m-u_b|_{j,\sigma}^{\,g}\lesssim N^c\delta_h,\qquad
    |\nabla_X(p_m-p_b)|_{j,\sigma}^{\,g}\lesssim N^c .
\end{equation}
\item The changes in $E_h,E_\theta,E_v$ on $\mathcal O$ and
in $E_m$ in the global norm are at most $N^{-d_0}$ at order
$j$ and rate zero.
\end{enumerate}
Only finitely many orders of the hypotheses are required. The
exponent $c$ is independent of $j,d_0,b$ for fixed $c_0$.
\end{proposition}

\begin{proof}
Extend $R_b,u_b$ to the past by a smooth change of time into
$[-J_p,0]$ equal to the identity on $[-J_p+1,0]$ and constant
before $-J_p$. Use a fixed transition translated by $-J_p$.
The normalized bounds persist since $\rho$ is comparable to
$N^{-b_v}$ for $\tau\leq-J_p+1$. Only changes in pressure will
enter the construction.

\emph{Mean velocity.}
Write $u_m=u_b+\ell^2 m$ with $\diver_X m=0$. The increment
of $(u_m)_3/\ell$ in $E_\theta$ is $\ell(m\cdot\mathbf{e}_3)$.
Use the projections $\PP_X=\Id-\QQ_X$ and
$\QQ_X=\nabla_X\Delta_X^{-1}\diver_X$. At each step write
\begin{equation}\label{eq:meanupdate}
 \begin{aligned}
  \mathcal S&=u_m\otimes u_m-u_b\otimes u_b+\mathcal R-\mathcal R_b,\\
  \nabla_X(p_m-p_b)&=-\QQ_X\diver_X\mathcal S,\\
  z&=\ell^{-2}(E_m-E_m^b)=\partial_\tau m+\ell^2\PP_X\diver_X\mathcal S .
 \end{aligned}
\end{equation}
Here and below a superscript $b$ denotes the errors of the given
fields. The last identity uses $\delta_h=\ell^4$. We may take
$p_m-p_b=-\Delta_X^{-1}\diver_X\diver_X\mathcal S$.

The projections commute with $D_I$ and are contractions on
$L^2_X$. For the supremum estimate use the Newtonian kernels
$G,G_s$ of \eqref{eq:kernelparts} with $s=\lambda_X$.
For a matrix field $A$,
\[
 \begin{aligned}
  -\QQ_X\diver_X A&=\nabla(G-G_s)*\diver_X\diver_X A
    +\sum_{i,j}\partial_i\partial_j\nabla G_s*A_{ij},\\
  \|\QQ_X\diver_X A\|_\infty&\lesssim s\|\nabla_X^2 A\|_\infty+s^{-1}\|A\|_\infty .
 \end{aligned}
\]
Thus in the global norm,
\[
 |\PP_X\diver_X A,\QQ_X\diver_X A|_{j,\sigma}^{\,g}
    \lesssim\lambda_X^{-1}|A|_{j+2,\sigma}^{\,g},\qquad \left|\int_{-\infty}^\tau
    z(s)\dd s\right|_{j,\sigma}^{\,g}\lesssim_\sigma |z|_{j,\sigma}^{\,g}
\]
for $\sigma>0$. In the second estimate use $\rho(\tau)\leq\rho(s)$
for $s\leq\tau$, or differentiate the integral first when there
is a time derivative. For $\mathcal R-\mathcal R_b$ the local norm suffices by the
volume normalization. For the remaining terms use
\[
 u_m\otimes u_m-u_b\otimes u_b =\ell^2(m\otimes u_m+u_b\otimes m),
\]
so the global $L^2_X$ factor always falls on a mean correction.

\emph{The profiles.}
Along with the divergence-free error $z$ use
\[
 F=(E_h-E_h^b,E_\theta-E_\theta^b,E_v-E_v^b).
\]
Its first and third components have zero double mean by
\eqref{eq:profilesystem}.

At zero mean velocity retain the leading terms
\[
 \mathcal A(R)=
 \begin{pmatrix}
  \partial_\tau h+\partial_y(hU)\\
  W-(\partial_\tau+U\partial_y)\Theta\\
  P_0\big((\partial_\tau+U\partial_y)V+Q_y\mathbf{e}_1+\Pi\mathbf{e}_3\big)
 \end{pmatrix}.
\]
Differentiating \eqref{eq:profilesub} yields \eqref{eq:linearnorm}.
Conversely the profile variations are recovered by
\[
 \dot v=P_0\dot V,\qquad \dot\pi_0=\dot\Pi-\av{\dot\Pi}.
\]
In these variables $\mathrm d\mathcal A(R_p)=\mathcal L$
by \eqref{eq:layerlinear}. We use the approximate inverse
$\mathcal T$ of Proposition~\ref{prop:linear}.

To obtain $\dot R$, apply $\mathcal T$ to $F$ and change
only the translation,
\begin{equation}\label{eq:columnheight}
 \dot\theta\ \mapsto\ \dot\theta-\int_{-\infty}^\tau
    \big[(h_b-1)\dot v_3+\dot h(v_b)_3\big](s,X)\dd s .
\end{equation}
On $|X|>1$ the initial profiles are independent of $y$ and
$\mathcal T$ preserves this property by the infinite delay there.
For such profiles $[f]=\av f$, $P_0\Pi=\pi_0$ and
\[
 \mathcal A(R)=\big(\partial_\tau h,\, v_3-[hv_3]-\partial_\tau\Theta,\,
    \partial_\tau v+\pi_0\mathbf e_3\big).
\]
Changing the reference from $R_p=R_-$ to $R_0=R_b$ changes only
the second component of the linearization, by
$-[(h_b-1)\dot v_3+\dot h(v_b)_3]$. The negative time derivative
of the added translation cancels this term.

On $|X|\leq1$ use the full projection
$P_0\Pi=\pi_0-\av{h\pi_0}+[h\pi_0]$. By \eqref{eq:baseconditions},
$R_0-R_p=R_b-R_-=O(N^c\ell)$, so all coefficient differences
in the linearization are $O(N^c\ell)$. The added translation is
independent of $y$ and enters only through its time derivative,
whose coefficients satisfy the same bound. Hence for $\sigma=1/8$,
\begin{equation}\label{eq:columnidentity}
 |\mathrm d\mathcal A(R_0)\dot R-\mathcal L\mathcal T F|_{j,\sigma}
    \lesssim N^c\ell\,|\mathcal T F|_{j+1,\sigma}.
\end{equation}

On $\mathcal O\setminus\mathcal K$, if only $\theta$ and the
mean have changed, $h=h_b(\zeta)$ and $V=\Pi=Q=0$.
Thus $F=(0,G,0)$ with $G$ independent of $y,\zeta$.
The proof of Proposition~\ref{prop:linear} then yields $w_p=G$,
$\mathcal F(W,w_p)=(G,0)^\top$, $C_3=0$ and only the variation
$\dot\theta=-\int_{-\infty}^\tau G(s,X)\dd s$. Hence
\eqref{eq:columnheight} leaves it unchanged. The fluctuations
remain zero throughout this region.

\emph{One update.}
Starting from $(R_0,0)$, repeat
\begin{equation}\label{eq:profileupdate}
 R^+=R-\dot R,\qquad m^+=m-\int_{-\infty}^\tau z(s)\dd s
    =-\ell^2\int_{-\infty}^\tau\PP_X\diver_X\mathcal S(s)\dd s .
\end{equation}
In particular $m$ remains divergence-free and decays in the past.
Use superscript $+$ for the resulting fields and subscript $i$
after $i$ updates. Use local norms on profiles, global norms on
mean corrections and the sum on pairs. We claim
\begin{align}
 |F_0,z_0|_{j,\sigma}&\lesssim N^c\ell,\label{eq:firstprofile}\\
 |\dot R,z|_{j+2,\sigma}&\lesssim N^c|F,z|_{j+11,\sigma},\label{eq:profileinverse}\\
 |F^+,z^+|_{j,\sigma} &\lesssim \Big(N^{-2}+N^c\big(\ell+|R-R_0,m,\dot R,z|_{j+2,\sigma}\big)\Big)
    |F,z|_{j+11,\sigma}.\label{eq:profilediff}
\end{align}
In \eqref{eq:profilediff} assume $|R-R_0,m,\dot R,z|_{j+2,\sigma}\leq1$.

By \eqref{eq:profilesub} and \eqref{eq:profilesystem},
$F$ uses only products, averages, periodic integration
and at most one ordinary derivative. The term $(u_b)_3/\ell$
cancels in differences. The remaining coefficients satisfy
\[
 \begin{aligned}
  D&=\partial_\tau+U\partial_y+ ((u_b+\ell^2m)\cdot\mathbf{e}_1)\partial_y+\delta_h
    V_T\cdot\nabla_X,\\
  \delta_h\|L_\ell^{-1}\|&=\ell^3,\qquad \ell^2\|L_\ell^{-1}\|=\ell .
 \end{aligned}
\]
The term $(u_b)_1\partial_y$ has a small coefficient on
$|X|\leq1$ by \eqref{eq:baseconditions} and vanishes elsewhere
on our profiles.

The identities \eqref{eq:exactmass}, \eqref{eq:layervel} and
$\Pi=-DW$, together with the final bounds of Section~\ref{sec:layers},
yield
\[
 \mathcal A(R_p)=\mathcal A(R_-)=0,\qquad |R_p-R_-|_{j+1,1/2}\lesssim N^c .
\]
In the difference
$\mathcal A(R_0)-\mathcal A(R_b)-\mathcal A(R_p)+\mathcal A(R_-)$
each term contains factors from both $R_b-R_-$ and $R_p-R_-$,
possibly differentiated. The latter is supported in $|X|\leq1$.
Thus the preceding coefficient bounds yield
\[
 \begin{aligned}
  |F_0|_{j,\sigma} &\lesssim N^c\big(\ell+|R_b-R_-,u_b|_{j+1,0;\,|X|\leq1}\big)
    |R_p-R_-|_{j+1,\sigma}\\
  &\lesssim N^c\ell .
 \end{aligned}
\]
Together with \eqref{eq:meanupdate}
this yields \eqref{eq:firstprofile}. Estimate \eqref{eq:profileinverse}
follows from Proposition~\ref{prop:linear} since the inverse costs
nine derivatives and \eqref{eq:columnheight} costs none.

For \eqref{eq:profilediff}, take the difference of the two
stress updates. By \eqref{eq:meanupdate},
\[
 |z^+|_{j,\sigma}^{\,g} =\ell^2|\PP_X\diver_X(\mathcal S^+-\mathcal S)|_{j,\sigma}^{\,g}
    \lesssim N^c\ell^2|\dot R,z|_{j+2,\sigma}.
\]
For the profile,
\[
 |F^+-F+\mathrm d\mathcal A(R_0)\dot R|_{j,\sigma}
    \lesssim N^c\big(\ell+|R-R_0,m,\dot R,z|_{j+1,\sigma}\big)
    |\dot R,z|_{j+1,\sigma}.
\]
Indeed each term contains an increment. In the leading
polynomial $\mathcal A$, the linear term at $R_0$ cancels,
leaving another factor from $R-R_0$ or $\dot R$. All other
terms gain $\ell$ by the coefficient bounds above, including
the change $-\ell\int_{-\infty}^\tau z_3(s)\dd s$ in the height equation. By
\eqref{eq:columnidentity} and Proposition~\ref{prop:linear},
\[
 |\mathrm d\mathcal A(R_0)\dot R-F|_{j,\sigma}
    \lesssim N^c\ell\,|\mathcal T F|_{j+1,\sigma} +N^{-2}|F|_{j+7,\sigma}.
\]
Combining these bounds with \eqref{eq:profileinverse} yields
\eqref{eq:profilediff}.

\emph{Iteration.}
The exponent $c$ in \eqref{eq:firstprofile}--\eqref{eq:profilediff}
is independent of $b$ and the derivative order. Increase
it so that $c\geq c_0$ and the thickness in $R_p$ is at least
$N^{-c}$. Fix $b>3c+2$.
For output order $j$ and $i_0\geq1$ updates we claim, for
$0\leq i\leq i_0$,
\begin{equation}\label{eq:profilegain}
 |F_i,z_i|_{j_i,\sigma}\lesssim_i N^{c-2i}\ell,\qquad j_i=j+11(i_0-i).
\end{equation}
The initial bound is \eqref{eq:firstprofile}. For $i<i_0$,
\eqref{eq:profileinverse} yields
\[
 |\dot R_i,z_i|_{j_{i+1}+2,\sigma} \lesssim N^c|F_i,z_i|_{j_i,\sigma}.
\]
Through order $j_{i+1}+2$ the sum of the increments in
\eqref{eq:profileupdate}, including this one, is therefore
$O_i(N^{2c}\ell)=o(N^{-c})$. Since $R_0=R_b$ outside $|X|\leq1$
and $R_0-R_p=R_b-R_-$ inside, the thickness stays above
$\tfrac12 N^{-c}$ by \eqref{eq:baseconditions}.
Since $N^{3c}\ell\leq N^{-2}$, \eqref{eq:profilediff} yields
\[
 |F_{i+1},z_{i+1}|_{j_{i+1},\sigma} \lesssim_i N^{-2}|F_i,z_i|_{j_i,\sigma},
\]
establishing \eqref{eq:profilegain}.

At $i=i_0$ we have $j_{i_0}=j$ and $E_m-E_m^b=\ell^2 z_{i_0}$.
Choose $i_0$ with $b-c+2i_0>d_0$. Including the two derivatives for the
initial mean error, the required input order is at most
\[
 j_0+2=j+2+11i_0 .
\]

Summing the increments at rate $\sigma$ yields
$|R_{i_0}-R_0|_{j,\sigma}\lesssim N^{2c}\ell$.
For \eqref{eq:meanest} use \eqref{eq:profileupdate} for the velocity
and \eqref{eq:meanupdate} for the pressure. Since the last increment
is controlled through order $j+2$, both $\mathcal S_{i_0-1}$ and
$\mathcal S_{i_0}$ are bounded at that order by a fixed power
of $N$ at rate $\sigma$. The projected divergence estimates yield
\eqref{eq:meanest} with the factor $\ell^4=\delta_h$ for the velocity.

\emph{Return to the given fields.}
Multiply the changes in profile, mean velocity and pressure by a
smooth cutoff $\mu(\tau)$ increasing from zero to one on
$[-J_p+1,-J_p+2]$, and add them to the original fields. On this
strip every term in the error differences contains a change or
a derivative of one. Thus even after differentiating the cutoff
the errors at rate zero are
\[
 O\big(N^c\ee^{-\sigma(J_p-2)}\big)=o(N^{-d_0})
\]
in the stated norms. For the profile estimate on the whole interval
use
\[
 R-R_0=\mu(R_{i_0}-R_0)-(1-\mu)(R_p-R_-).
\]
The first term uses only times when the extended and original
data agree. At rate $\sigma$ the second is bounded by
$C N^c\ee^{-(1/2-\sigma)(J_p-2)}$ since $R_p-R_-$ decays
at rate $1/2$. Interpolation preserves the linear constraints
and positivity of the thickness.
\end{proof}

\section{Two growing oscillations}\label{sec:rays}

We now construct the incoming shear of Section~\ref{sec:localization}.
Through Section~\ref{sec:matching} we use \eqref{eq:units} with
hats omitted unless specified otherwise. Thus $t\in[-a_0,0]$
and $\tau=t/\eps$ on the growth interval \eqref{eq:window}.
In this section a dot denotes differentiation along a particle
in $t$ and a prime differentiation in $\tau$.

\subsection{Wave vector and velocity}
Let $u$ be the background velocity and $M=Du$ its gradient.
For a transported phase $\phi$ and wave vector $m=\nabla\phi$,
\[
 \dot\phi=0,\qquad \dot m=\nabla\dot\phi-M^\top m=-M^\top m .
\]
For velocity and pressure perturbations
$\delta u=v\sin(k\phi)$, $\delta p=-k^{-1}q_v\cos(k\phi)$,
the linearized equations have left hand sides
\[
 \begin{aligned}
  \diver\delta u&=k(m\cdot v)\cos(k\phi)+(\diver v)\sin(k\phi),\\
  \dot{\delta u}+M\delta u+\nabla\delta p &=(\dot v+Mv+mq_v)\sin(k\phi)-k^{-1}\nabla q_v\cos(k\phi).
 \end{aligned}
\]
Equating the leading terms with forcing $f\sin(k\phi)$ yields
\begin{equation}\label{eq:ray}
 \dot m=-M^\top m,\qquad \dot v+Mv+m q_v=f,\qquad m\cdot v=0,\qquad
    q_v=\frac{m\cdot f-2m\cdot Mv}{|m|^2}.
\end{equation}
Indeed the constraint determines the pressure by
$0=\dot m\cdot v+m\cdot\dot v=m\cdot f-2m\cdot Mv-|m|^2q_v$.
A solution with $f=0$ is called a ray,
cf.\ \cite{FV,LH} and \cite[(2.4)]{OAI}.

Along the central particle the first oscillation adds a fixed
multiple of $v_a\otimes m_a$ to the gradient in \eqref{eq:frame}.
We vary the terminal wave vector of the second oscillation to
reverse the sign of a transverse entry while retaining growth.
Fix $\nu>0$ small independently of $K$ and take
\begin{equation}\label{eq:terminalangles}
 c_a=\tfrac14,\qquad s_a=\sqrt{1-c_a^2},\qquad \tfrac65\nu
    s_a\leq s_b\leq2\nu s_a,\qquad c_b=\sqrt{1-s_b^2}.
\end{equation}
The same choice $c_a=1/4$ will ensure the sign of a weight
in Lemma~\ref{lem:rank}.

Take a first ray $(m_a,v_a)$ for $M$ on $-J\leq\tau\leq0$ and
a second one $(m_b,v_b)$ on $-J+1\leq\tau\leq0$ for
\begin{equation}\label{eq:secondgradient}
 M_b=M+\nu\eps^{-2}v_a\otimes m_a+O(K^{-5}).
\end{equation}
The two terminal wave vectors are
\[
 m_a(0)=c_a P(0)+s_a R(0),\qquad m_b(0)=c_b P(0)+s_b R(0).
\]
In the frame $(P,Q,R)$ use the dual scalings
\[
 S_\eps=\diag(\eps,1,\eps),\qquad T_\eps=\eps S_\eps^{-1},
    \qquad m=T_\eps\widetilde m,\qquad v=S_\eps\widetilde v .
\]
Group the $P,R$ components together and list them first,
\[
 \widetilde m=(z,\sigma),\qquad \widetilde v=(r,V),\qquad
    V=Q\cdot v,\qquad m\cdot v=\eps(z\cdot r+\sigma V).
\]
Thus $(z,\sigma)$ denotes $(z_1,\sigma,z_2)$ in frame order,
and similarly for $(r,V)$. With $z^\perp=(-z_2,z_1)$ and
$T_z=z^\perp/|z|$, use the two tangent coordinates $k_v=T_z\cdot r$
and $V$. For each ray impose
\begin{equation}\label{eq:entryline}
 r=k_v T_z-\frac{\sigma V}{|z|^2}z,\qquad k_v(\tau_i)=\sqrt2
    V(\tau_i),\qquad V(0)=1 ,
\end{equation}
where $\tau_i=-J$ for the first ray and $\tau_i=-J+1$ for
the second.

\begin{proposition}\label{prop:rays}
For each sufficiently small $\nu>0$ and all sufficiently large
$K$ depending on $\nu$, the two rays exist and satisfy the
following estimates uniformly in $s_b$ in \eqref{eq:terminalangles}.
\begin{enumerate}
\item For both rays, with $M_*$ denoting the corresponding gradient,
\begin{equation}\label{eq:raybounds}
 |m|\sim1,\qquad |v|\sim V>0,\qquad m\cdot M_*v\sim V,\qquad c\leq(\log V)'\leq C .
\end{equation}
\item For the terminal frame
$P_f=m_b(0)$, $Q_f=v_b(0)/|v_b(0)|$, $N_f=P_f\times Q_f$ we have
\begin{equation}\label{eq:transversesign}
 P_f\cdot M_b(0)Q_f\geq\tfrac12,\qquad N_f\cdot M_b(0)Q_f
 \begin{cases}
  <-s_b/8&\text{if }s_b=\tfrac65\nu s_a,\\
  >s_b/8&\text{if }s_b=2\nu s_a .
 \end{cases}
\end{equation}
\end{enumerate}
The constants in \eqref{eq:raybounds} may depend on $\nu$.
\end{proposition}

Section~\ref{sub:wavesign} uses the sign of $m\cdot M_*v$ to
control the pressure Hessian. The opposite signs in
\eqref{eq:transversesign} will allow us to cancel the transverse
entry by varying $s_b$.

\subsection{Equations in the moving frame}
In the order $(P,Q,R)$ let $\mathcal S$ have columns
$\dot P,\dot Q,\dot R$ expressed in that frame. Define
\[
 \mathcal D=\eps S_\eps^{-1} M_* S_\eps,\qquad \mathcal W=\eps
    S_\eps^{-1}\mathcal S S_\eps .
\]
By \eqref{eq:frame} and skew symmetry,
\[
 \mathcal W=
 \begin{pmatrix}
  0&B_{PQ}&\eps B_{PR}\\
  -\eps^2 B_{PQ}&0&\eps^2 B_{RQ}\\
  -\eps B_{PR}&-B_{RQ}&0
 \end{pmatrix}.
\]
For $M_*=M$ we have $\mathcal D_{QP}=\eps^2(G+B_{QP}+E_{QP})$,
$\mathcal D_{PQ}=B_{PQ}+E_{PQ}$ and $\mathcal D_{RQ}=B_{RQ}+E_{RQ}$.
Since $(\log K)^{-30}=J^{-20}$, \eqref{eq:framebounds} yields
\begin{equation}\label{eq:scaledframe}
 \mathcal D=
 \begin{pmatrix}
  0&1&0\\1&0&0\\0&0&0
 \end{pmatrix}+O(J^{-20}),\qquad
 \mathcal W=
 \begin{pmatrix}
  0&1&0\\0&0&0\\0&0&0
 \end{pmatrix}+O(J^{-20}).
\end{equation}
For $M_*=M_b$, \eqref{eq:secondgradient} adds
$\nu\widetilde v_a\otimes\widetilde m_a+O(K^{-5})$ to
$\mathcal D$, since $S_\eps m_a=\eps\widetilde m_a$.

Differentiating the moving components subtracts $\mathcal S$
from the evolution matrices. Since $\mathcal S^\top=-\mathcal S$,
the resulting matrices for $m,v$ before the pressure term are
$-(M_*-\mathcal S)^\top$ and $-(M_*+\mathcal S)$, respectively.
Using $T_\eps S_\eps=\eps\Id$ in \eqref{eq:ray} with $f=0$ yields
\begin{equation}\label{eq:raymoving}
 \begin{aligned}
  \widetilde m'&=-(\mathcal D-\mathcal W)^\top\widetilde m,\\
  \widetilde v'&=-(\mathcal D+\mathcal W)\widetilde v+ 2 T_\eps^2\widetilde m\,
    \frac{\widetilde m\cdot\mathcal D\widetilde v}{|T_\eps\widetilde m|^2}.
 \end{aligned}
\end{equation}
Here $\widetilde m\cdot\mathcal D\widetilde v=m\cdot M_*v$ and
$|T_\eps\widetilde m|^2=|z|^2+\eps^2\sigma^2$. The right hand
sides thus extend smoothly to $\eps=0$ for $|z|$ bounded below.

\subsection{Growth and change of sign}

\begin{proof}[Proof of Proposition~\ref{prop:rays}]
\emph{Model equations.}
On the same intervals and with the same data, omit the errors
in \eqref{eq:scaledframe} and \eqref{eq:secondgradient} and
take $\eps=0$ in \eqref{eq:raymoving}.
In the grouped coordinates write
\[
 A=(c_a,s_a),\qquad B_*=(c_b,s_b),\qquad e=(1,0),\qquad E_*=\ee^{\sqrt2 s_a\tau}.
\]
For the first ray $z'=-e\sigma$, $\sigma'=0$, whence
$z_a=A$ and $\sigma_a=0$. The pressure term is parallel to
$(A,0)$. Projecting onto $T_A$ and $Q$ yields
\[
 k_v'=2s_a V,\qquad V'=s_a k_v,\qquad V_a=E_*,\qquad r_a=\sqrt2 A^\perp E_* ,
\]
where \eqref{eq:entryline} selects the growing solution.

For the second ray,
\begin{equation}\label{eq:deformation}
 \begin{aligned}
  (\mathcal D-\mathcal W)(r,V) &=(0,e\cdot r)+\nu E_*(A\cdot r)(\sqrt2 A^\perp,1),\\
  (\mathcal D+\mathcal W)(r,V) &=(\mathcal D-\mathcal W)(r,V)+(2Ve,0).
 \end{aligned}
\end{equation}
The first line and the terminal data imply $\sigma=0$ and
$z'=-\nu\sqrt2 E_*(A^\perp\cdot z)A$. Thus
\[
 d_0=s_a c_b-c_a s_b=-A^\perp\cdot z,\qquad s_*=s_b-\nu d_0=z_2-\nu
    E_*d_0\geq s_b/6 .
\]
Since $r=k_vT_z$, $T_z'\cdot r=0$. Using
$A\cdot T_z=d_0/|z|$ and $T_z\cdot A^\perp=A\cdot z/|z|$
in the velocity equation yields
\begin{equation}\label{eq:limitingray}
 \begin{aligned}
  z&=B_*+\frac{\nu d_0}{s_a}(E_*-1)A,\\
  k_v'&=\frac{2z_2}{|z|}V-\nu\sqrt2 E_*\frac{d_0(A\cdot z)}{|z|^2}k_v,
    \qquad V'=\frac{s_*}{|z|}k_v .
 \end{aligned}
\end{equation}
In particular $|z|=1+O(s_b)$ and $A\cdot z=c_a+O(s_b)>0$.

Writing $k_v=wV$ yields the scalar initial value problem
with $w(\tau_i)=\sqrt2$,
\begin{equation}\label{eq:ratio}
 (w-\sqrt2)'=-\frac{s_*}{|z|}(w+\sqrt2)(w-\sqrt2)
    +\frac{\nu E_*d_0}{|z|}\left(2-\sqrt2\frac{A\cdot z}{|z|}w\right).
\end{equation}
On $[1,2]$ the derivative of the right hand side in $w$ is
at most $-cs_b$. At $w=\sqrt2$ the right hand side lies
between zero and $C\nu E_*$. Since $E_*'=\sqrt2 s_a E_*$,
comparison with $\sqrt2$ and $\sqrt2+C'\nu E_*$ yields
\begin{equation}\label{eq:ratiobound}
 0\leq w-\sqrt2\lesssim\nu E_* .
\end{equation}
For small $\nu$ both barriers lie in $[1,2]$. Recover
\[
 V(\tau)=\exp\left(-\int_\tau^0\frac{s_*w(r)}{|z(r)|}\dd r\right)>0,
    \qquad (\log V)'=\frac{s_* w}{|z|}\sim s_b .
\]

\emph{Pressure and terminal signs.}
In the model we have
\[
 \frac{\widetilde m\cdot\mathcal D\widetilde v}{V}
 =\begin{cases}
  c_a & \text{for the first ray},\\
  z_1-\nu\sqrt2 E_*d_0^2w/|z|=1+O(s_b) & \text{for the second ray}.
 \end{cases}
\]
At $\tau=0$ we have $k_v=w$ for the second ray. In the exact equations
\[
 v_b=(\eps wB_*^\perp,1),\qquad m_b\times v_b=(B_*^\perp,-\eps w).
\]
Since $T_\eps M_b v_b=\mathcal D\widetilde v_b$, it follows that
\[
 \begin{aligned}
  P_f\cdot M_b Q_f&=\frac{(B_*,0)\cdot\mathcal D\widetilde v_b}
    {\sqrt{1+\eps^2 w^2}},\\
  N_f\cdot M_b Q_f&=\frac{(B_*^\perp,-w)\cdot\mathcal D\widetilde v_b}
    {1+\eps^2 w^2}.
 \end{aligned}
\]
In particular the $Q$ component of the cross product contributes
at leading order. In the model
$\mathcal D\widetilde v_b=(e+\nu\sqrt2 d_0w A^\perp,-s_*w)$
at zero. The two entries are therefore
\begin{equation}\label{eq:signexpansion}
 \begin{aligned}
  c_b-\nu\sqrt2 d_0^2w&=1+O(s_b),\\
  -s_b+s_*w^2+\nu\sqrt2 d_0w(A\cdot B_*)&=s_b-2\nu s_a(1-c_a)+O(s_b^2),
 \end{aligned}
\end{equation}
by \eqref{eq:ratiobound}. Since $2(1-c_a)=3/2$, the leading
term of the transverse entry is $-s_b/4$ at the lower endpoint
of \eqref{eq:terminalangles} and $s_b/4$ at the upper endpoint.

\emph{Stability on the full interval.}
For either ray let $\Delta$ denote the difference from its model
on the same interval. Suppose
\[
 \rho=\|\Delta\mathcal D,\Delta\mathcal W\|_\infty+
    |\Delta\widetilde m(0)|+\eps=o(J^{-3}) .
\]
Write $\mathcal P(\tau,s)$ for the backward propagator of the
wave vector in \eqref{eq:raymoving}. Its coefficient is $L+H$,
where $L$ acts by $(z,\sigma)\mapsto(-e\sigma,0)$, $L^2=0$ and
$H=O(\nu E_*+\rho)$ by \eqref{eq:deformation}. We claim
\begin{equation}\label{eq:raypropagator}
 |\mathcal P(\tau,s)|\lesssim1+s-\tau,\qquad |\Delta\mathcal P(\tau,s)|\lesssim J^3\rho,\qquad \tau\leq s\leq0.
\end{equation}
Indeed $\exp((\tau-s)L)=\Id+(\tau-s)L$. In the variation of
constants formula use
\[
 \frac{(1+r-\tau)(1+s-r)}{1+s-\tau}\leq1+|r|\qquad(\tau\leq r\leq s).
\]
The supremum of $|\mathcal P|/(1+s-\tau)$ is thus bounded
by $C$ plus itself times
$C\int_{-J}^0(1+|r|)(\nu E_*+\rho)\dd r\lesssim\nu+J^2\rho$,
which we absorb. Applying the first bound to both propagators
then bounds their difference by
$C\rho\int_\tau^s(1+r-\tau)(1+s-r)\dd r\lesssim J^3\rho$.
In particular $\|\Delta\widetilde m\|_{C^1}\lesssim J^3\rho$ by
the terminal data and the wave vector equation.

For either ray write the projected velocity matrix as
$(a_{ij})$ in the order $(k_v,V)$. By \eqref{eq:entryline}
and \eqref{eq:raymoving} it depends smoothly on
$\mathcal D,\mathcal W,\widetilde m,\widetilde m',\eps$ for
$|z|$ bounded below. The scalar equations are
\[
 w'=a_{12}+(a_{11}-a_{22})w-a_{21}w^2,\qquad (\log V)'=a_{21}w+a_{22}.
\]
Thus $\max_{i,j}\|\Delta a_{ij}\|_\infty\lesssim J^3\rho$.
The model right hand side for $w$ is $s_a(2-w^2)$ or
\eqref{eq:ratio}, with derivative at most $-c_\nu<0$ on $[1,2]$.
Comparison from the common initial ratio yields
\[
 \|\Delta w\|_\infty+\|\Delta(\log V)'\|_\infty\lesssim_\nu J^3\rho .
\]
The model ratios stay in the interior of $[1,2]$, so the
estimate persists by continuation. Solving for $w$ forward
and for $\log V$ backward from $V(0)=1$ constructs the ray.
For large $K$ the exact and model logarithmic derivatives are
bounded below by some $2c>0$ depending on $\nu$. Thus
\[
 |\Delta V|\leq\ee^{2c\tau}|\Delta\log V| \lesssim_\nu
    J^3\rho|\tau|\ee^{2c\tau},\qquad |\Delta\widetilde v|\lesssim_\nu
    J^3\rho\ee^{c\tau}.
\]
For the first ray $\rho=O(J^{-20})$ by \eqref{eq:scaledframe}.
The errors of its two scaled vectors are $O(J^{-17})$, so
$\rho=O(J^{-17})$ for the second ray by \eqref{eq:secondgradient}.
The bounds on $z,r/V$ and the pressure numerators now yield
\eqref{eq:raybounds}. The exact terminal formulas and
\eqref{eq:signexpansion} yield \eqref{eq:transversesign}.
\end{proof}

\subsection{Inhomogeneous equations and nearby particles}\label{sub:forced}
Let $M_*=Du$ be the gradient of the corresponding incompressible
background. Write $m,v^+$ for the growing ray, $V_+=Q\cdot v^+$,
$\omega=\curl u$, $Z=m\times v^+$ and $Z_i=Z(t_i)/|Z(t_i)|$,
where $t_i=\eps\tau_i$. We solve
\begin{equation}\label{eq:forced}
 \dot v+M_*v+mq_v=f,\quad m\cdot v=g,\quad Z_i\cdot v(t_i)=\beta,\quad
    Q(0)\cdot v(0)=s .
\end{equation}
For $\beta=0$ the tangent part of $v(t_i)$ lies on the line
in \eqref{eq:entryline}. By $(M_*-M_*^\top)m=\omega\times m$,
$\tr M_*=0$ and $m\cdot v^+=0$,
\[
 \dot Z=(-M_*m)\times v^++m\times(-M_*v^+)+(\omega\times m)\times v^+
    =M_*^\top Z+m(\omega\cdot v^+).
\]
Thus we can integrate the transverse component forward by
\begin{equation}\label{eq:adjointcomponent}
 \frac{\dd}{\dd t}(Z\cdot v)=Z\cdot f+(\omega\cdot v^+)g,\qquad
    (Z\cdot v)(t_i)=|Z(t_i)|\beta .
\end{equation}
Write
\[
 v=a v^++b,\qquad b=\frac{Z\cdot v}{|Z|^2}Z+\frac{g}{|m|^2}m .
\]
Using $v^+\cdot\dot b=-\dot v^+\cdot b$, integrate backward by
\[
 |v^+|^2\dot a=v^+\cdot f+(\dot v^+-M_*^\top v^+)\cdot b,\qquad
    a(0)=s-Q(0)\cdot b(0) .
\]
With $q_v=(m\cdot f-2m\cdot M_*v-\dot g)/|m|^2$ the equation
holds in all three directions $Z,v^+,m$.

For $\mu=1$ or $V_+$ these formulas yield
\[
 \|v/\mu\|_\infty\lesssim K^c \big(|\beta|/\mu(t_i)+|s|+\|(f,g)/\mu\|_\infty\big).
\]
Indeed $|Z|\sim |v^+|\sim V_+$ and $|\dot v^+|\lesssim K^c V_+$.
Up to polynomial factors the kernels for $b$ and $a v^+$ after
weighting cost at most
\[
 \frac{V_+(r)\mu(r)}{V_+(t)\mu(t)}\leq1\quad(r\leq t),\qquad
    \frac{V_+(t)\mu(r)}{V_+(r)\mu(t)}\leq1\quad(r\geq t),
\]
respectively, by monotonicity of $V_+$. The interval length
costs at most $K$. For $q_v,\dot v$ include $\dot g$ in the data.

For the terminal flow $Y$ take $M_*=Du$ along $Y(t,y)$ and
$m(0,y)=\nabla\phi_f(y)$ with the prescribed gradient at $y_0$.
Assume polynomial bounds through the required orders on these
data and the flow. In the same frame for all labels,
\[
 |\widetilde m(0,y)-\widetilde m(0,y_0)| +\|\mathcal D(\cdot,y)-\mathcal D(\cdot,y_0)\|_\infty
    \lesssim K^c |y-y_0| .
\]
Hence the stability argument applies on a ball of radius $K^{-c_0}$
for sufficiently large $c_0$.

In physical coordinates $m(t,Y(t,y))=(D_yY)^{-\top}m(0,y)$.
Since $\det D_yY=1$, $j+1$ derivatives of $Y$ suffice for $j$
label derivatives of $m$. For $w$ the differentiated equation retains
the negative coefficient on its highest derivative. Induction
then bounds label derivatives of $w$ and positive order
derivatives of $\log V_+$ by powers of $K$. Thus derivatives of
$v^+,Z$ cost at most $C_jK^{c_j}V_+$. Differentiating the
integral formulas above preserves both weighted estimates up to
polynomial factors, since each derivative of a ratio of amplitudes
costs at most a power of $K$ times that ratio. Time derivatives
follow from \eqref{eq:ray} and \eqref{eq:forced} in fixed axes.
The formulas also yield continuous dependence on the data.

\section{Oscillations with prescribed slopes}\label{sec:waves}

Each oscillation adds a shear with one steep rise per period.
On the first ray this supplies the gradient in \eqref{eq:secondgradient}.
On the second ray we use the full slope to prepare the accelerating
flow. Near the edge of the spatial cutoff the same rise provides
a smaller slope for the next iteration.

\subsection{Phase and amplitude}
On $[-a_0,0]$ in the units of \eqref{eq:units} let $u$ be a
smooth divergence-free velocity with terminal flow $Y$, and
$p$ a smooth pressure. Write
\[
 A=Du,\qquad f_u=\partial_t u+Au+\nabla p .
\]
Assume polynomial bounds in $K$ at the required orders on
$u,\nabla p$ and the flow as in Section~\ref{sec:iteration}.
In original units suppose \eqref{eq:twoaction} holds with
an inverse polynomial lower bound on $\Omega$ and
$\beta\leq1/8$, and $\supp u(-1)\subset\overline B_\rho$ with
$2\leq\rho\leq7/2$. We use Corollary~\ref{cor:mean} in those
units with $m=6$, $\sigma=K^{-2}$ and $\Lambda$ a sufficiently
large power of $K$. The first background has $f_u=0$. On
the second we require $\|Df_u\|_\infty\leq(2\Lambda)^{-1}$
in original units.

Transport a terminal phase $\phi_f$ with polynomial bounds on its
positive order derivatives,
\[
 \phi_0(t,Y(t,y))=\phi_f(y),\qquad m=\nabla\phi_0,\qquad
    \phi_f(y_0)=0,\qquad |\nabla\phi_f(y_0)|=1 .
\]
Use a ball of terminal labels about $y_0$ whose radius and
distance to $\Omega$ are bounded below by inverse powers of $K$.
Choose it small enough for Section~\ref{sub:forced} and take
the growing solution $v^+$ of \eqref{eq:ray} with $M=A$,
$f=0$ and $V_+=Q\cdot v^+$. We write these fields in current
coordinates by composition with $Y^{-1}$.

Transport a smooth cutoff $0\leq\chi\leq1$ from this ball,
positive inside and equal to one on the concentric ball of
half the radius at time zero. Take the tail $\exp(-1/(1-r))$
near the boundary in the rescaled radius $r$. For $0<\Delta<1$,
\begin{equation}\label{eq:flatcutoff}
 |\partial_{t,x}^{\leq j}\chi| \lesssim_j K^{c_j}(\chi+\Delta)(1+|\log\Delta|)^{2j}.
\end{equation}
Indeed the $j$-th radial derivative of the tail is the tail
times a polynomial of degree $2j$ in $1/(1-r)$. Split at
$\chi=\Delta$ and use $\sup_{s\geq0}\ee^{-s}(1+s)^{2j}<\infty$.
Let $\chi_0$ rise smoothly from zero to one on
$[\tau_i,\tau_i+1]$ in $\tau$, with bounded derivatives in $\tau$.
Here $\tau_i=-J$ or $-J+1$ as in \eqref{eq:entryline}.

For either frequency of Section~\ref{sub:scales} write
$k=K^\gamma$ and $h=1/k$ in the common construction.
To distinguish background losses from powers of the new
frequency, write
\begin{equation}\label{eq:ostar}
 f=O_*(g)\quad\text{if}\quad |f|\leq C K^c g\qquad(g\geq0).
\end{equation}
At fixed background bounds the exponents may depend on the
orders, independently of $\gamma$. We take $K$ sufficiently large
after fixing $\gamma$, so each fixed power of $1+\log k$ costs
at most $K$. Thus
$O_*(h^\theta)=o(h^{\theta/2})$ for fixed $\theta>0$
and sufficiently large $\gamma$. We call errors \emph{negligible}
if we can make them at most $k^{-d_0}$ for any prescribed
$d_0>0$ at any fixed finite list of orders.

\subsection{Choice of the periodic function}
Where the cutoffs equal one the leading perturbation and its
contribution to the gradient will be
\[
 h S_1(\xi)v^+,\qquad S_1'(\xi)v^+\otimes m ,
\]
since the angle $\xi$ will have leading gradient $m/h$.
We prescribe $S_1'$ of period $2\pi$, distinguishing $S_1$ from
the incoming shear profile $S$ of Lemma~\ref{lem:quantile}.

Choose an even $\varphi\in C_c^\infty((-1,1))$ of integral
one with $0\leq\varphi\leq1$ and $\varphi=1$ near zero.
For $0<\Delta<1$ extend $\varphi_\Delta(\xi)=\varphi(\xi/\Delta)$
from $[-\pi,\pi]$ with period $2\pi$. Take
\begin{equation}\label{eq:singlerise}
 S_1(0)=0,\qquad S_1'=\Delta^{-1}\varphi_\Delta-c_\Delta(1-\varphi_\Delta),
    \qquad c_\Delta=\frac1{2\pi-\Delta}.
\end{equation}
Then $\int_0^{2\pi}S_1'=1-c_\Delta(2\pi-\Delta)=0$ and
$\int_0^{2\pi}|S_1'|\leq2$. Thus $S_1$ is odd, periodic and
uniformly bounded, with $S_1'=\Delta^{-1}$ near zero.

Use the widths
\begin{equation}\label{eq:risewidths}
 \Delta=
 \begin{cases}
  \eps^2/\nu &\text{on the first ray},\\
  d^2=h^q,\quad q=2304b &\text{on the second ray}.
 \end{cases}
\end{equation}
At angle zero the shear coefficient is $\chi/\Delta$ when the
time cutoff is one. In particular it is $\nu\eps^{-2}$ at the
center for the first ray. For the second we use two points of
the same phase surface (Figure~\ref{fig:slopes}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,line join=round,line cap=round,
  guide/.style={densely dashed,black!50,thin},
  graph/.style={blue!38!black,line width=.85pt}]
 \draw[->,thin] (-2.95,0) -- (3.18,0) node[right] {$\xi$};
 \draw[->,thin] (-2.7,-.68) -- (-2.7,2.08) node[above] {$S_1'$};
 \draw[guide] (-2.7,1.68) -- (0,1.68);
 \draw[guide] (0,0) -- (0,1.68);
 \node[left] at (-2.7,-.48) {$-c_\Delta$};
 \node[left] at (-2.7,1.68) {$\Delta^{-1}$};
 \node[below] at (0,0) {$0$};
 \draw[graph] (-2.7,-.48) -- (-.85,-.48)
    .. controls (-.36,-.48) and (-.69,1.68) .. (-.23,1.68)
    -- (.23,1.68)
    .. controls (.69,1.68) and (.36,-.48) .. (.85,-.48) -- (2.7,-.48);
 \foreach \x in {-.85,.85}
   \draw[thin,black!50] (\x,-.58) -- (\x,-1.06);
 \draw[<->,thin] (-.85,-.93) -- (.85,-.93) node[midway,below] {$2\Delta$};
 \begin{scope}[shift={(7,.45)}]
  \draw[black!60] (0,0) circle (1.85);
  \draw[guide] (0,0) circle (.925);
  \draw[graph,domain=-2.2:2.2,samples=41] plot (\x,{.14*\x*\x}) node[right] {$\phi_f=0$};
  \fill (0,0) circle (1.55pt) node[below] {$y_0$};
  \fill (1.45,.29435) circle (1.55pt) node[below] {$y_*$};
  \node at (0,1.34) {$0<\chi<1$};
  \node at (0,.48) {$\chi=1$};
 \end{scope}
\end{tikzpicture}
\caption{One period of $S_1'$ with the width exaggerated (left)
and a section of the supporting ball at time zero (right).
On the second ray the slope $\chi/\Delta$ is $\Delta^{-1}$
at $y_0$ and $\sqrt{k}$ at the point $y_*$ chosen in
Section~\ref{sec:conclusion}.}
\label{fig:slopes}
\end{figure}

\subsection{An angle transported by the perturbed flow}
The steep gradient requires tracking the angle along the new flow.
As in \cite[Section 3]{OAI} we first use an independent periodic
variable $\xi$. With $\av{\cdot}$ denoting its average, introduce a
phase $\phi(t,x)$ and spacing $H(t,x,\xi)$ by
\begin{equation}\label{eq:wavegraph}
 \phi(t,x)=h Z(t,x,\xi),\qquad Z(t,x,\xi)=\int_0^\xi H(t,x,\xi')\dd\xi',
    \qquad H>0,\quad \av H=1 .
\end{equation}
Since $Z-\xi$ is periodic and $Z_\xi>0$, the first equation
determines a unique real angle before reduction modulo $2\pi$.
We call derivatives in $t,x$ at fixed $\xi$ slow derivatives.

Write $U$ for the velocity and $p_m(t,x)+hP$ for the pressure,
where $P_\xi=H\Pi$ and $\av{H\Pi}=\av{HP}=0$. Using slow derivatives,
define
\[
 D=\partial_t+U\cdot\nabla,\qquad L=\nabla\phi-h\nabla Z ,
\]
and the errors
\begin{equation}\label{eq:waveerrors}
 \begin{aligned}
  E_\phi&=D\phi-hDZ,\qquad E_H=\partial_t H+\diver(HU),\\
  E_U&=DU+\nabla p_m+L\Pi+h\nabla P .
 \end{aligned}
\end{equation}
In Section~\ref{sub:graphs} take $\Psi=\phi/h-Z$, so that
$\nabla\Psi=L/h$ and $D\Psi=E_\phi/h$. By \eqref{eq:graphchain}
the divergence and momentum error on the graph are
\begin{equation}\label{eq:waveeval}
 \frac{E_H}H+\frac{\partial_\xi E_\phi}{hH},\qquad E_U+\frac{E_\phi}{hH}U_\xi .
\end{equation}

We use the velocity at angle zero and the mass average.
For any profile write $f^\flat=f(t,x,\xi)-f(t,x,0)$ and
$f^\circ=f-\av f$. With $\bar u=\av{HU}$ and $v=U-\bar u$,
we have
\begin{equation}\label{eq:basewave}
 \begin{aligned}
  U_b&=U(t,x,0)=\bar u-\av{H U^\flat},\qquad v=U^\flat-\av{H U^\flat},\\
  \Pi&=\Pi^\flat-\av{H\Pi^\flat},\qquad P^\flat=\int_0^\xi(H\Pi)(t,x,\xi')\dd\xi',\qquad
    P=P^\flat-\av{HP^\flat}.
 \end{aligned}
\end{equation}
These formulas enforce $\av{Hv}=\av{H\Pi}=\av{HP}=0$ exactly.
Since $Z(t,x,0)=0$, subtracting in \eqref{eq:waveerrors} yields
\begin{equation}\label{eq:wavedifference}
 \begin{aligned}
  E_\phi^\flat&=U^\flat\cdot\nabla\phi-hDZ,\\
  E_U^\flat&=DU^\flat+(U^\flat\cdot\nabla)U_b+\Pi^\flat\nabla\phi
    +h(\nabla P^\flat-\Pi\nabla Z).
 \end{aligned}
\end{equation}
Also \eqref{eq:waveerrors} and \eqref{eq:graphmean} yield
\begin{equation}\label{eq:wavemeans}
 \begin{aligned}
  E_\phi(t,x,0)&=(\partial_t+U_b\cdot\nabla)\phi,\qquad \av{E_H}=\diver\bar u,\\
  \av{HE_U}&=\partial_t\bar u+\diver(\bar u\otimes\bar u+\av{Hv\otimes v})
    +\nabla p_m-\av{U E_H}.
 \end{aligned}
\end{equation}
In particular $E_U=E_U^\flat+\av{HE_U}-\av{HE_U^\flat}$.

\subsection{Iteration of the wave equations}\label{sub:wavecoef}
Start from $H=1$, $\bar u=u$, $p_m=p$, $U^\flat=\Pi^\flat=0$,
$\phi=\phi_0$. We perform $l_0\geq1$ updates at the given $h$
and angular shape $S_1$. Write $D_u=\partial_t+u\cdot\nabla$
and use a subscript $+$ for the next fields. Form the sources
\begin{equation}\label{eq:wavesources}
 \begin{aligned}
  \mathcal S&=(\bar u-u)\otimes(\bar u-u)+\av{Hv\otimes v},\qquad
    \mathcal C=\big((H-1)(U-u)\big)^\circ,\\
  g&=hDZ-U^\flat\cdot\nabla(\phi-\phi_0),\\
  f&=-((U-u)\cdot\nabla)U^\flat-(U^\flat\cdot\nabla)(U_b-u)\\
  &\quad-\Pi^\flat\nabla(\phi-\phi_0)-h(\nabla P^\flat-\Pi\nabla Z).
 \end{aligned}
\end{equation}
Since $DZ=D(Z-\xi)$, every term contains two deviations from
the starting fields or a deviation multiplied by $h$.

Apply Corollary~\ref{cor:mean} on the whole interval with the
same initial cutoff at every step to solve
\[
 D_u(\bar u_+-u)+A(\bar u_+-u)+\nabla(p_{m,+}-p)
    =-\diver\mathcal S,\qquad \diver\bar u_+=0 .
\]
On the growth interval solve \eqref{eq:forced} for $w,q_w$
along the background paths in the transported ball with
$f,g$ from \eqref{eq:wavesources} and
\[
 \beta=0,\qquad s=h\chi(0,y)S_1(\xi).
\]
Here $y$ is the terminal label. Take $U_+^\flat=\chi_0 w$,
$\Pi_+^\flat=\chi_0 q_w$ inside the ball and zero outside.
The data vanish at angle zero.
At the first step $f=g=0$, hence
\begin{equation}\label{eq:wavefirst}
 U_+^\flat=h\chi_0\chi S_1v^+,\qquad \Pi_+^\flat=-2h\chi_0\chi
    S_1\frac{m\cdot A v^+}{|m|^2}.
\end{equation}

Since $\av{H(U-u)}=\bar u-u$ is divergence-free,
\[
 E_H=D_u H+\diver\big((U^\flat)^\circ+\mathcal C\big).
\]
Solve forward from entry by
\[
 D_u H_+=-\diver\big((U_+^\flat)^\circ+\mathcal C\big),\qquad H_+(t_i)=1 .
\]
The source has zero average. Extend $H_+-1,U_+^\flat,\Pi_+^\flat$
by zero to earlier times. Recover the new fields by
\eqref{eq:basewave} and transport $\phi_+$ backward from
$\phi_f$ by $U_{b,+}$.

By \eqref{eq:wavedifference}--\eqref{eq:wavemeans} the new
errors satisfy
\begin{equation}\label{eq:wavechanges}
 \begin{aligned}
  E_{H,+}&=\diver(\mathcal C_+-\mathcal C),\qquad E_{\phi,+}(t,x,0)=0,\\
  E_{\phi,+}^\flat&=\chi_0 g-g_+,\qquad E_{U,+}^\flat=\chi_0
    f-f_++(\partial_t\chi_0)w,\\
  \av{H_+ E_{U,+}}-f_u&=\diver(\mathcal S_+-\mathcal S)-\av{U_+ E_{H,+}} .
 \end{aligned}
\end{equation}

\subsection{Bounds on the updates}
The fields $H-1,U^\flat,\Pi^\flat$ vanish outside the
transported ball. Indeed all terms of $\mathcal C,f,g$
contain one such localized factor or its derivative, and
$\chi$ also vanishes outside. The time cutoff makes
$U_+^\flat,\Pi_+^\flat$ vanish to every order at entry, and
the spacing equation does the same for $H_+-1$ by induction.
At the spatial boundary the data vanish to every order by
flatness of $\chi$ and induction along background paths.
Thus both extensions are smooth.

Write $\delta_i$ for the change in the $i$-th update and
$\omega_\xi=\Delta+\dist(\xi,2\pi\mathbb Z)$. For
$B\in\{H,U^\flat,\Pi^\flat\}$ and fixed orders $l,j$,
we claim on the growth interval
\begin{equation}\label{eq:anglebounds}
 \begin{aligned}
  |\partial_{t,x}^l\partial_\xi^j\delta_i B| &\leq C K^c h^i V_+\,\omega_\xi^{-j},\\
  |\partial_{t,x}^l\partial_\xi\delta_i B| &\leq C K^c h^i V_+
    (1+\chi\Delta^{-1}\varphi_\Delta(\xi)).
 \end{aligned}
\end{equation}
The second estimate retains the spatial cutoff on the steep
rise. For $l=0$ and $B=U^\flat,\Pi^\flat$ both estimates hold
with an extra factor $\chi_0$. At fixed slow orders we also have
\[
 |\partial_{t,x}^l\delta_i(\bar u,\nabla p_m,U_b,\phi)| \leq C K^c h^{\max\{i,2\}},
\]
with the same bounds in $L^2_x$ for the first two fields.
The powers of $K$ may depend on the orders, $i$ and the
background bounds, independently of $\gamma$.

For $i=1$ use \eqref{eq:wavefirst} and the spacing equation.
By \eqref{eq:singlerise} the $j$-th
derivative of $S_1$ costs $K^c\omega_\xi^{-j}$. For the sharper
first derivative estimate use \eqref{eq:flatcutoff} and
\[
 (\chi+\Delta)(1+\Delta^{-1}\varphi_\Delta) \leq 3+\chi\Delta^{-1}\varphi_\Delta .
\]
Here $(1+|\log\Delta|)^{2l}\leq K$ for large $K$ in both cases.
By \eqref{eq:basewave},
\[
 U_b-u=(\bar u-u)-\av{U^\flat}-\av{(H-1)U^\flat}.
\]
In the first update the mean velocity is unchanged and
$\av{U_+^\flat}=0$ by oddness. Thus $U_{b,+}-u=O_*(h^2)$.

For the induction, each change in \eqref{eq:wavesources} contains
an increment and another small factor. Thus $\delta_i\mathcal S$
is $O(K^c h^{i+1})$ in fixed Sobolev norms, since the angular terms
have bounded support volume. The changes of $\mathcal C,f,g$
satisfy \eqref{eq:anglebounds} with $h^{i+1}$ in place of $h^i$.
Indeed the angular orders add in products, and in the second
bound only one factor is differentiated in $\xi$. Averages and
primitives at order zero use just the supremum norm.

Corollary~\ref{cor:mean} and \eqref{eq:forced} now yield the
next mean and ray increments. The terminal data cancel in
differences. The ray estimates precede multiplication by $\chi_0$,
yielding the extra factor for $l=0$. The ray and spacing equations
preserve the weights since $\chi$ is constant on each path and
$\int_{\tau_i}^\tau V_+(r)\dd r\lesssim V_+(\tau)$ by \eqref{eq:raybounds}.
Thus $\delta_{i+1}U_b=O_*(h^{i+1})$ by the formula above.
At every step, including the first,
\[
 (\partial_t+U_{b,+}\cdot\nabla)(\phi_+-\phi) =-(U_{b,+}-U_b)\cdot\nabla\phi,\qquad
    (\phi_+-\phi)|_{t=0}=0 .
\]
Since $U_{b,+}-u=O(K^c h^2)$, the flow in the labels of $Y$
differs from the identity by $O(K^c h^2)$ in fixed slow orders
by \eqref{eq:relflow}--\eqref{eq:relbounds}. Thus integration
bounds the phase increment with the same power of $h$ as
$U_{b,+}-U_b$. This closes the induction with finitely many
extra slow derivatives per step.

We have $H=1+O_*(h)>0$. On the time cutoff interval
$V_+\lesssim\ee^{-cJ}$. Hence after $l_0$ updates
\eqref{eq:wavechanges} yields
\begin{equation}\label{eq:waveaccuracy}
 E_H,\ E_\phi,\ E_U-f_u=O_*(h^{l_0+1}+\ee^{-cJ})
\end{equation}
through fixed slow and $\Delta\partial_\xi$ derivatives.
Outside the transported ball only slow terms of $E_U-f_u$ can
remain, with the same bounds in $L^2$. The possibly unbounded
phase $\phi_0$ enters only through its derivatives.

\subsection{The sign of the pressure Hessian}\label{sub:wavesign}
Write $p_{\rm tr}$ for $p_m+hP$ after substitution, $D_x$ for the
slow derivative matrix and $D_x^{\rm phys}$ for the full derivative.
For the pressure gradient $G=\nabla p_m+L\Pi+h\nabla P$,
\eqref{eq:graphchain} and \eqref{eq:graphhessian} yield
\begin{equation}\label{eq:wavehessian}
 \begin{aligned}
  D_x^{\rm phys}U&=D_x U+\frac{U_\xi\otimes L}{hH},\\
  D^2p_{\rm tr}=D_x^{\rm phys}G &=D_x G+\nabla\Pi\otimes L+\frac{\Pi_\xi}{hH}L\otimes L .
 \end{aligned}
\end{equation}
Since $\phi-\phi_0=O_*(h^2)$ and $Z-\xi=O_*(h)$ in slow derivatives,
\[
 L=m+O_*(h^2),\qquad D_x G+\nabla\Pi\otimes L=D^2p+O_*(h).
\]
Keeping the first angular derivative bound in \eqref{eq:anglebounds},
we obtain from \eqref{eq:wavefirst}
\begin{equation}\label{eq:wavegradient}
 D_x^{\rm phys}U=A+\chi_0\chi S_1' v^+\otimes m+ O_*\big(h(1+\chi\Delta^{-1}\varphi_\Delta)\big).
\end{equation}
Indeed $H=1+O_*(h)$, while $|S_1'|\lesssim 1+\Delta^{-1}\varphi_\Delta$.
For the pressure, replacing $L$ by $m$ in the last term of
\eqref{eq:wavehessian} could cost $O_*(h^2/\Delta)$. We retain
$L\otimes L$ and use the same angular estimate to obtain
\[
 \left|\frac{\Pi_\xi}h+2\chi_0\chi S_1'\frac{m\cdot A v^+}{|m|^2}\right|
    \leq CK^c h\chi_0 V_+ (1+\chi\Delta^{-1}\varphi_\Delta).
\]
Since $S_1'\geq\Delta^{-1}\varphi_\Delta-c_\Delta$, the pressure
sign in \eqref{eq:raybounds} implies
\[
 \frac{\Pi_\xi}h\leq \chi_0 V_+\big[C-(c-CK^c h)\chi\Delta^{-1}\varphi_\Delta\big]
    \leq C\chi_0 V_+ .
\]
Using $H\geq1/2$, $|L|\lesssim1$ on the support and
$V_+\lesssim\ee^{ct/\eps}$, we obtain
\begin{equation}\label{eq:sharpH}
 D^2p_{\rm tr}\leq D^2p+ (C\ee^{ct/\eps}+O_*(h))\Id,\qquad
    |D^2p_{\rm tr}|=O_*(\Delta^{-1}).
\end{equation}
The first error contributes little to \eqref{eq:twoaction}, since
$\int_{-a_0}^0|t|\ee^{ct/\eps}\dd t\leq\eps^2/c^2$.

\subsection{Physical errors and particle paths}\label{sub:waveexact}
We correct the divergence after each oscillation and the
momentum only at the end of the step in Section~\ref{sec:conclusion}.

Take $q=0$ for the first wave in the estimates below, absorbing
$\Delta^{-1}$ into powers of $K$. The chain rule \eqref{eq:graphchain}
replaces each slow space or time derivative $\partial$ by
\[
 \partial+\frac{h^{-1}\partial\phi-\partial Z}{H\Delta} (\Delta\partial_\xi).
\]
Each derivative thus costs at most $CK^c k^{1+q}$. Write $f,g$
for the momentum error and divergence in \eqref{eq:waveeval}.
Since $\diver\bar u=0$, $g$ is the divergence of the compactly
supported fluctuation after substitution. Thus $\int g=0$.

\emph{Divergence correction.}
Choose $1\leq R\leq K^c$ so that the transported ball lies in
$B_R$ at all times. Add to the velocity
\begin{equation}\label{eq:compactcorrection}
 b_*(x)=-R\big(\mathcal B[g(R\,\cdot)]\big)(x/R),\qquad \diver b_*=-g,\qquad
    \supp b_*\subseteq\overline B_R .
\end{equation}
With $\xi_{\rm old}$ the solution of \eqref{eq:wavegraph}, define
\begin{equation}\label{eq:wavetrial}
 u_e=U|_{\xi=\xi_{\rm old}}+b_*,\qquad p_e=p_{\rm tr},\qquad
    f_e=\partial_t u_e+(u_e\cdot\nabla)u_e+\nabla p_e .
\end{equation}
For $l_0+1\geq2(1+q)$ we claim
\begin{equation}\label{eq:physicalerror}
 \|\partial_{t,x}^{\leq j}(f-f_u,g,b_*,h^{1+q}(f_e-f_u))\|_{C_t L^2}
    \leq CK^c k^{(1+q)(j+1)}(h^{l_0+1}+\ee^{-c'J}).
\end{equation}
For $f-f_u,g$ this follows from \eqref{eq:waveaccuracy}, allowing
one extra derivative in \eqref{eq:waveeval}. The angular terms
have bounded support volume and the remaining terms have the
slow $L^2$ bound. For $b_*$ rescale \eqref{eq:bogestimate} to obtain
\[
 \|\partial_t^i b_*\|_{H^{j+1}}\lesssim_j R^{j+1}\|\partial_t^i g\|_{H^j}.
\]
By \eqref{eq:product},
\[
 \|\partial_{t,x}^{\leq j} b_*\|_\infty \leq C_j R^{j+2}\|\partial_{t,x}^{\leq j+1}g\|_{C_t L^2}
    \leq CK^c k^{(1+q)j}
\]
by the choice of $l_0$. The chain rule yields the same bound
for $U$ after substitution. In
\[
 f_e-f_u=f-f_u+(\partial_t+U\cdot\nabla)b_*+(b_*\cdot\nabla)u_e
\]
take the differentiated $b_*$ in $L^2$ and the velocity in
$L^\infty$. Distributing $j$ derivatives across either product
costs at most $CK^c k^{(1+q)(j+2)}(h^{l_0+1}+\ee^{-c'J})$.
This completes \eqref{eq:physicalerror}.

\emph{Path estimates.}
To avoid integrating the large gradient in \eqref{eq:wavehessian},
use the background label $y$ and the rescaled angle $\theta=\xi/\Delta$
as independent variables. At $(t,Y(t,y),\Delta\theta)$ the paths
of the corrected trial velocity satisfy
\begin{equation}\label{eq:pathangle}
 \dot y=(D_y Y)^{-1}(U-u+b_*),\qquad \dot\theta=\frac{E_\phi+L\cdot b_*}{hH\Delta}.
\end{equation}
The angle equation follows from \eqref{eq:graphchain} with
the additional velocity $b_*$ and preserves \eqref{eq:wavegraph}.
Since $\partial_\theta=\Delta\partial_\xi$
and $b_*$ is independent of $\theta$, for any fixed $d_0>0$
\[
 \|\dot y\|_{C^1_{y,\theta}}=O_*(h),\qquad \|\dot\theta\|_{C^1_{y,\theta}}\leq k^{-d_0}
\]
by \eqref{eq:waveaccuracy} and \eqref{eq:physicalerror}, taking
$l_0,\gamma$ large enough. The interval has length $a_0\leq K$,
so \eqref{eq:relbounds} bounds the first variation in the
extended variables in either direction. Restriction to the graph
at the starting time costs at most $CK^c k^{1+q}$ in this bound
by the chain rule above. For the terminal flow $Y^*$ of $u_e$ we obtain
\[
 \|Y^*-Y\|_\infty+\|\partial_t(Y^*-Y)\|_\infty=O_*(h)
\]
from the label change, the bound on $Du$ and $U-u+b_*=O_*(h)$.
Before the growth interval the velocity change is $O_*(h)$
in each fixed Sobolev order since only slow terms remain.

Thus in \eqref{eq:wavetrial} the fields $b_*,f_e-f_u$ are
negligible by \eqref{eq:physicalerror}. The fluctuation and
$b_*$ vanish initially, so Corollary~\ref{cor:mean} increases
the initial support radius by at most $K^{-2}$. For any
prescribed finite list of orders,
\begin{equation}\label{eq:wavepowers}
 \|\partial_{t,x}^{\leq j}(u_e,\nabla p_e)\|_{C_t L^2}
    +\|D_y Y^*\|_\infty\leq C K^c k^{(j+1)(1+q)} .
\end{equation}
Indeed each physical derivative costs $CK^c k^{1+q}$, the
angular terms have bounded support volume, and the slow fields
have polynomial Sobolev bounds. Only the powers of $K$ can
depend on the number of updates.

\subsection{The auxiliary oscillation}
Start with the admissible input $u$ of Proposition~\ref{prop:main}.
On the first ray for $-J\leq\tau\leq0$, take
$\phi_f(y)=m_a(0)\cdot(y-y_0)$ and $\Delta=\eps^2/\nu$.
Choose a supporting radius much smaller than $K^{-1}$.
Denote the resulting trial by $u_a,p_a$ and its terminal flow by $Y_a$.
For $y\in\Omega$ the label change is smaller than the distance
to the supporting ball. Only the slow terms and the small
correction contribute there. After substitution we have
\[
 |Du_a\circ Y_a-Du\circ Y|+|D^2p_a\circ Y_a-D^2p\circ Y|=O_*(h)
\]
by the displacement estimate and the bounds on $D^2u,D^3p$.
Thus \eqref{eq:actioncomparison} preserves a lower bound of
$1/(2K)$ in original units. On $\Omega^c$ evaluate
\eqref{eq:sharpH} at the new positions and change positions
only in $D^2p$. By \eqref{eq:units} the weighted pressure
integral in \eqref{eq:twoaction} is invariant under rescaling,
so its new bound is
\[
 \beta+C\eps^2+O_*(h)\leq\beta+C\eps^2+K^{-2}<1/8
\]
for sufficiently large $\gamma,K$ by \eqref{eq:window}.

The errors in \eqref{eq:iterationpaths} and the first inequality
of \eqref{eq:iterationvelocity} can be made smaller than any
prescribed inverse power of $K$ by the path estimates above,
since $J/\lambda<(\log K)^{-10}$ in original time.
Since $\phi_f(y_0)=0$, \eqref{eq:pathangle} keeps the angle
on the path ending at $y_0$ negligibly close to zero. Its
background label stays within $O_*(h)$ of $y_0$. Hence
\eqref{eq:wavegradient} with $\Delta^{-1}\lesssim K^2$ yields
\[
 Du_a(t,Y_a(t,y_0))=A(t,Y(t,y_0)) +\nu\eps^{-2}\chi_0(t)(v^+\otimes m)(t,Y(t,y_0))+O_*(h).
\]
Thus \eqref{eq:secondgradient} holds on $-J+1\leq\tau\leq0$.

Return to the notation $k_a=K^{\gamma_a}$ for this first frequency.
For any prescribed $D$ and finite list of orders we can ensure
\begin{equation}\label{eq:auxiliaryorders}
 \|\partial_{t,x}^{\leq j}(u_a,\nabla p_a)\|_{C_t L^2}
    +\|D_y Y_a\|_\infty\leq k_a^{j+2},\qquad \|\partial_{t,x}^{\leq j}
    f_{u_a}\|_{C_t L^2}\leq k_a^{-D}.
\end{equation}
Indeed take $q=0$ in \eqref{eq:physicalerror} and
\eqref{eq:wavepowers}. Take $l_0$ large enough for
\eqref{eq:pathangle} and $l_0+1>D+j+2$ at each required
order. Then increase $\gamma_a$ to absorb $C K^c$ in $k_a$.
Fixed derivatives of the flow and its inverse
also cost powers of $k_a$ independent of $D$, by the variation
equations in Section~\ref{sec:iteration}.

\subsection{The second oscillation}
In the units of \eqref{eq:units} start the second oscillation
on $u_a$ at $\tau=-J+1$ with $\Delta=d^2$ as in \eqref{eq:risewidths}.
Section~\ref{sec:alignment} chooses the terminal normal, the
phase surface and the supporting ball. Hereafter $k,h$ and
$u_e,p_e,f_e$ refer to this oscillation. We count fixed powers
of $k_a$ as background losses in \eqref{eq:ostar}.
Section~\ref{sec:conclusion} chooses the two frequencies and
the accuracy in \eqref{eq:auxiliaryorders} so that $f_{u_a}$
and hence $f_e$ are negligible at the required orders.

\section{Choice of the phase surface}\label{sec:alignment}

Translate $y_0$ to zero. The steep rise has width $h\Delta=h^{q+1}$
in the normal direction and velocity change of order $h$. We
need its transverse component and two tangential derivatives
to be $O_*(h\Delta)$, far beyond the first-order approximation
\eqref{eq:wavefirst}.

Subtracting the momentum equations at two angles eliminates the
mean pressure. We expand the velocity difference jointly
in the terminal amplitude and particle label. At every degree
the coefficients solve the same linear problem on the central ray.

\subsection{Expansion on the central ray}
Use the second ray $m,v$ on $u_a$ from Section~\ref{sec:waves}
starting at $t_i=\eps(-J+1)$. With the terminal frame $P_f,Q_f,N_f$
of Proposition~\ref{prop:rays}, write $E_0=P_f^\perp$. For a
smooth $f$ on $E_0$ with polynomial derivative bounds take
\begin{equation}\label{eq:terminalphase}
 \phi_f(rP_f+y)=r-f(y)\quad(y\in E_0),\qquad f(0)=0,\qquad Df(0)=0 .
\end{equation}
Since $\nabla\phi_f(0)=P_f$, the central ray is independent of $f$.
In the terminal labels $y\in\R^3$ of $u_a$ write
\[
 F=D_yY_a,\qquad M=(Du_a)\circ Y_a,\qquad m=F^{-\top}\nabla\phi_f .
\]
At $y=0$ write $\omega=(\curl u_a)\circ Y_a$ and define
\begin{equation}\label{eq:surfacevectors}
 \begin{aligned}
  d_v(t)&=\int_0^t F(r,0)^{-1}v(r)\dd r,\qquad Z_v=m\times v,\qquad
    \chi_v=2m\cdot M v/|m|^2,\\
  B_v(t)&=F^{-1}\big((\omega\cdot v)v-\chi_v Z_v\big).
 \end{aligned}
\end{equation}
Thus $d_v,B_v\in E_0$ by $m=F^{-\top}P_f$ and $m\cdot v=0$.
Keep $Z_i=Z_v(t_i)/|Z_v(t_i)|$ fixed.

Seek polynomials $W,\lambda_W$ in $(y,s)\in\R^3\times\R$ of
total degree at most $q+1$, divisible by $s$. With $F,M,m$
evaluated at $(t,y)$ require, through this degree,
\begin{equation}\label{eq:slip}
 \begin{aligned}
  \partial_t W+M W-m\lambda_W&=-(F^{-1}W\cdot\nabla_y)W,\qquad m\cdot W=0,\\
  Z_i\cdot W(t_i,y,s)&=0,\qquad Q(0)\cdot W(0,y,s)=s .
 \end{aligned}
\end{equation}
The degree-one terms are $sv,s\chi_v$. At degree $j\geq2$
the only term in the transport product involving the homogeneous
part $W_j$ is $s(F^{-1}v\cdot\nabla_y)W_j$, since $\nabla_y(sv)=0$.
All coefficients on the unknown terms are now evaluated at $y=0$.
The translation
\[
 \frac{\dd}{\dd t} W_j(t,y+s d_v(t),s) =\big[(\partial_t+s
    F^{-1}v\cdot\nabla_y)W_j\big](t,y+s d_v(t),s)
\]
absorbs this term and preserves the homogeneous endpoint conditions.
After translation each coefficient therefore satisfies
\eqref{eq:forced} with known data and pressure coefficient from
$-\lambda_W$. By Section~\ref{sub:forced} with weight one the
inverse acting on the forcing, constraint and endpoint data,
\[
 C_t^0\times C_t^1\times\R^2\to C_t^1\times C_t^0 ,
\]
has polynomial norm. Induction determines all coefficients uniquely
with polynomial bounds. Write $[s^p]$ for Taylor coefficient
extraction at zero.

\subsection{Effect of a homogeneous change of the graph}
For $y\in E_0$ consider
\[
 R(y,s)=N_f\cdot W(0,y,s).
\]

\begin{lemma}\label{lem:graphchange}
Let $g$ be a homogeneous polynomial of degree $j$ on $E_0$,
$2\leq j\leq q+1$. On replacing
$f$ by $f+g$ near zero, the Taylor coefficients of $R$ through
total degree $j-1$ in $(y,s)$ do not change. The change at
degree $j$ is
\begin{equation}\label{eq:graphchange}
 \frac{s}{|v(0)|}\int_{t_i}^0 B_v(t)\cdot\nabla g(y+s d_v(t))\dd t .
\end{equation}
\end{lemma}

\begin{proof}
Extend $g$ constantly in the $P_f$ direction. The first change
of $m$ is $-F^{-\top}\nabla g(y)$ of degree $j-1$. In
\eqref{eq:slip} it multiplies $W$ or $\lambda_W$, both divisible
by $s$. Thus the equations through degree $j-1$ are unchanged.
At degree $j$ write $b,\mu$ for the changes of $W,\lambda_W$
after the translation above and $G=F^{-\top}\nabla g(y+s d_v)$.
Then
\[
 \dot b=-M b+m\mu-s\chi_v G,\qquad m\cdot b=sG\cdot v .
\]
By \eqref{eq:adjointcomponent},
\[
 \frac{\dd}{\dd t}(Z_v\cdot b) =s\big((\omega\cdot v)v-\chi_v Z_v\big)\cdot G .
\]
At entry $Z_v(t_i)\parallel Z_i$ and $Z_i\cdot b(t_i)=0$.
At time zero the translation vanishes and $Z_v(0)=|v(0)|N_f$.
Integration yields \eqref{eq:graphchange}.
\end{proof}

\subsection{Three independent coefficients at each degree}
Use coordinates $(Y,Z)$ on $E_0$ in the basis
\[
 Q(0),\qquad \eps T_0,\qquad T_0=-s_b P(0)+c_b R(0).
\]
Thus $[v]_c=(v_1,v_2)$ means $v=v_1 Q(0)+v_2\eps T_0$ and
$v\cdot\nabla g=v_1\partial_Y g+v_2\partial_Z g$. This basis
incorporates the velocity scaling of Section~\ref{sec:rays}.

\begin{lemma}\label{lem:rank}
For any fixed $q$, take $\nu$ sufficiently small and then
$K$ sufficiently large. For every $s_b$ in \eqref{eq:terminalangles}
and $2\leq j\leq q+1$, the changes in
\begin{equation}\label{eq:threetests}
 [s^j]R(0,s),\qquad [s^{j-1}]\partial_Y R(0,s),\qquad [s^{j-1}]\partial_Z R(0,s)
\end{equation}
induced by homogeneous $g$ of degree $j$ have rank three.
The right inverses can be chosen continuously in $s_b$ with
polynomial bounds in $K$.
\end{lemma}

\begin{proof}
Write $\widetilde d=[d_v]_c/\eps$, $\widetilde B=\eps[B_v]_c$.
By \eqref{eq:graphchange}, homogeneity and $\dd t=\eps\dd\tau$,
the rows, after removing $1/|v(0)|$ and the respective factors
$\eps^{j-1},\eps^{j-2},\eps^{j-2}$, are
\begin{equation}\label{eq:rowfunctional}
 \int_{-J+1}^0\widetilde B\cdot\nabla (g,\partial_Y g,\partial_Z g)(\widetilde d)\dd\tau .
\end{equation}

\emph{Comparison with the model.}
On $[\tau_i,0]=[-J+1,0]$ use the propagator
$\mathcal P=\mathcal P(\tau,0)$ of \eqref{eq:raypropagator}.
In the moving frames
\[
 F^{-1}=S_\eps\mathcal P^\top S_\eps^{-1},\qquad |\mathcal P|\lesssim1+|\tau|,\qquad
    |\Delta\mathcal P|\lesssim J^{-14},
\]
since $\rho=O(J^{-17})$ for the second ray. Here $\Delta$ denotes
the difference from the model. Thus $[F^{-1}v]_c,\eps[F^{-1}Z_v]_c$
are the coordinates of $\mathcal P^\top\widetilde v,\mathcal P^\top
T_\eps Z_v$ in the basis $Q(0),T_0$. In frame order $(P,Q,R)$,
\[
 T_\eps Z_v=\widetilde m\times S_\eps^2\widetilde v,\qquad \eps S_\eps\omega=
 \begin{pmatrix}
  \eps^2\mathcal D_{RQ}-\mathcal D_{QR}\\
  \mathcal D_{PR}-\mathcal D_{RP}\\
  \mathcal D_{QP}-\eps^2\mathcal D_{PQ}
 \end{pmatrix}.
\]
Thus both pairs, $\eps\omega\cdot v=(\eps S_\eps\omega)\cdot\widetilde v$
and $\chi_v$ are smooth in the scaled variables for $|z|\geq1/2$
and linear in $\widetilde v$. By the comparison in
Proposition~\ref{prop:rays}, each is
$O_\nu((1+|\tau|)\ee^{c\tau})$ with error
$O_\nu(J^{-14}(1+|\tau|)\ee^{c\tau})$. Hence
\eqref{eq:surfacevectors} yields
\[
 \|\Delta\widetilde d\|_\infty+\|\Delta\widetilde B\|_{L^1} \lesssim_\nu J^{-14}.
\]
The rows in \eqref{eq:rowfunctional} therefore change by $o(1)$
at fixed $\nu$, uniformly in $s_b$.

\emph{The two tangent directions.}
We now use the model values at $\eps=0$ of the scaled expressions.
In the grouped coordinates of Section~\ref{sec:rays},
$T_0=B_*^\perp$ in the $P,R$ plane. The two solutions of
$U'=(\mathcal D-\mathcal W)U$ with terminal values
$(0,1),(T_0,0)$ are
\[
 \mathcal P^{-\top}(0,1)=(0,1),\qquad \mathcal P^{-\top}(T_0,0)=(z^\perp,-\tau s_*).
\]
Indeed \eqref{eq:deformation} applies since
$A\cdot z^\perp=d_0$, $(z^\perp)'=\nu\sqrt2 E_*d_0 A^\perp$
and $z_2-\nu E_*d_0=s_*$. Resolve $(z^\perp V'/s_*,V)$ and
$(Vz^\perp,0)$ in these columns, using $V'/s_*=wV/|z|$ by
\eqref{eq:limitingray}. With the scaled vorticity above this yields
\[
 \begin{aligned}
  [F^{-1}v]_c&=(V+\tau V',V'/s_*),& \eps[F^{-1}Z_v]_c&=V(\tau s_*,1),\\
  \frac{\eps\omega\cdot v}{V}&=(e+\nu E_* A)\cdot z\,\frac{w}{|z|}-\nu\sqrt2
    E_*,& \frac{\chi_v}{V}&=\frac{2}{|z|^2}\left(z_1-\nu\sqrt2
    E_*d_0^2\frac{w}{|z|}\right).
 \end{aligned}
\]
By \eqref{eq:surfacevectors},
\[
 \begin{aligned}
  \widetilde B_1-\tau s_*\widetilde B_2&=(\eps\omega\cdot v)V=(\sqrt2+O(s_b))V^2,\\
  \frac{|z|\widetilde B_2}{V^2}&=\frac{z_1}{|z|}(w^2-2)+
    \nu E_* w\left(\frac{A\cdot z}{|z|}w+\sqrt2\left(\frac{2d_0^2}{|z|^2}-1\right)\right).
 \end{aligned}
\]
By \eqref{eq:ratiobound}, $0\leq w^2-2\lesssim\nu E_*$.
Both terms in parentheses are positive since
$(A\cdot z)/|z|=\tfrac14+O(s_b)$ and $2d_0^2/|z|^2-1=\tfrac78+O(s_b)$.
Using $|\tau|E_*\lesssim1$ and integrating $[F^{-1}v]_c$ from zero yields
\begin{equation}\label{eq:rowlimits}
 \widetilde d=(\tau V,(V-1)/s_*),\qquad \widetilde B_1\sim V^2,\qquad
    \widetilde B_2\sim\nu E_*V^2 .
\end{equation}

\emph{The same three columns at every degree.}
Multiply the rows of \eqref{eq:rowfunctional} by
$s_*^j,s_*^{j-1},s_*^{j-1}$. By homogeneity the model rows become
\[
 s_*\int_{\tau_i}^0\widetilde B\cdot\nabla(g,\partial_Y g,\partial_Z g)(Y,Z)\dd\tau,
    \qquad (Y,Z)=s_*\widetilde d=(s_*\tau V,V-1).
\]
By \eqref{eq:rowlimits}, for each fixed integer $l\geq0$,
\begin{equation}\label{eq:momentrank}
 s_*\int_{\tau_i}^0\widetilde B_1|Z|^l\dd\tau\sim 1,\qquad
    s_*\int_{\tau_i}^0\widetilde B_2|Z|^l\dd\tau\sim s_*^{l+1}\nu .
\end{equation}
For the first use $V$ as variable, with $(\log V)'=s_*w/|z|\sim s_*$.
Since $V(\tau_i)\leq 1/2$
for large $K$ at fixed $\nu$, the integral is comparable to
$\int_{V(\tau_i)}^1 V(1-V)^l\dd V\sim1$. For the second use
$|Z|\lesssim s_*|\tau|$ against $E_*$ and $|Z|\sim s_*$
on $[-1,-1/2]$. The constants may depend on $l$.
The same upper bounds hold with $|Y|+|Z|$ in place of $|Z|$, since
\[
 |Y|=s_*|\tau|V(\tau)\lesssim\int_\tau^0 V'(r)\dd r=|Z|.
\]

For $j\geq2$ take the three columns
\[
 YZ^{j-1},\qquad \tfrac12Y^2Z^{j-2},\qquad Z^j/j .
\]
Since $\partial_Y(YZ^{j-1})=\partial_Z(Z^j/j)$, the same entry
$a_3$ occurs twice. By \eqref{eq:momentrank} the matrix is
\[
 \begin{pmatrix}
  a_1&O_j(1)&O_j(s_*|a_3|)\\
  a_3&a_2&0\\
  O_j(1)&O_j(1)&a_3
 \end{pmatrix},\qquad
 |a_1|,|a_2|\sim_j1,\qquad |a_3|\sim_j\nu s_*^{j-1}.
\]
Indeed $Y,Z\leq0$, so both weights contribute with the same
sign in each entry. The first weight supplies the diagonal
bounds for $a_1,a_2$ with $l=j-1,j-2$, respectively. Also
\[
 a_3=(j-1)s_*\int_{\tau_i}^0\widetilde B_2 Z^{j-2}\dd\tau .
\]
The top entry of the last column has one more power of $Z$.
Expansion along that column yields $a_3(a_1a_2+O_j(s_*))$.
Choose $\nu$ small enough for all $2\leq j\leq q+1$.
Since $s_*\sim\nu$, the determinant is then bounded away
from zero uniformly in $s_b$. The $o(1)$ row errors preserve
invertibility for large $K$. Inverting these minors and undoing
the row scalings costs at most
$C_{j,\nu}\eps^{1-j}\leq C_{j,\nu}K^{j-1}$.
\end{proof}

\subsection{Comparison with the actual wave}
For each $s_b$ prescribe the $3q$ entries of \eqref{eq:threetests}
for $2\leq j\leq q+1$ by $\theta\in[-1,1]^{3q}$. Start from
$f=0$ and apply Lemmas~\ref{lem:graphchange} and~\ref{lem:rank}
in increasing degree. Each change preserves all earlier conditions.
In the basis $Q(0),\eps T_0$ of the varying plane $E_0$ the
coefficients of $f$ depend continuously on $(s_b,\theta)$ and
are bounded by powers of $K$.

Multiply $f$ by a smooth cutoff equal to one near zero on a
sufficiently small inverse polynomial ball. Since $f(0)=Df(0)=0$,
this makes the slope as small as required in Section~\ref{sub:forced}
while preserving the Taylor coefficients. Use a still smaller
supporting ball of radius $R_*<K^{-2}/10$, an inverse power
of $k_a$. Choose it so that at time zero both normalized ray
entries on the left of \eqref{eq:transversesign} vary by at most
$K^{-7}$ across the ball. This is possible uniformly in the
parameters by the label derivative estimates of
Section~\ref{sub:forced}. The rays are determined before the
spatial cutoff is applied.

Choose $r_*>0$ fixed with $\varphi(r)=1$ for $|r|\leq r_*$.
By \eqref{eq:singlerise}, $h S_1(\Delta r)=hr$. Write
\[
 s=hr,\qquad U_r=U(t,x,\Delta r),\qquad W_r=U_r-U_b,\qquad
    \lambda_r=-\Pi^\flat(t,x,\Delta r) .
\]
In the labels of $Y_a$ write
\[
 (\widehat W,\widehat\lambda)(t,y,s)=(W_r,\lambda_r)(t,Y_a(t,y)),\qquad r=s/h .
\]
We claim that their Taylor coefficients in $(y,s)$ through
total degree $q+1$ differ from those of $W,\lambda_W$ by $O_*(h^2)$.

\emph{Amplitude derivatives.}
At $\xi=\Delta s/h$ all fixed slow and $s$ derivatives of
$H,U^\flat,\Pi^\flat$ are $O_*(1)$ on $|s|\leq h r_*$.
Indeed each update in Section~\ref{sub:wavecoef} has
terminal data $\chi(0,y)s$.
In \eqref{eq:wavesources} the averages are independent of $s$,
and the primitives satisfy
\[
 h(Z,P^\flat)(t,x,\Delta s/h) =\Delta\int_0^s (H,H\Pi)(t,x,\Delta p/h)\dd p .
\]
Thus induction in the updates suffices, since the ray and spacing
equations use only slow derivatives. The displayed primitives are
$O_*(\Delta)$ in these orders and $O_*(h\Delta)$ with $r$ derivatives.

To estimate the residuals, use, for $l_0\geq q+j$,
\[
 \partial_s^j=(h^{-1}\Delta\partial_\xi)^j,\qquad h^{l_0+1-j}\leq h\Delta.
\]
Taking $l_0$ this large at each required order, we obtain
from \eqref{eq:waveaccuracy} and \eqref{eq:wavedifference}
\begin{equation}\label{eq:sliperror}
 \begin{aligned}
  (\partial_t+U_r\cdot\nabla)W_r&=-(W_r\cdot\nabla)U_b+\lambda_r\nabla\phi+O_*(h\Delta),\\
  \nabla\phi\cdot W_r&=O_*(h\Delta)
 \end{aligned}
\end{equation}
with slow and $r$ derivatives. With $s$ derivatives the errors
are $O_*(\Delta)$. By the bounds after \eqref{eq:anglebounds},
replacing $U_b,\phi$ by $u_a,\phi_0$, also in $U_r=U_b+W_r$,
costs $O_*(h^2)$. Since $\Delta\leq h^2$, in the labels of $Y_a$
the pair $(\widehat W,\widehat\lambda)$ satisfies the first line of
\eqref{eq:slip} up to $O_*(h^2)$ through the required orders,
including the time derivative of the constraint. Near $y=0$
the time cutoff and the terminal data yield
\[
 \widehat W(t_i,y,s)=0,\qquad Q(0)\cdot\widehat W(0,y,s)=s .
\]

\emph{Coefficient comparison.}
Both fields vanish at $s=0$. At degree one the inverse in
Section~\ref{sub:forced} yields $\widehat W_1-sv=O_*(h^2)$
in the coefficients. At degree $j\geq2$ using $sv$ in the
transport operator costs only
\[
 (F^{-1}(\widehat W_1-sv)\cdot\nabla_y)\widehat W_j=O_*(h^2)
\]
in each coefficient by the amplitude bounds. The lower order
products change by $O_*(h^2)$ by induction. Applying the same
translation and inverse at degree $j$ yields the claim.

\subsection{Choice of the parameters}
Redefine the terminal frame by
\[
 v_f=(\Id-P_f\otimes P_f)\partial_s\widehat W(0,0,0),\qquad
    Q_f=v_f/|v_f|,\qquad N_f=P_f\times Q_f .
\]
Since $Q(0)\perp P_f$ we have $Q(0)\cdot v_f=1$.
Thus the frame changes by $O_*(h^2)$, and with
\[
 \widehat R(y,s)=N_f\cdot\widehat W(0,y,s)
\]
the tests in \eqref{eq:threetests} for $\widehat R$ equal
$\theta+O_*(h^2)$. At the endpoints of \eqref{eq:terminalangles},
$N_f\cdot DU_b(0,0)Q_f$ retains the signs of \eqref{eq:transversesign}.

On $[\tfrac65\nu s_a,2\nu s_a]\times[-1,1]^{3q}$ let $G$
consist of $N_f\cdot DU_b(0,0)Q_f$ followed by these tests.
The ray formulas, Corollary~\ref{cor:mean} and the transport
equations ensure continuous dependence on the parameters.
Each component is negative on its lower face and positive on its
upper face. By Brouwer's theorem the coordinatewise projection of
$z-G(z)$ onto the rectangle has a fixed point. The strict signs
exclude every face, so $G$ vanishes there. We obtain
\begin{equation}\label{eq:tuning}
 N_f\cdot DU_b(0,0)Q_f=0,\qquad a_*:=P_f\cdot DU_b(0,0)Q_f\sim1,
    \qquad\text{all tests for }\widehat R\text{ vanish}.
\end{equation}

Now $\partial_s\widehat R(0,0)=0$ by the choice of frame.
Thus at $y=0$ the transverse component vanishes through degree
$q+1$ in $s$ and both tangent derivatives through degree $q$.
Taylor's formula at $s=hr$ bounds all three by $O_*(h^{q+1})$
with fixed $r$ derivatives since $\partial_r=h\partial_s$.
At $(t,x)=(0,0)$ we have $P_f\cdot W_r=O_*(h\Delta)$ by
\eqref{eq:sliperror} and $Q(0)\cdot W_r=hr$ exactly. Thus
\begin{equation}\label{eq:across}
 W_r=\frac{hr Q_f}{Q(0)\cdot Q_f}+O_*(h\Delta),\qquad
    N_f\cdot\partial_{Q_f}W_r,\ N_f\cdot\partial_{N_f}W_r=O_*(h\Delta).
\end{equation}
The directional derivatives hold $r$ fixed. We use $u_e,p_e$
in \eqref{eq:wavetrial} from now on.

\subsection{Coordinates near the steep rise}\label{sub:chart}
Use the final axes $(P_f,Q_f,N_f)$ and the following scales
in the units \eqref{eq:units},
\[
 d=\sqrt\Delta,\qquad \delta=d^{3/4},\qquad t=d\tau,\qquad
    -J_2\leq\tau\leq0,\qquad J_2=(\log k)^2 .
\]
This interval lies in $[t_i,0]$. By \eqref{eq:basewave} write
\[
 u_e-U_b=U^\flat(t,x,\xi_{\rm old})+b_* .
\]

We now use $s$ for the height above the terminal graph in the
$P_f$ direction and $y,z$ for terminal coordinates along $Q_f,N_f$.
In these axes transport $a_c=(s,y,z)$ by $U_b$,
\begin{equation}\label{eq:chart}
 \partial_t\mathcal X=U_b(t,\mathcal X),\qquad \mathcal X(0,a_c)=(s+f(y,z),y,z),
\end{equation}
where $f(y,z)=f(yQ_f+zN_f)$. With derivatives in $a_c$ write
\[
 F=D_c\mathcal X,\qquad J_c=\det F,\qquad g=F^\top F,\qquad
    B=F^{-1}\big((u_e-U_b)\circ\mathcal X\big).
\]
Then $\dot a_c=B$ along a particle of $u_e$. Define
\begin{equation}\label{eq:chartcoefs}
 C=2F^{-1}(DU_b\circ\mathcal X)F,\qquad \Gamma^i_{jl}=(F^{-1}\partial_j\partial_l\mathcal X)^i .
\end{equation}
We write $\Gamma(v,w)^i=\sum_{j,l}\Gamma^i_{jl}v^j w^l$.
We have $U_b-u_a=O_*(h^2)$ in slow derivatives. By
\eqref{eq:relflow}--\eqref{eq:relbounds} in the labels of $u_a$,
the required derivatives of $U_b$ and positive order derivatives of
the chart and its inverse are $O_*(1)$. Exact transport by $U_b$ yields
\[
 \phi(t,\mathcal X(t,s,y,z))=s,\qquad F^{-\top}\mathbf e_1=\nabla\phi\circ\mathcal X .
\]

An addition $Fv$ to the physical velocity, evaluated in the chart,
has divergence $J_c^{-1}\diver_c(J_c v)$. Its change of acceleration
at the same space-time point has chart components
$\partial_t v+\mathcal A(v)$, where
\begin{equation}\label{eq:chartacc}
 \mathcal A(v)=((B+v)\cdot\nabla_c)v+(v\cdot\nabla_c)B+Cv+2\Gamma(B,v)+\Gamma(v,v).
\end{equation}
Indeed the second derivative of $\mathcal X(t,a_c(t))$ equals
$\mathcal X_{tt}+2F_t\dot a_c+D_c^2\mathcal X[\dot a_c,\dot a_c]
+F\ddot a_c$. Subtract the expressions for $\dot a_c=B+v$
and $\dot a_c=B$ and multiply by $F^{-1}$.
A physical pressure gradient in chart components is
$g^{-1}\nabla_c$ applied to its pullback.

Introduce the local variables $X=s/d^2$, $Y=y/\delta$ and
$Z_c=z/\delta$. Until Section~\ref{sec:matching}, $X$ is this
scalar variable. We work inside the steep rise on the region
\begin{equation}\label{eq:localbox}
 |X|<c h,\qquad |Y|,|Z_c|<2
\end{equation}
for a sufficiently small fixed $c>0$. We write $B^i$ for the
components of $B$ in the chart.

\begin{lemma}\label{lem:chart}
In \eqref{eq:localbox} there is a function $B_0(X)$ with the
following estimates, including fixed derivatives in
$h\partial_X,\partial_Y,\partial_{Z_c},\partial_\tau$ on the
error terms.
\begin{enumerate}
\item The velocity satisfies
\begin{equation}\label{eq:chartshear}
 \begin{aligned}
  B^1&=O_*(h d^2),\qquad B^2=B_0(X)+O_*(h\delta),\qquad B^3=O_*(h\delta^2),\\
  B_0(0)&=0,\qquad c\leq B_0'\leq C,\qquad (h\partial_X)^j B_0=O_*(h)\quad(j\geq0).
 \end{aligned}
\end{equation}
\item With $\kappa=\partial_y^2f(0,0)$ and $a_*$ from
\eqref{eq:tuning}, the chart satisfies
\begin{equation}\label{eq:chartbounds}
 \begin{aligned}
  F&=\Id+O_*(\delta),\qquad C_{12}=2a_*+O_*(\delta),\qquad C_{32}=O_*(\delta),\\
  \Gamma^1_{22}&=\kappa+O_*(\delta),\qquad \Gamma^3_{22}=O_*(\delta) .
 \end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
At the origin \eqref{eq:chart}--\eqref{eq:chartcoefs}
and \eqref{eq:tuning} yield
$F=\Id$, $\Gamma_{22}=\kappa\mathbf e_1$ and
$(C_{12},C_{32})=(2a_*,0)$. The slow bounds imply
\eqref{eq:chartbounds} since $dJ_2=O_*(\delta)$.

At fixed $r$ as in \eqref{eq:sliperror}, write
$B(r)=F^{-1}(W_r\circ\mathcal X)$. Up to the negligible term
$F^{-1}(b_*\circ\mathcal X)$, we recover $B$ by substituting
$r=\xi_{\rm old}/\Delta$ on the rise. All fixed slow and $r$
derivatives of $B(r)$ are $O_*(h)$. The first row of $F^{-1}$
and \eqref{eq:sliperror} yield $B^1(r)=O_*(h\Delta)$.

The last row of $F^{-1}$ at $t=0$ is constant. Thus at
$t=s=y=z=0$ \eqref{eq:across} yields
$B^3(r),\partial_y B^3(r),\partial_z B^3(r)=O_*(h\Delta)$.
Using $\partial_t F=(DU_b\circ\mathcal X)F$,
$N_f\cdot\nabla\phi=0$ and \eqref{eq:sliperror} there, we have
\[
 \partial_t B^3(r)=-N_f\cdot\big(2DU_b W_r+(W_r\cdot\nabla)W_r\big)
    +O_*(h\Delta)=O_*(h\Delta)
\]
by \eqref{eq:tuning} and \eqref{eq:across}. Taylor's formula
on \eqref{eq:localbox} now yields
\[
 B^3(r)=O_*\big(h(\Delta+|s|+t^2+y^2+z^2)\big)=O_*(h\delta^2)
\]
with the indicated derivatives. Use the first order Taylor estimate for
one derivative in $t,y,z$, and the scale factors for two such
derivatives or one $h\partial_X=h\Delta\partial_s$.

For the old angle $r=\xi_{\rm old}/\Delta$ compare the
two equations defining $r$ and $r_0(X)$, respectively,
\[
 \frac Xh=\int_0^r H(t,\mathcal X,\Delta v)\dd v,\qquad
    \frac Xh=\int_0^{r_0} H(0,0,\Delta v)\dd v .
\]
Since $H=1+O_*(h)$, both $|r|,|r_0|<r_*$ for small $c$.
By \eqref{eq:anglebounds} and $|t|+|\mathcal X|=O_*(\delta)$
the integrands differ by $O_*(h\delta)$, also in scaled
derivatives. Implicit differentiation therefore yields
$r-r_0=O_*(h\delta)$ in the same orders. Hence we may take
\[
 B_0(X)=\frac{h r_0(X)}{Q(0)\cdot Q_f},\qquad B_0'(X)=\frac{1}{(Q(0)\cdot Q_f)H(0,0,\Delta
    r_0(X))}\sim1 .
\]
Then $B_0(0)=0$ and for $j\geq1$,
$(h\partial_X)^j B_0'=O_*(h)$ by \eqref{eq:anglebounds}.
By \eqref{eq:across} and the slow bounds on $B(r)$,
$B^2=B_0+O_*(h\delta)$. Substitution preserves the
estimates for $B^1,B^3$ as well.
\end{proof}

\section{Pressure and the mean velocity}\label{sec:projection}

The next oscillation is confined to the box \eqref{eq:localbox}
of Section~\ref{sub:chart}, but the Leray projection of its
mean force acts throughout space. Its
normal component multiplies a large derivative at every steep
rise. We estimate that component by comparing the Leray projection
with the pointwise projection onto the tangent plane.

\subsection{A change of the normal coordinate}
Near $s=2\pi h n$ a normal derivative can cost $d^{-2}$ times
a power of $k$. To retain the improvement away from these levels,
use the length and stretched coordinate
\begin{equation}\label{eq:stretch}
 D_0(s)=\big(d^4+h^2\sin^2(s/(2h))\big)^{1/2},\qquad
    \sigma(s)=\int_0^s\frac{\dd v}{D_0(v)} .
\end{equation}
Thus $D_0\sim d^2+\dist(s,2\pi h\mathbb Z)$. For $\lambda\in\R$,
\begin{equation}\label{eq:Dweights}
 |\partial_s^jD_0^\lambda|\lesssim_{j,\lambda}D_0^{\lambda-j},
    \qquad |\partial_\sigma^jD_0^\lambda| \lesssim_{j,\lambda}D_0^\lambda .
\end{equation}
Indeed the $i$-th derivative of $h\sin(s/(2h))$ is bounded by
$C_i D_0^{1-i}$ for $i\geq0$, and $\partial_\sigma=D_0\partial_s$.

We use the four derivatives
\begin{equation}\label{eq:Zderivatives}
 \mathcal Z=(h\partial_\sigma,\partial_Y,\partial_{Z_c},\partial_\tau).
\end{equation}
On Cartesian fields they act after pullback by $\mathcal X$
at $t=d\tau$.
For example $\partial_s u_e=(D_x u_e\circ\mathcal X)\partial_s\mathcal X$.
On \eqref{eq:localbox}, \eqref{eq:Dweights} and $D_0\sim d^2$
allow us to replace $h\partial_\sigma$ by $h\partial_X$.
These are then the derivatives of Lemma~\ref{lem:chart}.

We write $A\lesssim_* B$ for $A=O_*(B)$ as in \eqref{eq:ostar}.
This allows powers of $k_a$, including any fixed product of
the slow bounds, and fixed powers of $1+\log k$. We keep the
powers of $k=h^{-1}$ explicit. In particular
$|\log d|=(q/2)\log k=O_*(1)$.

By \eqref{eq:compactcorrection} and the support of $U^\flat$,
$u_e-U_b$ is supported in a ball of radius $O_*(1)$ about
$y_0$. The same holds for $B$ in chart coordinates since the
chart and its inverse have displacements $O_*(1)$.
For $|I|\leq j$ we claim globally that
\begin{equation}\label{eq:oldglobal}
 |\mathcal Z^I B|+ D_0^{-1}|\mathcal Z^I B^1|+ |\mathcal Z^I\nabla_c B^1|+
    D_0|\mathcal Z^I\partial_s B|\lesssim_*1 .
\end{equation}
To see this write $\omega_\xi=\Delta+\dist(\xi_{\rm old},2\pi\mathbb Z)$
as in \eqref{eq:anglebounds}. Since $Z(2\pi n)=2\pi n$, integration
of $H-1$ from the nearest multiple of $2\pi$ yields, for $l,p\geq0$,
\[
 |\partial_{t,x}^l\partial_\xi^p(Z-\xi)|=O_*(h\omega_\xi^{1-p}).
\]
at $\xi_{\rm old}$, using \eqref{eq:anglebounds} for $p\geq1$.
The graph relation \eqref{eq:wavegraph} now implies
\begin{equation}\label{eq:oldangle}
 h\omega_\xi\lesssim D_0\lesssim\omega_\xi,\qquad |\partial_s^i\partial_{t,y,z}^j\xi_{\rm old}|
    =O_*(\omega_\xi(h\omega_\xi)^{-i}),\qquad i+j\geq1.
\end{equation}
Indeed $Z_\xi=1+O_*(h)$, $\Delta=d^2$ and
$Z(t,\mathcal X,\xi_{\rm old})=s/h$ exactly. Only the first
$s$ derivative on the right contributes $1/h$. On the left
a derivative of $Z$ of angular order $p\geq1$ costs
$O_*(\omega_\xi^{1-p})$. The $p$ factors from lower derivatives
of $\xi_{\rm old}$ contribute $\omega_\xi^p$ times the indicated
costs for $s$ derivatives. Divide by $Z_\xi$ to close the induction.

For $B^1$ use \eqref{eq:wavedifference} and $E_\phi(t,x,0)=0$,
\[
 U^\flat\cdot\nabla\phi=h(\partial_t+U\cdot\nabla)Z+E_\phi .
\]
After substitution the left hand side is
$B^1-(b_*\cdot\nabla\phi)\circ\mathcal X$. By
\eqref{eq:waveaccuracy} and \eqref{eq:physicalerror} we can
keep $b_*$ and $E_\phi$ negligible through all required
derivatives and divisions by $h\Delta$. Using the slow bounds
on $F^{-1}$ we obtain
\[
 |\partial_s^i\partial_{t,y,z}^j B|=O_*(h(h\omega_\xi)^{-i}),\qquad
    |\partial_s^i\partial_{t,y,z}^j B^1|=O_*(h\omega_\xi(h\omega_\xi)^{-i}).
\]
Each $h\partial_\sigma=hD_0\partial_s$ costs $O_*(1)$
by \eqref{eq:Dweights} and $D_0\lesssim\omega_\xi$.
This yields \eqref{eq:oldglobal}. In ordinary derivatives
\begin{equation}\label{eq:physicalold}
 \|\partial_{t,x}^{\leq i}(u_e,\nabla p_e)\|_\infty\lesssim_* (k/d^2)^i
\end{equation}
by \eqref{eq:oldangle} and the pressure gradient formula before
\eqref{eq:wavehessian}.

\subsection{The projection on the tangent plane}
For $p=2,\infty$ write
\[
 \|f\|_{B_p^j}=\max_{|I|\leq j}\sup_\tau\|\mathcal Z^I f\|_{L^p_x},
    \qquad \dd x=J_c\dd a_c .
\]
Use the same volume element for chart components. Write
$\mathcal D^j$ for $B_\infty^j$ restricted to \eqref{eq:localbox}
with $\partial_X$ in place of $\partial_\sigma$ in
\eqref{eq:Zderivatives}. The normal to tangential scale ratio
is $\eta_s=d^2/\delta=d^{5/4}$. To allow concentration near all
rises, use the weight
\[
 \Xi(s)=\eta_s+d^2/D_0(s)
\]
and measure the force by
\begin{equation}\label{eq:Bnorm}
 \|f\|_{\mathcal B^j} =\max_{|I|\leq j}\sup_\tau\|\Xi^{-1}\mathcal Z^I f\|_\infty
    +d^{-1}\|f\|_{B_2^j}.
\end{equation}
We apply the weight after differentiation. On \eqref{eq:localbox},
$\Xi\sim1$ and the volume is $O_*(h d^2\delta^2)$.
Hence for fields supported there,
$\|f\|_{\mathcal B^j}\lesssim_*\|f\|_{\mathcal D^j}$.
By \eqref{eq:Dweights}, an ordinary derivative costs one order
and a factor $k/D_0$ in $s$ or $1/\delta$ in $y,z$.

For any interval $I'$ of length $R$,
\begin{equation}\label{eq:thinmass}
 \begin{aligned}
  \int_{I'}\frac{d^2}{D_0(s)}\dd s &\lesssim (1+kR)d^2(1+|\log d|),\\
  \|d^2\partial_s B\|_{\mathcal B^j}&\lesssim_* k .
 \end{aligned}
\end{equation}
Indeed each period contributes at most
$C\int_0^{\pi h}d^2/(d^2+s)\dd s$ to the integral.
For the second estimate \eqref{eq:oldglobal} and
$d^2/D_0\leq\Xi$ control the weighted supremum. Integrating
$(d^2/D_0)^2\leq d^2/D_0$ on the support of $B$ bounds
the $B_2^j$ norm by $O_*(\sqrt k\,d)$.

The orthogonal projection onto the plane tangent to a level of
the first inverse coordinate $s$ is
\[
 T_x=\Id-\frac{\nabla_x s\otimes\nabla_x s}{|\nabla_x s|^2}.
\]

\begin{proposition}\label{prop:projection}
The Leray projection and the gradient projection in the physical
coordinates satisfy
\[
 \|\PP f\|_{\mathcal B^j}+\|\QQ f\|_{\mathcal B^j}
    +\eta_s^{-1}\|\PP f-T_x f\|_{B_\infty^j}\lesssim_*\|f\|_{\mathcal B^{j+1}} .
\]
The same estimate holds at each fixed $\tau$, omitting the
time suprema after differentiation.
\end{proposition}

\begin{proof}
Work at fixed $\tau$, first with fields whose derivatives
of all required orders in time belong to $H^\infty$ in space.
Write $R=\PP-T_x$. Since $\Xi\geq\eta_s$,
\[
 \|f\|_{\mathcal B^j}\leq N_j(f):=\eta_s^{-1}\|f\|_{B_\infty^j}
    +d^{-1}\|f\|_{B_2^j}.
\]
We prove
\begin{equation}\label{eq:bothprojections}
 N_j(R f)\lesssim_*\|f\|_{\mathcal B^{j+1}} .
\end{equation}
Adding $T_x f$ then yields the assertion.

\emph{Order zero.}
Normalize $\|f\|_{\mathcal B^1}=1$. Then $\|Rf\|_2\leq2d$ by
orthogonality. Use
\[
 Rf=-\nabla\Delta^{-1}\diver(T_x f)+(-\Delta)^{-1}\curl\curl((\Id-T_x)f).
\]
Only tangential derivatives of $f$ enter, since $T_x\nabla s=0$ and
\[
 \diver(T_x f)=\tr(T_x Df)+(\diver T_x)\cdot f,\qquad
    \curl((\Id-T_x)f)=\nabla\left(\frac{f\cdot\nabla s}{|\nabla s|^2}\right)\times\nabla s .
\]
Thus the divergence and the last curl are $O_*(\Xi/\delta)$.
Split the first derivative of the Newton kernel
at radius $\delta$ by \eqref{eq:kernelparts}. Leave one derivative
on the data for the inner part and move it onto the smoothed
kernel for the outer part. By \eqref{eq:smoothkernel} the two
kernels are bounded by $Cr^{-2}\mathbf 1_{\{r\leq\delta\}}$
and $C(\delta+r)^{-3}$, with $r=|x-x'|$. Hence
\[
 |Rf(x)|\lesssim_* \int_{r\leq d^{-1}}\frac{\Xi(s(x'))}{r^2(\delta+r)}\dd x'+d^{3/2}\|f\|_2
\]
by Cauchy--Schwarz on the tail. By \eqref{eq:thinmass},
\[
 \int_{r\leq l}\Xi(s(x'))\dd x'\lesssim_* l^2(d^2+\eta_s l).
\]
Indeed the preimage of the ball has diameter $O_*(l)$ and
slices at fixed $s$ of area $O_*(l^2)$ by the chart bounds,
and $kd^2\leq\eta_s$ since $\delta\leq h$. For $r\leq d^2$
use $\Xi\leq2$ to gain $\eta_s$. Each dyadic shell $l/2<r\leq l$ from
$d^2$ to $d^{-1}$ costs at most
\[
 O_*\left(\frac{d^2+\eta_s l}{\delta+l}\right)=O_*(\eta_s).
\]
There are $O_*(1)$ shells and the tail costs $O(d^{5/2})$,
yielding \eqref{eq:bothprojections} at order zero.

\emph{A common commutator.}
In physical coordinates each derivative $Z$ of
\eqref{eq:Zderivatives} is $V\cdot\nabla_x$, with the additional
term $d\partial_t$ for the fourth derivative. Write
$M=DV-(\diver V)\Id$. For $P=\PP$ use
\[
 \diver(Zv-Mv)=0\quad\text{if }\diver v=0,\qquad Z\nabla p+(DV)^\top\nabla p=\nabla(Zp).
\]
For $P=T_x$ we have $Zs=0$ or $hD_0(s)$.
Thus $\nabla(Zs)$ is normal. The second identity implies
$(Zv-Mv)\cdot\nabla s=0$ whenever $v\cdot\nabla s=0$,
and $Zv+(DV)^\top v$ is normal whenever $v$ is normal.
In both cases
\[
 (\Id-P)(Z-M)P=0,\qquad P(Z+(DV)^\top)(\Id-P)=0 .
\]
Consequently for $P=\PP,T_x$,
\[
 [Z,P]=(\Id-P)ZP-PZ(\Id-P)=(\Id-P)MP+P(DV)^\top(\Id-P).
\]

In chart coordinates $V$ is one of
\[
 hD_0\partial_s\mathcal X,\qquad \delta\partial_y\mathcal X,\qquad
    \delta\partial_z\mathcal X,\qquad d\,U_b\circ\mathcal X .
\]
Since $d\leq\delta\leq h$ and $\partial_\sigma^j D_0'=O_j(1)$ by
\eqref{eq:Dweights}, the slow bounds for the chart and $U_b$ yield
\[
 \|DV\|_{B_\infty^j}\lesssim_* h,\qquad \|T_x\|_{B_\infty^j}\lesssim_*1 .
\]

\emph{Higher orders.}
Subtract the two commutators to obtain
\[
 \begin{aligned}
  Z(R f)&=R\big(Zf+(DV)^\top(\Id-T_x)f-MT_x f\big)\\
  &\quad+\QQ(MR f)-\PP((DV)^\top R f).
 \end{aligned}
\]
Assume \eqref{eq:bothprojections} through order $j-1$.
By the product rule the first term has $N_{j-1}$ norm
$O_*(\|f\|_{\mathcal B^{j+1}})$.
Also $\PP=R+T_x$ and $\QQ=\Id-\PP$ satisfy
\[
 N_{j-1}(\PP g)+N_{j-1}(\QQ g)\lesssim_* N_j(g)
\]
by induction and the bounds on $T_x$. Since each
$\|DV\|_{B_\infty^j}=O_*(h)$, summing over the four derivatives yields
\[
 N_j(R f)\lesssim_*\|f\|_{\mathcal B^{j+1}}+h N_j(R f).
\]
Absorb the last term for large $\gamma,K$.

For general data at fixed parameters use expanding cutoffs,
then mollify in $(\sigma,Y,Z_c)$. The derivatives in
\eqref{eq:Zderivatives} commute with this convolution. Since
$\Xi$ and the volume density $J_cD_0\delta^2$ have bounded
logarithmic derivatives in these coordinates, the approximants
cost at most $1+o(1)$ in the norms. Pass to weak limits in
$L^2$ and weak-* limits in $L^\infty$.
\end{proof}

\subsection{Velocity components in the local box}
The fine oscillation has vertical period $2r_v$ with
$r_v=d^{17/8}$ by Table~\ref{tab:lengths}. In
\eqref{eq:localbox} rescale each chart velocity $u$ and its
transport operator by
\begin{equation}\label{eq:chartunits}
 \begin{aligned}
  L_d&=\diag(d,1,d^{9/8}),\qquad u_d=L_d^{-1}u,\\
  \nabla_d&=dL_d\nabla_c=(\partial_X,d^{1/4}\partial_Y,d^{11/8}\partial_{Z_c})^\top,\\
  d u\cdot\nabla_c&=u_d\cdot\nabla_d,\qquad d\diver_c u=\nabla_d\cdot u_d .
 \end{aligned}
\end{equation}
Rescale \eqref{eq:chartacc} by
\[
 \mathcal A_d(r)=dL_d^{-1}\mathcal A(L_dr),\qquad \Gamma_d(r,v)=dL_d^{-1}\Gamma(L_dr,L_dv).
\]
By \eqref{eq:chartshear}--\eqref{eq:chartbounds},
\begin{equation}\label{eq:scaledchart}
 \begin{aligned}
  B_d&=B_0\mathbf e_2+O_*(h d^{3/8}),\qquad \nabla_d\log J_c=O_*(d),\\
  dL_d^{-1}CL_d&=2a_*\mathbf e_1\otimes\mathbf e_2+O_*(d^{5/8}),\\
  \Gamma_d(r,v)&=\kappa r_2 v_2\mathbf e_1+O_*(d^{5/8})|r|\,|v|.
 \end{aligned}
\end{equation}
Here $r=(r_1,r_2,r_3)$ and similarly for $v$. All coefficient
bounds include the derivatives in Lemma~\ref{lem:chart}.
Indeed $B_d^1=O_*(hd)$ and
$B_d^3=O_*(h\delta^2/d^{9/8})=O_*(h d^{3/8})$. For the last two
lines the first two rows have errors $O_*(\delta+d)$. In the third
row $C_{32},\Gamma^3_{22}$ are $O_*(\delta)$, and every other term
gains $d$ before multiplication by $d^{-1/8}$. Thus the error is
$O_*(d^{-1/8}\delta)=O_*(d^{5/8})$.

Since $\partial_X$ costs $h^{-1}$ on the error in $B_d$, for
$G=2a_*+2\kappa B_0$ we obtain
\begin{equation}\label{eq:localacc}
 \begin{aligned}
  \mathcal A_d(r)&=((B_d+r)\cdot\nabla_d)r+ (G r_2+\kappa
    r_2^2)\mathbf e_1+B_0'r_1\mathbf e_2\\
  &\quad+O_*(d^{3/8})(|r|+|r|^2).
 \end{aligned}
\end{equation}
The last term is a polynomial in $r$ with linear and quadratic
coefficients of size $O_*(d^{3/8})$ in the same orders.

\subsection{The mean of the fine oscillation}
Use a new angle $\xi$ of period two with average
$\av f=\frac12\int_0^2 f(\xi)\dd\xi$. Take $H>0$, $\av H=1$
and a fluctuation $Fv$ supported strictly inside \eqref{eq:localbox}.
Write
\begin{equation}\label{eq:finevelocity}
 v_d=(P,V,W)^\top,\qquad \av{Hv}=0,\qquad \mathcal R=\av{H Fv\otimes Fv}.
\end{equation}
For a divergence-free change $w$ of the mean velocity and a
pressure change $\bar p$, the mean equation is
\begin{equation}\label{eq:finemean}
 \partial_\tau w+d\big((u_e\cdot\nabla) w+(w\cdot\nabla)u_e
    +(w\cdot\nabla)w+\nabla\bar p\big)=-d\diver\mathcal R .
\end{equation}
Here $\partial_\tau$ acts at fixed physical position.
To integrate along the chart while preserving divergence, use
\[
 \mathcal L_* w=(U_b\cdot\nabla)w-(w\cdot\nabla)U_b+(\diver U_b)w .
\]
Indeed $\partial_\tau F=d(DU_b\circ\mathcal X)F$ and
$\partial_\tau J_c=dJ_c(\diver U_b)\circ\mathcal X$, so
\[
 \partial_\tau\big(J_c F^{-1}(w\circ\mathcal X)\big)
    =J_c F^{-1}\big((\partial_\tau w+d\mathcal L_*w)\circ\mathcal X\big).
\]
Write $\mathcal I_* f$ for the solution of
$(\partial_\tau+d\mathcal L_*)w=f$, $w(-J_2)=0$, obtained
by integration at fixed $a_c$. By the Piola identity it is
divergence-free if $f$ is.

Thus \eqref{eq:finemean} takes the form
\[
 (\partial_\tau+d\mathcal L_*)w+d\nabla\bar p=\mathcal F .
\]
Use the force on the current fields to update both unknowns,
\begin{equation}\label{eq:fineupdate}
 \begin{aligned}
  \mathcal F&=-d\big(\diver\mathcal R+((u_e-U_b+w)\cdot\nabla)w+
    (Du_e+DU_b-(\diver U_b)\Id)w\big),\\
  w_+&=\mathcal I_*\PP\mathcal F,\qquad d\nabla\bar p_+=\QQ\mathcal F .
 \end{aligned}
\end{equation}
For $m=F^{-1}(w\circ\mathcal X)$ measure the change by
\begin{equation}\label{eq:Enorm}
 E_j(w)=\|w\|_{\mathcal B^j} +\eta_s^{-1}\|m^1\|_{B_\infty^j}
    +d^{-9/8}\|m^3\|_{\mathcal D^j}.
\end{equation}
Only the last term is local. The first component must be small
globally because it multiplies $\partial_s B$. We have
$E_j(\mathcal I_*f)\lesssim_* E_j(f)$. Indeed integration of
$J_c m$ followed by division by $J_c$ preserves each component.
The weights are fixed in $a_c$, the ratios of volume elements
at different times are $O_*(1)$ and the interval length costs
only $J_2=(\log k)^2$. A time derivative of the
integral recovers the integrand.

\begin{lemma}\label{lem:fineforce}
Let $U$ be the maximum over angles of the $\mathcal D^{j+2}$
norms of $P,V,W$ and let $E=E_{j+2}(w)$. Assume that $H$ is bounded
in these local norms by a constant depending only on the order.
The update \eqref{eq:fineupdate} satisfies
\begin{enumerate}
\item For the velocity,
\begin{equation}\label{eq:fineforce}
 E_j(w_+)\lesssim_* k\big(U^2+d^{1/8}(E+E^2)\big).
\end{equation}
\item For the pressure,
\begin{equation}\label{eq:finepressure}
 \|\nabla\bar p_+\|_{B_\infty^j}+\|\nabla\bar p_+\|_{B_2^j} \lesssim_*
    k(U^2+E+E^2).
\end{equation}
\end{enumerate}
The estimates also hold with the weight $\ee^{-\lambda_0\tau}$
applied after differentiation to $w,P,V,W$ and the outputs,
for any fixed $\lambda_0>0$.
\end{lemma}

\begin{proof}
In chart components \eqref{eq:chartacc} and
\eqref{eq:fineupdate} yield
\begin{equation}\label{eq:stressgain}
 \begin{aligned}
  -L_d^{-1}F^{-1}(\mathcal F\circ\mathcal X) &=J_c^{-1}\nabla_d\cdot\big(J_c\av{H
    v_d\otimes v_d}\big) +\av{H\Gamma_d(v_d,v_d)}\\
  &\quad+\mathcal A_d(m_d)-d((\diver U_b)\circ\mathcal X)m_d .
 \end{aligned}
\end{equation}
Indeed for chart vectors $r,v$ we have
\[
 \begin{aligned}
  F^{-1}((Fr\cdot\nabla_x)(Fv))&=(r\cdot\nabla_c)v+\Gamma(r,v),\\
  F^{-1}\diver_x(Fv\otimes Fr)&=J_c^{-1}\diver_c(J_c v\otimes r)+\Gamma(r,v).
 \end{aligned}
\]
The second identity follows by adding $v\diver_x(Fr)$.
Use the first with $(r,v)=(B+m,m),(m,B)$ and the second
with $r=Hv$ at fixed angle before averaging.

We claim the following bounds before projection,
\begin{equation}\label{eq:Gforce}
 \begin{aligned}
  \|\mathcal F\|_{\mathcal B^{j+1}}+ d^{-9/8}\|(F^{-1}(\mathcal F\circ\mathcal X))^3\|_{\mathcal D^{j+1}}
    &\lesssim_* k\big(U^2+d^{1/4}(E+E^2)\big),\\
  \|\mathcal F\cdot\nabla s\|_{B_\infty^{j+1}} &\lesssim_* kd(U^2+E+E^2).
 \end{aligned}
\end{equation}
By \eqref{eq:scaledchart} and \eqref{eq:Zderivatives} the first
line on the right of \eqref{eq:stressgain} costs
$O_*(k U^2)$ in $\mathcal D^{j+1}$, with one unscaled derivative.
Its support and the factors $d,1,d^{9/8}$ in $L_d$ therefore yield
all three stress bounds.

\emph{Global mean terms.}
Undoing $L_d$ in the second line of \eqref{eq:stressgain}
leaves $d(\mathcal A(m)-((\diver U_b)\circ\mathcal X)m)$.
By \eqref{eq:oldglobal} and \eqref{eq:Enorm}, for $|I|\leq j+1$,
\[
 |\mathcal Z^I(B^1+m^1)|\lesssim_* D_0+\eta_s E, \qquad \eta_s/D_0\leq 1/\delta .
\]
Thus the coefficients of $(B+m)\cdot\nabla_c$ in
$\sigma,Y,Z_c$ cost $O_*((1+E)/\delta)$. Only $\partial_\sigma$
costs a factor $k$. For $(m\cdot\nabla_c)B$ the tangential
terms cost $O_*(E/\delta)$ in $\mathcal B^{j+1}$ and \eqref{eq:thinmass}
yields
\[
 \|m^1\partial_s B\|_{\mathcal B^{j+1}}\lesssim_j \|m^1\|_{B_\infty^{j+1}}d^{-2}\|d^2\partial_s B\|_{\mathcal B^{j+1}}
    \lesssim_* k E/\delta .
\]
The terms without derivatives on $m,B$ cost $O_*(E+E^2)$.
Since $d/\delta=d^{1/4}$, this yields the force norm bound.
For the first component, differentiating $m^1$ gains $\eta_s$
with $\eta_s/\delta=d^{1/2}$, while $\nabla_c B^1$ is already
bounded by \eqref{eq:oldglobal}. This retains the full factor $d$
for $\mathcal F\cdot\nabla s$.

\emph{Local third component.}
By \eqref{eq:Enorm},
\[
 \|m_d\|_{\mathcal D^{j+2}}\lesssim_* E,\qquad \|m_d^1\|_{\mathcal D^{j+2}}\lesssim_*
    d^{1/4}E .
\]
Thus the coefficients of
$(B_d+m_d)\cdot\nabla_d$ in $X,Y,Z_c$ cost
$O_*(d^{1/4}(1+E))$. In the third component of
\eqref{eq:localacc} the other terms gain $d^{3/8}$.
This finishes \eqref{eq:Gforce}.

\emph{Projection.}
Since $T_x\mathcal F$ is tangent, Proposition~\ref{prop:projection} yields
\[
 \|\PP\mathcal F\|_{\mathcal B^j}+\eta_s^{-1}\|(\PP\mathcal F)\cdot\nabla s\|_{B_\infty^j}
    \lesssim_* \|\mathcal F\|_{\mathcal B^{j+1}} .
\]
For the third term in $E_j(\PP\mathcal F)$ use
\[
 F^{-1}T_x F=\Id-\frac{g^{-1}\mathbf{e}_1\otimes\mathbf{e}_1} {(g^{-1})_{11}} .
\]
After division by $d^{9/8}$, the error in replacing $\PP$ by $T_x$
costs $\eta_s/d^{9/8}=d^{1/8}$. The third row above adds
$O_*(\delta)$ times the first component by \eqref{eq:chartbounds},
so \eqref{eq:Gforce} yields a gain $d^{-1/8}\delta=d^{5/8}$.
Integration by $\mathcal I_*$ now yields \eqref{eq:fineforce}.
For \eqref{eq:finepressure} use
\[
 \QQ\mathcal F=(\Id-T_x)\mathcal F-(\PP\mathcal F-T_x\mathcal F).
\]
The two terms gain $d$ and $\eta_s\leq d$ respectively in
$B_\infty^j$, and \eqref{eq:Bnorm} supplies $d$ in $B_2^j$.

For the weighted estimate place the weight on one decaying factor
in each product. Apply Proposition~\ref{prop:projection} at fixed $\tau$.
Past integration preserves the bound since
$\ee^{\lambda_0(r-\tau)}\leq1$ for $r\leq\tau$.
\end{proof}

We will use the corresponding difference estimates. They follow
from the same calculations by changing one factor at a time in
each product. In particular the change of $H$ in the stress
contributes $O_*(k U^2)$ times its unweighted change
in the indicated local norms.

\section{Preparation of the incoming shear}\label{sec:preparation}

We produce the incoming profile $S$ of Lemma~\ref{lem:quantile}
on the steep rise of Lemma~\ref{lem:chart}. With $t=d\tau$
and $X=s/d^2$ as in \eqref{eq:chartunits}, the linear terms of
\eqref{eq:localacc} yield the leading system
\[
 \partial_\tau P+G V=0,\qquad \partial_\tau V+B_0'P=0 .
\]
Since $G=2a_*+2\kappa B_0\sim1$ by \eqref{eq:chartshear}
and \eqref{eq:tuning},
\[
 \partial_\tau^2 V=G B_0' V,\qquad \lambda(X)=\sqrt{G B_0'}\sim1 .
\]
We prescribe the amplitude at $\tau=0$ and use the mode growing
like $\ee^{\lambda\tau}$.

By \eqref{eq:scales},
\begin{equation}\label{eq:finescales}
 \alpha_0=\sqrt2\alpha=N^{-3/4}=k^{-12},\qquad d=\ell^{72}=k^{-1152b},\qquad
    r_v=d^{17/8}.
\end{equation}
Rotation by $\pi/4$ turns a velocity of size $\alpha_0$ into two
horizontal components of size $\alpha$. For the incoming
profile $S(\xi)$ of period two we have by \eqref{eq:Sbounds}
\[
 \av S=0,\qquad |S|\leq2,\qquad |S'|\lesssim N .
\]
Choose a smooth cutoff $0\leq\chi(X,Y,Z_c)\leq1$ supported
strictly inside \eqref{eq:localbox}, equal to one on a smaller
central box, with bounded derivatives in
$h\partial_X,\partial_Y,\partial_{Z_c}$. Use fixed proportional
margins between the boxes.

\subsection{The fine angle}
With $H,v,w,\bar p$ as in
\eqref{eq:finevelocity}--\eqref{eq:finemean}, seek velocity
and pressure
\begin{equation}\label{eq:finefields}
 u_e+w+Fv,\qquad p_e+\bar p+d^{9/4} I,\qquad I_\xi=H\Pi,\quad \av{HI}=\av{H\Pi}=0 .
\end{equation}
The new angle is determined by
\begin{equation}\label{eq:finegraph}
 z/r_v=\Theta=\xi+\theta+\mathcal I(H-1),\qquad H=\Theta_\xi>0 .
\end{equation}
We use the same periodic primitive $\mathcal I$ as in
Section~\ref{sec:linear}, now in $\xi$, so
$\partial_\xi\mathcal I f=f^\circ$ and $\av{\mathcal I f}=0$.
We require $H=1$ and $\theta=0$ at the terminal center to match
the vertical label of Section~\ref{sec:layers} after rescaling.

With $m=F^{-1}(w\circ\mathcal X)$ and the notation of
\eqref{eq:chartunits}, the material derivative at fixed $\xi$ is
\[
 D=\partial_\tau+(B_d+m_d+v_d)\cdot\nabla_d .
\]
The angle and thickness errors are
\begin{equation}\label{eq:finegeometry}
 E_\theta=B_d^3+m_d^3+W-D\Theta,\qquad E_H=DH+H J_c^{-1}\nabla_d\cdot(J_c v_d).
\end{equation}
In chart components the changes in acceleration and pressure
gradient beyond the mean are
\begin{equation}\label{eq:finemomentum}
 \begin{aligned}
  dL_d^{-1}U_1&=\partial_\tau v_d+\mathcal A_d(m_d+v_d)-\mathcal A_d(m_d),\\
  G_1&=g^{-1}\big(d^{1/8}\Pi\mathbf{e}_3+d^{9/4}(\nabla_c I-\Pi\nabla_c\Theta)\big).
 \end{aligned}
\end{equation}
In physical positions write $u'=u_e+w$, $v'=Fv$ and
$\Psi=z/r_v-\Theta$. For velocity $u'+v'$ the graph and
continuity errors of Section~\ref{sub:graphs} are $E_\theta/d$
and $E_H/d$, since $\diver_x u'=0$. Thus the material rate
of $\xi$ in $\tau$ is $E_\theta/H$. By \eqref{eq:graphchain}
the divergence times $d$ and the added momentum terms are
\[
 \frac{E_H+\partial_\xi E_\theta}{H},\qquad F\left(U_1+G_1+\frac{v_\xi
    E_\theta}{dH}\right).
\]
Indeed, with $D$ acting in chart variables, \eqref{eq:chartacc}
and the pressure gradient formula yield at fixed angle
\[
 F U_1=d^{-1}Dv'+(v'\cdot\nabla_x)u',\qquad F G_1=d^{9/4}(\nabla_x I+\Pi\nabla_x\Psi).
\]
Since $\av{HI}=\av{Hv'}=0$, applying \eqref{eq:graphmean} to
$I$ and $v'$ yields, with $\mathcal R$ from \eqref{eq:finevelocity},
\begin{equation}\label{eq:finemeanidentity}
 \av{HG_1}=0,\qquad \av{H F U_1}=\diver_x\mathcal R-d^{-1}\av{E_H Fv}.
\end{equation}
Thus in addition to \eqref{eq:finemean} we solve approximately
\begin{equation}\label{eq:finetarget}
 E_H=0,\qquad E_\theta=0,\qquad dL_d^{-1}(U_1+G_1)^\circ=0 ,
\end{equation}
so the time derivatives of $P,V,W$ have coefficient one.
We need $E_\theta=0$ only near the support of the fluctuation,
provided $\partial_\xi E_\theta=0$ elsewhere.

\subsection{The approximation and its terminal data}
Here negligible errors are bounded by any prescribed inverse
power of $k$ through any prescribed finite orders after finitely
many corrections. Use local supremum norms before substitution
and the global norms of Section~\ref{sec:projection} for the mean.
For physical errors use $C_t H^j$, including the required
time derivatives.

\begin{proposition}\label{prop:prepare}
For sufficiently large $\gamma,K$ there are smooth profiles in
\eqref{eq:finefields}--\eqref{eq:finegraph} on $[-J_2,0]$ with the
following properties.
\begin{enumerate}
\item We have $H\geq1/2$, $\theta(0)=0$, $H(0,0,0,0,\xi)=1$
in $(\tau,X,Y,Z_c,\xi)$ and
\begin{equation}\label{eq:fineterminal}
 V(0)=\alpha_0\chi\big(S-\av{H(0)S}\big).
\end{equation}
\item The errors in \eqref{eq:finemean} and \eqref{eq:finetarget}
are negligible in the regions just specified. The physical
momentum error and divergence are negligible after substitution.
\item For some fixed $\lambda_0>0$ the pressure change after
substitution satisfies
\begin{equation}\label{eq:fineH}
 |D_x^2(\bar p+d^{9/4} I)|\leq d^{-2} k^{-1}\ee^{\lambda_0\tau}.
\end{equation}
\end{enumerate}
The physical additions may be cut off to vanish through $\tau=-J_2$
and agree with \eqref{eq:finefields} from $\tau=-J_2+1$ onwards.
At each fixed order the profiles, velocity and pressure gradient
have polynomial bounds in $k$. So does the first variation
of the flow. The powers are independent of the number of corrections.
\end{proposition}

We prove the proposition in the rest of this section, retaining
the estimates before substitution for Section~\ref{sec:matching}.

\subsection{Equations for one correction}
Take the ordinary mean-free parts as unknowns. The weighted
normalizations in \eqref{eq:finevelocity} and \eqref{eq:finefields}
determine the four fields by
\[
 f=f^\circ-\av{H f^\circ}\qquad(f=P,V,W,\Pi).
\]
For the thickness use $b_h=\partial_\tau H$ with $\av{b_h}=0$.
Recover $H$ by
\begin{equation}\label{eq:finethickness}
 H=1+\int_{-J_2}^\tau b_h(r,X,Y,Z_c,\xi)\dd r -\int_{-J_2}^0
    b_h(r,0,0,0,\xi)\dd r .
\end{equation}
Thus $H=1$ at the terminal center and the last integral drops
out of every positive order slow derivative.
Keep $P^\circ,V^\circ,W^\circ,\Pi^\circ,b_h$ supported on
$\supp\chi$. Multiply each new
$\theta$ by a fixed cutoff inside \eqref{eq:localbox} equal to
one on a larger box about $\supp\chi$, with fixed proportional
margins.

With $\mathcal L=D-\partial_\tau$, separate the principal terms
by defining
\begin{equation}\label{eq:fineremainder}
 \begin{aligned}
  R&=dL_d^{-1}(U_1+G_1)^\circ-
  \begin{pmatrix}
   \partial_\tau P^\circ+G V^\circ\\
   \partial_\tau V^\circ+B_0'P^\circ\\
   \partial_\tau W^\circ+\Pi^\circ
  \end{pmatrix},\\
  R_H&=E_H-b_h-\partial_X P^\circ,\\
  R_\theta&=-\mathcal L\Theta-\av{H W^\circ}.
 \end{aligned}
\end{equation}
Using $\av W=-\av{H W^\circ}$, $\av H=1$ and $\av{Hv}=0$, we have
\[
 \begin{aligned}
  E_\theta&=B_d^3+m_d^3+W^\circ-\partial_\tau\theta-\mathcal I b_h+R_\theta,\\
  \av{R_H}&=\av{E_H}=J_c^{-1}\nabla_d\cdot(J_c\av{H v_d})=0 .
 \end{aligned}
\]

Use the current fields in \eqref{eq:fineupdate} and
\eqref{eq:fineremainder}. Denote updated fields by a subscript
$+$. First solve
\begin{equation}\label{eq:finepair}
 \partial_\tau P^\circ_++G V^\circ_+=-R_1,\qquad \partial_\tau
    V^\circ_++B_0' P^\circ_+=-R_2,\qquad V^\circ_+(0)=\alpha_0\chi S .
\end{equation}
Write $V^\circ_+=v_++v_-$ and
$P^\circ_+=(\lambda/B_0')(v_--v_+)$. Then
\[
 (\partial_\tau\mp\lambda)v_\pm =-\tfrac12 R_2\pm\frac{B_0'}{2\lambda}R_1 .
\]
Integrate $v_-$ forward from $v_-(-J_2)=0$ and $v_+$ backward
from $v_+(0)=\alpha_0\chi S-v_-(0)$. Both kernels decay in
their respective directions. Recover the remaining fields by
\begin{equation}\label{eq:finerecover}
 \begin{aligned}
  b_{h,+}&=-\partial_X P^\circ_+-R_H,\\
  W^\circ_+&=\mathcal I b_{h,+}-R_\theta^\circ,\qquad \Pi^\circ_+=-\partial_\tau
    W^\circ_+-R_3,\\
  \partial_\tau\theta_+&=B_d^3+m_{d,+}^3+\av{R_\theta},\qquad\theta_+(0)=0 .
 \end{aligned}
\end{equation}
Here $m_{d,+}=L_d^{-1}F^{-1}(w_+\circ\mathcal X)$ from \eqref{eq:fineupdate}.
In the last equation use the new mean velocity and the old
remainder. Apply the cutoff to $\theta_+$ after integration.

Off $\supp\chi$ the fluctuations, $b_h$ and all slow
derivatives of $H$ vanish. The drift of $\theta$ by $B_d+m_d$
is independent of $\xi$, so $R_\theta^\circ=0$ there.
Thus the support conditions persist and $E_\theta$ is
independent of $\xi$ outside $\supp\chi$.
At every positive step \eqref{eq:finethickness} and \eqref{eq:finerecover} yield
the terminal conditions on $H,\theta$, while
\eqref{eq:finepair} yields \eqref{eq:fineterminal}.

\subsection{Uniform estimates for the updates}
Choose $0<\lambda_0<\min\{1,\inf\lambda/2\}$. With the weight
$\ee^{-\lambda_0\tau}$ the two kernels for $v_-,v_+$ satisfy
\[
 \int_{-J_2}^\tau\ee^{-(\lambda+\lambda_0)(\tau-r)}\dd r
    \leq\frac1{\lambda+\lambda_0},\qquad \int_\tau^0\ee^{-(\lambda-\lambda_0)(r-\tau)}\dd r
    \leq\frac1{\lambda-\lambda_0}.
\]
The normalized local derivatives of $\lambda,\lambda/B_0'$ are
$O_*(1)$ by \eqref{eq:chartshear}. Kernel derivatives through
order $j$ cost $O_*((1+|\tau-r|)^j)$, integrable against the
remaining exponential. Time derivatives follow from
\eqref{eq:finepair}. Thus the inverse costs $O_*(1)$.

For each fixed angular order $i_0\geq1$ enlarge the local norm
$\mathcal D^j$ to take the supremum over $\xi$ and include the
operators
\begin{equation}\label{eq:angleweights}
 \Id,\qquad L(\lambda_\zeta\partial_\xi)^i\quad(1\leq i\leq i_0).
\end{equation}
The first derivative is $N^{-1}\partial_\xi$. All these operators
are bounded on $S$ by \eqref{eq:Sbounds}. Each Leibniz term with
derivatives on both factors gains $L^{-1}$. Averages and periodic
primitives also cost only order dependent constants.

Let $D_j$ be the sum of these norms on
$P^\circ,V^\circ,W^\circ,\Pi^\circ,b_h,\theta$ and $E_j(w)$
of \eqref{eq:Enorm}. Apply the weight $\ee^{-\lambda_0\tau}$
after differentiation to all fields except $\theta$.
By \eqref{eq:finethickness}, $H-1$ costs at most
$2D_j/\lambda_0$ without the weight. Its positive order slow
derivatives satisfy the same bound with the weight, since
$\int_{-J_2}^\tau\ee^{\lambda_0(r-\tau)}\dd r\leq1/\lambda_0$.
For two collections of fields use $D_j,\widetilde D_j$ for
their norms and $D_j^{\rm diff}$ for the norm of their difference.
The subscript $+$ on a norm denotes its value after one update.

Since $b\geq1$, \eqref{eq:finescales} yields
$d^{1/4}\leq d^{1/8}\leq\alpha_0^2$.

\begin{lemma}\leavevmode\label{lem:finecontraction}%
For inputs with $D_{j+2},\widetilde D_{j+2}\leq\lambda_0/4$ we have
\begin{enumerate}
\item The new fields satisfy
\[
 D_{j,+}\lesssim_* k^2\big(\alpha_0+D_{j+2}^2\big).
\]
\item Their differences satisfy
\[
 D_{j,+}^{\rm diff}\lesssim_* k^2(\alpha_0^2+D_{j+2}+\widetilde D_{j+2})D_{j+2}^{\rm diff}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
First we show that the remainders in \eqref{eq:fineremainder} satisfy
\begin{equation}\label{eq:remainderbound}
 \|\ee^{-\lambda_0\tau}(R,R_H,R_\theta^\circ)\|_{\mathcal D^j}+
    \|\av{R_\theta}\|_{\mathcal D^j} \lesssim_* k(\alpha_0^2 D_{j+1}+D_{j+1}^2).
\end{equation}
Apply the weight after differentiation. The hypothesis ensures
$H\geq1/2$. The weighted normalization changes each ordinary
mean-free part by a quadratic term,
\[
 f-f^\circ=-\av{(H-1)f^\circ}\qquad(f=P,V,W,\Pi).
\]
Likewise $I-\mathcal I\Pi^\circ$ is quadratic by
$I_\xi=H\Pi$ and $\av{HI}=0$.

\emph{Thickness and angle.}
By \eqref{eq:chartunits}--\eqref{eq:scaledchart}, the coefficients
of $B_d\cdot\nabla_d$ in $X,Y,Z_c$ are $O_*(d^{1/4})$.
The terms of $\mathcal L$ from $m_d+v_d$ cost at most
$O_*(kD_{j+1})$ with the exponential weight, since
$\|m_d\|_{\mathcal D^{j+1}}\lesssim_* E_{j+1}(w)$ and
$\partial_X$ costs $k$.
In the thickness equation use
\[
 \begin{aligned}
  R_H&=(B_d+m_d)\cdot\nabla_d H+\partial_X(HP-P^\circ)\\
  &\quad+d^{1/4}\partial_Y(HV)+d^{11/8}\partial_{Z_c}(HW)
    +Hv_d\cdot\nabla_d\log J_c .
 \end{aligned}
\]
Here $HP-P^\circ$ is quadratic and $\nabla_d H$ decays.
For the angle,
\[
 \begin{aligned}
  R_\theta^\circ&=-(B_d+m_d)\cdot\nabla_d\mathcal I(H-1)
    -(v_d\cdot\nabla_d\Theta)^\circ,\\
  \av{R_\theta}&=-(B_d+m_d)\cdot\nabla_d\theta -\av{v_d\cdot\nabla_d\Theta+(H-1)W^\circ}.
 \end{aligned}
\]
The only term without decay is $-B_d\cdot\nabla_d\theta$.
It gains $d^{1/4}$ in the unweighted estimate for the mean.

\emph{Momentum.}
In \eqref{eq:finemomentum} the time derivatives cancel in $R$
after the ordinary projection. By \eqref{eq:localacc} the
difference of accelerations contributes the leading pair
$G V\mathbf e_1+B_0' P\mathbf e_2$ and the transport terms
\[
 (B_d\cdot\nabla_d)v_d+((m_d+v_d)\cdot\nabla_d)v_d+ (v_d\cdot\nabla_d)m_d .
\]
The first transport gains $d^{1/4}$, the other two are quadratic,
and the remaining terms are quadratic or gain $d^{3/8}$ on $v_d$.
The pressure contribution is
\[
 \begin{aligned}
  dL_d^{-1}G_1&=\diag(1,d,d^{-1/8})g^{-1} \Big(d^{1/8}\Pi\mathbf e_3\\
  &\qquad+d^{1/4}\diag(1,\eta_s,\eta_s) (\nabla_{X,Y,Z_c} I-\Pi\nabla_{X,Y,Z_c}\Theta)\Big).
 \end{aligned}
\]
The angular term is $\Pi\mathbf e_3+O_*(\delta)|\Pi|$ by
$g^{-1}=\Id+O_*(\delta)$. For the slow derivatives the largest
row factor is $d^{1/4}d^{-1/8}=d^{1/8}\leq\alpha_0^2$.
This yields \eqref{eq:remainderbound} with one slow derivative
and no extra angular derivative.

\emph{Recovery and differences.}
Lemma~\ref{lem:fineforce} costs two derivatives for $w_+$.
By \eqref{eq:finepair} and the kernel estimates above,
$P^\circ_+,V^\circ_+$ cost only the one derivative in
\eqref{eq:remainderbound}. Thus $b_{h,+}$ and $W_+^\circ$
cost two derivatives. To keep the same order for $\Pi_+^\circ$
use \eqref{eq:finepair} in \eqref{eq:finerecover},
\begin{equation}\label{eq:pressureprimitive}
 \begin{aligned}
  \partial_\tau b_{h,+}&=\partial_X(GV^\circ_++R_1)-\partial_\tau R_H,\\
  \Pi^\circ_+&=-\mathcal I\partial_\tau b_{h,+}+\partial_\tau R_\theta^\circ-R_3 .
 \end{aligned}
\end{equation}
For $\theta_+$ use $B_d^3=O_*(d^{3/8})$ and integrate over
an interval of length $J_2=O_*(1)$ without the weight.
The mean update \eqref{eq:fineforce} costs one factor $k$.
For the fluctuation, \eqref{eq:remainderbound} costs one and
$\partial_X$ in \eqref{eq:finerecover} and \eqref{eq:pressureprimitive}
costs at most one more.
For differences the terminal amplitude and $B_d^3$ cancel.
In \eqref{eq:remainderbound} the product rule replaces
$D_{j+1}^2$ by $(D_{j+1}+\widetilde D_{j+1})D_{j+1}^{\rm diff}$,
and the linear terms retain the factor $\alpha_0^2$.
Together with the difference estimate after Lemma~\ref{lem:fineforce}
this yields the second bound.
\end{proof}

Starting with zero, allow two fewer slow derivatives after
each update and keep the same angular orders. For any fixed
number of updates, Lemma~\ref{lem:finecontraction} yields
\begin{equation}\label{eq:finebounds}
 D_j\lesssim_* k^{-10},\qquad D_{j,+}^{\rm diff}\leq k^{-4}D_{j+2}^{\rm diff}.
\end{equation}
Indeed $k^2\alpha_0=k^{-10}$, $k^2(k^{-10})^2=k^{-18}$,
and the coefficient of the difference is $O_*(k^{-8})\leq k^{-4}$
for sufficiently large $\gamma,K$.

Write $E_w$ for the left side minus the right side of
\eqref{eq:finemean}. By \eqref{eq:fineupdate},
\eqref{eq:finepair} and \eqref{eq:finerecover} the residuals are
\[
 \begin{aligned}
  E_{H,+}&=R_{H,+}-R_H,\qquad E_{\theta,+}=R_{\theta,+}-R_\theta,\\
  dL_d^{-1}(U_{1,+}+G_{1,+})^\circ&=R_+-R,\qquad E_{w,+}=\mathcal F-\mathcal F_+ .
 \end{aligned}
\]
The angle identity holds wherever the cutoff for $\theta$ is one.
Reserving two slow derivatives for these differences,
\eqref{eq:finebounds} yields any prescribed inverse power accuracy.

\subsection{The pressure Hessian}
An angular derivative on the linear term could cost
$\alpha_0 N=k^4$. By \eqref{eq:pressureprimitive} and
$\av{b_{h,+}}=0$,
\[
 \partial_\xi\Pi_+=-\partial_\tau b_{h,+} +\partial_\xi(\partial_\tau
    R_\theta^\circ-R_3).
\]
Only the second term incurs the factor $N$ in \eqref{eq:angleweights}.
Both time derivatives are included in \eqref{eq:Zderivatives}.
Thus \eqref{eq:remainderbound} and \eqref{eq:finebounds} yield
\begin{equation}\label{eq:angpressure}
 \begin{aligned}
  \ee^{-\lambda_0\tau}|\partial_\xi\Pi_+| &\lesssim_* D_{1,+}+
    k N(\alpha_0^2D_2+D_2^2)\\
  &\lesssim_* k^{-10}+k^{1+16-20}=k^{-10}+k^{-3}.
 \end{aligned}
\end{equation}

At fixed angle each physical derivative costs $O_*(k/d^2)$.
Since $k^2 D_{2,+}\ll1$, the slow derivatives of the graph satisfy
\[
 |\nabla_x\Psi|\lesssim_* r_v^{-1},\qquad |D_x^2\Psi|\lesssim_* (d^2r_v)^{-1}.
\]
By \eqref{eq:graphhessian} with $P=I$, $L=\nabla_x\Psi$ and
\eqref{eq:angpressure}, since $d^{9/4}/r_v^2=d^{-2}$,
\[
 \ee^{-\lambda_0\tau}d^{9/4}|(D_x^{\rm phys})^2 I| \lesssim_*
    d^{-2}\big(k^2D_{2,+}+k^{-3}\big).
\]
For the mean pressure, one derivative on \eqref{eq:finepressure}
costs $O_*(k/d^2)$, so its weighted Hessian is
$O_*(d^{-2}k^2 D_3)$. Since $k^2D_3=O_*(k^{-8})$,
we obtain \eqref{eq:fineH}.

\subsection{Physical errors and cutoff in time}
By $H\geq1/2$, \eqref{eq:angleweights} and \eqref{eq:finebounds},
solving \eqref{eq:finegraph} for the angle costs only powers of $k$
at fixed orders. The only angular derivative on an error is
$\partial_\xi E_\theta$ in the divergence,
so $i_0=j+1$ suffices for physical order $j$. For $A=U_1+G_1$,
\eqref{eq:finemeanidentity} yields
\[
 F A-\diver_x\mathcal R =F(A^\circ-\av{HA^\circ})-d^{-1}\av{E_H Fv}.
\]
The right hand side is negligible by \eqref{eq:finetarget}.
The fluctuation errors have compact support. The mean error
is $f_e+d^{-1}E_w$, with $f_e$ from \eqref{eq:wavetrial}.
By \eqref{eq:physicalerror}, \eqref{eq:auxiliaryorders} and
\eqref{eq:Bnorm}, both terms are
negligible globally in $L^2$ with the required derivatives.

Use a smooth cutoff $0\leq\mu\leq1$ rising from zero to one on
$[-J_2,-J_2+1]$ with derivatives bounded independently of $k$.
Multiply both physical additions in \eqref{eq:finefields} by
$\mu$, retaining $u_e,p_e$ at earlier times.
All changes on the transition, with each fixed number of
derivatives, cost a polynomial times $\ee^{-\lambda_0 J_2}$
by \eqref{eq:finebounds}, since the unweighted factors always
multiply a decaying factor. As $J_2=(\log k)^2$, we retain the
accuracy and \eqref{eq:fineH}. We will correct the divergence
only after inserting the pulse of Section~\ref{sec:localization}.

\subsection{Particle paths}
Allow an additional negligible velocity with chart components
$g_0$ on any initial part of the interval. In the larger box
where the mean angle equation holds, use independent variables
$(X,Y,Z_c,\xi)$. With dots denoting derivatives in $\tau$,
the chart motion and \eqref{eq:finegraph} yield
\[
 \begin{aligned}
  (\dot X,\dot Y,\dot Z_c)^\top &=\diag(1,d^{1/4},d^{11/8})\big(B_d+\mu(m_d+v_d)+L_d^{-1}g_0\big),\\
  H\dot\xi&=E_\theta+\big((\mu-1)(m_d+v_d)+L_d^{-1}g_0\big)
    \cdot(\mathbf e_3-\nabla_d\Theta).
 \end{aligned}
\]
By the estimate on $E_\theta$ before substitution and the
decay at entry on the support of $\mu-1$, the fourth rate
remains negligible through one derivative even in the
variable $N\xi$. Since $\partial_{N\xi}=N^{-1}\partial_\xi$
and $\eta_s/d=d^{1/4}$, the first three rates and their
derivatives in $(X,Y,Z_c,N\xi)$ are bounded by
\[
 O_*\big(k(d^{1/4}+D_1)\big)=o(h/J_2)
\]
by \eqref{eq:scaledchart} and \eqref{eq:finebounds}.
Thus every path meeting $\supp\chi$ remains in the larger box
throughout the interval, since the margins in $X$ are comparable
to $h$ and those in $Y,Z_c$ are fixed. By \eqref{eq:relbounds}
the first variation is bounded in both directions. Restriction
to \eqref{eq:finegraph} costs only polynomial powers.

For trajectories avoiding the closed support of $\chi$ use
$(\sigma,Y,Z_c)$ with $\sigma$ from \eqref{eq:stretch}. The rates are
\[
 \frac d{D_0}(B^1+\mu m^1+g_0^1),\qquad \frac d\delta(B^i+\mu
    m^i+g_0^i),\quad i=2,3 .
\]
These and their first derivatives have integrals $o(1)$ by
\eqref{eq:Dweights}, \eqref{eq:oldglobal} and
$d\eta_s/D_0\leq d^{1/4}$. Avoidance persists in a neighborhood
by compactness of the time interval, so the two estimates cover
all paths. All powers are independent of the number of updates.
This completes the proof of Proposition~\ref{prop:prepare}.

\section{Insertion of the accelerating flow}\label{sec:matching}

To apply Proposition~\ref{prop:localization} we express the
equations for the prepared shear in the variables of the
accelerating flow. We identify $\xi=\zeta$ before evaluating
the profiles on their graphs. In the units \eqref{eq:units} with hats suppressed,
the durations $T_p,T_2$ of acceleration and preparation are
\begin{equation}\label{eq:twolengths}
 T_p=J_p r_h/\alpha,\qquad T_2=d J_2,\qquad J_p=(\log N)^2,\qquad J_2=(\log k)^2 .
\end{equation}
By Table~\ref{tab:lengths} we have
$T_p\ll T_2\ll\min(\eps,a_0)$.
In this section $X,\tau,h$ denote the slow variable, time and
thickness of Section~\ref{sec:localization}, respectively. We
write $1/k$ for the wavelength parameter of the old oscillation
and keep $\delta=d^{3/4}$ for the tangential length of the
preparation. In \eqref{eq:scalednorm} the length multiplying
$X$ derivatives is $\lambda_X=N^{-2b_v}$, as in \eqref{eq:scaledlengths}.

\subsection{Change of coordinates}
With origin at $y_0$, rotate the horizontal axes by $\pi/4$
and translate with the terminal mean velocity at the center,
\[
 O=\left(\frac{P_f+Q_f}{\sqrt2},\frac{Q_f-P_f}{\sqrt2},N_f\right),
    \qquad c_v=(u_e+w)(0,0),\qquad x_o=c_v t+Ox .
\]
Thus $O^\top Q_f=(1,1,0)^\top/\sqrt2$ and $x_o$ is the old
position corresponding to $x$. The third coordinate $z_*$ of
$\mathcal X^{-1}$ satisfies
\[
 z_*(0,x_o)=x_o\cdot N_f,\qquad (\partial_t+U_b\cdot\nabla)z_*=0 .
\]

Use $\tau=\alpha t/r_h$, $X=x/r$ as in \eqref{eq:fast} on
$[-T_p,0]$, where the preparation cutoff is one. For the
prepared profiles write
\[
 f^\sharp(\tau,X,\zeta)=f\big(t/d,\diag(d^2,\delta,\delta)^{-1}
    \mathcal X^{-1}(t,x_o),\zeta\big).
\]
Evaluate physical fields at $(t,x_o)$ and $F$ in the corresponding
chart. The given fields of Section~\ref{sec:localization} are
\begin{equation}\label{eq:basechange}
 \begin{aligned}
  u_b&=\alpha^{-1}O^\top(u_e+w-c_v),\qquad p_b=\alpha^{-2}(p_e+\bar p),\qquad Q_b=0,\\
  h_b&=H^\sharp,\qquad \Theta_b=\Theta^\sharp+(x_3-z_*(t,x_o))/r_v,\\
  V_b&=\alpha^{-1}L_\ell^{-1}O^\top F(dP^\sharp,V^\sharp,d^{9/8} W^\sharp)^\top,\\
  \ell^2(P_b,\Pi_b)&=\alpha^{-2}d^{9/4}(I^\sharp,\Pi^\sharp).
 \end{aligned}
\end{equation}
All fields are independent of the fast horizontal variable $y$.
The angle averages are unchanged, so
\[
 [h_b V_b]=0,\qquad \av{h_b\Pi_b}=\av{h_b P_b}=0,\qquad \partial_\zeta
    P_b=h_b\Pi_b,\qquad \diver_X u_b=0 .
\]
In \eqref{eq:profilesub} take $v_b=V_b-[V_b]$,
$\pi_{0,b}=\Pi_b-\av{\Pi_b}$ and $\theta_b=\av{\Theta_b-\zeta}$.
The graphs in \eqref{eq:layergraph} and \eqref{eq:finegraph}
agree exactly,
\begin{equation}\label{eq:graphagree}
 \frac{x_3}{r_v}-\Theta_b=\frac{z_*(t,x_o)}{r_v}-\Theta^\sharp=\Psi^\sharp .
\end{equation}

In terms of the mean residual $E_w$ in \eqref{eq:finemean}
and $f_e$ in \eqref{eq:wavetrial}, the errors in
\eqref{eq:profilesystem} are
\begin{equation}\label{eq:baseerrors}
 \begin{aligned}
  (E_h^b,E_\theta^b)&=\frac{r_h}{\alpha d}(E_H^\sharp,E_\theta^\sharp),\\
  E_v^b&=\frac{r_h}{\alpha^2}L_\ell^{-1}O^\top F (U_1^\sharp+G_1^\sharp)^\circ,\qquad
    E_m^b=\frac{r_h}{\alpha^2}O^\top (f_e+d^{-1}E_w) .
 \end{aligned}
\end{equation}
Indeed $V_T^b=u_b+L_\ell V_b=\alpha^{-1}O^\top(u_e+w+Fv^\sharp-c_v)$.
Taking $\nabla_{x_o}$ in physical positions at fixed $\xi$,
we have for scalar profiles
\[
 \nabla_s f^\sharp=r_h O^\top(\nabla_{x_o}f)^\sharp,\qquad
    (\partial_\tau+V_T^b\cdot\nabla_s)f^\sharp=\frac{r_h}{\alpha d}(Df)^\sharp ,
\]
since the translation cancels in the material derivative.
Here $D$ is as in \eqref{eq:finegeometry}. Applying these rules
to $h_b$ and \eqref{eq:graphagree}, and using
$\nabla_s\cdot V_T^b=(r_h/\alpha)(\diver_{x_o}(Fv))^\sharp$,
yields the first line of \eqref{eq:baseerrors}.

For $E_v^b$ use \eqref{eq:layererror}. The fluctuation pressure
contributes
\[
 \ell^2\big(\nabla_s P_b+\Pi_b\nabla_s\Psi^\sharp\big)
    =\frac{r_h}{\alpha^2}O^\top F G_1^\sharp .
\]
By \eqref{eq:finemomentum} the change in acceleration is
$r_h O^\top F U_1^\sharp/\alpha^2$. The projection $P_0$ removes
the terms independent of angle and acts as $f\mapsto f^\circ$
on the others. Finally the stress becomes
$\alpha^{-2}O^\top\mathcal R O$, so the mean error before rescaling
is $f_e+d^{-1}E_w$. All factors in \eqref{eq:baseerrors} cost
only fixed powers of $k$ at fixed orders.

\subsection{Comparison with the incoming shear}
We check \eqref{eq:baseconditions} with $c_0$ independent of
$b$, the derivative orders and the numbers of corrections.
At each positive angular order the weight in \eqref{eq:scalednorm}
is $L^{-1}$ times the weight in \eqref{eq:angleweights}.

\emph{Derivative bounds.}
For $u_e,w$, the first derivatives of the chart and its inverse,
and $H,\Theta-\xi,P,V,W,I,\Pi$ of the preparation, we have
\[
 \|\partial_{t,x_o}^i(\lambda_\zeta\partial_\xi)^j f\|_\infty
    \lesssim_* (k/d^2)^i .
\]
For $u_e$ this is \eqref{eq:physicalold}. For $w$ and the
profiles use \eqref{eq:Enorm} and \eqref{eq:finebounds}.
Each unscaled derivative costs $k$ and contributes at most
$d^{-2}$ from $D_0^{-1},d^{-1},d^{-2},\delta^{-1}$.
Positive order derivatives of the chart and its inverse are
$O_*(1)$, also for time derivatives at fixed position.

Since $|c_v|=O_*(1)$, the change of variables
$\nabla_X=rO^\top\nabla_{x_o}$,
$\partial_\tau=(r_h/\alpha)(\partial_t+c_v\cdot\nabla_{x_o})$
yields, before the factors in \eqref{eq:basechange},
\begin{equation}\label{eq:slowgain}
 \|\partial_X^i\partial_\tau^j(\lambda_\zeta\partial_\zeta)^l
    f^\sharp\|_\infty \lesssim_* (k\ell^4)^i(k\ell^8/\alpha)^j .
\end{equation}
Here $k=N^{1/16}$, $k/\alpha\leq N$ for large $N$, and
the last choice of $\gamma$ bounds every required $O_*(1)$
factor by $N$. Thus \eqref{eq:slowgain} controls $u_b$ globally.
For fixed $N$ the fields $u_b,R_b$ and all their derivatives
are bounded. The projections preserve finiteness at each order,
and $x_3-z_*$ is bounded by the vertical displacement of the
chart and the translation.

\emph{Support.}
Enlarge the terminal support box in two steps with fixed
proportional margins inside the box where the angle equation
holds. Use their terminal images in $X$ as $\mathcal K,\mathcal O$.
These regions can stay fixed during $[-T_p,0]$. The physical
margin is at least $k^{-c}d^2/k$ by the chart bounds, while the
motion of the chart and the translation cost at most
\[
 C N^c T_p\leq C N^c J_p d^2\ell^8/\alpha\ll k^{-c}d^2/k
\]
for large $b$. Likewise $3r\ll k^{-c}d^2/k$, so
$\overline B_3\subset\operatorname{int}\mathcal K$.
By \eqref{eq:localbox} and the unit Jacobian of the terminal
chart \eqref{eq:chart},
\[
 r^3|\mathcal O|\lesssim d^2\delta^2/k .
\]
Outside $\mathcal K$ we have $V_b=\Pi_b=0$, and
\eqref{eq:finethickness} with $b_h=0$ there shows that $h_b$
depends only on $\zeta$.

\emph{Vertical velocity, pressure and translation.}
The first two entries of the last row of $O^\top F$ are
$O_*(\delta)$ by \eqref{eq:chartbounds}. Thus in the normalized
norms on $\mathcal O$,
\[
 |(V_b)_3|_{j,0}\lesssim N^c\frac{\delta}{\ell},\qquad
    |P_b,\Pi_b|_{j,0}\lesssim N^c\frac{d^{9/4}}{\ell^2}.
\]
Here $d^{9/8}\leq\delta$ and both bounds are $O(N^c\ell)$.
The derivatives on $F$ preserve
the gain $\delta$ by the slow chart bounds and the factors
$r,r_h/\alpha$.

The correction to $\Theta^\sharp$ vanishes at zero time. Its time
derivative is
\[
 \partial_\tau\frac{x_3-z_*(t,x_o)}{r_v} =\frac{(U_b-c_v)\cdot\nabla z_*}{\alpha\ell}.
\]
At the terminal center the numerator is $-(B^3+m^3)$ and hence
$O(N^c d^{9/8})$ by \eqref{eq:chartshear}, \eqref{eq:Enorm}
and \eqref{eq:finebounds}. Throughout the box the diameter in
old positions is $O_*(\delta)$, the bounds on $U_b$ are slow
and $\nabla z_*=N_f+O_*(|t|)$. Thus the numerator is
$O(N^c\delta)$ also with the indicated normalized
derivatives, since each positive derivative on a slow field
gains at least $d^2$. Using \eqref{eq:slowgain} on $\theta^\sharp$
and integrating from time zero, we obtain
\[
 |\theta_b|_{j,0;\,\mathcal O} \lesssim J_p N^c\left(\ell^8+\frac{\delta}{\ell}\right)
    \lesssim N^c\ell .
\]

\emph{The center.}
At $\tau=0$, $X=0$,
Proposition~\ref{prop:prepare} yields
\[
 H^\sharp=1,\qquad \Theta^\sharp=\zeta,\qquad V^\sharp=\alpha_0
    S(\zeta),\qquad F=\Id,\qquad u_b=0 .
\]
Thus the horizontal components of $V_b$ are
\[
 ((V_b)_1,(V_b)_2)=(S,S)+\frac{dP^\sharp}{\sqrt2\alpha}(1,-1)
\]
as functions of $\zeta$. Integrating \eqref{eq:slowgain}
along the segments $(0,0)$ to $(\tau,0)$ to $(\tau,X)$, we obtain
\[
 |f^\sharp-f^\sharp(0,0,\cdot)|_{j,0;\,|X|\leq3} \lesssim_* k\ell^4+J_p
    k\ell^8/\alpha .
\]
For positive orders in $X,\tau$ the same bound follows directly.
Even after division by $\alpha\ell$ in $L_\ell^{-1}u_b$ this
is $O(N^c\ell^3)$. Since $h_b\geq1/2$ and $d=\ell^{72}$,
the center values and the preceding estimates yield
\eqref{eq:baseconditions}.

\subsection{A divergence-free approximate solution}
Apply Proposition~\ref{prop:localization} and return to the old
axes and positions. Let $f,g$ denote the physical momentum
error and divergence. By \eqref{eq:baseerrors} and
\eqref{eq:layergrad}--\eqref{eq:layererror} we can achieve
\[
 \|\partial_t^i(f,g)\|_{C_t H^j}\leq k^{-D}
\]
for any prescribed $D$ and fixed orders $i,j$. Indeed implicit
differentiation in \eqref{eq:layergraph} costs only polynomial
powers since $h\geq N^{-c}$. We need at most $i+j+1$ layer
derivatives, including $\partial_\zeta E_\theta$ in the divergence.
For the fluctuations and the changes of mean fields the
conversion to physical $L^2$ costs at most
$(r^3|\mathcal O|)^{1/2}$ times their respective local and global
norms in Proposition~\ref{prop:localization}. For the original
mean error use \eqref{eq:finemean} and \eqref{eq:baseerrors}.
The fields join in time by \eqref{eq:graphagree}. The
fluctuations vanish on $\mathcal O\setminus\mathcal K$, so
their extension by zero is smooth.

Since $g$ is the divergence of the compactly supported
fluctuations, $\int g=0$. The chart boxes stay in a fixed
physical ball by \eqref{eq:twolengths} and the bound on $U_b$.
Apply \eqref{eq:compactcorrection} there on the whole interval,
leaving the pressure unchanged. As in Section~\ref{sub:waveexact}
the momentum error remains negligible with a fixed number of
extra orders. Denote the resulting
solenoidal trial velocity and pressure by $u^*,p^*$. They agree
with $u_e,p_e$ up to $-T_2$ and $p^*-p_e$ satisfies
\eqref{eq:fineH} on $[-T_2,-T_p]$.

\subsection{Velocity and pressure on the last interval}
Return to the moving frame and fast coordinates
$(x_1/r_h,x_2/r_h,x_3/r_v)$. Their rates in $\tau$ are, up to
negligible errors,
\[
 L_\ell^{-1}u_m+(U,B,W).
\]
For $|X|\leq2$ these differ in spatial $C^1$ from
\eqref{eq:layervel} at delay $\tau_0(X)$ by at most $C N^c\ell$.
At fixed $\zeta$ this follows from \eqref{eq:baseconditions}
and Proposition~\ref{prop:localization}, since the mean change
costs at most $C N^c\delta_h/\ell=C N^c\ell^3$.
At fixed height the change of label is bounded by
$\|\Theta-Z\|_\infty/\inf h$, with $Z$ the model graph.
Implicit differentiation yields the same comparison through
one derivative up to a polynomial factor. Each fast derivative
on $X$ contributes at most $\delta_h$. The inverse lengths in
\eqref{eq:scalednorm} are independent of $b$.

For the scaled physical Hessian $H_T$ in \eqref{eq:physicalH},
the old pressure contributes
\[
 (r_h/\alpha)^2\|D^2(p_e+\bar p)\|_\infty \lesssim N^c (r_h/\alpha)^2
    d^{-2}\lesssim N^c d^2\ell^{16}
\]
by \eqref{eq:sharpH}, \eqref{eq:physicalold} and
\eqref{eq:finepressure}. The new mean pressure costs
$C N^c\delta_h^2$ by \eqref{eq:meanest}. Since
$\ell M_v=\mathbf e_3-\ell\nabla_s\Theta$, the remaining terms yield
\[
 H_T=Q_{yy}\mathbf e_1\otimes\mathbf e_1+ \frac{\Pi_\zeta}{h}\mathbf e_3\otimes\mathbf e_3+O(N^c\ell).
\]
Thus on $|X|\leq2$ the same label comparison as for the velocity
bounds the difference from \eqref{eq:layerH} by $C N^c\ell$.
For $|X|\geq1$ there is no $y$ dependence and
$|\Pi|+|\Pi_\zeta|\lesssim N^c\ell$ in $\mathcal O$ by
the bounds on $\Pi_b$ above and Proposition~\ref{prop:localization}.
Outside $\mathcal O$ the pressure fluctuations vanish. Hence
\begin{equation}\label{eq:matchedH}
 \sup_{|X|\geq1}|H_T|\leq C N^c\ell .
\end{equation}

At $\tau=0$, $x=r_v\mathbf e_3$, the fast horizontal coordinate is
zero and the height is one. For the model $Z(0,0,1)=1$ since
$h$ is even with period two and average one. At zero delay
$U(0,0,1)=N+O(L^{-1})$ by \eqref{eq:toplayer}. Since $X=\delta_h\ell\mathbf e_3$,
the delay changes this value by at most $C N^c(\delta_h\ell)^2$
by \eqref{eq:delay}. Also $|c_v|=o(\alpha N)$ by
\eqref{eq:finebounds}, $u_e=O_*(1)$ and the last choice of
$\gamma$. In the original axes with origin still at $y_0$, we have
\begin{equation}\label{eq:matchedspeed}
 |u^*(0,r_v N_f)|\geq\alpha N/2,\qquad \sup_{[-T_2,0]\times\R^3}|u^*|\lesssim k^4 .
\end{equation}
For the upper bound use $|U|\leq2w\lesssim N$ for the model,
$|S|\leq2$ and the factor $\ell$ on its third component.
Outside the central region we use \eqref{eq:basechange} at
any angle, \eqref{eq:finebounds} and the small change of the
profiles. On $[-T_2,-T_p]$ the same upper bound follows from
\eqref{eq:finefields}, since $u_e=O_*(1)$ and the two velocity
additions are $O_*(k^{-10})$ by \eqref{eq:finebounds}.

\subsection{Estimates on the flow}
The preceding conversions yield polynomial Sobolev and supremum
bounds on the velocity and pressure gradient at fixed orders.
For the flow up to $-T_p$ use Section~\ref{sec:preparation},
including the negligible divergence correction. On $[-T_p,0]$
the change of $X$ is at most $C\delta_h J_p N^c$ by
\eqref{eq:matchedspeed}.

On cubes of side $2/\ell$ in the fast coordinates meeting
the terminal region $|X|\leq3/2$, freeze $X$ at the center.
Even the concentric cubes of triple side length lie in $|X|\leq2$ since
$\delta_h/\ell=\ell^3$. By the bounds after \eqref{eq:meanzero}
and $\|\nabla X\|_\infty\leq\delta_h$, the errors from freezing
in spatial $C^1$ for the rates and in supremum norm for the
Hessian are at most $C N^c\delta_h/\ell$. Including the
comparison with the model above, the total error is at most
\begin{equation}\label{eq:freeze}
 C N^c(\ell+\delta_h/\ell)\lesssim N^c\ell .
\end{equation}
The flow comparison in the proof of Corollary~\ref{cor:boxes}
therefore bounds the first derivatives of the terminal flow
and its inverse by powers of $N$ for large $b$, including for
infinite delay.

For terminal $|X|\geq3/2$ the paths stay in $|X|>1$. A path
meeting $\mathcal K$ stays in $\mathcal O$, since the
displacement is smaller than the margin $k^{-c}d^2/(kr)$ in
$X$. Thus the angle equation holds to the prescribed precision
throughout the path. Here
the profiles are independent of $y$. Write $v_0$ for the
negligible change in $V_T$ due to the divergence correction.
In the independent variables $(X,\zeta)$, \eqref{eq:layergraph}
is preserved by
\[
 \dot X=\delta_h(V_T+v_0),\qquad \dot\zeta=\frac1h\left(E_\theta+(v_0)_3/\ell
    -\delta_h v_0\cdot\nabla_X\Theta\right)
\]
with the dot denoting differentiation in $\tau$. The rates
have $C^1$ norm at most $C\delta_h N^c$ by \eqref{eq:baseconditions},
\eqref{eq:baseerrors} and Proposition~\ref{prop:localization}.
Thus \eqref{eq:relbounds} bounds the first variation. Restriction
to the graph costs polynomial powers. A path missing the closed
region $\mathcal K$ has a neighborhood where
$\dot X=\delta_h(u_m+v_0)$, with the same $C^1$ bound.

These bounds on the first variation of the terminal maps and
their inverses extend to all subintervals by composition. In
particular they control the deformation gradient in
\eqref{eq:trialnorm} in the original units.

\subsection{Second variation on the new ball}
In the old terminal positions with origin at $y_0$, take
$B=B_{3r/2}(0)$ for the new ball of Proposition~\ref{prop:main}.
Apply Corollary~\ref{cor:boxes} on $[-J_p,0]$ with time unit
$r_h/\alpha$. Under \eqref{eq:constraint} we obtain
\begin{equation}\label{eq:matchedaction}
 A_{[-T_p,0],B}\geq\tfrac12 N^{-\gamma_0} E_{[-T_p,0],B}.
\end{equation}
Indeed each cube meeting $\overline B_{5r/4}(0)$ in physical lengths
lies compactly inside $B$ since the variation in $X$ is
$O(\ell^3)$, and satisfies \eqref{eq:boxcomparison} by
\eqref{eq:freeze}. On all other cubes, paths ending in $B$
stay in $|X|>1$, so $|H_T|\lesssim N^c\ell$ by
\eqref{eq:matchedH}. Neither case requires initial or lateral
boundary conditions.

Fix $b_v$ as in
Section~\ref{sec:layers} and then $b_s$ as in
Proposition~\ref{prop:linear}. With $\gamma_0$ from
Proposition~\ref{prop:action}, take $b$ sufficiently large in
Corollary~\ref{cor:boxes}, Proposition~\ref{prop:localization}
and the comparisons above and below involving only fixed orders.
The powers in the ordinary physical estimates at fixed orders
are now independent of the numbers of corrections. We specify
the accuracy required of these corrections at the end of the
next section.

\section{Proof of the main iteration}\label{sec:conclusion}

To finish Proposition~\ref{prop:main} we must preserve the speeds
and second variation on $\Omega$ and the shear near the edge
of the supporting ball. On the two final intervals we use a
local estimate with logarithmic dependence on the global
derivative bound.

\subsection{A local estimate in a ball}
In this subsection we work in the original units. Let $v,\pi$
be a smooth approximate solution on $[-T,0]$, with
$v,\partial_t v,\nabla\pi\in C_t L^2$, and write
\[
 \partial_t v+(v\cdot\nabla)v+\nabla\pi=f,\qquad \diver v=0,\qquad
    \|f\|_{C_t H^4}\leq1 .
\]
Let $M,M_2$ be upper bounds satisfying
\[
 2\leq M\leq M_2,\qquad \|v\|_\infty\leq M,\qquad \|v\|_{C_t C_x^2}\leq M_2 .
\]

\begin{lemma}\label{lem:local}
Let $x_*\in\R^3$, $0<r_0\leq1$ and assume
\[
 r_0\|Dv(-T)\|_{L^\infty(B_{r_0}(x_*))}\leq M/4,\qquad TM\log M_2\leq c r_0
\]
for a sufficiently small absolute $c>0$. Then on
$[-T,0]\times B_{r_0/2}(x_*)$ we have $|Dv|\lesssim M/r_0$ and
\begin{equation}\label{eq:localpressure}
 |\nabla^{i+1}\pi|+|(\partial_t+v\cdot\nabla)\nabla^i v|
    \lesssim M^2 r_0^{-1-i}\log M_2,\qquad i=0,1 .
\end{equation}
\end{lemma}

\begin{proof}
For a large absolute $C_0$ write
\[
 V=C_0 M\log M_2,\qquad b(t,x)=r_0-|x-x_*|-V(t+T).
\]
Assume $b|Dv|\leq M$ in $b>0$ up to time $t$. At $(t,x)$
with $b=b(t,x)>0$ we first derive \eqref{eq:localpressure}
with $b$ in place of $r_0$. By projection
$\nabla\pi=\nabla p[v]+\QQ f$ with $\|\QQ f\|_{C_t C_x^1}\lesssim1$.

For fixed $s>0$ use \eqref{eq:kernelparts}. Since
$-\Delta p[v]=\tr((Dv)^2)$,
\[
 \|\nabla(p[v]-\chi_s*p[v])\|_{C^1} =\|\nabla(G-G_s)*\tr((Dv)^2)\|_{C^1}\lesssim s M_2^2 .
\]
Here the extra derivative falls on the source.

Write $\delta_z v=v(t,x-z)-v(t,x)$. The bootstrap bound for
$|z|\leq b/2$ and the global speed bound yield
$|\delta_z v|\lesssim M\min(1,|z|/b)$. For $i=0,1$,
\[
 D^{1+i}(\chi_s*p[v])(x)=\sum_{j,l}\int_{\R^3}D^{1+i}\partial_j\partial_l G_s(z)\,\delta_z
    v_j\,\delta_z v_l\dd z .
\]
Indeed the cross terms vanish by $\diver v=0$ and the constant
term by zero integral of the differentiated kernel. Taking
$s=b/M_2^2$ after differentiation, \eqref{eq:smoothkernel}
bounds the right hand side by
\[
 C M^2\int_0^\infty\frac{\min(1,r^2/b^2)r^2}{(s+r)^{4+i}}\dd r
    \lesssim M^2 b^{-1-i}\log M_2 ,
\]
splitting at $s,b$. The velocity equation and
$(\partial_t+v\cdot\nabla)Dv=-(Dv)^2-D^2\pi+Df$
yield the material derivative bounds.

Along trajectories $b'\leq-(V-M)$ almost everywhere. Hence
where $M/2\leq b|Dv|\leq M$,
\[
 (b|Dv|)'\leq -(V-M)\frac{M}{2b}+C M^2 b^{-1}\log M_2<0
\]
for $C_0$ large. This precludes a first crossing of $M$, since
$b|Dv|\leq M/4$ initially and vanishes on the lateral boundary.
Taking $c$ small enough that $VT\leq r_0/4$ ensures $b\geq r_0/4$
on the stated ball.
\end{proof}

\subsection{Comparison along the old and new paths}
Take the auxiliary trial $u_a,p_a$ from
Section~\ref{sec:waves}. Require errors below $K^{-3}$ in
\eqref{eq:iterationpaths} and in the first estimate of
\eqref{eq:iterationvelocity}. The second variation on $\Omega$
has lower bound $1/(2K)$.

Take the second trial $u_e,p_e$ of \eqref{eq:wavetrial}.
We now distinguish original and hatted units as in \eqref{eq:units}.
By \eqref{eq:basewave}, \eqref{eq:anglebounds}, \eqref{eq:sharpH}
and the negligible divergence correction,
\begin{equation}\label{eq:secondestimate}
 \begin{aligned}
  \|u_e-u_a\|_\infty&=O_*(h),\\
  D^2\widehat p_e(\widehat t,x)&\leq D^2\widehat p_a(\widehat t,x)
    +\big(C\ee^{c\widehat t/\eps}+O_*(h)\big)\Id ,
 \end{aligned}
\end{equation}
where $c>0$ and again $h=k^{-1}$. Outside the image under
$Y_a$ of the supporting ball only the slow mean and small
corrections remain, so there
\[
 |D(u_e-u_a)|+|D^2(p_e-p_a)|=O_*(h).
\]

Use $u^*,p^*$ from Section~\ref{sec:matching} in original units
and denote the corresponding terminal flow by $Y^*$. Take
\[
 T=T_2/a_0,\qquad M=k^8,\qquad M_2=k^C
\]
with $C$ large enough for the physical derivative bounds.
Through $-T$ the trial is $u_e$. On $[-T,0]$ the global
hypotheses of Lemma~\ref{lem:local} follow from
\eqref{eq:matchedspeed}, $a_0\leq K$ and the momentum error
bound. Take $\gamma$ large enough that $M$ also dominates the
fixed low order bounds on the auxiliary trial.
By \eqref{eq:finescales} and \eqref{eq:twolengths},
\begin{equation}\label{eq:shorttime}
 T\leq K k^{-1152b}(\log k)^2,\qquad T M^2 h^{-2}\log M_2\leq h^2 .
\end{equation}

Up to $-T$ use \eqref{eq:secondestimate}, and thereafter
$|u^*-u_a|\leq2M$. By \eqref{eq:relflow}--\eqref{eq:relbounds}
and the polynomial bounds on $Y_a,Y_a^{-1}$,
\begin{equation}\label{eq:positionchange}
 \|Y_a^{-1}\circ Y^*-\Id\|_\infty+\|Y^*-Y_a\|_\infty=O_*(h+TM)=O_*(h).
\end{equation}
For $y\in\Omega$, $|y-y_0|\geq K^{-1}$ and the supporting
radius is less than $K^{-2}/10$. Thus the auxiliary label
of $Y^*(t,y)$ stays outside
the supporting ball. Up to $-T$ we obtain on these paths
\begin{equation}\label{eq:oldlocal}
 \big| (u^*,Du^*,D^2p^*)\circ Y^*-(u_a,Du_a,D^2p_a)\circ Y_a\big|=O_*(h)
\end{equation}
by changing positions only in the auxiliary fields.

\emph{A smaller slope on the same rise.}
In original time write $\chi(t,x)$ for the cutoff transported by
$u_a$. On the terminal surface $\phi_f=0$ in
\eqref{eq:terminalphase}, translated back to $y_0$, choose $y_*$ with
\[
 \chi(0,y_*)=\sqrt k\,\Delta,\qquad R_*/2\leq |y_*-y_0|\leq R_* .
\]
Indeed this graph joins the center to the boundary of the
supporting ball and $0<\sqrt k\,\Delta<1$.
By \eqref{eq:flatcutoff}, $|\nabla\log(\chi(0,\cdot)+\Delta)|=O_*(1)$.
Consequently
\begin{equation}\label{eq:cutoffslope}
 \frac{\chi(t,x)}{\Delta}=\sqrt k+O_*(k^{-1/2}) \quad\text{if}\quad
    |Y_a(t)^{-1}(x)-y_*|=O_*(h),
\end{equation}
since $\chi+\Delta$ changes by a factor $1+O_*(h)$.

Follow $a_0 U_b(a_0t,\cdot)$ backward from $y_*$ to
$x_*$ at $-T$. Choose the next particle by
\begin{equation}\label{eq:nextparticle}
 y_1=Y^*(-T)^{-1}(x_*),\qquad z(t)=Y^*(t,y_1).
\end{equation}
Exact transport by $U_b$ yields
$\phi(-a_0T,x_*)=\phi_f(y_*)=0$, hence
$\xi_{\rm old}(-a_0T,z(-T))=0$ by \eqref{eq:wavegraph}.
Both speeds on $[-T,0]$ are bounded by $M$, so
\[
 |y_1-y_*|\leq |y_1-x_*|+|x_*-y_*|\leq 2TM\ll h^2 .
\]

Apply Lemma~\ref{lem:local} with radius $h/8$ at each
$y\in\Omega\cup\{y_1\}$. Since $\|Y_a(-T)-\Id\|_\infty=O_*(T)$,
the balls about $\Omega$ miss the transported support at $-T$.
Throughout $B_{h/8}(y_1)$ at $-T$ we have
\eqref{eq:cutoffslope}. Thus $|\chi S_1'|\lesssim\sqrt k$
there at every angle. By \eqref{eq:wavegradient} the gradient
on all the indicated balls at $-T$ is $O_*(\sqrt k)$, so
$h|Du^*(-T)|=O_*(k^{-1/2})$ as required.
By \eqref{eq:shorttime} the paths stay within $TM\ll h^2$
of their terminal labels on $[-T,0]$. Thus
\eqref{eq:localpressure} yields
\begin{equation}\label{eq:nextlocal}
 \int_{-T}^0\sup_{y\in\Omega\cup\{y_1\}} \big(|\partial_t[(u^*,Du^*)\circ
    Y^*]|+|D^2p^*\circ Y^*|\big)\dd t \lesssim TM^2h^{-2}\log M_2\leq h^2.
\end{equation}
For the auxiliary fields the same integral is $O_*(T)$.
Consequently \eqref{eq:oldlocal} extends through zero for
the velocities and gradients. For the Hessians,
\[
 \int_I |t|\,\|D^2p^*\circ Y^*-D^2p_a\circ Y_a\|_{L^\infty(\Omega)}\dd t =O_*(h).
\]
By \eqref{eq:actioncomparison}, for sufficiently large $\gamma$,
\begin{equation}\label{eq:oldaction}
 A_{I,\Omega}\geq(4K)^{-1}E_{I,\Omega},\qquad \sup_{I\times\Omega}|\partial_t Y^*-\partial_t Y|
    \leq2K^{-3}.
\end{equation}

\subsection{The next growth interval}
On $(-J+2)/\lambda\leq t\leq-T$ the trial equals $u_e$ and
the time cutoff is one. By \eqref{eq:pathangle} the change in
$\xi_{\rm old}/\Delta$ along $z$ is negligible, so
$S_1'=\Delta^{-1}$ there. Also
$|Y_a(t)^{-1}(z(t))-y_*|=O_*(h)$ by \eqref{eq:positionchange},
so \eqref{eq:cutoffslope} applies.

Write $m,v^+$ for the second ray on the auxiliary path ending
at $y_*$ and $M_a(t)=Du_a(t,Y_a(t,y_*))$ in original units.
The ray solves \eqref{eq:ray} with this gradient and zero forcing.
Changing the auxiliary label to $y_*$ in the gradient and ray
costs $O_*(h)$ by the label derivative bounds. Thus
\eqref{eq:wavegradient} yields
\begin{equation}\label{eq:renew}
 Du^*(t,z(t))=M_a(t)+a_0\sqrt k\,v^+(t)\otimes m(t)+O_*(k^{-1/2}).
\end{equation}
By \eqref{eq:nextlocal} the left side changes by at most $Ch^2$
on $[-T,0]$. The first two terms on the right change by
$O_*(T\sqrt k)$ there by \eqref{eq:auxiliaryorders} and
\eqref{eq:ray}. Hence \eqref{eq:renew} holds through zero.

For the next frame take
\[
 P'=m/|m|,\qquad Q'=v^+/|v^+|,\qquad R'=P'\times Q',\qquad a_f=(P'\cdot M_a Q')(0).
\]
At $y_0$ the normalized ray directions at zero differ from
$P_f,Q_f$ by $O_*(h^2)$, and
$DU_b-D\widehat u_a=O_*(h^2)$ by \eqref{eq:basewave} and
\eqref{eq:anglebounds}. By \eqref{eq:tuning} and the choice of
$R_*$ the two entries at $y_*$ therefore satisfy
\[
 a_f=a_0(a_*+O_*(h^2)+O(K^{-7}))\sim a_0,\qquad |(R'\cdot M_a Q')(0)|\leq K^{-5}.
\]
In time $a_f t$ take
\[
 \begin{aligned}
  B'&=M_a/a_f,\qquad G'=a_0\sqrt k\,|v^+||m|/a_f,\\
  \eps_f&=G'(0)^{-1/2}\sim k^{-1/4},\qquad \lambda_f=a_f/\eps_f .
 \end{aligned}
\]
Normalizing \eqref{eq:ray} yields
\[
 \partial_t P'=-(\Id-P'\otimes P')M_a^\top P',\qquad
    \partial_t Q'=(\Id-Q'\otimes Q')(-M_a Q'+2(P'\cdot M_a Q')P'),
\]
which are the frame equations in \eqref{eq:frame} after division by $a_f$.

At time zero $(\eps_f^2G',B'_{P'Q'},B'_{R'Q'})=(1,1,O(K^{-4}))$.
By \eqref{eq:ray} this triple has $O_*(1)$ first time derivatives
on a terminal interval of inverse polynomial length in $k_a$,
since $\eps_f^2G'=|v^+||m|/(|v^+(0)||m(0)|)$. For
$K_1=K^{c_m}$ with any fixed $c_m>0$,
\[
 (\log K_1)^{3/2}/\lambda_f=O_*(k^{-1/4}),\qquad \eps_f(1+|B'|)=O_*(k^{-1/4}) .
\]
For large $\gamma,K$ the new interval therefore lies in the range
of \eqref{eq:renew}. The bounds on $G',B'$ in \eqref{eq:framebounds}
follow since $K^{-4}=o((\log K_1)^{-30})$.

\subsection{Second variation on all the particles}
In hatted time $s$ write $f_a(s),f_*(s)$ for
\[
 \sup_{y\notin\Omega} \lambda_{\max}\big(D^2\widehat p(s,Y(s/a_0,y))\big)_+
\]
computed with $(p,Y)=(p_a,Y_a),(p^*,Y^*)$, respectively.
By Section~\ref{sec:waves},
\[
 \|f_a\|_\infty\lesssim k_a^c,\qquad \int_{-a_0}^0|s|f_a(s)\dd s\leq\beta+C\eps^2+K^{-2}.
\]
On $[-a_0,-T_p]$ we have by \eqref{eq:secondestimate} and \eqref{eq:fineH}
\[
 f_*(s)\leq f_a(s)+C\ee^{cs/\eps}+\frac{\ee^{\lambda_0 s/d}}{kd^2}+O_*(h),
\]
since changing $Y^*$ to $Y_a$ in the auxiliary Hessian costs
$O_*(h)$ by \eqref{eq:positionchange}.

For $B=B_{3r/2}(y_0)$, disjoint from $\Omega$, write
$g=N^{-\gamma_0}/2$ as in \eqref{eq:matchedaction}.
Using $\int_{-\infty}^0(|s|+T_p/g)\ee^{s/L}\dd s=L^2+LT_p/g$
for $L>0$, we obtain
\begin{equation}\label{eq:earlierH}
 \begin{aligned}
  \int_{-a_0}^{-T_p}(|s|+T_p/g) f_*(s)\dd s &\leq\beta+K^{-2}+C(\eps^2+k^{-1})+O_*(h)\\
  &\quad +C\frac{T_p}{g}(k_a^c+d^{-1})\\
  &\leq\beta+\tfrac14(\log K)^{-2}.
 \end{aligned}
\end{equation}
Indeed $k_a^c\leq d^{-1}$ for large $\gamma/\gamma_a$ and
\[
 T_p/(gd)=2J_p N^{\gamma_0}d\ell^8/\alpha \lesssim J_p N^{\gamma_0+3/4}\ell^{80}.
\]
This is $O(k^{-1})$ by the choice of $b$, and $\eps\leq(\log K)^{-30}$
by \eqref{eq:window}.

On $B$ let $Z$ satisfy \eqref{eq:constraint} for the trial
and write $E_-,E_+$ for the kinetic integrals in hatted time
before and after $-T_p$. By Cauchy--Schwarz with weights
$1,g$ on these intervals, for $s\leq-T_p$,
\[
 \|Z(s)\|_{L^2(B)}^2\leq (|s|-T_p+T_p/g)(E_-+gE_+).
\]
Consequently \eqref{eq:matchedaction} and \eqref{eq:earlierH}
yield
\[
 A_{[-a_0,0],B}\geq \big(1-\beta-\tfrac14(\log K)^{-2}\big)(E_-+gE_+)
    \geq\tfrac12 E_-+\tfrac14 N^{-\gamma_0} E_+ .
\]

On paths ending outside $B$ we have $|X|\geq1$ on the last
interval by Section~\ref{sec:matching}. The additional weighted
cost is at most $C J_p^2 N^c\ell$ by \eqref{eq:matchedH},
since the time scaling cancels the Hessian factor. Thus on
$(\Omega\cup B)^c$ the second estimate in \eqref{eq:twoaction}
holds with $\beta+\tfrac12(\log K)^{-2}$. Together with
\eqref{eq:oldaction} and the bound on $B$ this supplies the
global inverse polynomial lower bound in Proposition~\ref{prop:correction}.

\subsection{Exact correction and order of choices}
In original units apply Proposition~\ref{prop:correction} to
$u^*,p^*$ at order $m$ with $\sigma=K^{-2}$. The initial velocity
of the trial is that of $u_e$. We first specify the required
orders and errors independently of the two frequency exponents.

\emph{Physical orders.}
Take $j=m+3$ in Proposition~\ref{prop:localization}.
Before the divergence correction Section~\ref{sec:matching}
bounds the velocity in $C_t H^j$ and yields, for any prescribed $D$,
\[
 \|\partial_{t,x}^{\leq j-1}(f,g)\|_{C_t L^2}\leq k^{-D} .
\]
The extra derivative in $\partial_\zeta E_\theta$ accounts for the
loss of one order. The correction \eqref{eq:compactcorrection}
gains one spatial derivative and commutes with $\partial_t$.
Thus the velocity retains the $H^j$ bound and the momentum
error in $C_t H^m$ costs only a polynomial factor.

By \eqref{eq:profilegain}, \eqref{eq:finebounds} and the flow
estimates of Sections~\ref{sec:preparation} and~\ref{sec:matching},
the powers of $k$ at these orders are independent of the numbers
of corrections. Take $\Lambda=k^{b_0}$ with $b_0\geq1$ large enough
to dominate the left side of \eqref{eq:trialnorm},
$8\max(K,N^{\gamma_0})$ and the losses in converting profile
errors, including the divergence correction. Include also the
factors in the stability estimates below, computed from the trial
bounds alone. With $\kappa_m\geq4$
from Proposition~\ref{prop:correction} take
\begin{equation}\label{eq:lastprecision}
 \eta=\Lambda^{-4},\qquad 16d_0\geq b_0(\kappa_m+6).
\end{equation}
Thus profile errors at most $N^{-d_0}$ suffice since
\[
 \|R\|_{C_tH^m}\leq\Lambda^2 N^{-d_0}\leq\Lambda^{-\kappa_m}\eta .
\]

\emph{Numbers of updates.}
For localization use \eqref{eq:profilegain} with $i_0\geq1$ such that
\[
 b-c+2i_0>d_0,\qquad j_0=j+11i_0.
\]
The required input order is $j_0+2$. At this order let $k^C$
cover the losses in \eqref{eq:baseerrors} and the conversion
of the preparation errors, including the final differences
in Section~\ref{sec:preparation}. The $i$-th increment in
\eqref{eq:finebounds} is at most $k^{-4i}$ since the first
is $O_*(k^{-10})\leq k^{-4}$. Thus take
\[
 4i>C+16d_0,\qquad j_0+4+2i\ \text{slow derivatives},\qquad
    j_0+3\ \text{angular derivatives}.
\]
This reserves two slow derivatives for the residuals and one
angular derivative for the divergence.

The remaining requirements on $b_*,f_e$ and the phase error
are a finite list of accuracies $k^{-l}$ at orders $j'$, including
the losses from $(h\Delta)^{-1}$ in \eqref{eq:pathangle} and
\eqref{eq:oldangle}. For the second oscillation take
\[
 l_0+1>(1+q)(j'+2)+l
\]
for every such pair by \eqref{eq:waveaccuracy} and
\eqref{eq:physicalerror}, leaving the inherited $f_{u_a}$ to
be controlled separately. The Taylor conditions of
Section~\ref{sec:alignment} stop at degree $q+1$, so $\nu$ can
be fixed as soon as $q$ is known.

\emph{The two frequencies.}
By \eqref{eq:auxiliaryorders}, each required background bound for
the second oscillation costs $k_a^c$ with $c$ independent of the
accuracy of the first. The same holds for $R_*^{-1}$ and all
background losses in the ray estimates, Corollary~\ref{cor:mean}
and the subsequent construction, since each uses only a finite
list of these bounds.
For the resulting finite list of $C,c,\theta,l>0$ choose the ratio
$\gamma/\gamma_a$ so that
\[
 \frac{\gamma}{\gamma_a}>\max\left\{1,\frac{c+l}{\theta}\right\},
    \qquad C k_a^c k^{-\theta}=C K^{c\gamma_a-\theta\gamma}\leq K^{-l}
\]
for each fixed $\gamma_a>1$ and large $K$. This absorbs the background
losses in all estimates normalized by powers of $k$.

For each required accuracy $k^{-l}$ of the inherited error
$f_{u_a}$ take $D>(\gamma/\gamma_a)l+1$ in \eqref{eq:auxiliaryorders}.
Increase $D$ also to ensure $\|Df_{u_a}\|_\infty\leq(2\Lambda)^{-1}$
in Corollary~\ref{cor:mean}, whose $\Lambda$ costs only a fixed
power of $k_a$. Now choose the number of auxiliary updates and
$\gamma_a$ as in \eqref{eq:auxiliaryorders}. With both exponents
fixed, the time cutoff errors are negligible since for every
fixed $c,l>0$,
\[
 \ee^{-cJ}+\ee^{-\lambda_0 J_2}+\ee^{-J_p/8}=o(k^{-l}) .
\]
This verifies \eqref{eq:lastprecision} and the hypotheses of
Proposition~\ref{prop:correction}.

\subsection{Verification of the iteration estimates}
For the exact solution $u_1,p_1$ and terminal flow $Y_1$ we have
\[
 \|u_1-u^*,Y_1-Y^*\|_{C_t H^m} +\|\nabla(p_1-p^*)\|_{C_t H^{m-1}}\leq2\eta .
\]
By Sobolev embedding and the mean value theorem,
\[
 \|(Du_1,D^2p_1)\circ Y_1-(Du^*,D^2p^*)\circ Y^*\|_\infty
    \lesssim \eta\big(1+\|D^2u^*,D^3p^*\|_\infty\big).
\]
By \eqref{eq:actioncomparison} and the choice of $\Lambda$,
the lower bounds decrease by at most $\Lambda\eta=\Lambda^{-3}$.
They remain at least $(8K)^{-1}$ on $\Omega$ and $N^{-\gamma_0}/8$
on $B$. For $\Omega_1=\Omega\cup B$,
\[
 \beta_1\leq\beta+\tfrac12(\log K)^{-2}+\Lambda^{-3}
    \leq\beta+(\log K)^{-2},\qquad \rho_1\leq\rho+3K^{-2},
\]
since the two mean inverses and the final correction each
cost at most $K^{-2}$ in support radius.

By \eqref{eq:matchedspeed} and $a_0\geq K^{-1}$,
\[
 |u_1(0,y_0+r_v N_f)|\geq\frac{k^4}{2\sqrt2 K}-C\eta>2m .
\]
This point lies in $B$. Since $T<J/\lambda<(\log K)^{-10}$,
$u_1-u$ consists only of the mean and correction terms for
$t\leq-(\log K)^{-10}$. Thus Section~\ref{sub:waveexact} and the final
correction yield \eqref{eq:iterationvelocity}. The auxiliary estimates,
\eqref{eq:positionchange} and \eqref{eq:oldaction} yield \eqref{eq:iterationpaths}.

At $y_1$ in \eqref{eq:nextparticle}, replacing $Du^*\circ Y^*$ in
\eqref{eq:renew} by $Du_1\circ Y_1$ leaves an error after division by $a_f$
of $O_*(k^{-1/2})+O(K\Lambda^{-3})\leq K^{-4}$. This verifies
\eqref{eq:framebounds}. The correction supplies \eqref{eq:size} with
\[
 K_1=(\Lambda/\eta)^{\kappa_m}=\Lambda^{5\kappa_m}=K^{c_m},\qquad
    c_m=5\gamma b_0\kappa_m .
\]
Then $K_1\geq k^{20}$ and the lower bound on $\Omega_1$ is at least
$(8\max(K,N^{\gamma_0}))^{-1}\geq K_1^{-1}$. Since $a_f\sim a_0$
and $\eps_f^{-1}\sim k^{1/4}$,
\[
 (\log K_1)^{30}\ll K^{-1}k^{1/4}\lesssim \lambda_f,\eps_f^{-1}
    \lesssim K k^{1/4}\ll K_1 ,
\]
as required in \eqref{eq:window}. Finally, $|y_1-y_*|\leq2TM\ll h^2$
and $R_*^{-1}$ costs only a power of $k_a$, so
\[
 K_1^{-1}\leq h^3,\qquad 3r/2\ll h\ll R_*\sim |y_1-y_0|<K^{-2}.
\]
Thus $B\subset B_{K^{-2}}(y_0)$, $B_{1/K_1}(y_1)\cap\Omega_1=\varnothing$
and $|y_1|\leq1-K^{-1}+K^{-2}\leq1-K_1^{-1}$.
This completes the proof of Proposition~\ref{prop:main} uniformly
for fixed $m$, and hence of Theorem~\ref{thm:main}.\hfill$\square$

\end{document}